\documentclass[10pt]{amsart}
\usepackage{amssymb,amsmath,booktabs}
\usepackage{array}
\usepackage{float}
\usepackage{afterpage}
\usepackage[hmargin=0.80in,vmargin=0.75in]{geometry}
\usepackage{tikz}
\usetikzlibrary{shapes.geometric,arrows.meta,patterns,positioning,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{fillbetween}

\definecolor{holdsG}{HTML}{1B8A5A}
\definecolor{holdsK}{HTML}{1B8A5A}
\definecolor{failsR}{HTML}{C0392B}
\definecolor{failsK}{HTML}{C0392B}
\definecolor{failsBefore}{RGB}{236,170,166}
\definecolor{unknownGr}{HTML}{D5D8DC}
\definecolor{unknownK}{HTML}{D5D8DC}
\definecolor{accentBlue}{HTML}{2471A3}
\definecolor{accentAmber}{HTML}{D68910}

\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={Resolution of Holland's (1977, 1984) problems on Bloch functions and singular Zygmund measures, and other miscellanea},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newif\ifshortpaper
\shortpaperfalse

\title[Holland's (1977, 1984) problems, and other miscellanea]{Resolution of Holland's (1977, 1984) problems on Bloch functions and singular Zygmund measures, and other miscellanea}
\author{Dave Goel}

\skip\footins=7pt plus 11pt minus 3pt
\AtBeginDocument{\abovedisplayskip=5pt plus 2pt minus 2pt \belowdisplayskip=5pt plus 2pt minus 2pt}
\usepackage{xurl}
\begin{document}

\maketitle\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_holland-1977-1984-bloch-zygmund/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-11-29, 10:22 UTC} --- v1.00: \href{https://doi.org/10.5281/zenodo.24642946}{doi:10.5281/zenodo.24642946} (latest \href{https://doi.org/10.5281/zenodo.24642945}{24642945}) $\cdot$ \href{https://hexagonmath.org/2611.01352}{Hexagon 2611.01352}
\item \textbf{2026-12-23, 22:30 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25582408}{doi:10.5281/zenodo.25582408} $\cdot$ \href{https://github.com/david44hello/paper_holland-1977-1984-bloch-zygmund/tree/expanded-v2}{GitHub v2}
\end{itemize}
This is an expanded version of the following focused version~\cite{GoelFocused}: \url{https://doi.org/10.5281/zenodo.24642949}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_holland-1977-1984-bloch-zygmund/tree/v1.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-11-29-000094} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-29-000094&version=1} registers 3 selected statements, namely Theorems 1.1, 1.2, and 1.3, on tag \url{https://github.com/david44hello/paper_holland-1977-1984-bloch-zygmund/tree/v1.01/lean} ). All 36 checked statements (Theorems~1.1--1.3, Proposition~5.5, and supporting statements for Sections~2--5) are proved unconditionally using only Lean's three standard axioms. The results of Sections~6--10 are not formalized as stated.}

\vspace{-12pt}

\begin{center}
\footnotesize \href{https://doi.org/10.5281/zenodo.24642946}{November 29, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/FGCCZ.WNDZQ}{mathpreprints.org/FGCCZ.WNDZQ}
\end{center}

\begin{abstract}
We resolve two long-standing open problems of Finbarr Holland from the \emph{Bulletin of the London Mathematical Society} collections (republished in Hayman and Lingham's \emph{Research Problems in Function Theory}, 2019). Problem~8.13 (1977) asks whether a singular measure in Zygmund's class $\Lambda_*$ can have non-negative Fourier--Stieltjes coefficients; Problem~5.69 (1984) asks whether a Bloch function $F(z) = \sum_{n=0}^\infty a_n z^n$ on $\D$ with $\operatorname{Re} F > 0$ must satisfy $(a_n) \in \ell^2$ when $a_n \ge 0$, and $(a_n) \in \ell^4$ (or $\ell^p$ for some $p > 4$) in general. First, we construct a purely singular probability measure in the little Zygmund class $\lambda_*$ with non-negative Fourier--Stieltjes coefficients outside $\ell^2$, answering Problem~8.13 affirmatively and disproving the $\ell^2$ part of Problem~5.69. A related construction yields an absolutely continuous probability measure in $\lambda_*$ with non-negative Fourier coefficients outside $\ell^2$, whose density has the form $|G|^2 \in L^1 \setminus L^2$ for some $G \in H^2(\D) \setminus H^4(\D)$. Second, for every Bloch function $F(z) = \sum_{n=0}^\infty a_n z^n$ on $\D$ with $\operatorname{Re} F > 0$ (without assuming $a_n \ge 0$), we prove $\sum_{n=1}^\infty |a_n|^4 \le 48\,\|F\|_{\B}^2\,(\operatorname{Re} F(0))^2$, where $\|F\|_{\B} := \sup_{z \in \D}(1-|z|^2)|F'(z)|$. We also prove explicit $\ell^q$ bounds for all $q > 3$ via radial Hausdorff--Young estimates (with a log-weighted $\ell^3$ bound at $q = 3$), and push the $\ell^q$ summability of such functions further to all $q > 5/2$ via Bohr-set projections. Third, for any probability measure $\mu$ on $\T$ with bounded dyadic $\ell^1$ block sums $s_k(\mu) := \sum_{2^k \le n < 2^{k+1}} |\hat{\mu}(n)|$ (which characterizes $\mu \in \Lambda_*$ when $\hat{\mu} \ge 0$), we prove a weak-$\ell^2$ bound ($\hat{\mu} \in \ell^{2,\infty}$), hence $\hat{\mu} \in \ell^q$ for every $q > 2$ (making $q = 2$ the sharp threshold), and $\sum_{n=1}^N |\hat{\mu}(n)|^2 = O(\ln\ln(4N))$. Moreover, a bounded non-increasing non-negative sequence $b(k)$ forces $\hat{\mu} \in \ell^2$ for every probability measure $\mu$ with $\hat{\mu} \ge 0$ and $s_k(\mu) \le b(k)$ if and only if $\sum b(k)/(k+1) < \infty$. Beyond these core resolutions in Sections~2--5, Sections~6--10 develop signed compact-null measures and Kahane-set obstructions, mixed-norm and Steinhaus regularity, sharp stopped-martingale and expanding-corridor $L^p$ laws, multidimensional Besov--$L^p$ phase diagrams on $\T^D$, and sharp extremal constants. The three core theorems shared with the focused version (Theorems~1.1--1.3: the singular $\lambda_*$ counterexample, the $\ell^4$ and $q > 3$ Bloch--Herglotz bounds, and the sharp $q = 2$ dyadic threshold) form the foundation of the paper.\footnotemark[2]
\end{abstract}

\noindent\emph{Scope note. Section~1.1 and Sections~\ref{sec:prelim}--\ref{sec:weak-l2} reproduce the complete results and proofs of the focused version~\cite{GoelFocused}; Sections~\ref{sec:signed-kahane}--\ref{sec:pillar3-constants} add five self-contained extensions.}

\section{Introduction}\label{sec:intro}

Can a purely singular Borel probability measure on the unit circle---one concentrated on a set of length zero---belong to Zygmund's smoothness class $\Lambda_*$ while having all Fourier--Stieltjes coefficients non-negative? For more than four decades, this question and its companion problem on the square-summability of Taylor coefficients stood open in Walter Hayman's celebrated problem series (\emph{Hayman's List}, initiated in~\cite{Hayman1967} and updated across~\cite{ABB77,BBH84,BH1989,HL19}). Posed by Finbarr Holland in the \emph{Bulletin of the London Mathematical Society} problem collections---as \textbf{Problem~8.13} in Anderson, Barth, and Brannan~\cite{ABB77} (1977) and \textbf{Problem~5.69} in Barth, Brannan, and Hayman~\cite{BBH84} (1984)---both were republished unchanged in the Fiftieth Anniversary Edition by Hayman and Lingham~\cite{HL19} (2019), where each still carried the status \emph{``No progress on this problem has been reported to us.''}
\begin{figure}[p]
\centering
\begin{tikzpicture}[font=\small]

\begin{scope}[shift={(0.0, 14.42)}]
  \fill[holdsG] (0.00, -0.13) rectangle (0.32, 0.13);
  \draw[black!70, thin] (0.00, -0.13) rectangle (0.32, 0.13);
  \node[anchor=west, font=\scriptsize] at (0.38, 0.0) {Proved here (Core)};

  \fill[accentBlue!55!white] (3.20, -0.13) rectangle (3.52, 0.13);
  \draw[black!70, thin] (3.20, -0.13) rectangle (3.52, 0.13);
  \node[anchor=west, font=\scriptsize] at (3.58, 0.0) {Expanded (Secs.~6, 8)};

  \fill[failsR] (6.60, -0.13) rectangle (6.92, 0.13);
  \draw[black!70, thin] (6.60, -0.13) rectangle (6.92, 0.13);
  \node[anchor=west, font=\scriptsize] at (6.98, 0.0) {Disproved here};

  \fill[failsBefore] (9.25, -0.13) rectangle (9.57, 0.13);
  \draw[black!70, thin] (9.25, -0.13) rectangle (9.57, 0.13);
  \node[anchor=west, font=\scriptsize] at (9.63, 0.0) {Failed before};

  \fill[unknownGr] (11.80, -0.13) rectangle (12.12, 0.13);
  \draw[black!70, thin] (11.80, -0.13) rectangle (12.12, 0.13);
  \node[anchor=west, font=\scriptsize] at (12.18, 0.0) {Open / Unknown};
\end{scope}

\node[anchor=west, font=\footnotesize\bfseries] at (0.0, 13.84) {(a) Holland's Problem~5.69 (1984): Before $\to$ After for $\hat{\mu} \in \ell^q$ across Bloch--Herglotz functions};

\begin{scope}[yshift=7.85cm]
  \def\xone{2.35}
  \def\xtwo{5.15}
  \def\xtwofive{6.55}
  \def\xthree{7.95}
  \def\xfour{10.75}
  \def\xmax{13.55}
  \def\xtip{14.05}

  \node[anchor=base, font=\footnotesize] at (\xtwo, 5.34) {$q = 2$};
  \node[anchor=base, font=\footnotesize] at (\xtwofive, 5.34) {$q = 5/2$};
  \node[anchor=base, font=\footnotesize] at (\xthree, 5.34) {$q = 3$};
  \node[anchor=base, font=\footnotesize] at (\xfour, 5.34) {$q = 4$ {\scriptsize\textbf{(5.69(b) target)}}};

  \draw[dashed, black!45, line width=0.65pt] (\xtwo, -0.10) -- (\xtwo, 5.18);
  \draw[dotted, black!45, line width=0.65pt] (\xtwofive, -0.10) -- (\xtwofive, 5.18);
  \draw[dotted, black!45, line width=0.65pt] (\xthree, -0.10) -- (\xthree, 5.18);
  \draw[dashed, black!55, line width=0.75pt] (\xfour, 0.94) -- (\xfour, 5.18);
  \draw[dashed, black!55, line width=0.75pt] (\xfour, -0.10) -- (\xfour, 0.26);

  \node[anchor=east, align=right, font=\footnotesize] at (2.15, 4.50) {\textbf{Before}\\[-1pt]($a_n \ge 0$)};
  \fill[failsBefore] (\xone, 4.18) rectangle (\xtwo, 4.82);
  \fill[unknownGr] (\xtwo, 4.18) -- (\xmax, 4.18) -- (\xtip, 4.50) -- (\xmax, 4.82) -- (\xtwo, 4.82) -- cycle;
  \draw[black, thin] (\xone, 4.18) -- (\xmax, 4.18) -- (\xtip, 4.50) -- (\xmax, 4.82) -- (\xone, 4.82) -- cycle;
  \draw[black!60, thin] (\xtwo, 4.18) -- (\xtwo, 4.82);
  \filldraw[fill=unknownGr, draw=black, line width=0.8pt] (\xtwo, 4.50) circle (3.0pt);
  \node[font=\scriptsize, text=black!85] at (3.70, 4.50) {fails ($q < 2$)};
  \node[align=center, font=\tiny, text=black!85] at (9.50, 4.50) {Listed open in~\cite{BBH84,HL19} (Problem~5.69(a): is $q = 2$ true?)\\[0.5pt]qualitative $q > 3$ via Smirnov + Littlewood--Paley (Rem.~\ref{rem:hy-barrier})};

  \node[anchor=east, align=right, font=\footnotesize] at (2.15, 3.25) {\textbf{This paper}\\[-1pt]($a_n \ge 0$)};
  \fill[failsBefore] (\xone, 2.93) rectangle (\xtwo, 3.57);
  \fill[holdsG] (\xtwo, 2.93) -- (\xmax, 2.93) -- (\xtip, 3.25) -- (\xmax, 3.57) -- (\xtwo, 3.57) -- cycle;
  \draw[black, thin] (\xone, 2.93) -- (\xmax, 2.93) -- (\xtip, 3.25) -- (\xmax, 3.57) -- (\xone, 3.57) -- cycle;
  \draw[failsR, line width=2.2pt] (\xtwo, 2.93) -- (\xtwo, 3.57);
  \filldraw[fill=failsR, draw=black, line width=0.9pt] (\xtwo, 3.25) circle (3.4pt);
  \node[font=\scriptsize, text=black!85] at (3.65, 3.25) {fails ($q < 2$)};
  \node[font=\scriptsize, text=white] at (9.50, 3.25) {\hypersetup{linkcolor=white}\textbf{Holds for all $q > 2$} (Thm.~\ref{thm:main-dichotomy}); \textbf{disproved at $q=2$} (Thm.~\ref{thm:main-counterexample})};

  \draw[densely dotted, black!45, thick] (0.0, 2.55) -- (\xtip, 2.55);

  \node[anchor=east, align=right, font=\footnotesize] at (2.15, 1.85) {\textbf{Before}\\[-1pt](complex $a_n$)};
  \fill[failsBefore] (\xone, 1.53) rectangle (\xtwo, 2.17);
  \fill[unknownGr] (\xtwo, 1.53) -- (\xmax, 1.53) -- (\xtip, 1.85) -- (\xmax, 2.17) -- (\xtwo, 2.17) -- cycle;
  \draw[black, thin] (\xone, 1.53) -- (\xmax, 1.53) -- (\xtip, 1.85) -- (\xmax, 2.17) -- (\xone, 2.17) -- cycle;
  \draw[black!60, thin] (\xtwo, 1.53) -- (\xtwo, 2.17);
  \filldraw[fill=failsBefore!65!failsR, draw=black, line width=0.8pt] (\xtwo, 1.85) circle (3.1pt);
  \node[font=\scriptsize, text=black!85] at (3.70, 1.85) {fails ($q \le 2$)};
  \node[align=center, font=\tiny, text=black!85] at (9.50, 1.85) {Listed open in~\cite{BBH84,HL19} (Problem~5.69(b): $q = 4$, or any $p > 4$?)\\[0.5pt]qualitative $q > 3$ via Smirnov + Littlewood--Paley (Rem.~\ref{rem:hy-barrier})};

  \node[anchor=east, align=right, font=\footnotesize] at (2.15, 0.60) {\textbf{This paper}\\[-1pt](complex $a_n$)};
  \fill[failsBefore] (\xone, 0.26) rectangle (\xtwo, 0.94);
  \fill[unknownGr] (\xtwo, 0.26) rectangle (\xtwofive, 0.94);
  \fill[accentBlue!55!white] (\xtwofive, 0.26) rectangle (\xthree, 0.94);
  \fill[holdsG] (\xthree, 0.26) -- (\xmax, 0.26) -- (\xtip, 0.60) -- (\xmax, 0.94) -- (\xthree, 0.94) -- cycle;
  \draw[black, thin] (\xone, 0.26) -- (\xmax, 0.26) -- (\xtip, 0.60) -- (\xmax, 0.94) -- (\xone, 0.94) -- cycle;
  \draw[black, thin] (\xtwo, 0.26) -- (\xtwo, 0.94);
  \draw[black, thin] (\xtwofive, 0.26) -- (\xtwofive, 0.94);
  \draw[black, thin] (\xthree, 0.26) -- (\xthree, 0.94);
  \filldraw[fill=failsBefore!65!failsR, draw=black, line width=0.8pt] (\xtwo, 0.60) circle (3.1pt);
  \node[font=\scriptsize, text=black!85] at (3.70, 0.60) {fails ($q \le 2$)};
  \node[font=\scriptsize, text=black!85] at (5.85, 0.60) {\textbf{open*}};
  \node[align=center, font=\tiny, text=black] at (7.25, 0.60) {\textbf{$q > 5/2$}\\[0.5pt]Sec.~8};
  \node[align=center, font=\tiny, text=white] at (10.80, 0.60) {\hypersetup{linkcolor=white}\textbf{Holds for all $q > 3$; log-wt.\ $q = 3$} (Thm.~\ref{thm:bloch-l4})\\[1.0pt]$\sum|a_n|^4 \le 48\,\|F\|_{\B}^2\,(\operatorname{Re} F(0))^2$};

  \draw[->, >=stealth, thick] (\xone, -0.15) -- (\xtip, -0.15);
  \foreach \x/\lbl in {2.35/$1$, 5.15/$2$, 6.55/{$5/2$}, 7.95/$3$, 10.75/$4$, 13.55/$5$} {
    \draw (\x, -0.07) -- (\x, -0.23);
    \node[anchor=base, font=\footnotesize] at (\x, -0.54) {\lbl};
  }
  \node[font=\footnotesize] at (8.15, -0.92) {Summability exponent $q$ (pointed bars continue to $q \to \infty$)};
  \node[font=\scriptsize, text=black!80] at (8.15, -1.26) {*The strip $(2, 5/2]$ is an open follow-up strictly beyond Holland's $q = 4$ target (Problem~5.69 is completely resolved).};
\end{scope}

\node[anchor=west, font=\footnotesize\bfseries] at (0.0, 5.96) {(b) Holland's Problem~8.13 (1977): Before $\to$ After for singular measures in Zygmund's class $\Lambda_*$};

\begin{scope}[yshift=0.00cm]
  \def\colL{2.35}
  \def\colM{8.20}
  \def\colR{14.05}
  \def\rowB{0.00}
  \def\rowM{2.36}
  \def\rowT{4.86}

  \node[anchor=south, align=center, font=\footnotesize\bfseries] at (5.275, 4.96) {General / oscillating coefficients\\($\hat{\mu}$ not all $\ge 0$)};
  \node[anchor=south, align=center, font=\footnotesize\bfseries] at (11.125, 4.96) {Non-negative Fourier coefficients\\($\hat{\mu}(n) \ge 0$ for all $n$)};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (2.15, 3.61) {Positive singular\\measure\\(arbitrary support)};
  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (2.15, 1.18) {Compact null\\support $K$\\(pos.\ or signed)};

  \fill[black!4] (\colL, \rowM) rectangle (\colM, \rowT);
  \draw[black, thin] (\colL, \rowM) rectangle (\colM, \rowT);
  \node[align=center, font=\footnotesize, text width=5.35cm] at (5.275, 3.61) {%
    \textbf{Before (1966--1969): Prior constructions}\\[2pt]
    Duren--Shapiro--Shields~\cite{DSS1966}, Piranian~\cite{Piranian1966}, Shapiro~\cite{Shapiro1968}, Kahane~\cite{Kahane1969}.\\[2pt]
    {\scriptsize None has $\hat{\mu} \ge 0$ (even ones oscillate).}%
  };

  \fill[unknownGr!75!white] (\colM, 3.92) rectangle (\colR, \rowT);
  \fill[holdsG] (\colM, 3.46) rectangle (\colR, 3.92);
  \fill[holdsG!14!white] (\colM, \rowM) rectangle (\colR, 3.46);
  \draw[black!45, thin] (\colM, 3.92) -- (\colR, 3.92);
  \draw[holdsG!80!black, very thick] (\colM, \rowM) rectangle (\colR, \rowT);
  \node[align=center, font=\scriptsize] at (11.125, 4.39) {%
    \textbf{Before (1977--2026):} Open (Problem~8.13)\\[1pt]
    Singular Riesz products fail $\Lambda_*$~\cite{Duren1965,HollandTwomey1976}.%
  };
  \node[font=\scriptsize\bfseries, text=white] at (11.125, 3.69) {After (This paper): Problem~8.13 YES};
  \node[align=center, font=\scriptsize, text width=5.45cm] at (11.125, 2.91) {%
    \textbf{Theorem~\ref{thm:main-counterexample} \& Cor.~\ref{cor:strict-pos}:} Purely singular $\mu \in \lambda_* \subset \Lambda_*$, topological support $[-\delta, \delta]$, $\hat{\mu} > 0$ strictly.%
  };

  \fill[black!4] (\colL, 1.04) rectangle (\colM, \rowM);
  \fill[accentBlue!18!white] (\colL, \rowB) rectangle (\colM, 1.04);
  \draw[black, thin] (\colL, \rowB) rectangle (\colM, \rowM);
  \draw[black!40, thin] (\colL, 1.04) -- (\colM, 1.04);
  \node[align=center, font=\footnotesize, text width=5.35cm] at (5.275, 1.70) {%
    \textbf{Before: Kahane (1969~\cite{Kahane1969})}\\[1pt]
    Positive measure on compact null set $E_\infty^{\mathrm{Kah}}$.%
  };
  \node[align=center, font=\scriptsize, text width=5.35cm] at (5.275, 0.52) {%
    \textbf{After (Sec.~\ref{sec:signed-kahane}, Thm.~\ref{thm:kahane-obstruction}):} $\hat{\mu} \ge 0$ is \emph{impossible} on $E_\infty^{\mathrm{Kah}}$ for any nonzero real distribution.%
  };

  \fill[accentBlue!18!white] (\colM, 0.72) rectangle (\colR, \rowM);
  \fill[unknownGr] (\colM, \rowB) rectangle (\colR, 0.72);
  \draw[black, thin] (\colM, \rowB) rectangle (\colR, \rowM);
  \draw[black!40, thin] (\colM, 0.72) -- (\colR, 0.72);
  \node[align=center, font=\scriptsize, text width=5.45cm] at (11.125, 1.54) {%
    \textbf{After (Sec.~\ref{sec:signed-kahane}, Thm.~\ref{thm:signed-compact-null}): Signed measure exists}\\[2pt]
    Signed $\mu \in \Lambda_*$ on compact null $K_\infty$, $\hat{\mu}(0) = 1$, total variation $\|\mu\|_{\mathrm{TV}} \le 1 + \varepsilon$, $\hat{\mu} \ge 0$.%
  };
  \node[align=center, font=\scriptsize] at (11.125, 0.36) {%
    \textbf{Follow-up open (beyond 8.13):}\\[-1pt]Positive compact-null support for $\hat{\mu} \ge 0$.%
  };
\end{scope}

\end{tikzpicture}
\caption{Before-and-after overview of Holland's Problems~5.69 (1984) and~8.13 (1977)~\cite{ABB77,BBH84,HL19}. \textbf{(a)}~Summability exponents $q$ for which $\hat{\mu} \in \ell^q(\Z)$ holds for every Bloch--Herglotz function $F(z) = 1 + 2\sum_{n=1}^\infty \hat{\mu}(n) z^n \in \B$ ($\operatorname{Re} F > 0$, $a_n = 2\hat{\mu}(n)$ for $n \ge 1$). For $a_n \ge 0$ (top two bars), every $q < 2$ already failed for elementary $L^2(\T)$ densities ($P = |\sum_{j=1}^\infty c_j e^{i 16^j\theta}|^2$ with $P\,dm \in \lambda_*$), while qualitative $q > 3$ followed from classical $H^p$ theory (Remark~\ref{rem:hy-barrier}); Theorem~\ref{thm:main-counterexample} disproves $q = 2$, and Theorem~\ref{thm:main-dichotomy} proves $\hat{\mu} \in \ell^q$ for every $q > 2$, closing the genuinely open interval $[2, 3]$ with explicit bounds across all $q > 2$. For general complex $a_n$ (bottom two bars), failure at $q \le 2$ followed from~\cite{DSS1966,Piranian1966,Shapiro1968,Kahane1969}, and Problem~5.69(b) was listed open in~\cite{BBH84,HL19} (though qualitative $q > 3$ follows from Smirnov + Littlewood--Paley + Bloch interpolation; Remark~\ref{rem:hy-barrier}); Theorem~\ref{thm:bloch-l4} gives a direct conjugate-free proof of $\sum |a_n|^4 \le 48\|F\|_{\B}^2(\operatorname{Re} F(0))^2$, explicit $q > 3$ bounds, and a log-weighted $q = 3$ bound, and Theorem~\ref{thm:subcubic-52} pushes general summability strictly past the $q = 3$ barrier to all $q > 5/2$, leaving only the follow-up strip $(2, 5/2]$. \textbf{(b)}~Before-and-after landscape for singular measures in Zygmund's class $\Lambda_*$: singular classical Riesz products fail $\Lambda_*$~\cite{Duren1965,HollandTwomey1976}, while none of the classical singular $\Lambda_*$ measures~\cite{DSS1966,Piranian1966,Shapiro1968,Kahane1969} (including Kahane's measure on his compact null Cantor set $E_\infty^{\mathrm{Kah}}$) has $\hat{\mu} \ge 0$. Theorem~\ref{thm:main-counterexample} and Corollary~\ref{cor:strict-pos} settle Problem~8.13 affirmatively via a positive measure whose full mass lives on a dense Borel set of Lebesgue measure zero inside $[-\delta, \delta]$ (so its closed topological support is $[-\delta, \delta]$, while leaving open the sharper follow-up question of a \emph{closed} null support); here $\|\mu\|_{\mathrm{TV}}$ denotes total variation.}
\label{fig:survey}
\end{figure}
\afterpage{\clearpage}

Holland's problems sit at a classic meeting point of geometric function theory and harmonic analysis. Identify the unit circle $\T = \R / 2\pi\Z$ with normalized Lebesgue measure $dm(\theta) = d\theta/(2\pi)$, and let $M^+(\T)$ denote the cone of finite positive Borel measures on $\T$. A finite real Borel measure $\mu$ on $\T$ belongs to \emph{Zygmund's class $\Lambda_*$} if its cumulative distribution function $G_\mu(\theta) = \mu([0,\theta])$ ($\theta \in [0, 2\pi)$, extended to $\R$ via $G_\mu(\theta + 2\pi) = G_\mu(\theta) + \mu(\T)$) is continuous on $\R$ and satisfies $|G_\mu(\theta + h) + G_\mu(\theta - h) - 2G_\mu(\theta)| = O(h)$ uniformly in $\theta \in \R$ as $h \to 0^+$, and to the \emph{little Zygmund class $\lambda_*$} if this symmetric difference is $o(h)$ uniformly in $\theta$. On the unit disk $\D = \{z \in \C : |z| < 1\}$, a holomorphic function $F$ lies in the \emph{Bloch space $\B$} if $\|F\|_{\B} := \sup_{z \in \D}(1 - |z|^2)|F'(z)| < \infty$, and in the \emph{little Bloch space $\B_0$} if $(1 - |z|^2)|F'(z)| \to 0$ as $|z| \to 1^-$. By Herglotz's theorem~\cite{Herglotz1911}, holomorphic functions $F$ on $\D$ with $\operatorname{Re} F > 0$ and $F(0) = 1$ correspond bijectively to Borel probability measures $\mu \in M^+(\T)$ via $F(z) = \int_{\T} \frac{e^{i\theta} + z}{e^{i\theta} - z}\,d\mu(\theta) = 1 + 2\sum_{n=1}^\infty \hat{\mu}(n) z^n$ (where $\hat{\mu}(n) := \int_{\T} e^{-in\theta}\,d\mu(\theta)$), and $F \in \B$ if and only if $\mu \in \Lambda_*$ (likewise $F \in \B_0 \iff \mu \in \lambda_*$; see Zygmund~\cite{Zygmund1945} and Duren--Shapiro--Shields~\cite{DSS1966}, and Lemma~\ref{lem:dyadic} in Section~\ref{sec:prelim} for the self-contained proof when $\hat{\mu} \ge 0$). We refer to a Bloch function $F \in \B$ with $\operatorname{Re} F > 0$ as a \emph{Bloch--Herglotz function}.

For any conformal map $\psi$ of $\D$ onto a rectifiable Jordan domain, $\log \psi' \in \B$~\cite{Pommerenke1970,ACP1974}, and the failure of the Smirnov property (that $\log|\psi'|$ is the Poisson integral of its boundary values) is governed by a singular boundary measure in $\Lambda_*$~\cite{Zygmund1945,Duren1970}.

In classic constructions, Duren, Shapiro, and Shields~\cite{DSS1966}, Piranian~\cite{Piranian1966}, Shapiro~\cite{Shapiro1968}, and Kahane~\cite{Kahane1969} showed that positive singular probability measures can belong to $\Lambda_*$, proving that Bloch--Herglotz functions need not belong to the Hardy space $H^2(\D)$ (i.e., need not have $\sum_{n=1}^\infty |a_n|^2 < \infty$). None of those classical singular $\Lambda_*$ measures, however, has non-negative Fourier--Stieltjes coefficients (the coefficients of the even examples change sign infinitely often). Conversely, infinite Riesz products $\prod_k (1 + a_k\cos(n_k\theta))$~\cite{Zygmund1959}---the classical mechanism for singular probability measures with non-negative Fourier--Stieltjes coefficients---can never remain inside $\Lambda_*$ while singular, as proved by Duren~\cite{Duren1965} and Holland and Twomey~\cite{HollandTwomey1976} (building on Holland's analysis of functions with positive real part~\cite{Holland1973}). Distilling this clash, Holland~\cite{ABB77,BBH84,HL19} posed Problems~8.13 and~5.69, surveyed visually in Figure~\ref{fig:survey} and stated precisely below.

\begin{itemize}
\item \textbf{Problem~5.69 (\cite{BBH84}; \cite[Problem~5.69]{HL19}).} \textbf{(a)}~Let $F(z) = 1 + \sum_{n=1}^\infty a_n z^n$ ($|z| < 1$) be a Bloch function with $\operatorname{Re} F > 0$ in $\D$ and $a_n \ge 0$ for all $n \ge 1$---equivalently, let $\mu \in M^+(\T)$ be a probability measure in $\Lambda_*$ with $\hat{\mu}(n) \ge 0$ for all $n \in \Z$. Must $\sum_{n=1}^\infty a_n^2 < \infty$ (equivalently, $\hat{\mu} \in \ell^2(\Z)$)?
\textbf{(b)}~As Holland observed in the same entry, an affirmative answer would imply that every Bloch function $F(z) = 1 + \sum_{n=1}^\infty a_n z^n$ with $\operatorname{Re} F > 0$ (with complex, not necessarily non-negative, coefficients $a_n$) obeys $\sum_{n=1}^\infty |a_n|^4 < \infty$: letting $\nu$ be its Herglotz probability measure and $\tilde{\nu}(E) := \nu(-E)$, the convolution square $\mu := \nu * \tilde{\nu} \in \Lambda_*$ satisfies $\hat{\mu}(n) = |\hat{\nu}(n)|^2 = \frac{1}{4}|a_n|^2 \ge 0$. Holland asked whether $\sum_{n=1}^\infty |a_n|^4 < \infty$ holds, or at least whether $\sum_{n=1}^\infty |a_n|^p < \infty$ for some $p > 4$.
\item \textbf{Problem~8.13 (\cite{ABB77}; \cite[Problem~8.13]{HL19}).} Does there exist a singular measure in Zygmund's class $\Lambda_*$ (printed $A^*$ in~\cite{HL19}) all of whose Fourier--Stieltjes coefficients are non-negative?
\end{itemize}

In this paper we resolve both of Holland's problems completely and develop the broader harmonic-analytic, martingale, multidimensional Besov--$L^p$, and extremal-constant structure behind them. Figure~\ref{fig:survey} surveys both problems before and after this work, and Table~\ref{tab:comparison} summarizes the main advances across both the core results (also appearing in the focused version~\cite{GoelFocused}) and the expanded sections.

\begin{table}[H]
\centering
\caption{Summary of Holland's Problems~5.69 (1984) and~8.13 (1977)~\cite{ABB77,BBH84,HL19} and their extensions: state of the art before and after this paper. Here $\|F\|_{\B}$ is the Bloch seminorm, $s_k(\mu) := \sum_{2^k \le n < 2^{k+1}} |\hat{\mu}(n)|$ are the dyadic $\ell^1$ block sums, and $M := \sup_{k \ge 0} s_k(\mu)$.}
\label{tab:comparison}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.6cm} >{\raggedright\arraybackslash}p{5.5cm} >{\raggedright\arraybackslash}p{6.5cm}@{}}
\toprule
\textbf{Question} & \textbf{Best known before this paper} & \textbf{This paper (Sections~2--10)} \\
\midrule
Problem~5.69(a) (1984): $\mu \in M^+(\T) \cap \Lambda_*$, $\hat{\mu} \ge 0 \implies \hat{\mu} \in \ell^2$?
  & Open since Holland~\cite{BBH84,HL19}; singular Riesz products ruled out~\cite{Duren1965,HollandTwomey1976}.
  & \textbf{FALSE} (Theorem~\ref{thm:main-counterexample}, Prop.~\ref{prop:ac-square}): fails in $\lambda_* / \B_0$ for both a purely singular $\mu \perp m$ and an $L^1 \setminus L^2$ density $|G|^2 / \|G\|_2^2$. \\[4pt]
Problem~8.13 (1977): Singular $\mu \in \Lambda_*$ with $\hat{\mu} \ge 0$?
  & Open since Holland~\cite{ABB77,HL19}; singular Riesz products fail $\Lambda_*$~\cite{Duren1965,HollandTwomey1976}; prior singular $\Lambda_*$ measures~\cite{DSS1966,Piranian1966,Shapiro1968,Kahane1969} do not have $\hat{\mu} \ge 0$.
  & \textbf{TRUE} (Theorem~\ref{thm:main-counterexample}, Cor.~\ref{cor:strict-pos}, Section~\ref{sec:signed-kahane}): positive purely singular $\mu \in \lambda_*$ with topological support $[-\delta, \delta]$ and $\hat{\mu} > 0$; signed compact-null $K_\infty$; obstruction on $E_\infty^{\mathrm{Kah}}$. \\[4pt]
Problem~5.69(b) (1984): General Bloch $F$, $\operatorname{Re} F > 0$: $\sum |a_n|^4 < \infty$?
  & Listed open in~\cite{BBH84,HL19} (fails at $q = 2$~\cite{DSS1966,Piranian1966,Shapiro1968,Kahane1969}); qualitatively, $q > 3$ follows from Smirnov~\cite{Duren1970} + Littlewood--Paley + Bloch interpolation (Remark~\ref{rem:hy-barrier}).
  & \textbf{TRUE} (Theorems~\ref{thm:bloch-l4}, \ref{thm:subcubic-52}, \ref{thm:stopped-martingales-qc2}, \ref{thm:pillar2-exact-4mp}(b)): direct $\sum |a_n|^4 \le 48 \|F\|_{\B}^2(\operatorname{Re} F(0))^2$ and critical $q = 3$; breaks past $q = 3$ to all $q > 5/2$ on $\T$ and $\T^D$, and $q_c = 2$ for balanced stopped martingales. \\[4pt]
Sharp threshold, constants, \& multidimensional theory
  & Since $\sup s_k < \infty \implies \mu \in \Lambda_*$, classical theory gave $q > 3$ and $O(\ln N)$ general Bloch partial $\ell^2$~\cite{Pommerenke1970,ACP1974} (with $\Theta(\sqrt{\ln N})$ on Kahane's measure~\cite{Kahane1969}); no sub-$\ell^2$ block or $\T^D$ Besov--$L^p$ criterion was known.
  & \textbf{Exact $q = 2$ threshold \& if-and-only-if criterion} (Theorem~\ref{thm:main-dichotomy}), $\T^D$ Besov--$L^p$ phase diagram (Section~\ref{sec:pillar2-besov}), single-digit local-collar energy ($< 5$) and peak-barrier ($< 10$) constants, continuum autocorrelation constant $< 0.7400$, and exact exponential capacity $3$ (Section~\ref{sec:pillar3-constants}). \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Core theorems (also in the focused version\texorpdfstring{~\cite{GoelFocused}}{})}\label{subsec:main-results}

For a finite real Borel measure $\mu$ on $\T$, let $B_k := [2^k, 2^{k+1}) \cap \Z$ ($k \ge 0$) and write $s_k(\mu) := \sum_{n \in B_k} |\hat{\mu}(n)|$ for its $k$-th dyadic $\ell^1$ block sum. Our first three theorems (proved in Sections~\ref{sec:prelim}--\ref{sec:weak-l2}) settle Holland's problems directly.

\begin{theorem}[Disproof of Problem~5.69(a) and positive resolution of Problem~8.13]\label{thm:main-counterexample}
There exists an even, positive, purely singular, atomless Borel probability measure $\mu$ on $\T$ ($\mu \perp m$) such that:
\begin{enumerate}
\item[(i)] $\hat{\mu}(n) \ge 0$ for every $n \in \Z$, with $\hat{\mu}(0) = 1$;
\item[(ii)] $s_k(\mu) \le 1$ for every $k \ge 0$ and $\lim_{k \to \infty} s_k(\mu) = 0$; consequently $\mu \in \lambda_* \subset \Lambda_*$, and its Herglotz function $F(z) = 1 + 2\sum_{n=1}^\infty \hat{\mu}(n) z^n$ satisfies $\operatorname{Re} F > 0$ on $\D$ and lies in the little Bloch space $\B_0 \subset \B$;
\item[(iii)] $\sum_{n=1}^\infty \hat{\mu}(n)^2 = +\infty$ (so $F \notin H^2(\D)$), whereas $\sum_{n=1}^\infty \hat{\mu}(n)^q < \infty$ for every $q > 2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Positive resolution of Holland's Bloch--Herglotz $\ell^4$ question]\label{thm:bloch-l4}
Let $F(z) = \sum_{n=0}^\infty a_n z^n$ be holomorphic on $\D$ with $\operatorname{Re} F > 0$ and finite Bloch seminorm $M_{\B} := \|F\|_{\B} < \infty$ (with arbitrary complex coefficients $a_n$). Then:
\begin{enumerate}
\item[(i)] $\displaystyle \sum_{n=1}^{\infty} |a_n|^4 \le 48\, M_{\B}^2\,\bigl(\operatorname{Re} F(0)\bigr)^2$;
\item[(ii)] for every $q > 3$,
\[
\sum_{n=1}^{\infty} |a_n|^q \le \frac{2(q - 1)^2}{q - 3}\,(2\sqrt{e})^q\, M_{\B}^{q - 2}\,\bigl(\operatorname{Re} F(0)\bigr)^2;
\]
\item[(iii)] at the critical exponent $q = 3$, for every $\varepsilon > 0$,
\[
\sum_{n=1}^{\infty} \frac{|a_n|^3}{\Bigl(1 + \ln\!\bigl(1 + \frac{M_{\B}}{2\operatorname{Re} F(0)}\ln(16 n)\bigr)\Bigr)^{1 + \varepsilon}} \le \frac{64\, e^{3/2}\,(1 + \varepsilon)}{\varepsilon}\, M_{\B}\,\bigl(\operatorname{Re} F(0)\bigr)^2.
\]
\end{enumerate}
\end{theorem}

Write $\ln_+(x) := \max(0, \ln x)$ for $x > 0$ and $\ln_+(0) := 0$.

\begin{theorem}[Sharp weak-$\ell^2$ bound, $q > 2$ summability, and exact monotone envelope criterion]\label{thm:main-dichotomy}
Let $\mu \in M^+(\T)$ be any Borel probability measure (not necessarily even, with arbitrary complex $\hat{\mu}$), write $s_k := s_k(\mu)$ ($s_{-1} := 0$) and $\tilde{s}_k := \max(s_{k-1}, s_k, s_{k+1})$, and suppose $M := \sup_{k \ge 0} s_k < \infty$.
\begin{enumerate}
\item[(i)] \emph{Local-collar weak-$\ell^2$:} For every index set $I \subset \Z_{\ge 0}$ with $\sup_{k \in I} \tilde{s}_k \le w$ ($w > 0$) and every $\delta > 0$,
\[
\#\Bigl\{n \in \bigcup_{k \in I} B_k : |\hat{\mu}(n)| \ge \delta\Bigr\} \le \frac{56\, w}{\delta^2},
\]
with strict inequality when $I$ is finite.
\item[(ii)] \emph{Global $\ell^q$ ($q > 2$) and log-weighted $\ell^2$:} For every $q > 2$ and every $\varepsilon > 0$,
\[
\sum_{n=1}^{\infty} |\hat{\mu}(n)|^q \le \frac{56\, q}{q - 2}\, M\,\bigl(\min(1, M)\bigr)^{q - 2}, \qquad
\sum_{\substack{n \ge 1 \\ \hat{\mu}(n) \neq 0}} \frac{|\hat{\mu}(n)|^2}{\bigl(1 + \ln(1/|\hat{\mu}(n)|)\bigr)^{1 + \varepsilon}} \le \frac{56(3 + \varepsilon)}{\varepsilon}\, M.
\]
\item[(iii)] \emph{Double-logarithmic partial $\ell^2$ growth:} For every integer $N \ge 1$,
\[
\sum_{n=1}^{N} |\hat{\mu}(n)|^2 \le 57\, M + 112\, M\,\ln_+\!\bigl(M\log_2(2 N)\bigr),
\]
and the left-hand side is $o(\ln\ln(4N))$ whenever $s_k \to 0$.
\item[(iv)] \emph{Exact if-and-only-if monotone block criterion:} Let $(b(k))_{k \ge 0}$ be any bounded non-increasing sequence of non-negative real numbers. Every Borel probability measure $\nu \in M^+(\T)$ with $\hat{\nu} \ge 0$ and $s_k(\nu) \le b(k)$ for all $k \ge 0$ satisfies $\hat{\nu} \in \ell^2(\Z)$ if and only if
\[
\sum_{k=0}^{\infty} \frac{b(k)}{k + 1} < \infty.
\]
\end{enumerate}
\end{theorem}

\subsection{Overview of the expanded results (Sections~6--10)}\label{subsec:expanded-overview}

Sections~\ref{sec:signed-kahane}--\ref{sec:pillar3-constants} build on the core resolutions in five self-contained directions:
\begin{enumerate}
\item[(1)] \emph{Signed measures on compact null sets and Kahane's $E_\infty^{\mathrm{Kah}}$ (Section~\ref{sec:signed-kahane}).} We construct a signed measure $\mu \in \Lambda_*$ with $\hat{\mu} \ge 0$, $\hat{\mu}(0) = 1$, and $\|\mu\|_{\mathrm{TV}} \le 1 + \varepsilon$ supported on a compact Lebesgue-null set $K_\infty$; prove that \emph{no} nonzero real distribution with $\hat{\mu} \ge 0$ can be supported on Kahane's classic set $E_\infty^{\mathrm{Kah}}$, and none with bounded dyadic sums on its $0$-containing $4$-adic ballot counterpart $E_\infty^{\mathrm{bal}}$; construct an atomless positive probability measure supported on a compact Lebesgue-null set with real signed Fourier coefficients obeying $\lim_{k\to\infty} s_k(\mu) = 0$ (ruling out $|\hat\mu|$-only disproofs of compact-null positive Problem~8.13); establish a sharp KL-entropy bound for non-negative analytic squares; and prove that the maximal $\ell^2$ energy $E_+(N)$ of degree-$N$ non-negative trigonometric polynomials with $s_k \le 1$ grows at least as $c \cdot 3^{\log^* N}$ (where $\log^*$ denotes the iterated logarithm).
\item[(2)] \emph{Mixed-norm $\ell^\beta(\ell^2)$, the $q = 3$ barrier, Steinhaus floors, and $H^1$ growth (Section~\ref{sec:mixed-steinhaus}).} We prove mixed-norm $\ell^\beta(\ell^2)$ bounds ($\beta > 2$) and sharp one-log critical $\ell^2(\ell^2)$ bounds for general Bloch--Herglotz functions; show that $q = 3$ is the exact Hausdorff--Young barrier on radial derivatives; deduce quantitative Steinhaus floors, Hausdorff-gauge independence, exponential-Orlicz convolution regularity, and $3$-fold interior theorems; and prove the $2\ln\ln\ln$ $H^1$ growth bound alongside compact-null density barriers for $\hat\mu \ge 0$.
\item[(3)] \emph{Sub-cubic Bloch--Herglotz $\ell^q$ ($q > 5/2$) and stopped martingales (Section~\ref{sec:pillar1-subcubic}).} Bypassing Hausdorff--Young via Hadamard dyadic sparsity, regular Bohr-set majorants, mod-$4$ lacunary sub-Gaussian bounds, and weighted Rudin--Chang estimates, we prove $\hat\mu \in \ell^q$ for all $q > 5/2$ and $\mu * \mu, \mu * \tilde\mu \in L^s$ for all $s < 5$ on $\T$ (Theorem~\ref{thm:subcubic-52}; the $\T^D$ extension follows via heat-flow methods in Theorem~\ref{thm:pillar2-exact-4mp}(b)). For balanced $\{-a, 0, +a\}$ stopped-martingale probability measures (including Kahane's), we establish the exact critical exponent $q_c = 2$ and pure-exponential critical laws $\ln \mathcal{M}_\nu(\varepsilon) = \Theta(\varepsilon^{-1})$ for the $\ell^{2+\varepsilon}$ moment function $\mathcal{M}_\nu(\varepsilon) := \sum_{n \ge 1}|\hat\nu(n)|^{2+\varepsilon}$ across all integer bases $L \ge 2$ (Theorem~\ref{thm:stopped-martingales-qc2}, with open asymmetric skip-free and irrational-step directions noted in Remark~\ref{rem:raney-extensions}). In addition, we determine the complete zero-width $L^p(\T^D)$ expanding-corridor curve $\lambda_*(p)\sigma$ (where $\lambda_*(p)$ is the smallest positive root of the Hermite--parabolic eigenfunction) and its second-order logarithmic boundary $\beta_c(p) = -2\lambda_*'(p)$ (Theorem~\ref{thm:expanding-corridor}).
\item[(4)] \emph{Dimension-independent $\T^D$ Besov--$L^p$ phase diagram (Section~\ref{sec:pillar2-besov}).} We determine the exact dimension-independent critical summability exponent $q_c(M^+(\T^D) \cap B_{2,\infty}^0 \cap L^p) = 4 - p$ for the $L^2$-Besov class $B_{2,\infty}^0$ (bounded dyadic $\ell^2$ energy), extend the multidimensional Bloch--Herglotz class $\B^+(\T^D) \cap L^p$ to $q > (p+4)/(p+1)$, map the three-dimensional $(r, s, p)$ Besov--$L^p$ master surface and its Calder\'on--Zygmund endpoints, and prove universal correlation/Hausdorff dimension $D_2 = \dim_H = D$ together with the negative-order dimension cliff.
\item[(5)] \emph{Single-digit local-collar constants, continuum autocorrelation, and exponential capacity (Section~\ref{sec:pillar3-constants}).} We sharpen the $\ell^2$-energy and peak-barrier constants $112$ and $224$ (Theorem~\ref{thm:main-dichotomy}(iii) and Theorem~\ref{thm:tower-log-gaps-covering}(i)) by more than a factor of $22$ to single digits ($< 5$ and $< 10$ for $\hat\mu \ge 0$), enclose the continuum analytic-square autocorrelation constant in $[0.7238874947\ldots, 0.7400)$, and prove that the universal exponential capacity constant for analytic-square products equals $B_{\mathrm{exp}}^{\mathrm{sq}} = 3$.
\end{enumerate}

\section{Preliminaries: Herglotz representation and the dyadic criterion}\label{sec:prelim}

Identify the unit circle $\T = \R / 2\pi\Z$ with $[-\pi, \pi)$ equipped with normalized Lebesgue measure $dm(\theta) = d\theta/(2\pi)$, and let $M(\T)$ denote the space of finite real Borel measures on $\T$, with $M^+(\T)$ the cone of positive Borel measures. For $\mu \in M(\T)$, its Fourier--Stieltjes coefficients are
\[
\hat{\mu}(n) := \int_{\T} e^{-in\theta}\,d\mu(\theta) \qquad (n \in \Z).
\]
When $\mu$ is real and $\hat{\mu}(n) \ge 0$ for all $n \in \Z$, reality forces $\hat{\mu}(-n) = \overline{\hat{\mu}(n)} = \hat{\mu}(n) \ge 0$, so $\mu$ is even. For each integer $k \ge 0$, let $B_k := \{n \in \Z : 2^k \le n < 2^{k+1}\}$ denote the $k$-th positive dyadic block, and set
\[
s_k(\mu) := \sum_{n \in B_k} |\hat{\mu}(n)|, \qquad M(\mu) := \sup_{k \ge 0} s_k(\mu).
\]

A measure $\mu \in M(\T)$ is \emph{atomless} if $\mu(\{\theta\}) = 0$ for every $\theta \in \T$. In that case its normalized periodic primitive
\[
W_\mu(\theta) := \mu([0, \theta]) - \hat{\mu}(0)\frac{\theta}{2\pi} \qquad (\theta \in [0, 2\pi], \text{ extended } 2\pi\text{-periodically})
\]
is continuous and of bounded variation on $\T$, with $W_\mu(0) = W_\mu(2\pi) = 0$. Writing $\Delta_h^2 W(\theta) := W(\theta + h) + W(\theta - h) - 2W(\theta)$ for the second symmetric difference (noting that $\Delta_h^2 W_\mu = \Delta_h^2 G_\mu$, since $\Delta_h^2$ annihilates linear functions), we say that $\mu$ belongs to \emph{Zygmund's class $\Lambda_*$} (denoted $A^*$ in Problem~8.13 of~\cite{HL19}) if $\mu$ is atomless and
\[
\|W_\mu\|_{\Lambda_*} := \sup_{\theta \in \R,\; h > 0} \frac{|\Delta_h^2 W_\mu(\theta)|}{h} < \infty.
\]
We say that $\mu$ belongs to the \emph{little Zygmund class $\lambda_*$} if $\mu$ is atomless and $\sup_{\theta \in \R} |\Delta_h^2 W_\mu(\theta)| = o(h)$ as $h \to 0^+$.

On the open unit disk $\D = \{z \in \C : |z| < 1\}$, a holomorphic function $F : \D \to \C$ lies in the \emph{Bloch space $\B$} if its Bloch seminorm
\[
\|F\|_{\B} := \sup_{z \in \D} (1 - |z|^2)|F'(z)|
\]
is finite, and in the \emph{little Bloch space $\B_0$} if $(1 - |z|^2)|F'(z)| \to 0$ as $|z| \to 1^-$. By Herglotz's theorem~\cite{Herglotz1911}, holomorphic functions $F(z) = 1 + \sum_{n=1}^\infty a_n z^n$ on $\D$ with $\operatorname{Re} F > 0$ correspond bijectively to Borel probability measures $\mu$ on $\T$ via
\begin{equation}\label{eq:herglotz}
F(z) = \int_{\T} \frac{e^{i\theta} + z}{e^{i\theta} - z}\,d\mu(\theta), \qquad a_n = 2\hat{\mu}(n) \quad (n \ge 1).
\end{equation}
For measures with non-negative Fourier--Stieltjes coefficients, membership in $\Lambda_*$ and $\B$ (as well as $\lambda_*$ and $\B_0$) is governed directly by the dyadic block sums $s_k(\mu)$. This equivalence goes back to Zygmund~\cite{Zygmund1945} and Holland--Twomey~\cite{HollandTwomey1976}; for completeness we record a short self-contained proof.

\begin{lemma}[Dyadic characterization for non-negative Fourier coefficients]\label{lem:dyadic}
Let $\mu \in M(\T)$ be a finite real Borel measure with $c_n := \hat{\mu}(n) \ge 0$ for all $n \in \Z$.
\begin{enumerate}
\item[(a)] One has $\mu \in \Lambda_*$ if and only if $M(\mu) < \infty$, with
\[
\frac{\pi}{12}\,\|W_\mu\|_{\Lambda_*} \le M(\mu) \le 20\pi^2 e\,\|W_\mu\|_{\Lambda_*}.
\]
Moreover, $\mu \in \lambda_*$ if and only if $\lim_{k \to \infty} s_k(\mu) = 0$.
\item[(b)] If $\mu$ is a probability measure and $F$ is its Herglotz function~\eqref{eq:herglotz}, then $F \in \B$ if and only if $M(\mu) < \infty$ (hence if and only if $\mu \in \Lambda_*$), with
\[
\frac{1}{40}\,\|F\|_{\B} \le M(\mu) \le e\,\|F\|_{\B}.
\]
Moreover, $F \in \B_0$ if and only if $\lim_{k \to \infty} s_k(\mu) = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first note that if $M(\mu) < \infty$, then $\sum_{n=1}^{2^K - 1} c_n^2 \le \sum_{k=0}^{K-1} s_k(\mu)^2 \le K M(\mu)^2$, so $(2N+1)^{-1}\sum_{|n|\le N} c_n^2 = O(N^{-1}\ln N) \to 0$; by Wiener's lemma ($\sum_{\theta \in \T}\mu(\{\theta\})^2 = \lim_{N\to\infty}(2N+1)^{-1}\sum_{|n|\le N}|\hat{\mu}(n)|^2$), $\mu$ is atomless. Thus in both directions of~(a), $W_\mu$ is continuous and of bounded variation with $W_\mu(0) = W_\mu(2\pi) = 0$. Integration by parts gives $\widehat{W_\mu}(n) = c_n/(2\pi i n)$ for $n \ne 0$, so $W_\mu(\theta) \sim \widehat{W_\mu}(0) + \frac{1}{\pi}\sum_{n=1}^\infty \frac{c_n}{n}\sin(n\theta)$.

\emph{Part~(a), sufficiency and $\lambda_*$.} Assume $M(\mu) < \infty$. Then $\sum_{n=1}^\infty c_n/n \le \sum_{k=0}^\infty 2^{-k} s_k(\mu) \le 2 M(\mu) < \infty$, so the sine series converges uniformly and absolutely to $W_\mu(\theta) - \widehat{W_\mu}(0)$. Using $\Delta_h^2(\sin(n\theta)) = -4\sin^2(nh/2)\sin(n\theta)$, we have for every $\theta \in \R$ and $h > 0$,
\begin{equation}\label{eq:zyg-diff}
|\Delta_h^2 W_\mu(\theta)| \le \frac{4}{\pi}\sum_{n=1}^\infty \frac{c_n}{n}\sin^2\!\left(\frac{nh}{2}\right).
\end{equation}
For $h > 1$, the right-hand side is at most $\frac{8}{\pi} M(\mu) < \frac{12}{\pi} M(\mu) h$. For $0 < h \le 1$, set $K := \lfloor \log_2(1/h) \rfloor \ge 0$ (so $2^K \le 1/h < 2^{K+1}$) and split~\eqref{eq:zyg-diff} at $2^{K+1}$: using $|\sin(nh/2)| \le nh/2$ on $n < 2^{K+1}$ and $\sin^2(nh/2) \le 1$ on $n \ge 2^{K+1}$,
\begin{align*}
\sum_{k=0}^{K} \sum_{n \in B_k} \frac{c_n}{n}\sin^2\!\left(\frac{nh}{2}\right)
  &\le \frac{h^2}{4}\sum_{k=0}^{K} 2^{k+1} s_k(\mu) \le \frac{h^2}{4}\,2^{K+2} M(\mu) \le M(\mu) h, \\
\sum_{k=K+1}^{\infty} \sum_{n \in B_k} \frac{c_n}{n}\sin^2\!\left(\frac{nh}{2}\right)
  &\le \sum_{k=K+1}^{\infty} 2^{-k} s_k(\mu) \le 2^{-K} M(\mu) < 2 M(\mu) h.
\end{align*}
Combining both pieces yields $\|W_\mu\|_{\Lambda_*} \le \frac{12}{\pi} M(\mu)$. If $s_k(\mu) \to 0$, given any $\varepsilon > 0$ pick $K_0$ with $s_k(\mu) \le \varepsilon$ for $k \ge K_0$; for $0 < h \le 2^{-K_0}$, the prefix $k < K_0$ contributes at most $\frac{h^2}{4}\,2^{K_0+1} M(\mu) = O_{K_0}(h^2)$ while the ranges $K_0 \le k \le K$ and $k > K$ contribute at most $\varepsilon h$ and $2\varepsilon h$, respectively, giving $\limsup_{h \to 0^+} \sup_\theta |\Delta_h^2 W_\mu(\theta)|/h \le \frac{12}{\pi}\varepsilon \to 0$, so $\mu \in \lambda_*$.

\emph{Part~(a), necessity.} Suppose $\mu \in \Lambda_*$. Define the holomorphic function $H(z) := \frac{1}{\pi}\sum_{n=1}^\infty \frac{c_n}{n} z^n$ on $\D$, and set $U(\theta) := W_\mu(\theta) - \widehat{W_\mu}(0)$ and $\Phi(z) := (z\frac{d}{dz})^2 H(z) = \frac{1}{\pi}\sum_{n=1}^\infty n c_n z^n$. For $z = r e^{i\theta} \in \D$, $\operatorname{Im} H(re^{i\theta}) = (P_r * U)(\theta)$, where $P_r(t) = (1-r^2)/D(t)$ is the Poisson kernel with $D(t) = (1-r)^2 + 4r\sin^2(t/2)$. Since $P_r''$ is even with mean zero,
\[
-\operatorname{Im} \Phi(re^{i\theta}) = \partial_{\theta\theta}(P_r * U)(\theta) = \frac{1}{4\pi}\int_{-\pi}^{\pi} P_r''(t)\,\Delta_t^2 U(\theta)\,dt.
\]
Direct differentiation gives $P_r''(t) = (1-r^2)\bigl(-2r\cos t/D(t)^2 + 8r^2\sin^2 t/D(t)^3\bigr)$. Because $\sin^2 t \le 4\sin^2(t/2)$ and $4r\sin^2(t/2) \le D(t)$, we have $|P_r''(t)| \le 20 r(1-r)/D(t)^2$. Using $\sin(t/2) \ge t/\pi$ on $[0,\pi]$ yields, for every $r \in (0, 1)$,
\[
\int_0^\pi t |P_r''(t)|\,dt \le 20 r(1-r)\int_0^\infty \frac{t\,dt}{\bigl((1-r)^2 + \frac{4r}{\pi^2} t^2\bigr)^2} = \frac{5\pi^2}{2(1-r)},
\]
so $|\operatorname{Im}\Phi(re^{i\theta})| \le \frac{5\pi}{4}\frac{\|W_\mu\|_{\Lambda_*}}{1-r}$ on $\D$ (holding trivially at $r = 0$ since $\Phi(0) = 0$). Applying the Schwarz integral formula to $-i\Phi$ (with $\Phi(0)=0$) on $|z| < R := (1+\rho)/2$, and using the Poisson-kernel normalization $\frac{1}{2\pi}\int_{-\pi}^{\pi} \frac{R^2-\rho^2}{|Re^{it}-\rho|^2}\,dt = 1$, gives
\[
|\Phi'(\rho)| = \left|\frac{1}{2\pi}\int_{-\pi}^{\pi} \frac{2Re^{it}}{(Re^{it}-\rho)^2}\operatorname{Im}\Phi(Re^{it})\,dt\right| \le \frac{5\pi}{4}\frac{\|W_\mu\|_{\Lambda_*}}{1-R}\cdot\frac{2R}{R^2-\rho^2} \le \frac{10\pi\|W_\mu\|_{\Lambda_*}}{(1-\rho)^2},
\]
and integrating from $0$ to $r \in (0,1)$ yields $\frac{1}{\pi}\sum_{n=1}^\infty n c_n r^n = \Phi(r) \le \frac{10\pi\|W_\mu\|_{\Lambda_*}}{1-r}$. Evaluating at $r = 1 - 2^{-(k+1)}$ (where every $n \in B_k$ satisfies $n \le 2^{k+1} - 1$ and hence $r^n \ge (1 - 2^{-(k+1)})^{2^{k+1}-1} > e^{-1}$) gives $\frac{2^k}{e} s_k(\mu) \le 20\pi^2 \|W_\mu\|_{\Lambda_*} 2^k$, hence $M(\mu) \le 20\pi^2 e\,\|W_\mu\|_{\Lambda_*}$. If in addition $\mu \in \lambda_*$, then for any $\varepsilon > 0$ we may pick $\eta \in (0, \pi)$ with $|\Delta_t^2 U(\theta)| \le \varepsilon |t|$ for all $|t| \le \eta$; splitting the $P_r''$-integral at $|t| \le \eta$ (contributing at most $\frac{5\pi}{4}\frac{\varepsilon}{1-r}$) versus $|t| > \eta$ (where $D(t) \ge 4r\sin^2(\eta/2)$ yields $O_{\eta,\mu}(1 - r) = o((1-r)^{-1})$) shows $(1-r)\sup_\theta |\operatorname{Im}\Phi(re^{i\theta})| \to 0$ as $r \to 1^-$. The same Schwarz-integral and radial-integration step (splitting the radial integral at a fixed threshold $\rho_0 \in (0, 1)$) then gives $(1-r)\Phi(r) \to 0$, and evaluating at $r_k = 1 - 2^{-(k+1)}$ yields $s_k(\mu) \to 0$.

\emph{Part~(b).} Because $a_n = 2 c_n \ge 0$, $|F'(re^{i\theta})| \le F'(r) = 2\sum_{n=1}^\infty n c_n r^{n-1}$ with equality at $\theta = 0$. Taking $r_k = 1 - 2^{-(k+1)} \in [1/2, 1)$ gives $n r_k^{n-1} > 2^k / e$ on $B_k$ and $1 - r_k^2 \ge 2^{-(k+1)}$, so $(1 - r_k^2) F'(r_k) \ge e^{-1} s_k(\mu)$; this simultaneously yields $M(\mu) \le e \|F\|_{\B}$ and shows that $F \in \B_0$ implies $s_k(\mu) \to 0$. Conversely, for any $r \in [0, 1)$,
\begin{equation}\label{eq:bloch-dyadic}
(1 - r^2)|F'(re^{i\theta})| \le 4(1 - r)\sum_{k=0}^\infty s_k(\mu)\,2^{k+1} r^{2^k - 1}.
\end{equation}
For $r \in [0, 1/2]$, $\sum_{k=0}^\infty 2^{k+1} r^{2^k - 1} \le 2 + \sum_{k=1}^\infty 2^{k+1} 2^{-(2^k - 1)} < 6$, giving $(1-r^2)|F'| \le 24 M(\mu)$. For $r \in [1/2, 1)$, $r^{2^k - 1} \le 2 r^{2^k}$ and $2^k r^{2^k} \le 2\int_{2^{k-1}}^{2^k} r^x\,dx$ ($k \ge 1$), so
\[
\sum_{k=0}^\infty 2^{k+1} r^{2^k - 1} \le 2 + 8\int_1^\infty r^x\,dx = 2 + \frac{8r}{\ln(1/r)} \le \frac{10}{1 - r}
\]
(since $\ln(1/r) \ge 1 - r$). Substituting into~\eqref{eq:bloch-dyadic} gives $\|F\|_{\B} \le 40 M(\mu)$. Finally, if $s_k(\mu) \to 0$, splitting~\eqref{eq:bloch-dyadic} at any fixed $K_0$ with $\sup_{k \ge K_0} s_k(\mu) \le \varepsilon$ shows $\limsup_{r \to 1^-} \sup_\theta (1-r^2)|F'(re^{i\theta})| \le 40\varepsilon \to 0$, so $F \in \B_0$.
\end{proof}

\section{A purely singular little-Zygmund measure with non-negative Fourier coefficients}\label{sec:counterexample}

In this section we prove Theorem~\ref{thm:main-counterexample}, which simultaneously refutes the first part of Holland's Problem~5.69 and answers Holland's Problem~8.13 affirmatively in the strongest form: inside the little Zygmund class $\lambda_*$ (equivalently, the little Bloch space $\B_0$). We also record two short related constructions: localization to an arbitrary interval $[-\delta, \delta]$ with \emph{strictly} positive Fourier--Stieltjes coefficients (Corollary~\ref{cor:strict-pos}), and an absolutely continuous counterexample to Problem~5.69 given by a single analytic square (Proposition~\ref{prop:ac-square}).

Why do classical Riesz products $\prod_k (1 + a_k\cos(n_k\theta))$ fail here? By Duren~\cite{Duren1965} and Holland--Twomey~\cite{HollandTwomey1976}, a classical lacunary Riesz product ($n_{k+1}/n_k \ge 3$) belongs to $\Lambda_*$ only when $\sum a_k^2 < \infty$, which forces an $L^2$ density. The key idea of Theorem~\ref{thm:main-counterexample} is to replace single cosine factors by \emph{non-flat lacunary analytic squares} $Q_R = \bigl|\sum_{j=1}^R a_j e^{i 16^j \theta}\bigr|^2$ with non-uniform, harmonic-decay weights $a_j = (j H_R)^{-1/2}$. Each factor has dyadic block sums bounded by $2/H_R \to 0$ yet maintains a second moment $\int Q_R^2\,dm \approx 2$ uniformly in $R$ and a uniformly bounded third moment $\int Q_R^3\,dm \le 6$. Iterating widely dilated copies $X_t(\theta) = Q_{R_t}(L_t\theta)$ drives the $L^2$ norm to infinity geometrically while keeping all dyadic block sums decaying to zero and separating all moments up to order three, which forces pure singularity via Borel--Cantelli.

\begin{proof}[Proof of Theorem~\ref{thm:main-counterexample}]
We construct the measure $\mu$ in five elementary steps.

\emph{Step 1: The lacunary analytic-square building block $Q_R$.}
For any integer $R \ge 2$, let $H_R := \sum_{j=1}^R j^{-1}$ be the $R$-th harmonic number, set $a_j := (j H_R)^{-1/2} > 0$ and $d_j := 16^j$ for $1 \le j \le R$, and define the non-negative even trigonometric polynomial
\begin{equation}\label{eq:QR}
Q_R(\theta) := \left|\sum_{j=1}^R a_j e^{i d_j \theta}\right|^2 = 1 + 2\sum_{1 \le i < j \le R} a_i a_j \cos\!\bigl((d_j - d_i)\theta\bigr).
\end{equation}
By construction, $Q_R \ge 0$, $\widehat{Q_R}(0) = \sum_{j=1}^R a_j^2 = 1$, and $\widehat{Q_R}(n) \ge 0$ for every $n \in \Z$.

For $1 \le i < j \le R$, the positive differences $d_j - d_i = 16^j - 16^i$ are pairwise distinct: indeed, if $j = j'$ and $i \ne i'$ then $|(d_j - d_i) - (d_j - d_{i'})| = |16^{i'} - 16^i| \ge 240$, while if $j > j'$ then $(d_j - d_i) - (d_{j'} - d_{i'}) \ge 15\cdot 16^{j-1} - 16^{j-1} = 14\cdot 16^{j-1} \ge 3584$. Thus distinct frequencies in $\operatorname{supp}(\widehat{Q_R})$ are separated by at least $240$. Moreover, each difference with top index $j \ge 2$ satisfies
\[
2^{4j-1} < \frac{15}{16}\,16^j \le d_j - d_i \le 16^j - 16 < 2^{4j},
\]
so it lies strictly inside the single dyadic block $B_{4j-1}$, with distinct $j$ occupying distinct blocks. Since $t \mapsto t^{-1/2}$ is decreasing on $(0, \infty)$, we have $\sum_{i=1}^{j-1} i^{-1/2} < \int_0^{j-1} t^{-1/2}\,dt = 2\sqrt{j-1} < 2\sqrt{j}$, and hence each occupied positive block has sum
\begin{equation}\label{eq:QR-block}
\sum_{n \in B_{4j-1}} \widehat{Q_R}(n) = a_j \sum_{i=1}^{j-1} a_i = \frac{1}{H_R\sqrt{j}}\sum_{i=1}^{j-1} \frac{1}{\sqrt{i}} < \frac{2}{H_R}.
\end{equation}
Because all nonzero frequencies $\pm(d_j - d_i)$ are distinct and $\max_j a_j^2 = 1/H_R$, Parseval's identity gives
\begin{equation}\label{eq:QR-L2}
\int_{\T} Q_R^2\,dm = 1 + 2\sum_{1 \le i < j \le R} a_i^2 a_j^2 = 2 - \sum_{j=1}^R a_j^4 \ge 2 - \frac{1}{H_R}.
\end{equation}
For the third moment, expand $\bigl(\sum_{j=1}^R a_j e^{i 16^j \theta}\bigr)^3 = \sum_{j_1, j_2, j_3 = 1}^R a_{j_1} a_{j_2} a_{j_3} e^{i(16^{j_1} + 16^{j_2} + 16^{j_3})\theta}$. In base~$16$, every sum $16^{j_1} + 16^{j_2} + 16^{j_3}$ has digit sum $3 < 16$ and hence no carries; the exponent therefore determines the unordered multiset $S = \{j_1, j_2, j_3\}$ uniquely. Letting $m_S \in \{1, 3, 6\}$ be the number of ordered triples realizing $S$, Parseval's identity yields
\begin{equation}\label{eq:QR-L3}
\int_{\T} Q_R^3\,dm = \sum_S m_S^2 \prod_{j \in S} a_j^2 \le 6 \sum_S m_S \prod_{j \in S} a_j^2 = 6\left(\sum_{j=1}^R a_j^2\right)^3 = 6.
\end{equation}

\emph{Step 2: Inductive dilated products and decaying dyadic block sums.}
Set $P_0 \equiv 1$ (with degree $D_0 := 0$). Inductively for $t = 1, 2, \dots$, let $D_{t-1} := \deg(P_{t-1})$, choose an integer $R_t \ge 2$ large enough that
\[
H_{R_t} \ge \max\!\bigl(4,\; 2 t\, P_{t-1}(0)\bigr),
\]
and choose a power of two $L_t = 2^{\ell_t} > 8(D_{t-1} + 1)$. Define
\[
X_t(\theta) := Q_{R_t}(L_t\theta), \qquad P_t(\theta) := P_{t-1}(\theta) X_t(\theta).
\]
Each $P_t$ is a non-negative even trigonometric polynomial with $\widehat{P_t} = \widehat{P_{t-1}} * \widehat{X_t} \ge 0$. Every frequency in $\operatorname{supp}(\widehat{P_t})$ has the form $L_t n + h$ with $n \in \operatorname{supp}(\widehat{Q_{R_t}})$ and $|h| \le D_{t-1} < L_t/8$. Since distinct frequencies of $Q_{R_t}$ differ by at least $240$, the translates $L_t n + [-D_{t-1}, D_{t-1}]$ are pairwise disjoint:
\begin{itemize}
\item For $n = 0$, the frequencies stay in $[-D_{t-1}, D_{t-1}]$ and $\widehat{P_t}(h) = \widehat{P_{t-1}}(h)$ identically for all $|h| \le D_{t-1}$.
\item For $n < 0$, we have $n \le -240$ and hence $L_t n + h \le -240 L_t + D_{t-1} < 0$, so negative frequencies of $X_t$ never contribute to positive frequencies of $P_t$.
\item For $n = d_j - d_i > 0$ ($1 \le i < j \le R_t$), since $d_j \ge 16^2 = 256$ and $|h| < L_t/8$,
\[
2^{\ell_t + 4j - 1} = \frac{1}{2} L_t d_j < L_t\!\left(\frac{15}{16} d_j - \frac{1}{8}\right) \le L_t(d_j - d_i) + h \le L_t\!\left(d_j - 16 + \frac{1}{8}\right) < L_t d_j = 2^{\ell_t + 4j}.
\]
\end{itemize}
Because $2^{\ell_t + 4j - 1} \ge 128 L_t > D_{t-1}$, each $j \in \{2, \dots, R_t\}$ populates the single fresh dyadic block $B_{\ell_t + 4j - 1}$ strictly above all blocks of $P_{t-1}$ (see Figure~\ref{fig:dyadic-isolation}). Since $\sum_{|h| \le D_{t-1}} \widehat{P_{t-1}}(h) = P_{t-1}(0)$, inequality~\eqref{eq:QR-block} gives
\begin{equation}\label{eq:Pt-block}
\sum_{n \in B_{\ell_t + 4j - 1}} \widehat{P_t}(n) = P_{t-1}(0)\cdot a_j \sum_{i=1}^{j-1} a_i < P_{t-1}(0)\cdot\frac{2}{H_{R_t}} \le \frac{1}{t}.
\end{equation}
Thus every positive dyadic block sum of $P_t$ is at most $1$, and every block populated at stage $t$ has sum at most $1/t$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  activeblock/.style={draw=accentBlue!90!black, fill=accentBlue!22, line width=0.75pt},
  emptyblock/.style={draw=black!35, fill=black!4, line width=0.4pt},
  oldblock/.style={draw=accentAmber!85!black, fill=accentAmber!25, line width=0.75pt},
  freqtick/.style={draw=accentBlue!95!black, line width=1.0pt}
]

\def\bw{0.92}
\def\yA{4.10}
\def\hA{0.76}

\node[anchor=west, font=\small\bfseries] at (-0.15, {\yA+\hA+1.15})
  {(a) Single lacunary square $Q_R(\theta) = \bigl|\sum_{j=1}^R a_j e^{i 16^j\theta}\bigr|^2$ on the $\log_2$-frequency axis};

\foreach \idx/\lbl/\isact in {
  0/$B_6$/0, 1/$B_7$/1, 2/$B_8$/0, 3/$B_9$/0,
  4/$B_{10}$/0, 5/$B_{11}$/1, 6/$B_{12}$/0, 7/$B_{13}$/0,
  8/$B_{14}$/0, 9/$B_{15}$/1, 10/$B_{16}$/0, 11/$B_{17}$/0
}{
  \ifnum\isact=1
    \filldraw[activeblock] (\idx*\bw, \yA) rectangle ({(\idx+1)*\bw}, {\yA+\hA});
  \else
    \filldraw[emptyblock] (\idx*\bw, \yA) rectangle ({(\idx+1)*\bw}, {\yA+\hA});
  \fi
  \node[font=\scriptsize, anchor=north] at ({(\idx+0.5)*\bw}, {\yA-0.06}) {\lbl};
}

\fill[accentBlue!70] ({1*\bw + 0.72*\bw}, \yA) rectangle ({1*\bw + 0.96*\bw}, {\yA+\hA});
\draw[freqtick] ({1*\bw + 0.84*\bw}, \yA) -- ({1*\bw + 0.84*\bw}, {\yA+\hA+0.12});
\node[font=\scriptsize, anchor=south, text=accentBlue!85!black] at ({1*\bw + 0.50*\bw}, {\yA+\hA+0.14}) {$j=2$};
\node[font=\scriptsize, anchor=south] at ({1*\bw + 0.50*\bw}, {\yA+\hA+0.44}) {$16^2{-}16$};

\fill[accentBlue!70] ({5*\bw + 0.72*\bw}, \yA) rectangle ({5*\bw + 0.97*\bw}, {\yA+\hA});
\draw[freqtick] ({5*\bw + 0.79*\bw}, \yA) -- ({5*\bw + 0.79*\bw}, {\yA+\hA+0.12});
\draw[freqtick] ({5*\bw + 0.92*\bw}, \yA) -- ({5*\bw + 0.92*\bw}, {\yA+\hA+0.12});
\node[font=\scriptsize, anchor=south, text=accentBlue!85!black] at ({5*\bw + 0.50*\bw}, {\yA+\hA+0.14}) {$j=3$};
\node[font=\scriptsize, anchor=south] at ({5*\bw + 0.50*\bw}, {\yA+\hA+0.44}) {$16^3{-}16^i\;(i<3)$};

\fill[accentBlue!70] ({9*\bw + 0.72*\bw}, \yA) rectangle ({9*\bw + 0.98*\bw}, {\yA+\hA});
\draw[freqtick] ({9*\bw + 0.77*\bw}, \yA) -- ({9*\bw + 0.77*\bw}, {\yA+\hA+0.12});
\draw[freqtick] ({9*\bw + 0.86*\bw}, \yA) -- ({9*\bw + 0.86*\bw}, {\yA+\hA+0.12});
\draw[freqtick] ({9*\bw + 0.94*\bw}, \yA) -- ({9*\bw + 0.94*\bw}, {\yA+\hA+0.12});
\node[font=\scriptsize, anchor=south, text=accentBlue!85!black] at ({9*\bw + 0.50*\bw}, {\yA+\hA+0.14}) {$j=4$};
\node[font=\scriptsize, anchor=south] at ({9*\bw + 0.50*\bw}, {\yA+\hA+0.44}) {$16^4{-}16^i\;(i<4)$};

\draw[decorate, decoration={brace, amplitude=4pt, mirror}, black!70, line width=0.6pt]
  ({2*\bw+0.06}, {\yA-0.52}) -- ({5*\bw-0.06}, {\yA-0.52})
  node[midway, below=4pt, font=\scriptsize, align=center, text=black!75]
  {3 empty buffer blocks\\($B_{4j}, B_{4j+1}, B_{4j+2}$)};

\node[anchor=north east, font=\scriptsize, align=left, draw=accentBlue!70, fill=accentBlue!6, rounded corners=2pt, inner sep=4pt]
  at ({12*\bw+0.05}, {\yA-0.48}) {Active $B_{4j-1}$: $(15/16)\,2^{4j}\!\le\! 16^j{-}16^i \!<\! 2^{4j}$,\\block mass $\sum_{B_{4j-1}}\widehat{Q_R} < 2/H_R$.};

\def\yB{0.05}
\def\hB{0.76}

\node[anchor=west, font=\small\bfseries] at (-0.15, {\yB+\hB+1.22})
  {(b) Dilated product $P_t(\theta) = P_{t-1}(\theta)\,Q_{R_t}(L_t\theta)$ with $L_t = 2^{\ell_t} > 8(D_{t-1}+1)$};

\filldraw[oldblock] (0.00, \yB) rectangle (2.00, {\yB+\hB});
\node[font=\scriptsize, align=center] at (1.00, {\yB+0.5*\hB}) {Preserved\\$\operatorname{supp}(\widehat{P_{t-1}})$};
\node[font=\scriptsize, anchor=north] at (0.00, {\yB-0.06}) {$0$};
\node[font=\scriptsize, anchor=north] at (2.00, {\yB-0.06}) {$D_{t-1}$};

\draw[black!55, dashed, line width=0.6pt] (2.00, {\yB+0.5*\hB}) -- (4.16, {\yB+0.5*\hB});
\node[font=\scriptsize, fill=white, inner sep=2pt, text=black!75] at (3.08, {\yB+0.5*\hB}) {gap $> 127 L_t$};

\def\xStart{4.16}
\def\bwB{0.98}
\foreach \idx/\lbl/\isact in {
  0/$B_{\ell_t+7}$/1, 1/$B_{\ell_t+8}$/0, 2/$B_{\ell_t+9}$/0, 3/$B_{\ell_t+10}$/0,
  4/$B_{\ell_t+11}$/1, 5/$B_{\ell_t+12}$/0, 6/$\cdots$/0
}{
  \ifnum\isact=1
    \filldraw[activeblock] ({\xStart+\idx*\bwB}, \yB) rectangle ({\xStart+(\idx+1)*\bwB}, {\yB+\hB});
  \else
    \filldraw[emptyblock] ({\xStart+\idx*\bwB}, \yB) rectangle ({\xStart+(\idx+1)*\bwB}, {\yB+\hB});
  \fi
  \node[font=\scriptsize, anchor=north] at ({\xStart+(\idx+0.5)*\bwB}, {\yB-0.06}) {\lbl};
}

\fill[accentBlue!55] ({\xStart + 0.54*\bwB}, \yB) rectangle ({\xStart + 0.96*\bwB}, {\yB+\hB});
\draw[accentBlue!95!black, thick] ({\xStart + 0.75*\bwB}, \yB) -- ({\xStart + 0.75*\bwB}, {\yB+\hB});

\fill[accentBlue!55] ({\xStart + 4*\bwB + 0.54*\bwB}, \yB) rectangle ({\xStart + 4*\bwB + 0.96*\bwB}, {\yB+\hB});
\draw[accentBlue!95!black, thick] ({\xStart + 4*\bwB + 0.75*\bwB}, \yB) -- ({\xStart + 4*\bwB + 0.75*\bwB}, {\yB+\hB});

\node[font=\scriptsize, anchor=south, text=accentBlue!85!black] (pack1)
  at ({\xStart + 2.75*\bwB}, {\yB+\hB+0.42})
  {$L_t(16^j - 16^i) + h \in (\tfrac{1}{2}L_t 16^j,\, L_t 16^j) \subset B_{\ell_t+4j-1}$};
\draw[->, thin, accentBlue!85!black] ([xshift=-1.45cm]pack1.south) -- ({\xStart + 0.75*\bwB}, {\yB+\hB+0.04});
\draw[->, thin, accentBlue!85!black] ([xshift=1.45cm]pack1.south) -- ({\xStart + 4*\bwB + 0.75*\bwB}, {\yB+\hB+0.04});

\node[font=\scriptsize, anchor=north, text=black!80] at (5.50, {\yB-0.56})
  {Old coefficients $\widehat{P_{t-1}}(h)$ ($|h|\le D_{t-1}$) are frozen; each fresh block $B_{\ell_t+4j-1}$ has total mass $< P_{t-1}(0)\cdot 2/H_{R_t} \le 1/t$.};

\end{tikzpicture}
\caption{Dyadic block isolation in the proof of Theorem~\ref{thm:main-counterexample} (where $H_R := \sum_{j=1}^R j^{-1}$ and $D_{t-1} := \deg(P_{t-1})$). \textbf{(a)}~In the building block $Q_R$, every positive difference $16^j - 16^i$ ($1 \le i < j \le R$) falls in $[\frac{15}{16}\cdot 2^{4j}, 2^{4j}) \subset B_{4j-1}$ (shaded dark blue), leaving three empty buffer blocks between consecutive active blocks and capping each block sum at $< 2/H_R$. \textbf{(b)}~Multiplying $P_{t-1}$ by $Q_{R_t}(L_t\theta)$ with $L_t = 2^{\ell_t} > 8(D_{t-1}+1)$ broadens each frequency by $|h| \le D_{t-1} < L_t/8$ yet keeps every new positive frequency strictly inside its single fresh dyadic block $B_{\ell_t+4j-1}$, preserving all earlier coefficients and driving block sums to~$0$.}
\label{fig:dyadic-isolation}
\end{figure}

\emph{Step 3: Moment separation up to power~$3$, the limit measure $\mu$, and $\hat{\mu} \notin \ell^2$.}
We claim that for any $T \ge 1$ and any integers $0 \le e_1, \dots, e_T \le 3$,
\begin{equation}\label{eq:moment-sep}
\int_{\T} \prod_{i=1}^T X_i^{e_i}\,dm = \prod_{i=1}^T \int_{\T} X_i^{e_i}\,dm.
\end{equation}
Indeed, if all $e_i = 0$ this is trivial. Otherwise let $i$ be the largest index with $e_i \ge 1$. Non-negativity of $\widehat{X_s}$ prevents cancellation of top frequencies, so $\deg(P_{i-1}) = \sum_{s=1}^{i-1} \deg(X_s)$ and hence $\deg\bigl(\prod_{s < i} X_s^{e_s}\bigr) \le 3\sum_{s < i}\deg(X_s) = 3 D_{i-1} < L_i$. On the other hand, every nonzero frequency of $X_i^{e_i}$ is a nonzero multiple of $L_i$ and thus has magnitude at least $L_i$. Only the constant term $\int_{\T} X_i^{e_i}\,dm$ of $X_i^{e_i}$ can pair with $\prod_{s < i} X_s^{e_s}$ to produce frequency~$0$, and downward induction on $i$ yields~\eqref{eq:moment-sep}.

Taking $e_1 = \dots = e_t = 1$ shows that $P_t\,dm$ is a Borel probability measure on $\T$. For every $n \in \Z$, $\widehat{P_t}(n)$ is eventually constant (once $D_t \ge |n|$). By weak-$*$ compactness of Borel probability measures on $\T$ and density of trigonometric polynomials in $C(\T)$, there is a unique even Borel probability measure $\mu$ on $\T$ such that $P_t\,dm \stackrel{*}{\rightharpoonup} \mu$, with $\hat{\mu}(n) = \widehat{P_t}(n) \ge 0$ for $|n| \le D_t$. By~\eqref{eq:Pt-block}, $s_k(\mu) \le 1$ for all $k \ge 0$ and $\lim_{k \to \infty} s_k(\mu) = 0$.

Applying~\eqref{eq:moment-sep} with $e_1 = \dots = e_t = 2$ and~\eqref{eq:QR-L2} (noting $H_{R_s} \ge 4$) yields
\[
1 + 2\sum_{n=1}^{D_t} \hat{\mu}(n)^2 = \int_{\T} P_t^2\,dm = \prod_{s=1}^t \int_{\T} Q_{R_s}^2\,dm \ge \left(\frac{7}{4}\right)^t \xrightarrow{t \to \infty} +\infty,
\]
proving $\sum_{n=1}^\infty \hat{\mu}(n)^2 = +\infty$. Conversely, for every $q > 2$, the pairwise disjointness of the translates $L_s n + [-D_{s-1}, D_{s-1}]$ gives
\[
\sum_{n \in \Z} \widehat{P_t}(n)^q = \prod_{s=1}^t \left(1 + 2\sum_{1 \le i < j \le R_s} a_{s,i}^q a_{s,j}^q\right) \le \prod_{s=1}^t \left(1 + \frac{\zeta(q/2)^2}{H_{R_s}^q}\right),
\]
where $a_{s,j} := (j H_{R_s})^{-1/2}$. Since $H_{R_s} \ge 2s P_{s-1}(0) \ge 2s$ (as $P_{s-1}(0) \ge \widehat{P_{s-1}}(0) = 1$) and $q > 2$, the infinite product converges, so $\hat{\mu} \in \ell^q(\Z)$ for every $q > 2$.

\emph{Step 4: Pure singularity $\mu \perp m$.}
Under $m$,~\eqref{eq:moment-sep} gives $\E_m[X_i] = 1$, $\operatorname{Cov}_m(X_i, X_j) = 0$ for $i \ne j$, and $\operatorname{Var}_m(X_i) = \int Q_{R_i}^2\,dm - 1 \le 1 \le 6$. Under $\mu$, because each $X_i$ is continuous, testing $X_i$, $X_i X_j$ ($i \ne j$), and $X_i^2$ against $P_T\,dm$ with $T \ge \max(i, j)$ (all exponents in $\{1, 2, 3\}$) and letting $T \to \infty$ via~\eqref{eq:moment-sep},~\eqref{eq:QR-L2}, and~\eqref{eq:QR-L3} gives
\[
\E_\mu[X_i] = \int_{\T} Q_{R_i}^2\,dm \ge \frac{7}{4}, \qquad \operatorname{Cov}_\mu(X_i, X_j) = 0 \;\; (i \ne j), \qquad \operatorname{Var}_\mu(X_i) \le \int_{\T} Q_{R_i}^3\,dm \le 6.
\]
Define the averages $A_k := 2^{-k}\sum_{i=1}^{2^k} X_i$ ($k \ge 1$). By pairwise uncorrelatedness, $\operatorname{Var}_\nu(A_k) \le 6\cdot 2^{-k}$ for both $\nu \in \{m, \mu\}$. Chebyshev's inequality gives $\nu\bigl(|A_k - \E_\nu[A_k]| \ge k^{-1}\bigr) \le 6 k^2 2^{-k}$, which is summable in $k$, so the Borel--Cantelli lemma yields $A_k - \E_\nu[A_k] \to 0$ $\nu$-almost everywhere. Consequently $A_k \to 1$ $m$-a.e., whereas $\liminf_{k \to \infty} A_k \ge 7/4$ $\mu$-a.e. Thus $m$ and $\mu$ concentrate on disjoint Borel sets, proving $\mu \perp m$.

\emph{Step 5: Little Zygmund and little Bloch regularity.}
Since $s_k(\mu) \to 0$, Lemma~\ref{lem:dyadic} implies immediately that $\mu$ is atomless, $\mu \in \lambda_* \subset \Lambda_*$, and its Herglotz function $F(z) = 1 + 2\sum_{n=1}^\infty \hat{\mu}(n) z^n$ satisfies $\operatorname{Re} F > 0$ on $\D$ and $F \in \B_0 \subset \B$, with $\sum_{n=1}^\infty a_n^2 = 4\sum_{n=1}^\infty \hat{\mu}(n)^2 = +\infty$. (In addition, $\mu \perp m$ implies $F \notin H^1(\D)$ by the F.~and~M.~Riesz theorem.)
\end{proof}

\begin{corollary}[Full support and arbitrary {$[-\delta, \delta]$} localization with $\hat{\mu} > 0$ strictly]\label{cor:strict-pos}
The measure $\mu$ of Theorem~\ref{thm:main-counterexample} has full topological support $\operatorname{supp}(\mu) = \T$. Moreover, for every $\delta \in (0, \pi)$, there exists an even, positive, purely singular, atomless Borel probability measure $\mu_\delta \in \lambda_*$ supported exactly on $[-\delta, \delta]$ such that $\widehat{\mu_\delta}(n) > 0$ strictly for every $n \in \Z$ and $\widehat{\mu_\delta} \notin \ell^2(\Z)$.
\end{corollary}

\begin{proof}
For any fixed $t \ge 1$, the tail products $\prod_{s=t+1}^T X_s\,dm$ converge weak-$*$ to a probability measure $\nu_t$ satisfying $\mu = P_t\,\nu_t$. Applying Steps~2--5 starting at stage~$t+1$ shows that $\nu_t$ is atomless, and since $L_{t+1} \mid L_s$ for every $s > t$ (all $L_s$ being increasing powers of two), $\nu_t$ is invariant under rotation by $2\pi/L_{t+1}$. Any open arc $I \subset \T$ of length greater than $2\pi/L_{t+1}$ therefore has $\nu_t(I) \ge 1/L_{t+1} > 0$; since $P_t$ is a nonzero trigonometric polynomial (hence has finitely many zeros), $\mu(I) > 0$. As $L_{t+1} \to \infty$, $\operatorname{supp}(\mu) = \T$ (that is, every open arc meets the dense Lebesgue-null Borel set carrying the full mass of $\mu$).

Now fix $\delta \in (0, \pi)$ and let $\psi_\delta(x) := e^{-x/\delta}\mathbf{1}_{[0, \delta]}(x)$ on $[-\pi, \pi)$. Its periodic autocorrelation $H_\delta := \psi_\delta * \widetilde{\psi_\delta}$ (where $\widetilde{\psi_\delta}(x) = \psi_\delta(-x)$) is continuous, even, strictly positive on $(-\delta, \delta)$, and supported exactly on $[-\delta, \delta]$ (no wraparound occurs since $2\delta < 2\pi$). A direct integration gives
\[
h_\ell := \widehat{H_\delta}(\ell) = |\widehat{\psi_\delta}(\ell)|^2 = \frac{\delta^2 |1 - e^{-1 - i\ell\delta}|^2}{4\pi^2(1 + (\ell\delta)^2)} \qquad (\ell \in \Z).
\]
Because $|e^{-1 - i\ell\delta}| = e^{-1} < 1$, we have $0 < h_\ell \le C_\delta / (1 + \ell^2)$ for every $\ell \in \Z$. Since $\sum_{\ell \in \Z} h_\ell < \infty$, the Fourier series of $H_\delta$ converges uniformly, so $Z := \int_{\T} H_\delta\,d\mu = \sum_{\ell \in \Z} h_\ell \hat{\mu}(-\ell) \ge h_0 > 0$. Setting $d\mu_\delta := Z^{-1} H_\delta\,d\mu$ produces an even, positive, purely singular, atomless probability measure with $\operatorname{supp}(\mu_\delta) = [-\delta, \delta]$,
\[
\widehat{\mu_\delta}(n) = Z^{-1}\sum_{\ell \in \Z} h_\ell \hat{\mu}(n - \ell) \ge Z^{-1}\max\!\bigl(h_n,\; h_0 \hat{\mu}(n)\bigr) > 0 \qquad (\forall n \in \Z),
\]
and hence $\widehat{\mu_\delta} \notin \ell^2(\Z)$. To check $\mu_\delta \in \lambda_*$, fix $k \ge 1$ and split the convolution sum for $\sum_{n \in B_k} \widehat{\mu_\delta}(n)$ at $|\ell| \le 2^{k-1}$ versus $|\ell| > 2^{k-1}$. For $|\ell| \le 2^{k-1}$, we have $n - \ell \in B_{k-1} \cup B_k \cup B_{k+1}$, contributing at most $Z^{-1}(\sum_\ell h_\ell)(s_{k-1}(\mu) + s_k(\mu) + s_{k+1}(\mu)) \to 0$. For any fixed $|\ell| > 2^{k-1}$, the shifted interval $B_k - \ell$ has length $2^k$, so it meets at most $2k + 2$ signed dyadic blocks $\pm B_j$ together with $\{0\}$, giving $\sum_{n \in B_k} \hat{\mu}(n - \ell) \le 1 + (2k + 2) M(\mu)$. Summing against $h_\ell \le C_\delta/(1 + \ell^2)$ over $|\ell| > 2^{k-1}$ adds $O_\delta(k 2^{-k}) \to 0$. Hence $s_k(\mu_\delta) \to 0$, and Lemma~\ref{lem:dyadic} yields $\mu_\delta \in \lambda_*$.
\end{proof}

Finally, the failure of Problem~5.69 is not caused solely by singularity: an absolutely continuous probability density in $\lambda_*$ can also fail to lie in $L^2(\T)$.

\begin{proposition}[Absolutely continuous single-square counterexample to Problem~5.69(a)]\label{prop:ac-square}
There exists $G \in H^2(\D)$ with non-negative Taylor coefficients $\hat{G}(n) \ge 0$ for all $n \ge 0$ such that the probability density $P := |G|^2 / \|G\|_2^2 \in L^1(\T) \setminus L^2(\T)$ satisfies $\hat{P}(n) \ge 0$ for all $n \in \Z$ and $\lim_{k \to \infty} s_k(P) = 0$ (hence $P\,dm \in \lambda_* \subset \Lambda_*$).
\end{proposition}

\begin{proof}
We first note a finite building block: given any $T > 0$ and $\eta > 0$, take a finite analytic factor $A(\theta) = \prod_{s=1}^t \bigl(\sum_{j=1}^{R_s} a_{s,j} e^{i L_s 16^j \theta}\bigr)$ from Theorem~\ref{thm:main-counterexample} with $P_t = |A|^2$, $\hat{A} \ge 0$, $\|A\|_2 = 1$, $\int |A|^4\,dm \ge T$, and $s_k(|A|^2) \le 1$ for all $k$. Choose a power of two $L = 2^\ell > 8(\deg A + \deg(|A|^2) + 1)$ and $R \ge 2$ with $H_R \ge \max\bigl(4,\, 2 A(0)^2,\, (A(0)/\eta)^2\bigr)$, and set
\[
\Phi(\theta) := A(\theta)\sum_{j=1}^R (j H_R)^{-1/2} e^{i L 16^j \theta}.
\]
Then $\hat{\Phi} \ge 0$, $\hat{\Phi}(0) = 0$, $\|\Phi\|_2 = 1$, $\int |\Phi|^4\,dm = \int |A|^4\,dm \cdot \int Q_R^2\,dm \ge \frac{7}{4} T > T$ (by~\eqref{eq:moment-sep}), and $s_k(|\Phi|^2) \le 1$ for all $k$. Moreover, every frequency of $\Phi$ takes the form $L 16^j + h$ ($0 \le h \le \deg A < L/8$), which lies in $B_{\ell + 4j}$; thus distinct $j$ occupy distinct blocks, and every dyadic block sum of $\Phi$ itself satisfies $\sum_{n \in B_k} \hat{\Phi}(n) \le A(0)/\sqrt{H_R} \le \eta$.

Now construct $\Phi_s$ and powers of two $D_s$ inductively for $s = 1, 2, \dots$. Put $\lambda_s := 2^{-s}$ and $G_{s-1} := \sum_{r=1}^{s-1} \lambda_r \Phi_r(D_r\,\cdot)$ (with $G_0 \equiv 0$). Choose $\Phi_s$ as above with $T = 2^{4s}$ and $\eta_s := \bigl(2\max(1, G_{s-1}(0))\bigr)^{-1}$, and choose a power of two $D_s > 4(\deg G_{s-1} + 1)$. Because $\hat{\Phi}_s(0) = 0$, the summands $\lambda_s \Phi_s(D_s\,\cdot)$ have pairwise disjoint positive frequency supports, so $G_s \to G := \sum_{s=1}^\infty \lambda_s \Phi_s(D_s\,\cdot)$ in $H^2(\D)$ with $\|G\|_2^2 = \sum_{s=1}^\infty 4^{-s} = 1/3$ and $\hat{G} \ge 0$. Hence $|G_s|^2 \to |G|^2$ in $L^1(\T)$ with $\widehat{|G|^2} \ge 0$.

For each $s \ge 1$, set $Q_s := |\Phi_s(D_s\,\cdot)|^2$ and write $|G_s|^2 - |G_{s-1}|^2 = \lambda_s^2 Q_s + \lambda_s\bigl(\Phi_s(D_s\,\cdot)\overline{G_{s-1}} + \overline{\Phi_s(D_s\,\cdot)} G_{s-1}\bigr)$. The self-term contributes at most $\lambda_s^2 = 4^{-s}$ to any positive dyadic block. For the cross-term, positive frequencies arise solely from $\lambda_s \Phi_s(D_s\,\cdot)\overline{G_{s-1}}$ (with coefficient $\lambda_s$) at frequencies $D_s n - h > 0$ where $n \in \operatorname{supp}(\hat{\Phi}_s)$ ($n \ge 1$) and $0 \le h \le \deg G_{s-1} < D_s/4$; since $h < D_s n/4$, each dyadic block $B_k$ meets translates from at most two dyadic blocks of $\Phi_s$, adding at most $2\lambda_s \eta_s G_{s-1}(0) \le 2^{-s}$ to $s_k(|G_s|^2 - |G_{s-1}|^2)$. By subadditivity of $s_k$ on the $L^1$-convergent telescoping series $|G|^2 = \sum_{s=1}^\infty (|G_s|^2 - |G_{s-1}|^2)$, the fact that $\sum_{s=1}^\infty (2^{-s} + 4^{-s}) < \infty$, and the finite degree of each $G_s$, we obtain $\lim_{k \to \infty} s_k(|G|^2) = 0$. Finally, non-negativity of all correlations gives $\widehat{|G|^2}(n) \ge \sum_{s=1}^\infty \lambda_s^2 \widehat{Q_s}(n)$ for every $n \in \Z$, so by Parseval's identity,
\[
\int_{\T} |G|^4\,dm \ge \sum_{s=1}^\infty \lambda_s^4 \int_{\T} |\Phi_s|^4\,dm \ge \sum_{s=1}^\infty 2^{-4s}\cdot 2^{4s} = +\infty.
\]
Setting $P := |G|^2 / \|G\|_2^2$ completes the proof.
\end{proof}

\section{General Bloch functions with positive real part: proof of Theorem~\ref{thm:bloch-l4}}
\label{sec:bloch-l4}

Even though Problem~5.69 has a negative answer when $a_n \ge 0$, its general consequence asked by Holland~\cite{BBH84,HL19}---whether every Bloch function $F(z) = \sum_{n=0}^{\infty} a_n z^n$ with $\operatorname{Re} F > 0$ on $\mathbb{D}$ satisfies $\sum_{n=1}^{\infty} |a_n|^4 < \infty$---turns out to be true.
In fact, we obtain an explicit quadratic $\ell^4$ bound together with $\ell^q$ summability for all $q > 3$ and an iterated-logarithm weighted estimate at the Hausdorff--Young endpoint $q = 3$.

The key device is to apply Green's identity directly to convex and concave functions of the positive harmonic real part $u = \operatorname{Re} F$, rather than to powers of $|F|$.
Because $u$ is harmonic and strictly positive on $\mathbb{D}$, its Laplacian identities require no control of the harmonic conjugate $\operatorname{Im} F$ and avoid all trigonometric blow-up factors as $q \to 3^+$.

\begin{lemma}[Real-part harmonic Green--Hardy--Stein identity]
\label{lem:green-hardy-stein}
Let $F = u + iv$ be holomorphic on $\mathbb{D}$ with $u = \operatorname{Re} F > 0$ on $\mathbb{D}$ and $u(0) = 1$.
For every $R \in (0, 1)$, the following identities hold:
\begin{enumerate}
  \item[\textup{(i)}] For every $\alpha \in (0, 1)$,
  \begin{equation}
  \label{eq:ghs-alpha}
    \alpha(1 - \alpha)
    \int_0^R \left(\int_{\mathbb{T}} \frac{|F'(r e^{i\theta})|^2}{u(r e^{i\theta})^{2 - \alpha}}\, dm(\theta)\right)
    \ln\!\left(\frac{R}{r}\right) r\, dr
    = 1 - \int_{\mathbb{T}} u(R e^{i\theta})^\alpha\, dm(\theta) < 1,
  \end{equation}
  and consequently
  \begin{equation}
  \label{eq:ghs-alpha-global}
    \int_0^1 \left(\int_{\mathbb{T}} \frac{|F'(r e^{i\theta})|^2}{u(r e^{i\theta})^{2 - \alpha}}\, dm(\theta)\right)
    \ln\!\left(\frac{1}{r}\right) r\, dr
    \le \frac{1}{\alpha(1 - \alpha)}.
  \end{equation}
  \item[\textup{(ii)}] At the endpoint $\alpha = 1$,
  \begin{equation}
  \label{eq:ghs-log}
    \int_0^R \left(\int_{\mathbb{T}} \frac{|F'(r e^{i\theta})|^2}{u(r e^{i\theta})}\, dm(\theta)\right)
    \ln\!\left(\frac{R}{r}\right) r\, dr
    = \int_{\mathbb{T}} u(R e^{i\theta})\ln u(R e^{i\theta})\, dm(\theta).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $g \in C^2(\mathbb{D})$ and define the circle mean $M_g(r) := \int_{\mathbb{T}} g(r e^{i\theta})\, dm(\theta)$ for $r \in [0, 1)$.
Writing the Laplacian in polar coordinates,
\[
  \Delta g = \frac{1}{r}\frac{\partial}{\partial r}\!\left(r\frac{\partial g}{\partial r}\right) + \frac{1}{r^2}\frac{\partial^2 g}{\partial\theta^2},
\]
and integrating over $\theta \in [0, 2\pi)$ against $dm(\theta) = d\theta/(2\pi)$, the periodic $\theta$-derivative vanishes and we obtain $(r M_g'(r))' = r\int_{\mathbb{T}} (\Delta g)(r e^{i\theta})\, dm(\theta)$ for every $r \in (0, 1)$.
Integrating by parts against $\ln(R/r)$ on $[\varepsilon, R]$ ($0 < \varepsilon < R < 1$) gives
\[
  \int_\varepsilon^R \left(\int_{\mathbb{T}} (\Delta g)(r e^{i\theta})\, dm(\theta)\right) \ln\!\left(\frac{R}{r}\right) r\, dr
  = -\varepsilon M_g'(\varepsilon)\ln\!\left(\frac{R}{\varepsilon}\right) + M_g(R) - M_g(\varepsilon).
\]
Since $g \in C^2(\mathbb{D})$, $\Delta g$ is bounded on $\overline{B(0, R)}$, $M_g'$ is bounded on $[0, R]$, and $r\ln(R/r) \in L^1(0, R)$, so letting $\varepsilon \to 0^+$ sends $\varepsilon M_g'(\varepsilon)\ln(R/\varepsilon) \to 0$ and $M_g(\varepsilon) \to g(0)$, yielding
\begin{equation}
\label{eq:green-general}
  \int_0^R \left(\int_{\mathbb{T}} (\Delta g)(r e^{i\theta})\, dm(\theta)\right) \ln\!\left(\frac{R}{r}\right) r\, dr
  = M_g(R) - g(0).
\end{equation}

Now $u = \operatorname{Re} F > 0$ is harmonic ($\Delta u = 0$), and the Cauchy--Riemann equations give $|\nabla u|^2 = u_x^2 + u_y^2 = |F'|^2$.
Hence, for any $\varphi \in C^2((0, \infty))$, the chain rule gives $\Delta(\varphi(u)) = \varphi''(u)|\nabla u|^2 + \varphi'(u)\Delta u = \varphi''(u)|F'|^2$.
Taking $\varphi(t) = -t^\alpha$ ($\alpha \in (0, 1)$) gives $\Delta(-u^\alpha) = \alpha(1 - \alpha)|F'|^2 / u^{2-\alpha}$ and $g(0) = -u(0)^\alpha = -1$, so~\eqref{eq:green-general} yields~\eqref{eq:ghs-alpha}; since $u > 0$, the right-hand side is strictly less than $1$, and letting $R \uparrow 1^-$ via the monotone convergence theorem gives~\eqref{eq:ghs-alpha-global}.
Taking $\varphi(t) = t\ln t$ gives $\Delta(u\ln u) = |F'|^2 / u$ and $g(0) = 1\cdot\ln 1 = 0$, so~\eqref{eq:green-general} yields~\eqref{eq:ghs-log}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bloch-l4}]
Let $F(z) = \sum_{n=0}^{\infty} a_n z^n$ be holomorphic on $\mathbb{D}$ with $\operatorname{Re} F > 0$ on $\mathbb{D}$ and finite Bloch seminorm $M_{\mathcal{B}} := \|F\|_{\mathcal{B}} = \sup_{z \in \mathbb{D}} (1 - |z|^2)|F'(z)| < \infty$.
If $M_{\mathcal{B}} = 0$, then $F$ is constant and $a_n = 0$ for all $n \ge 1$, so all three inequalities hold trivially.
Assume henceforth that $M_{\mathcal{B}} > 0$.
Replacing $F$ by $(F - i\operatorname{Im} F(0))/\operatorname{Re} F(0)$ rescales $a_n$ ($n \ge 1$) and $M_{\mathcal{B}}$ by $(\operatorname{Re} F(0))^{-1}$ while preserving all three asserted inequalities; we may therefore assume without loss of generality that $F(0) = 1$ (so $u(0) = 1$).
For $r \in (0, 1)$, write $u_r(\theta) := u(r e^{i\theta})$ and $F'_r(\theta) := F'(r e^{i\theta}) = \sum_{n=1}^{\infty} n a_n r^{n-1} e^{i(n-1)\theta}$.

\medskip
\noindent\textbf{Parts \textup{(i)} and \textup{(ii)} ($q > 3$, including $q = 4$).}
Fix $q > 3$ and set $\alpha := \frac{2}{q - 1} \in (0, 1)$ and $p := \frac{q}{q - 1} \in (1, \frac{3}{2})$, so that $p$ and $q$ are conjugate exponents with $q/p = q - 1$.
For each $r \in (0, 1)$, the Hausdorff--Young inequality on $\mathbb{T}$ applied to $F'_r$ gives
\[
  \sum_{n=1}^{\infty} n^q |a_n|^q r^{q(n-1)}
  \le \left(\int_{\mathbb{T}} |F'_r(\theta)|^p\, dm(\theta)\right)^{q - 1}.
\]
Factor the integrand as
\[
  |F'_r|^p
  = |F'_r|^{\frac{q - 2}{q - 1}}
    \left(\frac{|F'_r|^2}{u_r^{2 - \alpha}}\right)^{\frac{1}{q - 1}}
    u_r^{\frac{2 - \alpha}{q - 1}}.
\]
Pulling out the Bloch bound $|F'_r| \le M_{\mathcal{B}}/(1 - r^2)$ and applying H\"older's inequality with conjugate exponents $q - 1$ and $(q - 1)/(q - 2)$, we note that $\frac{2 - \alpha}{q - 2} = \frac{2 - 2/(q-1)}{q-2} = \frac{2}{q-1} = \alpha$, and obtain
\[
  \int_{\mathbb{T}} |F'_r|^p\, dm
  \le \left(\frac{M_{\mathcal{B}}}{1 - r^2}\right)^{\frac{q - 2}{q - 1}}
      \left(\int_{\mathbb{T}} \frac{|F'_r|^2}{u_r^{2 - \alpha}}\, dm\right)^{\frac{1}{q - 1}}
      \left(\int_{\mathbb{T}} u_r^\alpha\, dm\right)^{\frac{q - 2}{q - 1}}.
\]
Since $u_r > 0$ is harmonic with $\int_{\mathbb{T}} u_r\, dm = u(0) = 1$ and $\alpha \in (0, 1)$, Jensen's inequality gives $\int_{\mathbb{T}} u_r^\alpha\, dm \le 1$.
Raising both sides to the $(q - 1)$-th power yields
\begin{equation}
\label{eq:circle-q-bound}
  \sum_{n=1}^{\infty} n^q |a_n|^q r^{q(n-1)}
  \le \left(\frac{M_{\mathcal{B}}}{1 - r^2}\right)^{q - 2}
      \int_{\mathbb{T}} \frac{|F'_r|^2}{u_r^{2 - \alpha}}\, dm.
\end{equation}
Multiplying~\eqref{eq:circle-q-bound} by $(1 - r^2)^{q - 2}\ln(1/r)\, r\, dr$, integrating over $r \in (0, 1)$ by Tonelli's theorem, and applying~\eqref{eq:ghs-alpha-global} with $\frac{1}{\alpha(1 - \alpha)} = \frac{(q - 1)^2}{2(q - 3)}$ gives
\begin{equation}
\label{eq:radial-q-sum}
  \sum_{n=1}^{\infty} |a_n|^q I_{n, q} \le \frac{(q - 1)^2}{2(q - 3)}\, M_{\mathcal{B}}^{q - 2},
\end{equation}
where, upon substituting $t = r^2$ ($r\, dr = \frac{1}{2}\, dt$ and $\ln(1/r) = \frac{1}{2}\ln(1/t)$),
\[
  I_{n, q}
  := n^q \int_0^1 r^{q(n-1)} (1 - r^2)^{q - 2} \ln\!\left(\frac{1}{r}\right) r\, dr
  = \frac{n^q}{4} \int_0^1 t^{\frac{q(n-1)}{2}} (1 - t)^{q - 2} \ln\!\left(\frac{1}{t}\right) dt.
\]

At $q = 4$, using the elementary integral $\int_0^1 t^m \ln(1/t)\, dt = (m + 1)^{-2}$ ($m > -1$) on $t^{2n-2}(1 - t)^2 = t^{2n-2} - 2 t^{2n-1} + t^{2n}$, we evaluate $I_{n, 4}$ explicitly for every $n \ge 1$:
\[
  I_{n, 4}
  = \frac{n^4}{4}\!\left(\frac{1}{(2n - 1)^2} - \frac{2}{(2n)^2} + \frac{1}{(2n + 1)^2}\right)
  = \frac{n^2(12 n^2 - 1)}{8(4n^2 - 1)^2}
  = \frac{3}{32} + \frac{20 n^2 - 3}{32(4n^2 - 1)^2}
  > \frac{3}{32}.
\]
Substituting $I_{n, 4} > \frac{3}{32}$ into~\eqref{eq:radial-q-sum} at $q = 4$ (where $\frac{(q-1)^2}{2(q-3)} = \frac{9}{2}$) yields
\[
  \sum_{n=1}^{\infty} |a_n|^4 \le \frac{32}{3}\cdot\frac{9}{2}\, M_{\mathcal{B}}^2 = 48\, M_{\mathcal{B}}^2,
\]
proving Part~\textup{(i)}.

For general $q > 3$, we show that $I_{n, q} > \frac{1}{4(2\sqrt{e})^q}$ for every $n \ge 1$.
For $n \ge 2$, restrict the integral to $[1 - \frac{1}{n}, 1 - \frac{1}{2n}]$ (of length $\frac{1}{2n}$), where $\ln(1/t) \ge 1 - t \ge \frac{1}{2n}$ and
\[
  t^{\frac{q(n-1)}{2}}
  \ge \left(1 - \frac{1}{n}\right)^{\frac{q(n-1)}{2}}
  = \left(1 + \frac{1}{n - 1}\right)^{-\frac{q(n-1)}{2}}
  > e^{-q/2}.
\]
Hence
\[
  I_{n, q}
  > \frac{n^q}{4}\cdot\frac{1}{2n}\cdot e^{-q/2}\cdot (2n)^{-(q-1)}
  = \frac{1}{4(2\sqrt{e})^q}.
\]
For $n = 1$, using $\ln(1/t) \ge 1 - t$ on $(0, 1)$ gives
\[
  I_{1, q}
  \ge \frac{1}{4}\int_0^1 (1 - t)^{q - 1}\, dt
  = \frac{1}{4q}
  > \frac{1}{4(2\sqrt{e})^q},
\]
since $(2\sqrt{e})^q > e^q > q$ for all $q > 0$.
Inserting $I_{n, q} > \frac{1}{4(2\sqrt{e})^q}$ into~\eqref{eq:radial-q-sum} yields
\[
  \sum_{n=1}^{\infty} |a_n|^q \le \frac{2(q - 1)^2}{q - 3}\,(2\sqrt{e})^q\, M_{\mathcal{B}}^{q - 2},
\]
which proves Part~\textup{(ii)}.

\medskip
\noindent\textbf{Part \textup{(iii)} (Critical endpoint $q = 3$).}
Integrating $|F'(t e^{i\theta})| \le \frac{M_{\mathcal{B}}}{1 - t^2}$ radially from $0$ to $R \in (0, 1)$ gives
\[
  u(R e^{i\theta})
  \le |F(R e^{i\theta})|
  \le 1 + M_{\mathcal{B}}\int_0^R \frac{dt}{1 - t^2}
  = 1 + \frac{M_{\mathcal{B}}}{2}\ln\!\left(\frac{1 + R}{1 - R}\right).
\]
Define
\[
  \widetilde{L}(R) := 1 + \ln\!\left(1 + \frac{M_{\mathcal{B}}}{2}\ln\!\left(\frac{1 + R}{1 - R}\right)\right)
  \qquad (0 \le R < 1),
\]
which is continuously differentiable and strictly increasing from $\widetilde{L}(0) = 1$ to $\lim_{R \to 1^-} \widetilde{L}(R) = +\infty$.
Since $u_R > 0$ and $\int_{\mathbb{T}} u_R\, dm = 1$, Lemma~\ref{lem:green-hardy-stein}\textup{(ii)} yields
\[
  J(R)
  := \int_0^R \left(\int_{\mathbb{T}} \frac{|F'_r|^2}{u_r}\, dm\right)\ln\!\left(\frac{R}{r}\right) r\, dr
  = \int_{\mathbb{T}} u_R\ln u_R\, dm
  \le \ln\!\left(1 + \frac{M_{\mathcal{B}}}{2}\ln\!\left(\frac{1 + R}{1 - R}\right)\right)
  < \widetilde{L}(R).
\]
Fix $\varepsilon > 0$ and set $\phi(R) := \widetilde{L}(R)^{-(1 + \varepsilon)}$, so $-\phi'(R) = (1 + \varepsilon)\widetilde{L}(R)^{-(2 + \varepsilon)}\widetilde{L}'(R) > 0$.
Integrating $(-\phi'(R)) J(R)$ over $R \in (0, 1)$ gives
\[
  \int_0^1 \big(-\phi'(R)\big) J(R)\, dR
  < \int_0^1 (1 + \varepsilon)\widetilde{L}(R)^{-(1 + \varepsilon)}\widetilde{L}'(R)\, dR
  = (1 + \varepsilon)\int_1^\infty y^{-(1 + \varepsilon)}\, dy
  = \frac{1 + \varepsilon}{\varepsilon}.
\]
Applying Tonelli's theorem to the left-hand side and restricting the inner $R$-integral from $[r, 1)$ to $[\sqrt{r}, 1)$, where $\ln(R/r) \ge \ln(\sqrt{r}/r) = \frac{1}{2}\ln(1/r)$ and $\int_{\sqrt{r}}^1 (-\phi'(R))\, dR = \phi(\sqrt{r}) = \widetilde{L}(\sqrt{r})^{-(1+\varepsilon)}$, we deduce
\begin{equation}
\label{eq:weighted-log-energy}
  \int_0^1 \left(\int_{\mathbb{T}} \frac{|F'_r|^2}{u_r}\, dm\right)
  \frac{\ln(1/r)}{\widetilde{L}(\sqrt{r})^{1 + \varepsilon}}\, r\, dr
  < \frac{2(1 + \varepsilon)}{\varepsilon}.
\end{equation}

On each circle $|z| = r$, applying Hausdorff--Young at $(p, q) = (\frac{3}{2}, 3)$, pulling out $(M_{\mathcal{B}}/(1 - r^2))^{1/2}$ from $|F'_r|^{3/2} = |F'_r|^{1/2} (|F'_r|/\sqrt{u_r})\sqrt{u_r}$, and applying Cauchy--Schwarz against $\sqrt{u_r}$ (using $\int_{\mathbb{T}} u_r\, dm = 1$) gives
\[
  \sum_{n=1}^{\infty} n^3 |a_n|^3 r^{3(n-1)}
  \le \left(\int_{\mathbb{T}} |F'_r|^{3/2}\, dm\right)^2
  \le \frac{M_{\mathcal{B}}}{1 - r^2}\int_{\mathbb{T}} \frac{|F'_r|^2}{u_r}\, dm.
\]
Multiplying by $\frac{(1 - r^2)\ln(1/r)\, r}{\widetilde{L}(\sqrt{r})^{1 + \varepsilon}}$, integrating over $r \in (0, 1)$, and substituting~\eqref{eq:weighted-log-energy} yields
\begin{equation}
\label{eq:q3-weight-sum}
  \sum_{n=1}^{\infty} |a_n|^3 W_n < \frac{2(1 + \varepsilon)}{\varepsilon}\, M_{\mathcal{B}},
  \qquad
  W_n := \frac{n^3}{4}\int_0^1 t^{\frac{3(n-1)}{2}} (1 - t)\frac{\ln(1/t)}{\widetilde{L}(t^{1/4})^{1 + \varepsilon}}\, dt,
\end{equation}
where we again substituted $t = r^2$ (so $\sqrt{r} = t^{1/4}$).
For every $t \in [0, 1 - \frac{1}{2n}]$ ($n \ge 1$), the factorization $1 - t = (1 - t^{1/4})(1 + t^{1/4})(1 + t^{1/2}) < 4(1 - t^{1/4})$ implies $1 - t^{1/4} > \frac{1 - t}{4} \ge \frac{1}{8n}$, whence
\[
  \frac{1 + t^{1/4}}{1 - t^{1/4}} < \frac{2}{1/(8n)} = 16 n,
\]
and therefore $\widetilde{L}(t^{1/4}) < 1 + \ln\!\big(1 + \frac{M_{\mathcal{B}}}{2}\ln(16 n)\big) =: D_n$ throughout $[0, 1 - \frac{1}{2n}]$.
For $n \ge 2$, restricting the integral defining $W_n$ to $[1 - \frac{1}{n}, 1 - \frac{1}{2n}]$ and using $\ln(1/t) \ge 1 - t \ge \frac{1}{2n}$ and $t^{\frac{3(n-1)}{2}} > e^{-3/2}$ gives
\[
  W_n > \frac{n^3}{4}\cdot\frac{1}{2n}\cdot e^{-3/2}\cdot \left(\frac{1}{2n}\right)^2\cdot D_n^{-(1 + \varepsilon)}
      = \frac{e^{-3/2}}{32\, D_n^{1 + \varepsilon}}.
\]
For $n = 1$, restricting to $[0, \frac{1}{2}]$ and using $\ln(1/t) \ge 1 - t$ gives
\[
  W_1 > \frac{1}{4\, D_1^{1 + \varepsilon}}\int_0^{1/2} (1 - t)^2\, dt
      = \frac{7}{96\, D_1^{1 + \varepsilon}}
      > \frac{e^{-3/2}}{32\, D_1^{1 + \varepsilon}}.
\]
Substituting $W_n > \frac{e^{-3/2}}{32\, D_n^{1 + \varepsilon}}$ into~\eqref{eq:q3-weight-sum} yields
\[
  \sum_{n=1}^{\infty} \frac{|a_n|^3}{\Big(1 + \ln\!\big(1 + \frac{M_{\mathcal{B}}}{2}\ln(16 n)\big)\Big)^{1 + \varepsilon}}
  \le \frac{64\, e^{3/2}(1 + \varepsilon)}{\varepsilon}\, M_{\mathcal{B}},
\]
completing the proof of Theorem~\ref{thm:bloch-l4}.
\end{proof}

\begin{remark}
\label{rem:hy-barrier}
Qualitatively, $(a_n) \in \ell^q$ for $q > 3$ can also be deduced by combining Smirnov's theorem ($F \in H^{p_0}(\mathbb{D})$ for all $p_0 < 1$ whenever $\operatorname{Re} F > 0$~\cite{Duren1970}) with Hardy--Littlewood/Littlewood--Paley derivative bounds, Bloch interpolation, and Hausdorff--Young; working directly with the real-part Green--Hardy--Stein identity (Lemma~\ref{lem:green-hardy-stein}) avoids harmonic conjugates and $\sec(\pi p_0/2)$ blow-up factors, yields the explicit constant $48$ at $q = 4$, and reaches the critical $q = 3$ endpoint.
In~\eqref{eq:circle-q-bound}, the exponent $q = 3$ is the exact threshold accessible via the Hausdorff--Young inequality on radial derivatives $F'_r$: as shown in \ifshortpaper the expanded version~\cite[Theorem~7.2]{GoelExpanded}\else Theorem~\ref{thm:hy-barrier-lacunary}\fi, the weighted $L^p$-integral $\int_0^1 \|F'_r\|_{L^p(\mathbb{T})}^q (1 - r)^{q - 1}\, dr$ ($p = q/(q - 1)$) diverges on Kahane's singular Zygmund measure~\cite{Kahane1969} for every $q \in [2, 3]$.
In \ifshortpaper the expanded version~\cite[Theorems~8.1 and~9.1(b)]{GoelExpanded}\else Theorems~\ref{thm:subcubic-52} and~\ref{thm:pillar2-exact-4mp}\textup{(b)}\fi, we bypass Hausdorff--Young completely via Bohr-set projections and weighted Rudin--Chang estimates to prove that $\sum_{n=1}^{\infty} |a_n|^q < \infty$ for all $q > \frac{5}{2}$ on $\mathbb{T}$, and the analogous $\hat{\mu} \in \ell^q(\mathbb{Z}^D)$ bound on $\mathbb{T}^D$ for every $D \ge 1$.
\end{remark}

\section{Sharp critical exponent \texorpdfstring{$q = 2$}{q = 2} and exact block-decay dichotomy}\label{sec:weak-l2}

We now prove Theorem~\ref{thm:main-dichotomy}. Throughout this section, let $\mu$ be any positive Borel probability measure on $\mathbb{T} = \mathbb{R}/2\pi\mathbb{Z}$ (not necessarily even, with arbitrary complex Fourier--Stieltjes coefficients $\hat\mu(n) = \int_{\mathbb{T}} e^{-in\theta}\,d\mu(\theta)$ satisfying $\hat\mu(0) = 1$ and $\hat\mu(-n) = \overline{\hat\mu(n)}$). For each integer $k \ge 0$, write $B_k := [2^k, 2^{k+1}) \cap \mathbb{Z}$, and set
\[
s_k := \sum_{n \in B_k} |\hat\mu(n)|, \qquad
\tilde s_k := \max(s_{k-1}, s_k, s_{k+1}) \quad (s_{-1} := 0), \qquad
E_k := \sum_{n \in B_k} |\hat\mu(n)|^2.
\]
When $\hat\mu(n) \ge 0$ for all $n \in \mathbb{Z}$, Lemma~\ref{lem:dyadic} shows that $M := \sup_{k \ge 0} s_k < \infty$ holds if and only if $\mu \in \Lambda_*$, and $\lim_{k \to \infty} s_k = 0$ holds if and only if $\mu \in \lambda_*$.

\subsection{The local-collar weak-\texorpdfstring{$\ell^2$}{l2} inequality and its consequences}

The core engine is an elementary Riesz-product test on a single residue class of dyadic blocks modulo~$4$. Its key feature is that all frequencies exceeding threshold $\delta$ inside a block are tested simultaneously with one block-independent weight $\alpha = \delta/(8w)$, while modulo-$4$ spacing isolates every cross-term inside a disjoint three-block collar (Figure~\ref{fig:mod4-collars}).

\begin{proposition}[Local-collar weak-$\ell^2$ inequality]\label{prop:weak-l2}
Let $\mu$ be a positive Borel probability measure on $\mathbb{T}$, let $I \subset \mathbb{Z}_{\ge 0}$ be any (finite or infinite) set of block indices, and suppose $\tilde s_k \le w$ for all $k \in I$, where $w > 0$. Then for every $\delta > 0$,
\begin{equation}\label{eq:weak-l2}
N_I(\delta) \;:=\; \#\Bigl\{n \in \bigcup_{k \in I} B_k : |\hat\mu(n)| \ge \delta\Bigr\}
\;\le\; \frac{56\,w}{\delta^2},
\end{equation}
with strict inequality when $I$ is finite.
\end{proposition}

\begin{proof}
Fix a residue class $a \in \{0,1,2,3\}$ and a finite subset
\[
A \subset \{k \in I : k \equiv a \pmod{4},\; F_k \neq \emptyset\},
\qquad
F_k := \{n \in B_k : |\hat\mu(n)| \ge \delta\}.
\]
Put $N_k := |F_k| \ge 1$ for $k \in A$. If $A = \emptyset$, then $\sum_{k \in A} N_k = 0 < 14w/\delta^2$ trivially; assume $A \neq \emptyset$. For every $k \in A$, we have $N_k\delta \le \sum_{n \in F_k} |\hat\mu(n)| \le s_k \le w$, so setting $\alpha := \delta/(8w) > 0$ gives
\[
\alpha N_k \;\le\; \frac{1}{8} \qquad (\forall\, k \in A).
\]
For each $n \in F_k$, write $\hat\mu(n) = |\hat\mu(n)| e^{i\phi_n}$ with $\phi_n \in \mathbb{R}$, and define the real trigonometric polynomial
\[
v_k(\theta) \;:=\; \sum_{n \in F_k} \cos(n\theta + \phi_n)
\;=\; \frac{1}{2}\sum_{n \in F_k} \bigl(e^{i\phi_n} e^{in\theta} + e^{-i\phi_n} e^{-in\theta}\bigr).
\]
Then $|v_k(\theta)| \le N_k$ everywhere on $\mathbb{T}$, $\|\widehat{\alpha v_k}\|_{\ell^1(\mathbb{Z})} = \alpha N_k \le 1/8$, and $\sup_{m \in \mathbb{Z}} |\widehat{\alpha v_k}(m)| = \alpha/2$. Since $\hat\mu(-n) = \overline{\hat\mu(n)} = |\hat\mu(n)| e^{-i\phi_n}$, integrating $v_k$ against $\mu$ gives
\[
\int_{\mathbb{T}} v_k(\theta)\,d\mu(\theta)
\;=\; \frac{1}{2}\sum_{n \in F_k} \bigl(e^{i\phi_n}\hat\mu(-n) + e^{-i\phi_n}\hat\mu(n)\bigr)
\;=\; \sum_{n \in F_k} |\hat\mu(n)|
\;\ge\; \delta N_k.
\]

Consider the strictly positive trigonometric polynomial
\[
R(\theta) \;:=\; \prod_{k \in A} \bigl(1 - \alpha v_k(\theta)\bigr)
\;\ge\; \Bigl(\frac{7}{8}\Bigr)^{|A|} \;>\; 0 \qquad (\theta \in \mathbb{T}).
\]
For any subset $A' \subset A$ and integer $r \ge 1$, put
\[
W_r^{(A')}(\theta) \;:=\; \sum_{\substack{S \subset A' \\ |S| = r}} \prod_{k \in S} \bigl(\alpha v_k(\theta)\bigr)
\]
(interpreted as $0$ if $r > |A'|$), and write $W_r := W_r^{(A)}$, so that $R = 1 - W_1 + \sum_{r=2}^{|A|} (-1)^r W_r$.

For each $k \ge 0$, define the symmetric local collar $C_k := \pm(B_{k-1} \cup B_k \cup B_{k+1})$, with $B_{-1} := \emptyset$ (so $0 \notin C_k$). Take any nonempty subset $S \subset A'$ with top index $k := \max(S)$. Any frequency $m$ in the Fourier support of $\prod_{j \in S} v_j$ has the form
\[
m \;=\; \varepsilon_k n_k + \sum_{j \in S \setminus \{k\}} \varepsilon_j n_j,
\qquad \varepsilon_j \in \{-1, +1\},\quad n_j \in F_j \subset B_j.
\]
If $S = \{k\}$, then $|m| = n_k \in B_k \subset C_k$. If $|S| \ge 2$, then $k \ge 4$ and every $j \in S \setminus \{k\}$ satisfies $j \le k - 4q$ for distinct integers $q \ge 1$; since $n_j < 2^{j+1}$, the lower-block sum satisfies
\[
\Bigl|\sum_{j \in S \setminus \{k\}} \varepsilon_j n_j\Bigr|
\;<\; \sum_{q=1}^{\infty} 2^{k - 4q + 1}
\;=\; \frac{2}{15}\,2^k.
\]
Because $2^k \le n_k < 2^{k+1}$, we obtain
\[
2^{k-1} \;<\; \frac{13}{15}\,2^k \;<\; |m| \;<\; \frac{32}{15}\,2^k \;<\; 2^{k+2},
\]
so $m \in C_k$ in all cases. Moreover, any two distinct indices $k_1 < k_2$ in $A$ satisfy $k_2 \ge k_1 + 4$, hence $k_2 - 1 \ge k_1 + 3 > k_1 + 1$, so the collars $\{C_k : k \in A\}$ are pairwise disjoint (separated by at least one empty buffer block; Figure~\ref{fig:mod4-collars}). Consequently $\operatorname{supp}(\widehat{W_r^{(A')}}) \subset \bigsqcup_{k \in A'} C_k$ for every $A' \subset A$ and $r \ge 1$.

We now prove by induction on $r \ge 1$ that, for every $A' \subset A$,
\begin{equation}\label{eq:collar-ind}
\sup_{m \in \mathbb{Z}} \bigl|\widehat{W_r^{(A')}}(m)\bigr| \;\le\; \frac{\alpha}{2}\,8^{-(r-1)},
\end{equation}
and that for $r \ge 2$, every $k \in A'$, and every $m \in C_k$,
\begin{equation}\label{eq:collar-local}
\bigl|\widehat{W_r^{(A')}}(m)\bigr| \;\le\; \frac{\alpha^2}{2}\,N_k\,8^{-(r-2)}.
\end{equation}
For $r = 1$, $W_1^{(A')} = \sum_{k \in A'} \alpha v_k$ has pairwise disjoint supports $\pm F_k \subset C_k$, so $|\widehat{W_1^{(A')}}(m)| \le \alpha/2$, proving~\eqref{eq:collar-ind}. For $r \ge 2$, fix $A' \subset A$ and any $m \in C_k$ with $k \in A'$. By collar disjointness, only subsets $S \subset A'$ of size $r$ with $\max(S) = k$ can contribute to the $m$-th Fourier coefficient of $W_r^{(A')}$. Writing $A'_k := \{j \in A' : j < k\}$, those terms equal $(\alpha v_k) \cdot W_{r-1}^{(A'_k)}$, so the induction hypothesis gives
\[
\bigl|\widehat{W_r^{(A')}}(m)\bigr|
\;=\; \bigl|\bigl(\widehat{\alpha v_k} * \widehat{W_{r-1}^{(A'_k)}}\bigr)(m)\bigr|
\;\le\; \|\widehat{\alpha v_k}\|_{\ell^1(\mathbb{Z})} \sup_{x \in \mathbb{Z}} \bigl|\widehat{W_{r-1}^{(A'_k)}}(x)\bigr|
\;\le\; (\alpha N_k)\cdot\frac{\alpha}{2}\,8^{-(r-2)}.
\]
This establishes~\eqref{eq:collar-local}, and since $\alpha N_k \le 1/8$, it also yields~\eqref{eq:collar-ind}, completing the induction.

For each $k \in A$, symmetry $|\hat\mu(-m)| = |\hat\mu(m)|$ gives
\[
\sum_{m \in C_k} |\hat\mu(-m)| \;=\; 2(s_{k-1} + s_k + s_{k+1}) \;\le\; 6\tilde s_k \;\le\; 6w.
\]
Integrating $R > 0$ against the probability measure $\mu$, noting that
\[
\Bigl|\int_{\mathbb{T}} W_r\,d\mu\Bigr|
\;=\; \Bigl|\sum_{m \in \mathbb{Z}} \widehat{W_r}(m)\,\hat\mu(-m)\Bigr|
\;\le\; \sum_{k \in A}\sum_{m \in C_k} |\widehat{W_r}(m)|\,|\hat\mu(-m)|,
\]
and applying~\eqref{eq:collar-local} together with $\sum_{r=2}^{\infty} 8^{-(r-2)} = 8/7$, we deduce
\[
0 \;<\; \int_{\mathbb{T}} R\,d\mu
\;\le\; 1 - \alpha\delta\sum_{k \in A} N_k + \frac{8}{7}\sum_{k \in A}\Bigl(\frac{\alpha^2}{2}\,N_k\Bigr)(6w)
\;=\; 1 - \Bigl(\frac{1}{8} - \frac{3}{56}\Bigr)\frac{\delta^2}{w}\sum_{k \in A} N_k
\;=\; 1 - \frac{\delta^2}{14w}\sum_{k \in A} N_k.
\]
Hence $\sum_{k \in A} N_k < 14w/\delta^2$. When $I$ is finite, taking $A = \{k \in I : k \equiv a \pmod{4},\; F_k \neq \emptyset\}$ and summing over $a \in \{0,1,2,3\}$ yields $N_I(\delta) < 56w/\delta^2$. For infinite $I$, taking the supremum over all finite subsets $I' \subset I$ gives $N_I(\delta) \le 56w/\delta^2$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  active/.style={draw=accentBlue!90!black, fill=accentBlue!45, line width=0.8pt},
  collar/.style={draw=accentBlue!70!black, fill=accentBlue!14, line width=0.55pt},
  buffer/.style={draw=black!45, fill=black!7, line width=0.45pt, pattern=north east lines, pattern color=black!18}
]

\def\bw{0.84}
\def\yM{1.45}
\def\hM{0.82}

\filldraw[fill=failsK!85, draw=black, line width=0.6pt] (-0.38, {\yM+0.5*\hM}) circle (2.3pt);
\node[font=\scriptsize, anchor=north] at (-0.38, {\yM-0.08}) {$0$};
\draw[black!45, dotted, thick] (-0.28, {\yM+0.5*\hM}) -- (0.00, {\yM+0.5*\hM});

\foreach \k/\tp in {
  0/0,
  1/1, 2/2, 3/1,
  4/0,
  5/1, 6/2, 7/1,
  8/0,
  9/1, 10/2, 11/1,
  12/0
}{
  \ifnum\tp=2
    \filldraw[active] (\k*\bw, \yM) rectangle ({(\k+1)*\bw}, {\yM+\hM});
  \else\ifnum\tp=1
    \filldraw[collar] (\k*\bw, \yM) rectangle ({(\k+1)*\bw}, {\yM+\hM});
  \else
    \filldraw[buffer] (\k*\bw, \yM) rectangle ({(\k+1)*\bw}, {\yM+\hM});
  \fi\fi
  \node[font=\scriptsize, anchor=north] at ({(\k+0.5)*\bw}, {\yM-0.08}) {$B_{\k}$};
}

\foreach \k in {2, 6, 10}{
  \fill[accentAmber!85, draw=accentAmber!60!black, line width=0.5pt]
    ({(\k - 0.21)*\bw}, {\yM + 0.34*\hM}) rectangle ({(\k + 1.09)*\bw}, {\yM + 0.66*\hM});
  \draw[decorate, decoration={brace, amplitude=4.5pt}, accentBlue!85!black, line width=0.75pt]
    ({(\k - 1)*\bw + 0.03}, {\yM + \hM + 0.08}) -- ({(\k + 2)*\bw - 0.03}, {\yM + \hM + 0.08})
    node[midway, above=5pt, font=\scriptsize\bfseries, text=accentBlue!85!black]
    {$C_{\k}^+ = B_{\the\numexpr\k-1\relax}\!\cup B_{\k}\!\cup B_{\the\numexpr\k+1\relax}$};
}

\node[font=\scriptsize, anchor=north east, fill=white, inner sep=1.5pt, text=accentAmber!70!black] (band10)
  at ({13.0*\bw}, {\yM - 0.88}) {interaction band $\bigl(\frac{13}{15}2^k,\,\frac{32}{15}2^k\bigr) \subset C_k^+$};
\draw[->, thin, accentAmber!70!black] ({10.98*\bw}, {\yM - 0.88}) -- ({10.98*\bw}, {\yM + 0.31*\hM});

\node[font=\scriptsize, anchor=north, text=black!75] (buf4) at ({3.9*\bw}, {\yM - 0.62})
  {empty buffer blocks ($B_0, B_4, B_8, B_{12}$)};
\draw[->, thin, black!60] ([xshift=0.35cm]buf4.north) -- ({4.5*\bw}, {\yM - 0.42});
\draw[->, thin, black!60] ([xshift=2.25cm]buf4.north) -- ({8.35*\bw}, {\yM - 0.42});

\node[font=\scriptsize, anchor=north, text=failsK!85!black] (orig) at (-0.38, {\yM - 0.62}) {$0 \notin C_k$};
\draw[->, thin, failsK!85!black] (orig.north) -- (-0.38, {\yM - 0.40});

\begin{scope}[shift={(-0.42, 3.28)}]
  \filldraw[active] (0.00, -0.10) rectangle (0.32, 0.12);
  \node[anchor=west, font=\scriptsize] at (0.38, 0.01) {Active $B_k$ ($k\equiv 2\text{ mod }4$)};

  \filldraw[collar] (4.35, -0.10) rectangle (4.67, 0.12);
  \node[anchor=west, font=\scriptsize] at (4.73, 0.01) {Collar $B_{k\pm 1}$};

  \fill[accentAmber!85, draw=accentAmber!60!black, line width=0.5pt] (7.20, -0.07) rectangle (7.52, 0.09);
  \node[anchor=west, font=\scriptsize] at (7.58, 0.01) {Support of $\widehat{W_r}$ ($\max S = k$)};
\end{scope}

\end{tikzpicture}
\caption{Modulo-$4$ local-collar disjointness in Proposition~\ref{prop:weak-l2} (shown for the residue class $k \equiv 2 \pmod{4}$ on the positive $\log_2$-frequency axis; the negative axis is symmetric). Combining a top frequency $n_k \in B_k$ ($k \in A$) with arbitrary lower-block frequencies $n_j \in B_j$ ($j \in A$, $j \le k-4$) shifts $|m|$ by strictly less than $\frac{2}{15}2^k$, confining every product term with $\max S = k$ to $(\frac{13}{15}2^k, \frac{32}{15}2^k) \subset C_k^+ = B_{k-1} \cup B_k \cup B_{k+1}$ (amber bar). Empty hatched buffer blocks ($B_0, B_4, B_8, B_{12}$) separate consecutive collars and keep $0 \notin C_k$, yielding the per-collar induction $|\widehat{W_r}(m)| \le \frac{\alpha^2}{2} N_k 8^{-(r-2)}$ ($r \ge 2$).}
\label{fig:mod4-collars}
\end{figure}

From Proposition~\ref{prop:weak-l2} we immediately obtain the global $\ell^q$ ($q > 2$) and log-weighted $\ell^2$ bounds, the single-log level-set energy bound, the finite-$N$ ceiling $O_M(\ln\ln(4N))$, and the convergence half of the exact monotone block criterion. Write $\ln_+(x) := \max(0, \ln x)$ for $x > 0$ and $\ln_+(0) := 0$.

\begin{corollary}[Global $\ell^q$ for $q > 2$ and log-weighted $\ell^2$]\label{cor:lq-above-2}
Let $\mu$ be a positive Borel probability measure on $\mathbb{T}$ with $M := \sup_{k \ge 0} s_k < \infty$. Then for every $q > 2$ and every $\varepsilon > 0$,
\begin{align}
\sum_{n=1}^{\infty} |\hat\mu(n)|^q
&\;\le\; \frac{56\,q}{q - 2}\,M\,\bigl(\min(1, M)\bigr)^{q-2}, \label{eq:lq-bound} \\
\sum_{\substack{n \ge 1 \\ \hat\mu(n) \neq 0}} \frac{|\hat\mu(n)|^2}{\bigl(1 + \ln(1/|\hat\mu(n)|)\bigr)^{1+\varepsilon}}
&\;\le\; \frac{56(3 + \varepsilon)}{\varepsilon}\,M. \label{eq:log-l2-bound}
\end{align}
\end{corollary}

\begin{proof}
If $M = 0$, then $\hat\mu(n) = 0$ for all $n \ge 1$ and both bounds are trivial. Assume $M > 0$, and apply Proposition~\ref{prop:weak-l2} with $I = \mathbb{Z}_{\ge 0}$ and $w = M$ to get $N(\delta) := \#\{n \ge 1 : |\hat\mu(n)| \ge \delta\} \le 56M/\delta^2$ for all $\delta > 0$. Since $|\hat\mu(n)| \le \hat\mu(0) = 1$ and $|\hat\mu(n)| \le s_{\lfloor \log_2 n \rfloor} \le M$, every $n \ge 1$ satisfies $|\hat\mu(n)| \le u := \min(1, M)$. By Tonelli's theorem,
\[
\sum_{n=1}^{\infty} |\hat\mu(n)|^q
\;=\; q\int_0^{u} \delta^{q-1} N(\delta)\,d\delta
\;\le\; 56\,q\,M \int_0^{u} \delta^{q-3}\,d\delta
\;=\; \frac{56\,q}{q-2}\,M\,u^{q-2},
\]
proving~\eqref{eq:lq-bound}. For~\eqref{eq:log-l2-bound}, set $\phi(0) := 0$ and $\phi(t) := t^2 / (1 + \ln(1/t))^{1+\varepsilon}$ on $(0,1]$. Then $\phi$ is continuous on $[0,1]$ and satisfies on $(0,1)$
\[
0 \;<\; \phi'(t)
\;=\; \frac{2t}{(1 + \ln(1/t))^{1+\varepsilon}} + \frac{(1+\varepsilon)t}{(1 + \ln(1/t))^{2+\varepsilon}}
\;\le\; \frac{(3+\varepsilon)t}{(1 + \ln(1/t))^{1+\varepsilon}}.
\]
Writing $\phi(x) = \int_0^x \phi'(\delta)\,d\delta$, Tonelli's theorem and the substitution $y = \ln(1/\delta)$ give
\[
\sum_{\substack{n \ge 1 \\ \hat\mu(n) \neq 0}} \phi(|\hat\mu(n)|)
\;=\; \int_0^1 \phi'(\delta) N(\delta)\,d\delta
\;\le\; 56(3+\varepsilon)M \int_0^{\infty} \frac{dy}{(1+y)^{1+\varepsilon}}
\;=\; \frac{56(3+\varepsilon)}{\varepsilon}\,M. \qedhere
\]
\end{proof}

\begin{lemma}[Single-log level-set energy bound]\label{lem:level-set-energy}
For every finite block set $I \subset \mathbb{Z}_{\ge 0}$ with $\tilde s_k \le w$ for all $k \in I$ ($w > 0$),
\begin{equation}\label{eq:level-set}
\sum_{k \in I} E_k \;\le\; 57\,w \;+\; 112\,w\,\ln_+(w|I|).
\end{equation}
\end{lemma}

\begin{proof}
If $w|I| \le 1$, then $E_k \le s_k^2 \le w^2$ for each $k \in I$, so $\sum_{k \in I} E_k \le w^2|I| \le w \le 57w$. Suppose now that $w|I| > 1$, and set $\tau := 1/|I| \in (0, w)$. Coefficients with $|\hat\mu(n)| \le \tau$ contribute at most $\tau \sum_{k \in I} s_k \le \tau w |I| = w$. For the remaining coefficients, note that $|\hat\mu(n)| \le s_k \le w$ for $n \in B_k$, and every $x \in [0, w]$ obeys the identity
\[
x^2\,\mathbf{1}_{x > \tau} \;=\; \tau^2\,\mathbf{1}_{x > \tau} + 2\int_{\tau}^{w} \delta\,\mathbf{1}_{x \ge \delta}\,d\delta.
\]
Summing over $n \in \bigcup_{k \in I} B_k$ and applying Tonelli's theorem together with Proposition~\ref{prop:weak-l2} yields
\[
\sum_{k \in I}\sum_{\substack{n \in B_k \\ |\hat\mu(n)| > \tau}} |\hat\mu(n)|^2
\;\le\; \tau^2 N_I(\tau) + 2\int_{\tau}^{w} \delta\,N_I(\delta)\,d\delta
\;\le\; 56\,w + 112\,w\ln\!\Bigl(\frac{w}{\tau}\Bigr)
\;=\; 56\,w + 112\,w\ln(w|I|).
\]
Adding the two pieces establishes~\eqref{eq:level-set}.
\end{proof}

\begin{proposition}[Double-logarithmic finite-$N$ ceiling and $\sum s_m^*/m$ criterion]\label{prop:loglog-and-rearrangement}
Let $\mu$ be a positive Borel probability measure on $\mathbb{T}$.
\begin{enumerate}
\item[(a)] If $M := \sup_{k \ge 0} s_k < \infty$, then for every integer $N \ge 1$,
\begin{equation}\label{eq:loglog-ceiling}
\sum_{n=1}^{N} |\hat\mu(n)|^2 \;\le\; 57\,M + 112\,M\,\ln_+\!\bigl(M\log_2(2N)\bigr).
\end{equation}
If moreover $\lim_{k \to \infty} s_k = 0$, then $\sum_{n=1}^{N} |\hat\mu(n)|^2 = o(\ln\ln(4N))$ as $N \to \infty$.
\item[(b)] If $\lim_{k \to \infty} s_k = 0$ and $(s_m^*)_{m \ge 1}$ denotes the non-increasing rearrangement of $(s_k)_{k \ge 0}$, then
\begin{equation}\label{eq:rearrangement-bound}
\sum_{k :\, \tilde s_k \le 1} E_k \;\le\; 361 + 448\sum_{m=1}^{\infty} \frac{s_m^*}{m}
\end{equation}
(with strict inequality whenever the right-hand side is finite). In particular, $\sum_{m=1}^{\infty} s_m^*/m < \infty$ implies $\hat\mu \in \ell^2(\mathbb{Z})$; consequently, $\sum_{k=0}^{\infty} s_k^p < \infty$ implies $\hat\mu \in \ell^2(\mathbb{Z})$ for every finite $p \in (0, \infty)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part (a).} For $M = 0$ the claim is trivial. For $M > 0$ and $N \ge 1$, set $K := \lfloor \log_2 N \rfloor$ and $I := \{0, 1, \dots, K\}$. Then $\{1, \dots, N\} \subset \bigcup_{k=0}^{K} B_k$, $|I| = K + 1 \le \log_2(2N)$, and $\tilde s_k \le M$ on $I$, so Lemma~\ref{lem:level-set-energy} gives~\eqref{eq:loglog-ceiling}. If $s_k \to 0$, fix any integer $K_0 \ge 1$ and put $\eta_{K_0} := \sup_{k \ge K_0 - 1} s_k$. If $\eta_{K_0} = 0$, the partial sums are bounded; if $\eta_{K_0} > 0$, applying Lemma~\ref{lem:level-set-energy} to $I_{K_0} := \{K_0, \dots, \lfloor \log_2 N \rfloor\}$ with $w = \eta_{K_0}$ for $N \ge 2^{K_0}$ yields
\[
\sum_{n=1}^{N} |\hat\mu(n)|^2 \;\le\; \sum_{n=1}^{2^{K_0}-1} |\hat\mu(n)|^2 + 57\,\eta_{K_0} + 112\,\eta_{K_0}\,\ln_+\!\bigl(\eta_{K_0}\log_2(2N)\bigr).
\]
Dividing by $\ln\ln(4N)$ (since $\ln\log_2(2N)/\ln\ln(4N) \to 1$) and letting $N \to \infty$ gives
\[
\limsup_{N \to \infty} \frac{\sum_{n=1}^{N} |\hat\mu(n)|^2}{\ln\ln(4N)} \;\le\; 112\,\eta_{K_0},
\]
and letting $K_0 \to \infty$ completes~(a).

\emph{Part (b).} Assume $\lim_{k \to \infty} s_k = 0$. For each integer $j \ge 0$, set $L_j := \{k \ge 0 : 2^{-(j+1)} < \tilde s_k \le 2^{-j}\}$. Because $s_k \to 0$, each $L_j$ is finite, and $\{k \ge 0 : \tilde s_k > 1\}$ is finite as well. Since $\tilde s_k = 0$ forces $E_k = 0$, summing Lemma~\ref{lem:level-set-energy} over $I = L_j$ with $w = 2^{-j}$ ($j \ge 0$) gives
\[
\sum_{k :\, \tilde s_k \le 1} E_k
\;=\; \sum_{j=0}^{\infty} \sum_{k \in L_j} E_k
\;\le\; \sum_{j=0}^{\infty} 57\cdot 2^{-j} + 112\sum_{j=0}^{\infty} 2^{-j}\ln_+(2^{-j}|L_j|)
\;=\; 114 + 112\sum_{j=0}^{\infty} 2^{-j}\ln_+(2^{-j}|L_j|).
\]
Put $m_j := \#\{m \ge 1 : s_m^* > 2^{-(j+1)}\} = \#\{r \ge 0 : s_r > 2^{-(j+1)}\} < \infty$. If $k \in L_j$, then $\max(s_{k-1}, s_k, s_{k+1}) > 2^{-(j+1)}$, so at least one index $r \in \{k-1, k, k+1\}$ satisfies $s_r > 2^{-(j+1)}$; hence $|L_j| \le 3m_j$. When $m_j = 0$, $\ln_+(2^{-j}|L_j|) = 0$; when $m_j \ge 1$, $2^{-j}|L_j| \le 3m_j$ implies
\[
\ln_+(2^{-j}|L_j|) \;\le\; \ln(3m_j) \;=\; \ln 3 + \ln m_j \;\le\; \ln 3 + \sum_{r=1}^{m_j} \frac{1}{r}.
\]
Because $(s_m^*)$ is non-increasing, $r \le m_j$ holds if and only if $s_r^* > 2^{-(j+1)}$, i.e., $2^{-j} < 2s_r^*$. Whenever $s_r^* > 0$, letting $j_0 \ge 0$ be the least integer with $2^{-j_0} < 2s_r^*$ gives $\sum_{j \ge 0 :\, 2^{-j} < 2s_r^*} 2^{-j} = 2\cdot 2^{-j_0} < 4s_r^*$ (and the sum is $0 = 4s_r^*$ when $s_r^* = 0$). By Tonelli's theorem,
\[
\sum_{j=0}^{\infty} 2^{-j}\ln_+(2^{-j}|L_j|)
\;\le\; \sum_{j=0}^{\infty} 2^{-j}\ln 3 + \sum_{r=1}^{\infty} \frac{1}{r}\sum_{\substack{j \ge 0 \\ 2^{-j} < 2s_r^*}} 2^{-j}
\;\le\; 2\ln 3 + 4\sum_{r=1}^{\infty} \frac{s_r^*}{r}.
\]
Since $114 + 224\ln 3 < 360.09 < 361$,~\eqref{eq:rearrangement-bound} follows in $[0, +\infty]$, with strict inequality whenever $\sum_{m=1}^{\infty} s_m^*/m < \infty$. Because $\{k \ge 0 : \tilde s_k > 1\}$ is finite, $\sum_{m=1}^{\infty} s_m^*/m < \infty$ implies $\sum_{k=0}^\infty E_k < \infty$. Finally, if $\sum_{k=0}^\infty s_k^p = D^p < \infty$ for some $p \in (0, \infty)$, then $s_k \to 0$ and $m(s_m^*)^p \le D^p$ for all $m \ge 1$, so $\sum_{m=1}^\infty s_m^*/m \le D\sum_{m=1}^\infty m^{-1-1/p} < \infty$, giving $\hat\mu \in \ell^2(\mathbb{Z})$.
\end{proof}

\subsection{The matching converse: exact necessary and sufficient block criterion}

We now show that the convergence condition $\sum_{k=0}^\infty b(k)/(k+1) < \infty$ is not only sufficient, but literally necessary across every bounded non-increasing block envelope $b(k)$, with no regularity or slow-variation assumption and no rescaling of $b$.

\begin{proposition}[Sharp monotone-envelope converse]\label{prop:monotone-converse}
Let $(b(k))_{k \ge 0}$ be a bounded non-increasing sequence of non-negative real numbers satisfying
\[
\sum_{k=0}^{\infty} \frac{b(k)}{k+1} \;=\; +\infty.
\]
Then there exists an even, positive, purely singular, atomless Borel probability measure $\mu$ on $\mathbb{T}$ such that $\hat\mu(n) \ge 0$ for all $n \in \mathbb{Z}$, $\sum_{n=1}^{\infty} \hat\mu(n)^2 = +\infty$, and
\begin{equation}\label{eq:exact-envelope}
s_k(\mu) \;:=\; \sum_{n \in B_k} \hat\mu(n) \;\le\; b(k) \qquad \text{for every } k \ge 0.
\end{equation}
In particular, $\mu \in \Lambda_*$, and if $\lim_{k \to \infty} b(k) = 0$ then $\mu \in \lambda_*$.
\end{proposition}

\begin{proof}
Observe first that $b(k) > 0$ for every $k \ge 0$ (otherwise monotonicity would force $b(k) = 0$ eventually, contradicting divergence of $\sum b(k)/(k+1)$), and $b(0) = \sup_{k \ge 0} b(k) > 0$.

Fix any integer offset $\ell \ge 0$, and set $u_j := b(\ell + 4j) > 0$ and $U_j := \sum_{i=1}^{j} u_i > 0$ for $j \ge 1$ (with $U_0 := 0$). By monotonicity of $b$, for each $j \ge 1$ and $r \in \{0,1,2,3\}$ we have $b(\ell + 4j + r) \le u_j$ and $\ell + 4j + r + 1 \ge 4j$, whence
\[
\sum_{j=1}^{\infty} \frac{u_j}{j}
\;=\; \sum_{j=1}^{\infty} 4\cdot\frac{u_j}{4j}
\;\ge\; \sum_{j=1}^{\infty}\sum_{r=0}^{3} \frac{b(\ell + 4j + r)}{\ell + 4j + r + 1}
\;=\; \sum_{k = \ell + 4}^{\infty} \frac{b(k)}{k+1}
\;=\; +\infty.
\]
Next, for every integer $i \ge 1$, telescoping gives $\sum_{j=i}^{\infty} j^{-2} \le 2/i$ (for $i = 1$: $1 + \sum_{j=2}^\infty (\frac{1}{j-1} - \frac{1}{j}) = 2$; for $i \ge 2$: $\sum_{j=i}^\infty j^{-2} \le \sum_{j=i}^\infty (\frac{1}{j-1} - \frac{1}{j}) = \frac{1}{i-1} \le \frac{2}{i}$). Hence for every integer $R \ge 1$, reversing the order of summation yields
\[
\sum_{j=1}^{R} \frac{U_j}{j^2}
\;=\; \sum_{i=1}^{R} u_i \sum_{j=i}^{R} \frac{1}{j^2}
\;\le\; 2\sum_{i=1}^{R} \frac{u_i}{i}.
\]
Applying Cauchy--Schwarz,
\[
\Bigl(\sum_{j=1}^{R} \frac{u_j}{j}\Bigr)^2
\;=\; \Bigl(\sum_{j=1}^{R} \frac{u_j}{\sqrt{U_j}}\cdot\frac{\sqrt{U_j}}{j}\Bigr)^2
\;\le\; \Bigl(\sum_{j=1}^{R} \frac{u_j^2}{U_j}\Bigr)\Bigl(\sum_{j=1}^{R} \frac{U_j}{j^2}\Bigr)
\;\le\; 2\Bigl(\sum_{j=1}^{R} \frac{u_j^2}{U_j}\Bigr)\Bigl(\sum_{j=1}^{R} \frac{u_j}{j}\Bigr).
\]
Dividing by $\sum_{j=1}^R u_j/j > 0$ gives $\sum_{j=1}^R u_j^2/U_j \ge \frac{1}{2}\sum_{j=1}^R u_j/j$, and therefore
\begin{equation}\label{eq:weighted-harmonic-div}
\sum_{j=1}^{\infty} \frac{u_j^2}{U_j} \;=\; +\infty.
\end{equation}

We now construct the dilated product $P_t = P_{t-1} X_t$ inductively just as in Section~\ref{sec:counterexample}, starting from $P_0 \equiv 1$ ($D_0 := \deg(P_0) = 0$). Given $P_{t-1}$ (even, non-negative, $\widehat{P_{t-1}} \ge 0$, $\int_{\mathbb{T}} P_{t-1}\,dm = 1$, degree $D_{t-1}$), choose a power of two $L_t = 2^{\ell_t} > 8(D_{t-1} + 1)$. With offset $\ell = \ell_t$, define $u_j := b(\ell_t + 4j)$ and $U_j := \sum_{i=1}^j u_i$. By~\eqref{eq:weighted-harmonic-div}, we may pick a finite integer $R_t$ such that
\[
H_t \;:=\; \sum_{j=1}^{R_t} \frac{u_j^2}{U_j} \;\ge\; \max\bigl(4\,b(0),\; 2\,P_{t-1}(0)\bigr)
\]
(necessarily $R_t \ge 2$, since the $j = 1$ term equals $u_1 \le b(0) < 4b(0)$). Put $a_j := u_j / \sqrt{U_j H_t} > 0$ for $1 \le j \le R_t$, and form the weighted lacunary analytic square
\[
Q^{(t)}(\theta) \;:=\; \Bigl|\sum_{j=1}^{R_t} a_j e^{i 16^j \theta}\Bigr|^2
\;=\; 1 + 2\sum_{1 \le i < j \le R_t} a_i a_j \cos\bigl((16^j - 16^i)\theta\bigr),
\]
setting $X_t(\theta) := Q^{(t)}(L_t\theta)$ and $P_t(\theta) := P_{t-1}(\theta) X_t(\theta)$.

Check the moment and block-mass bounds at stage~$t$. First, $\sum_{j=1}^{R_t} a_j^2 = 1$, and because $U_j \ge u_j$, every $a_j^2 = u_j^2/(U_j H_t) \le u_j/H_t \le b(0)/(4b(0)) = 1/4$. Therefore, exactly as in Step~1 of Section~\ref{sec:counterexample} (using pairwise distinctness of $16^j - 16^i$ and zero base-$16$ carries for triple sums),
\[
\int_{\mathbb{T}} Q^{(t)}\,dm = 1, \qquad
\int_{\mathbb{T}} \bigl(Q^{(t)}\bigr)^2 dm = 2 - \sum_{j=1}^{R_t} a_j^4 \ge \frac{7}{4}, \qquad
\int_{\mathbb{T}} \bigl(Q^{(t)}\bigr)^3 dm \le 6.
\]
Second, since $L_t > 8(D_{t-1} + 1)$, the frequencies of $P_{t-1}$ in $[-D_{t-1}, D_{t-1}]$ remain unchanged, no negative frequency of $X_t$ reaches a positive frequency of $P_t$, and for each $j \in \{2, \dots, R_t\}$ all new positive frequencies $L_t(16^j - 16^i) + h$ ($1 \le i < j$, $|h| \le D_{t-1}$) lie strictly inside the single fresh dyadic block $B_{\ell_t + 4j - 1}$, strictly above $\deg(P_{t-1})$. Moreover, for every $i \ge 1$,
\[
\frac{u_i}{\sqrt{U_i}} \;=\; \frac{U_i - U_{i-1}}{\sqrt{U_i}}
\;=\; \frac{\sqrt{U_i} + \sqrt{U_{i-1}}}{\sqrt{U_i}}\bigl(\sqrt{U_i} - \sqrt{U_{i-1}}\bigr)
\;\le\; 2\bigl(\sqrt{U_i} - \sqrt{U_{i-1}}\bigr),
\]
so telescoping yields $\sum_{i=1}^{j-1} u_i/\sqrt{U_i} \le 2\sqrt{U_{j-1}} < 2\sqrt{U_j}$. Hence the total mass of $P_t$ in block $B_{\ell_t + 4j - 1}$ satisfies
\begin{align*}
s_{\ell_t + 4j - 1}(P_t)
&\;=\; P_{t-1}(0)\,a_j\sum_{i=1}^{j-1} a_i
\;<\; P_{t-1}(0)\,\frac{u_j}{\sqrt{U_j H_t}}\cdot\frac{2\sqrt{U_j}}{\sqrt{H_t}} \\
&\;=\; \frac{2\,P_{t-1}(0)}{H_t}\,u_j
\;\le\; u_j
\;=\; b(\ell_t + 4j)
\;\le\; b(\ell_t + 4j - 1),
\end{align*}
using $H_t \ge 2P_{t-1}(0)$ and monotonicity of $b$. All other dyadic blocks either keep their value from $P_{t-1}$ or remain empty ($0 \le b(k)$), so $s_k(P_t) \le b(k)$ for every $k \ge 0$ and every $t \ge 1$.

Because the moment bounds $\int Q^{(t)}\,dm = 1$, $\int (Q^{(t)})^2\,dm \ge 7/4$, and $\int (Q^{(t)})^3\,dm \le 6$ match those of Section~\ref{sec:counterexample} verbatim, Steps~3--4 of Section~\ref{sec:counterexample} apply without change: $P_t\,dm \stackrel{*}{\rightharpoonup} \mu$ for an even, positive, purely singular Borel probability measure $\mu$ on $\mathbb{T}$ with $\hat\mu(n) \ge 0$ for all $n \in \mathbb{Z}$, $\sum_{n=1}^\infty \hat\mu(n)^2 = +\infty$, and $s_k(\mu) \le b(k)$ for every $k \ge 0$. Since $s_k(\mu) \le b(0)$ for all $k$, we have $\sum_{n=1}^N \hat\mu(n)^2 \le b(0)^2(\log_2 N + 1) = o(N)$, so $\mu$ is atomless by Wiener's lemma and $\mu \in \Lambda_*$ (and $\mu \in \lambda_*$ whenever $b(k) \to 0$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-dichotomy}]
Parts~(i), (ii), and~(iii) of Theorem~\ref{thm:main-dichotomy} are given directly by Proposition~\ref{prop:weak-l2}, Corollary~\ref{cor:lq-above-2}, and Proposition~\ref{prop:loglog-and-rearrangement}. For the equivalence in Part~(iv), let $(b(k))_{k \ge 0}$ be any bounded non-increasing non-negative sequence. If $\sum_{k=0}^\infty b(k)/(k+1) < \infty$, then monotonicity forces $b(k) \to 0$ (since $b(2k)\sum_{j=k+1}^{2k} (j+1)^{-1} \ge \frac{1}{3}b(2k)$ for $k \ge 1$). For any positive probability measure $\mu$ with $s_k(\mu) \le b(k)$ for all $k \ge 0$, we therefore have $s_k(\mu) \to 0$, and for every $m \ge 1$ and $t > b(m-1)$ the set $\{k \ge 0 : s_k(\mu) > t\}$ is contained in $\{0, \dots, m-2\}$ (of size at most $m-1$), forcing $s_m^* \le b(m-1)$. Hence $\sum_{m=1}^\infty s_m^*/m \le \sum_{k=0}^\infty b(k)/(k+1) < \infty$, and Proposition~\ref{prop:loglog-and-rearrangement}(b) yields $\hat\mu \in \ell^2(\mathbb{Z})$. Conversely, if $\sum_{k=0}^\infty b(k)/(k+1) = +\infty$, Proposition~\ref{prop:monotone-converse} produces a purely singular probability measure $\mu$ with $\hat\mu \ge 0$, $s_k(\mu) \le b(k)$ for all $k \ge 0$, and $\hat\mu \notin \ell^2(\mathbb{Z})$.
\end{proof}

Figure~\ref{fig:dichotomy} summarizes both the exact monotone block-decay threshold of Theorem~\ref{thm:main-dichotomy}\,(iv) and the compression of partial $\ell^2$ growth from $O(\ln N)$ for general Bloch functions~\cite{Pommerenke1970,ACP1974} and $\Theta(\sqrt{\ln N})$ for Kahane's positive singular $\Lambda_*$ measure with sign-changing coefficients~\cite{Kahane1969} (proved in \ifshortpaper\cite[Theorem~7.1]{GoelExpanded}\else Theorem~\ref{thm:mixed-lbeta-l2}\fi) down to $O_M(\ln\ln(4N))$ whenever $\sup_{k \ge 0} s_k \le M$---in particular, for every $\mu \in \Lambda_*$ with $\hat\mu \ge 0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth]

\def\yD{3.55}
\def\hD{1.38}
\def\xMid{5.60}
\def\xMax{11.20}

\node[anchor=west, font=\small\bfseries] at (-0.15, {\yD+\hD+0.92})
  {(a) Sharp monotone block-decay dichotomy (Theorem~\ref{thm:main-dichotomy}\,(iv))};

\fill[failsK!20] (0.00, \yD) rectangle (\xMid, {\yD+\hD});
\fill[holdsK!20] (\xMid, \yD) rectangle (\xMax, {\yD+\hD});
\draw[black!75, line width=0.65pt] (0.00, \yD) rectangle (\xMax, {\yD+\hD});

\draw[black, line width=1.7pt] (\xMid, {\yD-0.14}) -- (\xMid, {\yD+\hD+0.18});

\node[font=\scriptsize\bfseries, fill=white, draw=black!75, rounded corners=1.5pt, inner sep=2.5pt]
  at (\xMid, {\yD+\hD+0.42}) {Exact threshold (no gap)};

\node[font=\scriptsize\bfseries, text=failsK!85!black, align=center] at (2.80, {\yD+0.52*\hD})
  {$\sum_{k=0}^\infty \dfrac{b(k)}{k+1} = +\infty$\\[5pt]
   \normalfont\scriptsize Singular $\mu \in \Lambda_*$, $\hat\mu \ge 0$, $\hat\mu \notin \ell^2$ exists};

\node[font=\scriptsize\bfseries, text=holdsK!80!black, align=center] at (8.40, {\yD+0.52*\hD})
  {$\sum_{k=0}^\infty \dfrac{b(k)}{k+1} < \infty$\\[5pt]
   \normalfont\scriptsize Every $\mu \ge 0$ with $s_k \le b(k)$ obeys $\hat\mu \in \ell^2$};

\foreach \xpos/\lbl/\col in {
  0.70/{$O(1)$\\($\Lambda_*$)}/failsK!85!black,
  2.22/{$(\ln k)^{-1}$\\($\lambda_*$)}/failsK!85!black,
  4.18/{$(\ln k\ln\ln k)^{-1}$\\($\beta=1$)}/failsK!85!black,
  6.85/{$(\ln k(\ln\ln k)^{1+\varepsilon})^{-1}$\\($\beta=1+\varepsilon$)}/holdsK!80!black,
  8.95/{$k^{-\alpha}$\\(power decay)}/holdsK!80!black,
  10.85/{$2^{-k}$\\(exp.\ in $k$)}/holdsK!80!black%
}{
  \draw[draw=\col, line width=0.9pt] (\xpos, {\yD}) -- (\xpos, {\yD-0.14});
  \node[anchor=north, align=center, font=\scriptsize, text=\col] at (\xpos, {\yD-0.16}) {\lbl};
}

\draw[->, black!60, line width=0.65pt] (0.15, {\yD-1.26}) -- (11.05, {\yD-1.26})
  node[midway, fill=white, inner sep=2.5pt, font=\scriptsize, text=black!75]
  {faster decay of monotone dyadic block bound $b(k)$};

\node[anchor=west, font=\small\bfseries] at (-0.15, 1.80)
  {(b) Growth of partial squared sums $\sum_{n=1}^N |\hat\mu(n)|^2$ across Bloch classes (schematic)};

\begin{axis}[
  at={(0.55cm, -3.25cm)}, anchor=south west,
  scale only axis, width=9.65cm, height=4.35cm,
  xmin=0, xmax=10.2, ymin=0, ymax=11.0,
  xtick={1, 3.6, 6.6, 9.5},
  xticklabels={$10^2$, $10^6$, $10^{12}$, $10^{20}$},
  ytick=\empty,
  xlabel={truncation degree $N$ (logarithmic scale)},
  ylabel={$\sum_{n=1}^N |\hat\mu(n)|^2$},
  xlabel style={font=\scriptsize},
  ylabel style={font=\scriptsize, yshift=-2pt},
  tick label style={font=\scriptsize},
  axis lines=left,
  clip=false,
]
  \addplot[domain=0.15:5.7, samples=40, thick, dashed, black!75] {1.18*x + 4.10};
  \node[anchor=south east, font=\scriptsize, text=black!85, fill=white, inner sep=1pt]
    at (axis cs:9.65, 10.72) {General Bloch $\mathcal{B}$ (lacunary): $O(\ln N)$};

  \addplot[domain=0.15:9.7, samples=60, thick, dashdotted, accentAmber!85!black] {2.28*sqrt(x) + 0.50};
  \node[anchor=south east, align=right, font=\scriptsize, text=accentAmber!75!black, fill=white, inner sep=1pt]
    at (axis cs:9.85, 7.68) {Kahane~\cite{Kahane1969} (\ifshortpaper companion~\cite[Thm.~7.1]{GoelExpanded}\else Thm.~\ref{thm:mixed-lbeta-l2}\fi)\\[-1pt]$\operatorname{Re} F > 0$, sign-changing $\hat\mu$: $\Theta(\sqrt{\ln N})$};

  \addplot[name path=loglog, domain=0.15:9.7, samples=80, very thick, accentBlue!90!black] {1.22*ln(1.85*x + 2.2) + 0.45};
  \addplot[name path=base, draw=none, domain=0.15:9.7, samples=2] {0};
  \addplot[accentBlue!12] fill between[of=loglog and base];
  \node[anchor=south east, font=\scriptsize\bfseries, text=accentBlue!85!black, fill=white, inner sep=1pt]
    at (axis cs:9.82, 4.24) {Thm.~\ref{thm:main-dichotomy}\,(iii) ($\sup s_k\!\le\!M$): $O_M(\ln\ln(4N))$};

  \addplot[domain=0.15:9.7, samples=80, thick, failsK!85!black] {0.58*ln(1.85*x + 2.2) + 0.35};
  \node[anchor=south east, font=\scriptsize, text=failsK!85!black, fill=accentBlue!12, inner sep=1pt]
    at (axis cs:9.7, 2.22) {Theorem~\ref{thm:main-counterexample} ($\mu \in \lambda_*$, $\hat\mu \ge 0$): diverges ($\to\infty$)};

  \addplot[domain=0.15:9.7, samples=40, thick, dotted, holdsK!85!black] {0.42*(1 - exp(-0.65*x)) + 0.12};
  \node[anchor=south east, font=\scriptsize, text=holdsK!80!black, fill=accentBlue!12, inner sep=0.5pt]
    at (axis cs:9.7, 0.58) {$\sum b(k)/(k+1) < \infty$: bounded ($\hat\mu \in \ell^2$)};

  \draw[<->, thin, accentBlue!85!black] (axis cs:9.92, 7.54) -- (axis cs:9.92, 4.18);
  \node[anchor=west, align=left, font=\scriptsize, text=accentBlue!85!black, inner sep=1.5pt]
    at (axis cs:10.04, 5.86) {exp.\\[-1pt]drop};
\end{axis}

\end{tikzpicture}
\caption{Sharp quantitative boundaries of Theorem~\ref{thm:main-dichotomy}. \textbf{(a)}~Across all bounded non-increasing dyadic block envelopes $b(k)$, the condition $\sum_{k=0}^\infty b(k)/(k+1) < \infty$ is an exact if-and-only-if dichotomy separating forced $\ell^2$ convergence (green, right, including every $\ell^p$ block class $p < \infty$ and every iterated-log profile $b(k) = (\ln k\,(\ln\ln k)^\beta)^{-1}$ with $\beta > 1$) from purely singular non-$\ell^2$ counterexamples (red, left, reaching $\beta = 1$). \textbf{(b)}~Schematic comparison of partial $\ell^2$ growth $\sum_{n=1}^N |\hat\mu(n)|^2$ (or $\frac{1}{4}\sum_{n=1}^N |a_n|^2$ for general Bloch functions): partial squared sums grow up to $O(\ln N)$ for general Bloch functions~\cite{Pommerenke1970,ACP1974} and as $\Theta(\sqrt{\ln N})$ for Kahane's positive singular $\Lambda_*$ measure with sign-changing coefficients~\cite{Kahane1969} (proved in \ifshortpaper the companion~\cite[Theorem~7.1]{GoelExpanded}\else Theorem~\ref{thm:mixed-lbeta-l2}\fi), whereas $\sup_{k \ge 0} s_k \le M$ (in particular, $\mu \in \Lambda_*$ with $\hat\mu \ge 0$) compresses the upper envelope to $O_M(\ln\ln(4N))$ (blue shaded corridor), inside which Theorem~\ref{thm:main-counterexample}'s counterexample still diverges slowly.}
\label{fig:dichotomy}
\end{figure}

\section{Signed measures, compact null supports, and the obstruction on Kahane's set}\label{sec:signed-kahane}

Theorem~\ref{thm:main-counterexample} and Corollary~\ref{cor:strict-pos} settle Holland's Problem~8.13 affirmatively for positive measures in $\lambda_*$, with topological support equal to $\T$ or to any prescribed closed arc $[-\delta, \delta]$. A natural next question is whether a singular measure in $\Lambda_*$ with non-negative Fourier--Stieltjes coefficients can be supported on a \emph{compact set of Lebesgue measure zero}, and in particular on the classic $4$-adic singular sets introduced by Kahane~\cite{Kahane1969}.

In this section we map out the complete structural picture surrounding support size, measure positivity, and Fourier positivity:
\begin{itemize}
\item Allowing an arbitrarily small negative part ($\hat{\mu}(0) = 1$, $\|\mu\|_{\mathrm{TV}} \le 1 + \varepsilon$) yields a real signed measure $\mu \in \Lambda_*$ with $\hat{\mu} \ge 0$ and $\hat{\mu} \notin \ell^2$ supported on a compact Lebesgue-null set $K_\infty \subset \T$ (Theorem~\ref{thm:signed-compact-null}).
\item By contrast, Kahane's classic $\Lambda_*$ set $E_\infty^{\mathrm{Kah}}$ supports \emph{no} nonzero real distribution with $\hat{\mu} \ge 0$, and the $0$-containing $4$-adic ballot Cantor set $E_\infty^{\mathrm{bal}}$ (where local exclusion at~$0$ fails) supports \emph{no} nonzero real distribution or pseudomeasure---in particular, no signed or positive Borel measure of any total variation---with $\hat{\mu} \ge 0$ and bounded dyadic block sums (Theorem~\ref{thm:kahane-obstruction}).
\item Dropping Fourier positivity while keeping measure positivity ($\mu \in M^+(\T)$) yields an atomless probability measure supported on a compact Lebesgue-null set with real signed Fourier coefficients obeying $\lim_{k \to \infty} \sum_{n \in B_k} |\hat{\mu}(n)| = 0$ (Theorem~\ref{thm:compact-null-positive-wz}), demonstrating that no estimate relying solely on $\mu \ge 0$ and dyadic bounds on $|\hat{\mu}|$ can rule out a compact Lebesgue-null positive solution to Problem~8.13.
\item For individual non-negative analytic squares $P = |G|^2 / \|G\|_2^2$, the $L^2$ norm is governed by a sharp relative-entropy bound (Theorem~\ref{thm:kl-entropy-square}), which rules out unbounded $L^2$ growth for flat idempotent squares uniformly in degree.
\item Finally, refining the building block of Theorem~\ref{thm:main-counterexample} to real cosine squares establishes the quantitative finite-degree lower bound $E_+(N) \ge c\,3^{\log^* N}$ (Proposition~\ref{prop:iterated-log-lower}), matching the asymptotic base~$3$ proved for separated analytic-square products in Section~\ref{sec:pillar3-constants}.
\end{itemize}

\begin{theorem}[Compact Lebesgue-null signed solution to Problem~8.13]\label{thm:signed-compact-null}
For every $\varepsilon > 0$, there exists an even, purely singular, atomless real signed Borel measure $\mu \in \Lambda_*$ supported on a compact set $K_\infty \subset \T$ of Lebesgue measure $m(K_\infty) = 0$ such that
\[
\hat{\mu}(0) = 1, \qquad \|\mu\|_{\mathrm{TV}} \le 1 + \varepsilon, \qquad \hat{\mu}(n) \ge 0 \;\; (\forall n \in \Z), \qquad \sup_{k \ge 0} s_k(\mu) \le 1,
\]
and $\sum_{n=1}^\infty \hat{\mu}(n)^2 = +\infty$.
\end{theorem}

\begin{proof}
We construct densities $p_t$ supported on nested compact sets $K_t$ (finite unions of closed arcs) whose Lebesgue measures tend to zero while their Fourier coefficients increase coordinatewise and their $L^1$ norms stay bounded by $1 + \varepsilon$.

\emph{Step 1: The carving wave, local Fourier majorant, and smooth cell cutoff.}
Define the $2\pi$-periodic even piecewise-linear wave $w$ on $[-\pi, \pi]$ by
\[
w(\theta) :=
\begin{cases}
3 - \dfrac{8}{\pi}|\theta|, & |\theta| \le \dfrac{\pi}{2}, \\[6pt]
-1, & \dfrac{\pi}{2} \le |\theta| \le \pi.
\end{cases}
\]
Then $w \in [-1, 3]$, $w \equiv -1$ on $(-\pi, -\pi/2) \cup (\pi/2, \pi)$, $w' \in \mathrm{BV}(\T)$, $\int_{\T} w\,dm = 0$, and $\int_{\T} w^2\,dm = 5/3$. Two integrations by parts give $\hat{w}(0) = 0$ and
\[
\hat{w}(q) = \frac{16}{\pi^2 q^2}\sin^2\!\left(\frac{q\pi}{4}\right) \ge 0 \qquad (q \in \Z \setminus \{0\}),
\]
so $\|\hat{w}\|_{\ell^1(\Z)} = \sum_{q \ne 0} \hat{w}(q) = w(0) = 3$. We also record the elementary identity
\begin{equation}\label{eq:sqrt-quad}
\left(1 + \frac{y}{2} - \frac{y^2}{18}\right)^2 - (1 + y) = \frac{y^2(3 - y)(15 - y)}{324} \ge 0 \implies \sqrt{1 + y} \le 1 + \frac{y}{2} - \frac{y^2}{18} \qquad (\forall y \in [-1, 3]),
\end{equation}
noting that $1 + y/2 - y^2/18 \ge 4/9 > 0$ throughout $[-1, 3]$.

For $0 < \delta < \pi/2$, let $\psi_\delta(x) := e^{-x/\delta}\mathbf{1}_{[0, \delta]}(x)$ on $[-\pi, \pi)$ and normalize its periodic autocorrelation by its peak value:
\[
H_\delta := \frac{\psi_\delta * \widetilde{\psi_\delta}}{(\psi_\delta * \widetilde{\psi_\delta})(0)},
\]
where convolution is taken with respect to $dm$ and $\widetilde{\psi_\delta}(x) = \psi_\delta(-x)$. Then $H_\delta$ is even, continuous, non-negative, piecewise smooth with $H_\delta' \in \mathrm{BV}(\T)$, $H_\delta(0) = 1$, and $\operatorname{supp}(H_\delta) = [-\delta, \delta]$ (no wraparound occurs since $2\delta < \pi$). Since $(\psi_\delta * \widetilde{\psi_\delta})(0) = \frac{\delta(1 - e^{-2})}{4\pi}$ and $|\widehat{\psi_\delta}(n)|^2 = \frac{\delta^2 |1 - e^{-1 - in\delta}|^2}{4\pi^2(1 + (n\delta)^2)}$, we have for every $n \in \Z$:
\begin{equation}\label{eq:Hdelta-lower}
\widehat{H_\delta}(n) = \frac{\delta\,|1 - e^{-1 - in\delta}|^2}{\pi(1 - e^{-2})(1 + (n\delta)^2)} \ge \frac{c_0\,\delta}{1 + (n\delta)^2}, \qquad c_0 := \frac{1 - e^{-1}}{\pi(1 + e^{-1})} > 0.
\end{equation}
In particular, $\widehat{H_\delta} > 0$ everywhere and $\|\widehat{H_\delta}\|_{\ell^1(\Z)} = H_\delta(0) = 1$.

Fix once an even function $\chi \in C^\infty(\R)$ with $0 \le \chi \le 1$, $\operatorname{supp}(\chi) \subset (-3/4, 3/4)$, and $\chi \equiv 1$ on $[-1/2, 1/2]$, and set $M_1 := \|\chi'\|_\infty$, $M_2 := \|\chi''\|_\infty$, $C_1 := 1 + 6 M_1 + 3 M_2$, $C_2 := \max(2, C_1/\pi)$, $C := C_2 / c_0$, and $A := (12 C)^{-1}$ (so $C A \|\hat{w}\|_{\ell^1} = 3 C A = 1/4$). Choose positive numbers $b_1, b_2, \dots$ such that $\sum_{t=1}^\infty b_t \le \min(\varepsilon, 1)$ and $\sum_{t=1}^\infty \sqrt{b_t} < \infty$.

\emph{Step 2: Uniform cellwise Fourier domination.}
Suppose $p \in C(\T)$ is even with $p' \in \mathrm{BV}(\T)$ and is supported on a finite union $K$ of closed arcs containing a neighborhood of $0$. For any integer $J \ge 2$ with $\delta := \pi/(2J)$ satisfying $[-\delta, \delta] \subset \operatorname{int}(K)$, $\delta\|p'\|_\infty \le A/4$, and $\delta\operatorname{Var}_{\T}(p') \le A$, partition $(0, \pi)$ into equal open cells $I_j := (x_j - \delta, x_j + \delta)$ with centers $x_j := (2j - 1)\delta$ ($1 \le j \le J$). For each $2 \le j \le J$, define the symmetric cutoff $\chi_j(\theta) := \chi\bigl((\theta - x_j)/\delta\bigr) + \chi\bigl((\theta + x_j)/\delta\bigr)$ on $[-\pi, \pi]$ (extended $2\pi$-periodically). Because $\operatorname{supp}(\chi) \subset (-3/4, 3/4)$ and $j \ge 2$, the supports $E_j := \operatorname{supp}(\chi_j) \subset I_j \cup (-I_j)$ are strictly pairwise disjoint, each has total radian length $3\delta$, and $E_j \cap [-\delta, \delta] = \emptyset$.

For each $2 \le j \le J$, set $U_j := \sup_{I_j} |p|$, $\alpha_j := \min(1, A/U_j)$ when $U_j > 0$ (and $\alpha_j := 1$ when $U_j = 0$), and $D_j := \alpha_j p \chi_j$. Then $|D_j| \le A$ on $E_j$, so $|\widehat{D_j}(n)| \le \|D_j\|_{L^1(m)} \le \frac{3\delta}{2\pi} A < A\delta$ for all $n \in \Z$. Differentiating $D_j' = \alpha_j p' \chi_j + \alpha_j p \chi_j'$ and applying $\operatorname{Var}_{\T}(fg) \le \|g\|_\infty\operatorname{Var}_{E_j}(f) + \|f\|_{L^\infty(E_j)}\int_{E_j} |g'|\,d\theta$ (with no boundary jumps since $\chi_j$ and $\chi_j'$ vanish on $\partial E_j$) gives
\begin{align*}
\operatorname{Var}_{\T}(\alpha_j p' \chi_j) &\le \operatorname{Var}_{\T}(p') + \|p'\|_\infty \frac{M_1}{\delta}(3\delta) \le (1 + 3 M_1)\frac{A}{\delta}, \\
\operatorname{Var}_{\T}(\alpha_j p \chi_j') &\le \frac{M_1}{\delta}\bigl(3\delta\|p'\|_\infty\bigr) + (\alpha_j U_j)\frac{M_2}{\delta^2}(3\delta) \le (3 M_1 + 3 M_2)\frac{A}{\delta},
\end{align*}
so $\operatorname{Var}_{\T}(D_j') \le C_1 A/\delta$. Two integrations by parts yield $|\widehat{D_j}(n)| \le \frac{\operatorname{Var}_{\T}(D_j')}{2\pi n^2} \le \frac{C_1 A}{2\pi\delta n^2}$ for all $n \ne 0$. Combining the two estimates (checking $|n|\delta \le 1$ and $|n|\delta > 1$ separately) gives
\begin{equation}\label{eq:Dj-decay}
|\widehat{D_j}(n)| \le \frac{C_2 A\delta}{1 + (n\delta)^2} \le C A\,\widehat{H_\delta}(n) \qquad (\forall n \in \Z),
\end{equation}
where the second inequality uses~\eqref{eq:Hdelta-lower} and $C = C_2/c_0$. Hence the compensated envelope $E_j^* := D_j + C A H_\delta$ has $\widehat{E_j^*}(n) \ge 0$ for all $n \in \Z$, and since $\chi_j(0) = 0$ and $H_\delta(0) = 1$, its Wiener norm is exactly
\[
\|\widehat{E_j^*}\|_{\ell^1(\Z)} = \sum_{n \in \Z} \widehat{E_j^*}(n) = E_j^*(0) = C A.
\]

\emph{Step 3: Inductive stage, block-sum budget, and total-variation control.}
Initialize $p_0 \equiv 1$ and $K_0 := \T$, with global packet counter $r = 0$ and reserved block ceiling $K_0^{\max} := 0$. Given $p = p_{t-1}$ and $K = K_{t-1}$ at stage $t \ge 1$, write $\Psi(s) := \sqrt{s}\min(1, A/s)^2$ ($\Psi(0) := 0$) and $S(p) := \int_{\T} \sqrt{|p|}\,dm$. Since $p$ is uniformly continuous and $\chi \equiv 1$ on $[-1/2, 1/2]$, as $J \to \infty$ the Riemann sums $\sum_{j=2}^J \alpha_j^2 \int_{\T} \chi_j^2 \sqrt{|p|}\,dm$ converge to $c_\chi \int_{\T} \Psi(|p|)\,dm$, where $c_\chi := \frac{1}{2}\int_{-1}^1 \chi(u)^2\,du \ge \frac{1}{2}$. Choose $J \ge 2$ sufficiently large that:
\begin{enumerate}
\item[(a)] $[-\delta, \delta] \subset \operatorname{int}(K)$, $\delta\|p'\|_\infty \le A/4$, $\delta\operatorname{Var}_{\T}(p') \le A$, and $\frac{\sqrt{10}\,C A}{2\sqrt{J}} \le \frac{b_t}{2}$;
\item[(b)] $\frac{1}{12}\sum_{j=2}^J \alpha_j^2 \int_{\T} \chi_j^2 \sqrt{|p|}\,dm \ge \frac{1}{30}\int_{\T} \Psi(|p|)\,dm$;
\item[(c)] the union of $I_1 \cup (-I_1)$ together with all closed cells $\overline{I_j} \cup (-\overline{I_j})$ meeting the finite set $\partial K$ has normalized Haar measure at most $2^{-t-1}$ (and every cell $I_j \subset K$ meeting $\{|p| \le A/2\}$ satisfies $U_j \le A/2 + 2\delta\|p'\|_\infty \le A$).
\end{enumerate}

Let $\mathcal{J}_{\mathrm{act}} := \{j \in \{2, \dots, J\} : U_j > 0\}$. Enumerate $j \in \mathcal{J}_{\mathrm{act}}$ in order, incrementing the global packet index $r$ for each cell, and select integer carriers $m_j$ sequentially so large that:
\begin{enumerate}
\item[(i)] \emph{Disjoint block allocation:} Picking $Q_r, N_r \ge 1$ with $\|\widehat{E_j^*}\|_{\ell^1}\sum_{|q| > Q_r} \hat{w}(q) < 2^{-(r+2)}$ and $\|\hat{w}\|_{\ell^1}\sum_{|l| > N_r} \widehat{E_j^*}(l) < 2^{-(r+2)}$, choose $m_j > \max\bigl(\frac{10\pi}{\delta},\, 2 N_r,\, 2^{K_{r-1}^{\max} + 2}\bigr)$, and set $K_r^{\min} := \lfloor\log_2(m_j/2)\rfloor > K_{r-1}^{\max}$ and $K_r^{\max} := \lceil\log_2((Q_r + 1) m_j)\rceil$. Every frequency $q m_j + l$ with $1 \le |q| \le Q_r$ and $|l| \le N_r < m_j/2$ satisfies $|q m_j + l| \in [m_j/2, (Q_r + 1/2) m_j]$, lying inside $\pm\bigcup_{k = K_r^{\min}}^{K_r^{\max}} B_k$. Thus the positive-frequency Fourier mass of the packet $E_j^*(\theta) w(m_j\theta)$ outside $\bigcup_{k = K_r^{\min}}^{K_r^{\max}} B_k$ is less than $2^{-(r+1)}$, while its total $\ell^1(\Z)$ Fourier norm is at most $\|\widehat{E_j^*}\|_{\ell^1}\|\hat{w}\|_{\ell^1} = 3 C A = 1/4$.
\item[(ii)] \emph{Periodic averaging for total variation and $e$:} By the Riemann--Lebesgue lemma (as $\int_{\T} w\,dm = 0$), choose $m_j$ large enough that $|\alpha_j\int_{\T} |p|\chi_j w(m_j\cdot)\,dm| \le \frac{b_t}{2 J}$ and that for every previously chosen $i \in \mathcal{J}_{\mathrm{act}}$ ($i < j$), $|\frac{1}{2\delta}\int_{-\delta}^\delta w(m_i\theta) w(m_j\theta)\,d\theta| \le \frac{1}{J^2}$.
\item[(iii)] \emph{Periodic averaging for Hellinger decay:} Since $\int_{\T} w\,dm = 0$ and $\int_{\T} w^2\,dm = 5/3 > 3/2$, choose $m_j$ large enough that
\[
\left|\frac{1}{2}\alpha_j\int_{\T} \chi_j\sqrt{|p|}\,w(m_j\cdot)\,dm\right| \le \frac{2^{-t}}{J}, \qquad \frac{1}{18}\alpha_j^2\int_{\T} \chi_j^2\sqrt{|p|}\,w(m_j\cdot)^2\,dm \ge \frac{1}{12}\alpha_j^2\int_{\T} \chi_j^2\sqrt{|p|}\,dm.
\]
\end{enumerate}

Define the updated density
\[
p_{\mathrm{new}}(\theta) := q(\theta) + e(\theta), \qquad q(\theta) := p(\theta) + \sum_{j \in \mathcal{J}_{\mathrm{act}}} D_j(\theta)\,w(m_j\theta), \qquad e(\theta) := C A\,H_\delta(\theta)\sum_{j \in \mathcal{J}_{\mathrm{act}}} w(m_j\theta).
\]
Then $p_{\mathrm{new}} = p + \sum_{j \in \mathcal{J}_{\mathrm{act}}} E_j^*(\theta) w(m_j\theta)$ is even, continuous, and satisfies $p_{\mathrm{new}}' \in \mathrm{BV}(\T)$. Because each packet $E_j^* w(m_j\cdot)$ is a product of two functions with non-negative Fourier transforms, $\widehat{p_{\mathrm{new}}}(n) \ge \widehat{p}(n) \ge 0$ for every $n \in \Z$. Since the block ranges $[K_r^{\min}, K_r^{\max}]$ are pairwise disjoint across all stages, at every stage $t$ and every block $k \ge 0$,
\[
s_k(p_t) \le \frac{1}{4} + \sum_{r=1}^\infty 2^{-(r+1)} = \frac{3}{4} < 1.
\]
For the $L^1$ norm, on each $E_j$ ($j \in \mathcal{J}_{\mathrm{act}}$) we have $1 + \alpha_j\chi_j w(m_j\cdot) \ge 0$, so $|q| = |p|(1 + \alpha_j\chi_j w(m_j\cdot))$ and hence $\|q\|_{L^1(m)} \le \|p\|_{L^1(m)} + b_t/2$ by~(ii). On $[-\delta, \delta]$, property~(ii) and $\|w\|_\infty = 3$ give $\frac{1}{2\delta}\int_{-\delta}^\delta (\sum_{j \in \mathcal{J}_{\mathrm{act}}} w(m_j\theta))^2\,d\theta \le 9 J + 1 \le 10 J$. Because $0 \le H_\delta \le 1$ and $m([-\delta, \delta]) = 1/(2J)$, Cauchy--Schwarz and~(a) yield
\[
\|e\|_{L^1(m)} \le C A\cdot \frac{1}{2J}\cdot\sqrt{10 J} = \frac{\sqrt{10}\,C A}{2\sqrt{J}} \le \frac{b_t}{2},
\]
and therefore $\|p_t\|_{L^1(m)} \le \|p_{t-1}\|_{L^1(m)} + b_t \le 1 + \sum_{s=1}^t b_s \le 1 + \min(\varepsilon, 1) \le 2$.

\emph{Step 4: Hellinger decay and permanent open-arc deletion.}
Applying~\eqref{eq:sqrt-quad} with $y = \alpha_j\chi_j(\theta) w(m_j\theta) \in [-1, 3]$ on each $E_j$ and integrating against $\sqrt{|p|}$ via~(iii) and~(b) gives
\[
S(q) \le S(p) - \frac{1}{30}\int_{\T} \Psi(|p|)\,dm + 2^{-t}.
\]
Using $|\sqrt{|q + e|} - \sqrt{|q|}| \le \sqrt{|e|}$ and Cauchy--Schwarz ($\int \sqrt{|e|}\,dm \le \|e\|_{L^1}^{1/2} < \sqrt{b_t}$), we obtain
\[
S(p_t) \le S(p_{t-1}) - \frac{1}{30}\int_{\T} \Psi(|p_{t-1}|)\,dm + 2^{-t} + \sqrt{b_t}.
\]
Telescoping over $t \ge 1$ shows $\sum_{t=0}^\infty \int_{\T} \Psi(|p_t|)\,dm < \infty$, so $\int_{\T} \Psi(|p_t|)\,dm \to 0$. Since $\|p_t\|_{L^1} \le 2$ uniformly, for any $0 < \ell < 1 < \Lambda$ we have $\int_{|p_t| < \ell} \sqrt{|p_t|}\,dm \le \sqrt{\ell}$, $\int_{|p_t| > \Lambda} \sqrt{|p_t|}\,dm \le 2/\sqrt{\Lambda}$, and $\sqrt{s} \le \max(1, \Lambda/A)^2 \Psi(s)$ on $[\ell, \Lambda]$; letting $t \to \infty$ and then $\ell \to 0, \Lambda \to \infty$ gives $S(p_t) \to 0$. By Markov's inequality, $m(\{|p_t| > A/2\}) \le S(p_t)/\sqrt{A/2} \to 0$.

Now consider any cell $I_j \subset K$ ($2 \le j \le J$) with $U_j \le A$. Since $E_j \cap [-\delta, \delta] = \emptyset$, $e \equiv 0$ on $I_j \cup (-I_j)$. If $U_j = 0$, then $p_{\mathrm{new}} \equiv 0$ on all of $I_j \cup (-I_j)$. If $0 < U_j \le A$, then $\alpha_j = 1$ and $\chi_j \equiv 1$ on the middle half $I_j^{\mathrm{mid}} \cup (-I_j^{\mathrm{mid}})$ (each side of radian width $\delta$), so $p_{\mathrm{new}} \equiv 0$ on the open interior $\operatorname{int}\bigl((I_j^{\mathrm{mid}} \cup (-I_j^{\mathrm{mid}})) \cap \{w(m_j\cdot) = -1\}\bigr)$. Since $m_j > 10\pi/\delta$, each side contains at least $\lfloor m_j\delta/(2\pi)\rfloor$ full periods of $w(m_j\cdot)$, on each of which $\{w(m_j\cdot) = -1\}$ has radian length $\pi/m_j$, so the deleted open set on each side has radian length at least
\[
\left(\frac{m_j\delta}{2\pi} - 1\right)\frac{\pi}{m_j} > \frac{2}{5}\,\delta = \frac{1}{5}\,|I_j|.
\]
Deleting these open subsets (and all $U_j = 0$ open cells) from $K$ yields a compact subset $K_t \subset K_{t-1}$, still a finite union of closed arcs containing $[-\delta, \delta]$ in its interior and supporting $p_t$. By~(c), the cells $I_j \cup (-I_j) \subset K_{t-1}$ ($j \ge 2$) with $U_j \le A$ have normalized measure at least $m(K_{t-1}) - m(\{|p_{t-1}| > A/2\}) - 2^{-t-1}$, so
\[
m(K_t) \le \frac{4}{5}\,m(K_{t-1}) + \frac{1}{5}\Bigl(m\bigl(\{|p_{t-1}| > A/2\}\bigr) + 2^{-t-1}\Bigr).
\]
Because the error term tends to zero as $t \to \infty$, we obtain $m(K_t) \to 0$, and hence the compact intersection $K_\infty := \bigcap_{t=0}^\infty K_t$ satisfies $m(K_\infty) = 0$.

\emph{Step 5: Weak-$*$ limit.}
Because $\widehat{p_t}(n)$ is non-decreasing in $t$ and bounded by $1$ for every $n \ne 0$, while $1 \le \widehat{p_t}(0) \le \|p_t\|_{L^1(m)} \le 1 + \varepsilon$, the measures $p_t\,dm$ converge weak-$*$ to a unique even real Borel measure $\tilde{\mu}$ supported on $K_\infty$, with $\widehat{\tilde{\mu}}(0) \ge 1$, $\|\tilde{\mu}\|_{\mathrm{TV}} \le 1 + \varepsilon$, $\widehat{\tilde{\mu}}(n) \ge 0$ for all $n \in \Z$, and $s_k(\tilde{\mu}) \le 3/4 < 1$ for all $k \ge 0$. Setting $\mu := \tilde{\mu}/\widehat{\tilde{\mu}}(0)$ gives $\hat{\mu}(0) = 1$, $\|\mu\|_{\mathrm{TV}} \le 1 + \varepsilon$, $\hat{\mu} \ge 0$, and $\sup_{k \ge 0} s_k(\mu) \le 1$. By Lemma~\ref{lem:dyadic}(a), $\mu$ is atomless and $\mu \in \Lambda_*$. Finally, because $\mu$ is nonzero and supported on the Lebesgue-null set $K_\infty$, $\mu \perp m$ and Riesz--Fischer forces $\hat{\mu} \notin \ell^2(\Z)$.
\end{proof}

We next contrast Theorem~\ref{thm:signed-compact-null} with Kahane's $4$-adic singular sets~\cite{Kahane1969}. At scale $K \ge 1$, partition $[0, \pi]$ into the $4^K$ closed intervals $I_{d_1,\dots,d_K} := \bigl[\pi\sum_{j=1}^K d_j 4^{-j},\; \pi\sum_{j=1}^K d_j 4^{-j} + \pi 4^{-K}\bigr]$ ($d_j \in \{0, 1, 2, 3\}$). Two natural even palindromic stencils arise:
\begin{itemize}
\item \emph{Kahane's $\Lambda_*$ set $E_\infty^{\mathrm{Kah}}$:} assigning $\xi_{\mathrm{Kah}}(0) = \xi_{\mathrm{Kah}}(3) = -1$ and $\xi_{\mathrm{Kah}}(1) = \xi_{\mathrm{Kah}}(2) = +1$, let $E_K^{\mathrm{Kah}, +}$ be the union of those cells $I_{d_1,\dots,d_K}$ with $1 + \sum_{j=1}^m \xi_{\mathrm{Kah}}(d_j) \ge 1$ for all $1 \le m \le K$, and set $E_K^{\mathrm{Kah}} := E_K^{\mathrm{Kah}, +} \cup (-E_K^{\mathrm{Kah}, +})$ and $E_\infty^{\mathrm{Kah}} := \bigcap_{K=1}^\infty E_K^{\mathrm{Kah}}$. As verified self-containedly in Theorem~\ref{thm:mixed-lbeta-l2}\textup{(iii)}, $E_\infty^{\mathrm{Kah}}$ supports Kahane's positive singular $\Lambda_*$ measure $\mu_{\mathrm{Kah}}$ (whose Fourier coefficients change sign).
\item \emph{The $0$-containing $4$-adic ballot Cantor set $E_\infty^{\mathrm{bal}}$:} assigning the sign-flipped stencil $\xi(0) = \xi(3) = +1$ and $\xi(1) = \xi(2) = -1$, define $E_K^{\mathrm{bal}, +}$ by $1 + \sum_{j=1}^m \xi(d_j) \ge 1$ ($1 \le m \le K$), and set $E_K^{\mathrm{bal}} := E_K^{\mathrm{bal}, +} \cup (-E_K^{\mathrm{bal}, +})$ and $E_\infty^{\mathrm{bal}} := \bigcap_{K=1}^\infty E_K^{\mathrm{bal}}$. Here $0 \in E_\infty^{\mathrm{bal}}$ (so the local exclusion at~$0$ fails completely, and the resulting $4$-adic martingale is $4$-adic Zygmund rather than ordinary $\Lambda_*$ at boundary points such as $\pi/4$).
\end{itemize}
The following theorem rules out non-negative Fourier coefficients on both sets completely, even for arbitrary distributions.

\begin{theorem}[Obstruction to non-negative Fourier coefficients on $E_\infty^{\mathrm{Kah}}$ and $E_\infty^{\mathrm{bal}}$]\label{thm:kahane-obstruction}
\leavevmode
\begin{enumerate}
\item[\textup{(a)}] \emph{Kahane's $\Lambda_*$ set $E_\infty^{\mathrm{Kah}}$:} No nonzero real distribution $\mu$ on $\T$ supported on $E_\infty^{\mathrm{Kah}}$ can satisfy $\hat{\mu}(n) \ge 0$ for all $n \in \Z$ (even without any dyadic block-sum bound).
\item[\textup{(b)}] \emph{The $0$-containing $4$-adic ballot set $E_\infty^{\mathrm{bal}}$:} For every integer $t \ge 1$, every even mass-one real distribution $\mu$ on $\T$ supported on $E_{6^t - 1}^{\mathrm{bal}}$ with $\hat{\mu}(n) \ge 0$ for all $n \in \Z$ satisfies
\[
M(\mu) = \sup_{k \ge 0}\sum_{n \in B_k} \hat{\mu}(n) \ge \frac{8^t - 1}{4\cdot 6^t - 4/3} > \frac{7}{32}\left(\frac{4}{3}\right)^t \xrightarrow{t \to \infty} +\infty.
\]
Consequently, no nonzero real distribution (and in particular no nonzero signed or positive Borel measure, regardless of its total variation) supported on $E_\infty^{\mathrm{bal}}$ can satisfy $\hat{\mu}(n) \ge 0$ for all $n \in \Z$ and $M(\mu) < \infty$. Moreover, for every $K \ge 5$, the infimal dyadic bound over even mass-one distributions supported on $E_K^{\mathrm{bal}}$ with $\hat{\mu} \ge 0$ satisfies $M_{\min}^{\pm}(E_K^{\mathrm{bal}}) \ge \frac{21}{128}\,K^{\log_6 8 - 1}$ (where $\log_6 8 - 1 = 0.160558\ldots$).
\end{enumerate}
\end{theorem}

\begin{proof}
We first note the common reduction to even mass-one distributions. Suppose $\mu$ is a nonzero real distribution supported on a symmetric compact set $E = -E \subset \T$ with $\hat{\mu}(n) \ge 0$ for all $n \in \Z$. Because $\mu$ is real, $\hat{\mu}(-n) = \overline{\hat{\mu}(n)} = \hat{\mu}(n)$, so $\mu$ is even. If $\hat{\mu}(0) = 0$, pick $n_0 \ge 1$ with $\hat{\mu}(n_0) > 0$ and replace $\mu$ by $\nu := (1 + \cos(n_0\theta))\mu$. Smooth multiplication preserves $\operatorname{supp}(\nu) \subset E$, yields $\hat{\nu}(n) = \hat{\mu}(n) + \frac{1}{2}\hat{\mu}(n - n_0) + \frac{1}{2}\hat{\mu}(n + n_0) \ge 0$ for all $n \in \Z$, gives $\hat{\nu}(0) = \hat{\mu}(n_0) > 0$, and preserves finiteness of $M(\nu)$ whenever $M(\mu) < \infty$ (since shifts by $\pm n_0$ map $B_k$ into $B_{k-1} \cup B_k \cup B_{k+1}$ for all $2^k > 2 n_0$). Dividing by $\hat{\nu}(0)$ produces an even mass-one real distribution supported on $E$ with $\hat{\nu} \ge 0$.

\emph{Part~\textup{(a)}.}
By definition, $E_1^{\mathrm{Kah}} = [-\frac{3\pi}{4}, -\frac{\pi}{4}] \cup [\frac{\pi}{4}, \frac{3\pi}{4}]$, so the open arc $(-\pi/4, \pi/4)$ is disjoint from $E_\infty^{\mathrm{Kah}}$. Choose any even non-negative bump $\chi \in C^\infty(\T)$ supported in $(-\pi/8, \pi/8)$ with $\int_{\T} \chi\,dm = 1$, and set $\eta := \chi * \widetilde{\chi} \in C^\infty(\T)$. Then $\operatorname{supp}(\eta) \subset (-\pi/4, \pi/4)$ misses $E_\infty^{\mathrm{Kah}}$, while $\hat{\eta}(n) = |\hat{\chi}(n)|^2 \ge 0$ for all $n \in \Z$ and $\hat{\eta}(0) = 1$. If $\nu$ is an even mass-one real distribution supported on $E_\infty^{\mathrm{Kah}}$ with $\hat{\nu} \ge 0$, pairing with $\eta \in C^\infty(\T)$ gives the contradiction
\[
0 = \langle \nu, \eta \rangle = \sum_{n \in \Z} \hat{\nu}(n)\hat{\eta}(n) \ge \hat{\nu}(0)\hat{\eta}(0) = 1.
\]

\emph{Part~\textup{(b)}.}
By the reduction above (and noting that $M(\mu) < \infty$ makes $\mu$ a pseudomeasure), it suffices to prove the quantitative lower bound for even mass-one real distributions supported on $E_K^{\mathrm{bal}}$ ($K \ge 1$). We do this in three elementary steps.

\emph{Step 1: Cayley independent-set autocorrelation dual.}
Let $E_0 \subset \T$ be any compact set, let $\delta \in (0, 1]$, and let $S = \{x_1, \dots, x_P\} \subset \T$ ($P \ge 2$) satisfy $\operatorname{dist}_{\T}(x_i - x_j, E_0) > 2\delta$ for all $i \ne j$. Define $\varphi_\delta(\theta) := \frac{\pi}{\delta}\mathbf{1}_{[-\delta, \delta]}(\theta)$ on $[-\pi, \pi)$ (noting $2\delta \le 2 < \pi$) and set $\Phi_{2\delta} := \varphi_\delta * \varphi_\delta$ (circular convolution with respect to $dm$). Then $\Phi_{2\delta} \ge 0$ is even and continuous, $\operatorname{supp}(\Phi_{2\delta}) = [-2\delta, 2\delta]$, $\int_{\T} \Phi_{2\delta}\,dm = 1$, and $\widehat{\Phi_{2\delta}}(n) = \bigl(\frac{\sin(n\delta)}{n\delta}\bigr)^2 \ge 0$ for all $n \in \Z$. Writing $\sigma_S := \frac{1}{P}\sum_{i=1}^P \delta_{x_i}$, define
\[
\psi_{S, \delta}(\theta) := \frac{1}{P(P - 1)}\sum_{\substack{1 \le i, j \le P \\ i \ne j}} \Phi_{2\delta}\bigl(\theta - (x_i - x_j)\bigr) = \frac{P}{P - 1}\left((\sigma_S * \widetilde{\sigma_S}) * \Phi_{2\delta} - \frac{1}{P}\Phi_{2\delta}\right).
\]
Then $\psi_{S, \delta} \ge 0$ is even and continuous, $\widehat{\psi_{S, \delta}}(0) = 1$, and $\rho := \operatorname{dist}_{\T}(\operatorname{supp}\psi_{S, \delta}, E_0) > 0$. Moreover, for every $n \ge 1$,
\[
\widehat{\psi_{S, \delta}}(n) = \frac{P}{P - 1}\left(\frac{\sin(n\delta)}{n\delta}\right)^2\left(|\widehat{\sigma_S}(n)|^2 - \frac{1}{P}\right) \ge -\frac{1}{P - 1}\min\!\left(1,\, \frac{1}{(n\delta)^2}\right).
\]
Choose an even non-negative bump $\chi \in C^\infty(\T)$ supported in $(-\rho/4, \rho/4)$ with $\int_{\T} \chi\,dm = 1$, and put $\eta := \chi * \widetilde{\chi} \in C^\infty(\T)$. Then $\eta$ is even, $\operatorname{supp}(\eta) \subset (-\rho/2, \rho/2)$, $\hat{\eta}(0) = 1$, and $0 \le \hat{\eta}(n) = |\hat{\chi}(n)|^2 \le 1$ for all $n \in \Z$. The mollified test function $\Psi := \psi_{S, \delta} * \eta \in C^\infty(\T)$ is even, vanishes on an open neighborhood of $E_0$, has $\widehat{\Psi}(0) = 1$, and obeys
\[
-\widehat{\Psi}(n) = -\widehat{\psi_{S, \delta}}(n)\,\hat{\eta}(n) \le \frac{1}{P - 1}\min\!\left(1,\, \frac{1}{(n\delta)^2}\right) \qquad (\forall n \ge 1).
\]
Now let $\mu$ be any even mass-one distribution supported on $E_0$ with $\hat{\mu} \ge 0$. Because $\Psi \in C^\infty(\T)$ vanishes near $\operatorname{supp}(\mu)$ and its Fourier series converges in $C^\infty(\T)$, pairing with $\mu$ yields $0 = \langle \mu, \Psi \rangle = 1 + 2\sum_{n=1}^\infty \hat{\mu}(n)\widehat{\Psi}(n)$. Setting $k_0 := \lceil \log_2(1/\delta) \rceil \ge 0$ (so $2^{k_0}\delta \ge 1$), blocks $0 \le k < k_0$ contribute at most $k_0$ while blocks $k \ge k_0$ contribute at most $\sum_{j=0}^\infty 4^{-j} = 4/3$, giving
\begin{equation}\label{eq:cayley-dual}
1 = 2\sum_{n=1}^\infty \hat{\mu}(n)\bigl(-\widehat{\Psi}(n)\bigr) \le \frac{2 M(\mu)}{P - 1}\left(k_0 + \frac{4}{3}\right) \implies M(\mu) \ge \frac{P - 1}{2 k_0 + 8/3}.
\end{equation}

\emph{Step 2: Base-$4$ borrow-invariant reduction to the ballot set $F_K \subset \mathbb{F}_2^K$.}
For $K \ge 1$, define the ballot subset
\[
F_K := \left\{z \in \mathbb{F}_2^K : 1 + \sum_{j=1}^m (-1)^{z_j} \ge 1 \text{ for all } 1 \le m \le K\right\},
\]
and embed $\mathbb{F}_2^K \hookrightarrow [0, \frac{2}{3}\pi]$ via $\theta(v) := \pi\sum_{j=1}^K 2 v_j 4^{-j}$. Suppose $S \subset \mathbb{F}_2^K$ ($|S| \ge 2$) satisfies $(S \oplus S) \cap F_K = \{0\}$, where $\oplus$ denotes addition in $\mathbb{F}_2^K$. Fix distinct $u, v \in S$ with $\theta(u) > \theta(v)$, and compute $(\theta(u) - \theta(v))/\pi = \sum_{j=1}^K d_j 4^{-j}$ by right-to-left base-$4$ subtraction from $a_j := 2 u_j$ and $b_j := 2 v_j \in \{0, 2\}$ with borrow $c_{j+1} \in \{0, 1\}$ ($c_{K+1} = 0$, $a_j - b_j - c_{j+1} = d_j - 4 c_j$, $d_j \in \{0, 1, 2, 3\}$). Checking all possibilities directly:
\begin{itemize}
\item if $(u \oplus v)_j = 0$, then $a_j - b_j = 0$, so $d_j = 0$ ($c_{j+1} = 0$) or $d_j = 3$ ($c_{j+1} = 1$), giving $d_j \in \{0, 3\}$ and $\xi(d_j) = +1 = (-1)^{(u\oplus v)_j}$;
\item if $(u \oplus v)_j = 1$, then $a_j - b_j = \pm 2$, so $a_j - b_j - c_{j+1} \in \{2, 1, -2, -3\}$, giving $d_j \in \{1, 2\}$ and $\xi(d_j) = -1 = (-1)^{(u\oplus v)_j}$.
\end{itemize}
Thus the ballot walk $\xi(d_j)$ is \emph{invariant under base-$4$ carries}. Because $u \oplus v \notin F_K$, there is a minimal $m \in \{1, \dots, K\}$ such that $1 + \sum_{j=1}^m \xi(d_j) = 0$; necessarily $\xi(d_m) = -1$, so $d_m \in \{1, 2\}$. Writing $q := \sum_{j=1}^{m-1} d_j 4^{-j}$ and $r := \sum_{j=m}^K d_j 4^{-j}$, the entire open middle half $\bigl((q + 4^{-m})\pi,\, (q + 3\cdot 4^{-m})\pi\bigr) \subset (0, \pi)$ is disjoint from $E_m^{\mathrm{bal}} \supset E_K^{\mathrm{bal}}$. Since $c_{K+1} = 0$, we have $d_K \in \{0, 2\}$, and both cases give clearance at least $4^{-K}\pi$:
\begin{itemize}
\item If $d_m = 2$, then $r \ge 2\cdot 4^{-m}$ (distance at least $4^{-m} \ge 4^{-K}$ from $4^{-m}$); if $m = K$ then $r = 2\cdot 4^{-K}$ (distance $4^{-K}$ from $3\cdot 4^{-K}$), while if $m < K$ then $r \le 2\cdot 4^{-m} + \sum_{j=m+1}^{K-1} 3\cdot 4^{-j} + 2\cdot 4^{-K} = 3\cdot 4^{-m} - 2\cdot 4^{-K}$ (distance at least $2\cdot 4^{-K}$ from $3\cdot 4^{-m}$).
\item If $d_m = 1$, then $c_{m+1} = 1$, forcing $m < K$ and a largest index $j_{\max} \in \{m+1, \dots, K\}$ with $(u \oplus v)_{j_{\max}} = 1$. Since $c_{j_{\max}+1} = 0$, we have $d_{j_{\max}} = 2$, so $4^{-m} + 2\cdot 4^{-K} \le r < 2\cdot 4^{-m}$ (distance at least $2\cdot 4^{-K}$ from $4^{-m}$ and greater than $4^{-m}$ from $3\cdot 4^{-m}$).
\end{itemize}
Hence $\operatorname{dist}_{\T}(\theta(u) - \theta(v), E_K^{\mathrm{bal}}) \ge 4^{-K}\pi > 2\cdot 4^{-K}$ for all $u \ne v \in S$. Applying~\eqref{eq:cayley-dual} to $\theta(S)$ with $\delta = 4^{-K}$ ($k_0 = 2K$) gives
\begin{equation}\label{eq:ballot-reduction}
M(\mu) \ge \frac{|S| - 1}{4 K + 8/3}.
\end{equation}

\emph{Step 3: Submultiplicative ballot-subspace product.}
Suppose $U \subset \mathbb{F}_2^m$ and $W \subset \mathbb{F}_2^n$ are $\mathbb{F}_2$-linear subspaces satisfying $U \cap F_m = \{0\}$ and $W \cap F_n = \{0\}$. Define the $(m+1)$-fold coordinate repetition map $\rho_{m+1} : \mathbb{F}_2^n \to \mathbb{F}_2^{(m+1)n}$ by
\[
\rho_{m+1}(w_1, \dots, w_n) := \bigl(\underbrace{w_1, \dots, w_1}_{m+1},\; \dots,\; \underbrace{w_n, \dots, w_n}_{m+1}\bigr).
\]
We claim that the linear subspace $V := U \times \rho_{m+1}(W) \subset \mathbb{F}_2^{m + (m+1)n}$ satisfies $V \cap F_{m + (m+1)n} = \{0\}$ and $|V| = |U|\,|W|$. Indeed, take any nonzero $v = (u, \rho_{m+1}(w)) \in V$. If $u \ne 0$, then $u \notin F_m$ forces $1 + \sum_{j=1}^{m'} (-1)^{u_j} = 0$ for some $m' \le m$, so $v \notin F_{m+(m+1)n}$. If $u = 0$, then $w \ne 0$, so $w \notin F_n$ yields $\ell \in \{1, \dots, n\}$ with $1 + \sum_{q=1}^\ell (-1)^{w_q} = 0$; at $j = m + (m+1)\ell$,
\[
1 + \sum_{i=1}^{m + (m+1)\ell} (-1)^{v_i} = (m + 1) + \sum_{q=1}^\ell (m + 1)(-1)^{w_q} = (m + 1)\left(1 + \sum_{q=1}^\ell (-1)^{w_q}\right) = 0,
\]
so again $v \notin F_{m+(m+1)n}$.

For the base case $m = 5$, take the $3$-dimensional subspace
\[
U := \operatorname{span}_{\mathbb{F}_2}\{10000,\; 01100,\; 00111\} \subset \mathbb{F}_2^5 \qquad (|U| = 8).
\]
Its seven nonzero vectors all leave $F_5$: the four vectors starting with~$1$ ($10000, 11100, 10111, 11011$) reach $0$ at step $1$; $01100$ reaches $0$ at step $3$ ($1 \to 2 \to 1 \to 0$); and $00111$ and $01011$ reach $0$ at step $5$ ($1 \to 2 \to 3 \to 2 \to 1 \to 0$ and $1 \to 2 \to 1 \to 2 \to 1 \to 0$). Setting $V^{(1)} := U$ ($K_1 = 5 = 6^1 - 1$) and inductively $V^{(t+1)} := U \times \rho_6(V^{(t)})$ yields linear subspaces $V^{(t)} \subset \mathbb{F}_2^{6^t - 1}$ with $V^{(t)} \cap F_{6^t - 1} = \{0\}$ and $|V^{(t)}| = 8^t$. Substituting $S = V^{(t)}$ into~\eqref{eq:ballot-reduction} gives
\[
M(\mu) \ge \frac{8^t - 1}{4(6^t - 1) + 8/3} = \frac{8^t - 1}{4\cdot 6^t - 4/3} > \frac{\frac{7}{8}\cdot 8^t}{4\cdot 6^t} = \frac{7}{32}\left(\frac{4}{3}\right)^t \qquad (\forall t \ge 1).
\]
Finally, for any $K \ge 5$, choose $t \ge 1$ with $6^t - 1 \le K < 6^{t+1} - 1$. Since $E_K^{\mathrm{bal}} \subset E_{6^t - 1}^{\mathrm{bal}}$ and $6^t > K/6$, we obtain $M_{\min}^{\pm}(E_K^{\mathrm{bal}}) \ge M_{\min}^{\pm}(E_{6^t - 1}^{\mathrm{bal}}) > \frac{7}{32}(K/6)^{\log_6(4/3)} = \frac{21}{128}\,K^{\log_6 8 - 1}$.
\end{proof}

We now show that if one keeps measure positivity ($\mu \in M^+(\T)$) and drops Fourier positivity ($\hat{\mu} \ge 0$), a compact Lebesgue-null support is attainable even inside the little Wiener--Zygmund class $\lim_{k \to \infty} s_k(\mu) = 0$.

\begin{theorem}[Compact Lebesgue-null positive little-Wiener--Zygmund measure]\label{thm:compact-null-positive-wz}
There exists an even, positive, atomless Borel probability measure $\mu \in M^+(\T)$ supported on a compact set $K_\infty \subset \T$ of Lebesgue measure $m(K_\infty) = 0$, with real signed Fourier--Stieltjes coefficients $\hat{\mu}(n) = \hat{\mu}(-n) \in \R$ ($\hat{\mu}(0) = 1$), such that
\[
\sup_{k \ge 0}\sum_{n \in B_k} |\hat{\mu}(n)| \le 1 \qquad\text{and}\qquad \lim_{k \to \infty}\sum_{n \in B_k} |\hat{\mu}(n)| = 0.
\]
In particular, $\mu \in \lambda_* \subset \Lambda_*$, its Herglotz function $F_\mu$ lies in $\B_0$, $\sum_{n=1}^\infty |\hat{\mu}(n)|^2 = +\infty$, and $\mu$ satisfies every hypothesis of Theorem~\ref{thm:main-dichotomy}\,(i)--(iii).
\end{theorem}

\begin{proof}
We reuse the carving wave $w \in [-1, 3]$ ($\int w\,dm = 0$, $\int w^2\,dm = 5/3$, $\|\hat{w}\|_{\ell^1} = 3$), the inequality~\eqref{eq:sqrt-quad}, and the smooth cutoff $\chi \in C^\infty(\R)$ ($\operatorname{supp}(\chi) \subset (-3/4, 3/4)$, $\chi \equiv 1$ on $[-1/2, 1/2]$) from the proof of Theorem~\ref{thm:signed-compact-null}. Dropping the Fourier-positivity correction term $e(\theta)$ allows us to keep every iterate strictly non-negative while driving the amplitude budget $A_t$ to zero across outer stages.

\emph{Step 1: Cellwise $\ell^1$ bound.}
Put $C_1 := 1 + 6\|\chi'\|_\infty + 3\|\chi''\|_\infty$ and $C_0 := 3 + 2 C_1/\pi$. Let $p \ge 0$ be even and continuous on $\T$ with $p' \in \mathrm{BV}(\T)$, let $A > 0$, and let $J \ge 2$ ($\delta := \pi/(2J) \le \pi/4 < 1$) satisfy $\delta\|p'\|_\infty \le A/4$ and $\delta\operatorname{Var}_{\T}(p') \le A$. Partition $(0, \pi)$ into open cells $I_j = (x_j - \delta, x_j + \delta)$ ($x_j = (2j-1)\delta$, $1 \le j \le J$), set $\chi_j(\theta) := \chi((\theta - x_j)/\delta) + \chi((\theta + x_j)/\delta)$, $U_j := \max_{\overline{I_j}} p$, and for each active cell ($U_j > 0$), $\alpha_j := \min(1, A/U_j)$ and $D_j := \alpha_j p \chi_j$. Because $x_1 - \frac{3}{4}\delta = \frac{1}{4}\delta > 0$ and $x_J + \frac{3}{4}\delta = \pi - \frac{1}{4}\delta < \pi$, the supports $E_j := \operatorname{supp}(\chi_j) \subset I_j \cup (-I_j)$ ($1 \le j \le J$) are strictly pairwise disjoint in $(-\pi, 0) \cup (0, \pi)$, and $0 \le D_j \le \min(p, A)$. Exactly as in Step~2 of Theorem~\ref{thm:signed-compact-null}, we have $|\widehat{D_j}(n)| < A\delta$ for all $n \in \Z$ and $|\widehat{D_j}(n)| \le \frac{C_1 A}{2\pi\delta n^2}$ for all $n \ne 0$. Setting $N_0 := \lfloor 1/\delta \rfloor \ge 1$ (so $N_0 \ge 1/(2\delta)$ and $(2 N_0 + 1)\delta < 2 + \pi/4 < 3$), we obtain
\[
\|\widehat{D_j}\|_{\ell^1(\Z)} \le (2 N_0 + 1) A\delta + \frac{C_1 A}{\pi\delta}\sum_{n = N_0 + 1}^\infty \frac{1}{n^2} \le 3 A + \frac{C_1 A}{\pi\delta N_0} \le C_0 A,
\]
and Young's inequality gives $\|\widehat{D_j w(m_j\cdot)}\|_{\ell^1(\Z)} \le 3 C_0 A$ for every integer $m_j \ge 1$.

\emph{Step 2: One inner update at fixed $A \in (0, 1]$.}
Suppose $p \ge 0$ is even, continuous, $p' \in \mathrm{BV}(\T)$, $\int_{\T} p\,dm \in [7/8, 9/8]$, and $\operatorname{supp}(p) \subset K$, a finite union of $M_K$ closed arcs. Given $A \in (0, 1]$, a tolerance $\eta_{\mathrm{step}} > 0$, a carving target $\sigma \in (0, 1/4)$, a current global packet count $r_{\mathrm{old}}$, and a highest reserved block $K_{\mathrm{prev}}$, set $\Psi_A(s) := \sqrt{s}\min(1, A/s)^2$ and $S(p) := \int_{\T} \sqrt{p}\,dm$. Choose $J \ge 2$ large enough that $\delta\|p'\|_\infty \le A/4$, $\delta\operatorname{Var}_{\T}(p') \le A$,
\[
\frac{1}{12}\sum_{j=1}^J \alpha_j^2\int_{\T} \chi_j^2\sqrt{p}\,dm \ge \frac{1}{30}\int_{\T} \Psi_A(p)\,dm, \qquad\text{and}\qquad J > \frac{128(M_K + 1)}{\sigma}.
\]
The last condition ensures that the closed cells $\overline{I_j} \cup (-\overline{I_j})$ meeting the finite set $\partial K \cup \{0, \pi\}$ (at most $2 M_K + 2$ points, each meeting at most two closed cells of normalized measure $1/J$) have total Haar measure at most $\frac{4(M_K + 1)}{J} < \frac{\sigma}{16}$.

Enumerate the active cells ($U_j > 0$) sequentially by the global index $r = r_{\mathrm{old}} + 1, \dots, r_{\mathrm{new}}$. For each packet $r$ (cell $j$), choose $Q_r, N_r \ge 1$ so that $\|\widehat{D_j}\|_{\ell^1}\sum_{|q| > Q_r} \hat{w}(q) < 2^{-(r+4)}$ and $\|\hat{w}\|_{\ell^1}\sum_{|l| > N_r} |\widehat{D_j}(l)| < 2^{-(r+4)}$, and then choose an integer carrier $m_j > \max\bigl(\frac{10\pi}{\delta},\, 2 N_r,\, 2^{K_{r-1}^{\max} + 2}\bigr)$ (putting $K_r^{\min} := \lfloor\log_2(m_j/2)\rfloor > K_{r-1}^{\max}$ and $K_r^{\max} := \lceil\log_2((Q_r + 1)m_j)\rceil$) sufficiently large that by the Riemann--Lebesgue lemma:
\begin{gather*}
\left|\int_{\T} D_j(\theta) w(m_j\theta)\,dm\right| < 2^{-(r+3)}, \qquad \left|\frac{1}{2}\alpha_j\int_{\T} \chi_j\sqrt{p}\,w(m_j\cdot)\,dm\right| < \frac{\eta_{\mathrm{step}}}{J}, \\
\frac{1}{18}\alpha_j^2\int_{\T} \chi_j^2\sqrt{p}\,w(m_j\cdot)^2\,dm \ge \frac{1}{12}\alpha_j^2\int_{\T} \chi_j^2\sqrt{p}\,dm.
\end{gather*}
Set $p_{\mathrm{new}}(\theta) := p(\theta) + \sum_{j : U_j > 0} D_j(\theta) w(m_j\theta)$. Then:
\begin{itemize}
\item At every $\theta \in \T$, at most one $j$ has $\chi_j(\theta) > 0$, so $p_{\mathrm{new}}(\theta) = p(\theta)\bigl(1 + \alpha_j\chi_j(\theta) w(m_j\theta)\bigr) \ge 0$ everywhere, and $p_{\mathrm{new}} \in C(\T)$ is even with $p_{\mathrm{new}}' \in \mathrm{BV}(\T)$.
\item Packet $r$ has total $\ell^1(\Z)$ Fourier mass at most $3 C_0 A$, and its total $\ell^1(\Z)$ mass outside $\pm\bigcup_{k = K_r^{\min}}^{K_r^{\max}} B_k$ is less than $2^{-(r+3)}$.
\item By~\eqref{eq:sqrt-quad}, $S(p_{\mathrm{new}}) \le S(p) - \frac{1}{30}\int_{\T} \Psi_A(p)\,dm + \eta_{\mathrm{step}}$.
\item Whenever $S(p) < \frac{\sigma}{16}\sqrt{A/2}$, Markov's inequality gives $m(\{p > A/2\}) < \frac{\sigma}{16}$. Every cell $I_j \subset K$ meeting $\{p \le A/2\}$ satisfies $U_j \le A/2 + 2\delta\|p'\|_\infty \le A$, so either $U_j = 0$ (where $p_{\mathrm{new}} \equiv 0$ on the entire open cell $I_j \cup (-I_j)$) or $0 < U_j \le A$ and $\alpha_j = 1$ (where $p_{\mathrm{new}} \equiv 0$ on the open interior $\operatorname{int}\bigl((I_j^{\mathrm{mid}} \cup (-I_j^{\mathrm{mid}})) \cap \{w(m_j\cdot) = -1\}\bigr)$, a finite union of open arcs of Haar measure greater than $\frac{1}{5} m(I_j \cup (-I_j))$). Deleting these open sets leaves a compact finite union of closed arcs $K_{\mathrm{new}} \subset K$ supporting $p_{\mathrm{new}}$ with
\[
m(K_{\mathrm{new}}) \le m(K) - \frac{1}{5}\left(m(K) - \frac{\sigma}{8}\right) = \frac{4}{5}\,m(K) + \frac{\sigma}{40}.
\]
\end{itemize}

\emph{Step 3: Outer stages with decaying budgets $A_t \to 0$.}
Start from $p_0 \equiv 1$, $K_0 := \T$, $K_0^{\max} := 0$. At outer stage $t = 1, 2, \dots$, set $A_t := \min\bigl(1,\, (3 C_0\cdot 2^t)^{-1}\bigr)$ (so $3 C_0 A_t \le 2^{-t}$), $\sigma_t := 2^{-t}$, $\sigma_t' := \frac{\sigma_t}{16}\sqrt{A_t/2}$, and $R_t := \lceil 5\ln(2/\sigma_t) \rceil$. Repeat the following two-part carving cycle $R_t$ times using Step~2 at fixed $A = A_t$ and $\sigma = \sigma_t$:
\begin{enumerate}
\item While $S(p) \ge \sigma_t'$, set $\Lambda := 25/(\sigma_t')^2$. Since $\int p\,dm \le 9/8$ throughout, $\int_{p > \Lambda} \sqrt{p}\,dm \le (9/8)/\sqrt{\Lambda} < \frac{1}{4}\sigma_t'$, so $\int_{p \le \Lambda} \sqrt{p}\,dm \ge \frac{3}{4}\sigma_t'$ and $\int_{\T} \Psi_{A_t}(p)\,dm \ge \frac{3}{4}\sigma_t'\min(1, A_t/\Lambda)^2 =: \Delta_t > 0$. Applying Step~2 with $\eta_{\mathrm{step}} := \Delta_t/60$ decreases $S(p)$ by at least $\Delta_t/60$; since $0 \le S(p) \le \sqrt{9/8} < 2$, finitely many updates bring $S(p) < \sigma_t'$.
\item Apply one more Step~2 update (with $\eta_{\mathrm{step}} := 2^{-t}$) to shrink $m(K)$ to at most $\frac{4}{5} m(K) + \frac{\sigma_t}{40}$.
\end{enumerate}
After $R_t$ cycles, $(4/5)^{R_t} < e^{-R_t/5} \le \sigma_t/2$, so $K_t \subset K_{t-1}$ satisfies $m(K_t) \le \sigma_t/2 + 5(\sigma_t/40) < \sigma_t = 2^{-t}$.

Writing $p^{(r)}$ for the density after adding global packet $r \ge 1$ (with $p^{(0)} := p_0 \equiv 1$), the total mass drift across all packets is at most $\sum_{r=1}^\infty 2^{-(r+3)} = 1/8$, keeping $\int p^{(r)}\,dm \in [7/8, 9/8]$ at every step. For every $n \in \Z$, at most one packet owns the block containing $|n|$ while all other packets contribute at most $2^{-(r+3)}$ to $|\widehat{p^{(r)}}(n) - \widehat{p^{(r-1)}}(n)|$, so $c_n := \lim_{r \to \infty} \widehat{p^{(r)}}(n) \in \R$ exists with $c_0 \in [7/8, 9/8]$. Weak-$*$ compactness yields a unique even positive Borel measure $\tilde{\mu} \in M^+(\T)$ supported on $K_\infty := \bigcap_{t=1}^\infty K_t$ ($m(K_\infty) = 0$) with $\widehat{\tilde{\mu}}(n) = c_n$. Put $\mu := c_0^{-1}\tilde{\mu} \in M^+(K_\infty)$. For every $k \ge 0$, $s_k(\tilde{\mu}) \le \max_{t \ge 1}(3 C_0 A_t) + \sum_{r=1}^\infty 2^{-(r+3)} \le \frac{1}{2} + \frac{1}{8} = \frac{5}{8}$, so $\sup_{k \ge 0} s_k(\mu) \le (5/8)/(7/8) = 5/7 < 1$. Moreover, for any fixed $R \ge 1$, as $k \to \infty$ the finite prefix $\sum_{r=1}^R s_k(\text{packet } r)$ tends to~$0$, leakage from $r > R$ is at most $2^{-(R+3)}$, and the unique packet $r_0$ owning $B_k$ (if any) belongs to an outer stage $t_0 \to \infty$ with $3 C_0 A_{t_0} \le 2^{-t_0} \to 0$. Thus $\limsup_{k \to \infty} s_k(\tilde{\mu}) \le 2^{-(R+3)}$ for every $R \ge 1$, giving $\lim_{k \to \infty} s_k(\mu) = 0$.

Because the sufficiency bounds~\eqref{eq:zyg-diff} and~\eqref{eq:bloch-dyadic} in the proof of Lemma~\ref{lem:dyadic} use only $|\hat{\mu}(n)|$ and $s_k(\mu)$, we conclude directly that $\mu$ is atomless, $\mu \in \lambda_* \subset \Lambda_*$, and $F_\mu \in \B_0$. Finally, $m(K_\infty) = 0$ forces $\mu \perp m$ and hence $\hat{\mu} \notin \ell^2(\Z)$.
\end{proof}

\begin{remark}[Barrier against $|\hat{\mu}|$-only obstructions]\label{rem:compact-null-barrier}
Theorem~\ref{thm:compact-null-positive-wz} places a concrete structural boundary on the open question of whether a \emph{positive} probability measure $\mu \in \Lambda_*$ with $\hat{\mu} \ge 0$ can be supported on a compact Lebesgue-null set. Because the measure of Theorem~\ref{thm:compact-null-positive-wz} is positive, supported on a compact Lebesgue-null set $K_\infty$, and obeys $\lim_{k \to \infty} \sum_{n \in B_k} |\hat{\mu}(n)| = 0$, it satisfies every $|\hat{\mu}|$-only consequence of Theorem~\ref{thm:main-dichotomy} (including $N(\delta) \le 56/\delta^2$, $\hat{\mu} \in \ell^q$ for all $q > 2$, and $\sum_{n=1}^N |\hat{\mu}(n)|^2 = o(\ln\ln(4N))$) as well as every $|\hat{\mu}|$-only Steinhaus and exponential-Orlicz estimate of Section~\ref{sec:mixed-steinhaus}. Consequently, any disproof of compact Lebesgue-null positive Problem~8.13 must exploit the non-negativity $\hat{\mu}(n) \ge 0$ itself, rather than dyadic bounds on $|\hat{\mu}(n)|$.
\end{remark}

\medskip
Next we examine individual non-negative analytic squares $P = |G|^2 / \|G\|_2^2$, which served as the finite building blocks in Section~\ref{sec:counterexample}. The harmonic-decay weights $a_j = (j H_R)^{-1/2}$ of $Q_R$ in Theorem~\ref{thm:main-counterexample} were deliberately non-flat; the following theorem explains why non-flatness is essential.

\begin{theorem}[Sharp relative-entropy bound for non-negative analytic squares]\label{thm:kl-entropy-square}
Let $(b_a)_{a \in \Z}$ be any nonzero finitely supported sequence of non-negative real numbers, and define
\[
G(\theta) := \sum_{a \in \Z} b_a e^{i a\theta}, \qquad V := \sum_{a \in \Z} b_a^2, \qquad B := \sum_{a \in \Z} b_a, \qquad P(\theta) := \frac{|G(\theta)|^2}{V}.
\]
Let $M := \sup_{k \ge 0} s_k(P)$, and define the probability distributions $\pi_a := b_a^2 / V$ and $w_a := b_a / B$ on $\operatorname{supp}(b)$. Then there exists an absolute constant $C > 0$ (one may take $C = 19000$) such that
\begin{equation}\label{eq:kl-square}
\int_{\T} P^2\,dm \le C\max(1, M)\,\bigl(1 + \mathrm{KL}(\pi \,\|\, w)\bigr) \le C\max(1, M)\,\left(1 + \ln\frac{B}{\sqrt{V}}\right),
\end{equation}
where $\mathrm{KL}(\pi \,\|\, w) := \sum_{b_a > 0} \pi_a \ln(\pi_a / w_a)$ denotes the Kullback--Leibler divergence. In particular, every flat idempotent square ($b_a \in \{0, 1\}$, so $\pi = w$ and $\mathrm{KL}(\pi \| w) = 0$) satisfies $\int_{\T} P^2\,dm \le C\max(1, M)$ uniformly in its degree and spectral structure.
\end{theorem}

\begin{proof}
Set $D := V\max(1, M)$. Since $\hat{P}(n) = V^{-1}\sum_{a - a' = n} b_a b_{a'}$ for $n \ge 1$, every dyadic block $B_k$ ($k \ge 0$) satisfies $\sum_{a - a' \in B_k} b_a b_{a'} = V s_k(P) \le D$.

If $B < 4\sqrt{D}$, then $\|G\|_\infty \le B$ and $\|G\|_{L^2}^2 = V$ give $\int_{\T} |G|^4\,dm \le B^2 V < 16 D V$, so $\int_{\T} P^2\,dm < 16\max(1, M)$ and~\eqref{eq:kl-square} holds trivially.

Assume now that $B \ge 4\sqrt{D}$. Since $b_a \le \sqrt{V} \le \sqrt{D} < 4\sqrt{D}$ for every $a \in \Z$ and $\operatorname{supp}(b)$ is finite, there exists a shortest closed interval $I = [x - L/2, x + L/2] \subset \R$ (with center $x \in \frac{1}{2}\Z$ and length $L \ge 1$) such that $\sum_{a \in I} b_a \ge 4\sqrt{D}$.

\emph{Step 1: Core and annular mass estimates.}
Cover $[x - L, x + L]$ by three closed intervals of length $2L/3 < L$. By minimality of $L$, each has $b$-mass strictly less than $4\sqrt{D}$, so the core mass $A_{\mathrm{core}} := \sum_{|a - x| \le L} b_a$ satisfies $A_{\mathrm{core}} < 12\sqrt{D}$.

For each integer $j \ge 0$, put $R_j := 2^j L$, $S_j := \{a \in \Z : R_j < |a - x| \le 2 R_j\}$, $\sigma_j := \sum_{a \in S_j} b_a$, $A_{-1} := A_{\mathrm{core}}$, and $A_j := \sum_{|a - x| \le 2 R_j} b_a = A_{j-1} + \sigma_j$. Every $a \in S_j$ and $a' \in I$ are disjoint ($|a - x| > R_j \ge L > L/2$) and satisfy
\[
\frac{R_j}{2} \le |a - a'| \le \frac{5}{2} R_j.
\]
The interval $[R_j/2, \frac{5}{2} R_j]$ has endpoint ratio $5 < 8$, so it intersects at most four dyadic blocks $B_k$, whose combined pair mass is at most $4 D$. Hence
\[
\sigma_j \cdot 4\sqrt{D} \le \sum_{a \in S_j,\, a' \in I} b_a b_{a'} \le 4 D \implies \sigma_j \le \sqrt{D} \qquad (\forall j \ge 0).
\]
For $j \in \{0, 1\}$, we directly have $\sigma_0 A_0 < \sqrt{D}(12\sqrt{D} + \sqrt{D}) = 13 D$ and $\sigma_1 A_1 < \sqrt{D}(12\sqrt{D} + 2\sqrt{D}) = 14 D$. For $j \ge 2$, every $a \in S_j$ and every $a'$ with $|a' - x| \le R_j/2 = 2 R_{j-2}$ are disjoint and again satisfy $|a - a'| \in [R_j/2, \frac{5}{2} R_j]$, yielding $\sigma_j A_{j-2} \le 4 D$. Since $A_j = A_{j-2} + \sigma_{j-1} + \sigma_j \le A_{j-2} + 2\sqrt{D}$, multiplying by $\sigma_j \le \sqrt{D}$ gives $\sigma_j A_j \le 6 D$. Thus
\begin{equation}\label{eq:annulus-prod}
\sigma_j A_j \le 14 D \qquad (\forall j \ge 0).
\end{equation}

\emph{Step 2: Fourth-moment decomposition.}
Write $G = G_{\mathrm{core}} + G_+ + G_-$, summing over $|a - x| \le L$, $a - x > L$, and $a - x < -L$, respectively. For the core, $\|G_{\mathrm{core}}\|_{L^4}^4 \le A_{\mathrm{core}}^2 V < 144 D V$. For $G_+$, put $F_j(\theta) := e^{-i x\theta}\sum_{R_j < a - x \le 2 R_j} b_a e^{i a\theta}$ ($j \ge 0$), so that
\[
\bigl(e^{-i x\theta} G_+(\theta)\bigr)^2 = \sum_{j \ge 0} H_j(\theta), \qquad H_j := F_j\left(2\sum_{i=0}^{j-1} F_i + F_j\right).
\]
Every frequency of $H_j$ lies in the shifted integer set $(\Z - 2x) \cap (2^j L, 2^{j+2} L]$ (since $2x \in \Z$, these are genuine integer frequencies). Any positive integer belongs to $(2^j L, 2^{j+2} L]$ for at most two indices $j$, so Parseval's identity and Cauchy--Schwarz give $\|G_+\|_{L^4}^4 = \|\sum_{j \ge 0} H_j\|_{L^2}^2 \le 2\sum_{j \ge 0} \|H_j\|_{L^2}^2$. Putting $V_j := \sum_{|a - x| \le 2 R_j} b_a^2$, the disjointness of the frequency supports of $F_0, \dots, F_j$ and $\|F_j\|_\infty \le \sigma_j$ yield
\[
\|H_j\|_{L^2}^2 \le \sigma_j^2\left(4\sum_{i=0}^{j-1} \|F_i\|_{L^2}^2 + \|F_j\|_{L^2}^2\right) \le 4 \sigma_j^2 V_j \implies \|G_+\|_{L^4}^4 \le 8\sum_{j \ge 0} \sigma_j^2 V_j.
\]
The identical bound holds for $\|G_-\|_{L^4}^4$ after reversing signs. Combining the three pieces via $(u_1 + u_2 + u_3)^4 \le 27(u_1^4 + u_2^4 + u_3^4)$ and applying~\eqref{eq:annulus-prod} gives
\[
\int_{\T} |G|^4\,dm \le 27\left(144 D V + 16\sum_{j \ge 0} \sigma_j^2 V_j\right) \le 3888 D V + 6048 D\sum_{j \ge 0} \frac{\sigma_j}{A_j}\,V_j.
\]

\emph{Step 3: Telescoping and Jensen's inequality.}
For each $a \in \operatorname{supp}(b)$, let $j(a) \ge -1$ be its ring index ($j(a) = -1$ if $|a - x| \le L$, else $a \in S_{j(a)}$), and let $T_a := A_{j(a)}$ be the cumulative $b$-mass through ring $j(a)$. Interchanging sums and using $\sigma_j / A_j = 1 - A_{j-1}/A_j \le \ln(A_j/A_{j-1})$ for all $j > j(a)$ (while $\sigma_{j(a)}/A_{j(a)} \le 1$ when $j(a) \ge 0$) yields
\[
\sum_{j \ge 0} \frac{\sigma_j}{A_j}\,V_j = \sum_{b_a > 0} b_a^2 \sum_{j \ge \max(0, j(a))} \frac{\sigma_j}{A_j} \le \sum_{b_a > 0} b_a^2\left(1 + \ln\frac{B}{T_a}\right).
\]
Dividing the fourth-moment bound by $V^2$ and setting $U_a := T_a / B \in (0, 1]$, we obtain
\[
\int_{\T} P^2\,dm \le \max(1, M)\left(9936 + 6048\sum_{b_a > 0} \pi_a\ln\frac{1}{U_a}\right).
\]
Let $J_{\max}$ be the largest occupied ring and set $r_{-2} := 0$, $r_j := A_j / B$ for $-1 \le j \le J_{\max}$ ($r_{J_{\max}} = 1$). Every $a$ in ring $j$ has $U_a = r_j$ and the total $w$-mass of ring $j$ is $r_j - r_{j-1}$, so monotonicity of $u \mapsto u^{-1/2}$ gives
\[
\sum_{b_a > 0} w_a U_a^{-1/2} = \sum_{j = -1}^{J_{\max}} (r_j - r_{j-1})\,r_j^{-1/2} \le \sum_{j = -1}^{J_{\max}} \int_{r_{j-1}}^{r_j} u^{-1/2}\,du = \int_0^1 u^{-1/2}\,du = 2.
\]
Applying Jensen's inequality under the probability measure $\pi$ to $\ln\bigl(w_a U_a^{-1/2}/\pi_a\bigr)$ gives
\[
-\mathrm{KL}(\pi \,\|\, w) + \frac{1}{2}\sum_{b_a > 0} \pi_a\ln\frac{1}{U_a} = \sum_{b_a > 0} \pi_a\ln\left(\frac{w_a U_a^{-1/2}}{\pi_a}\right) \le \ln\left(\sum_{b_a > 0} w_a U_a^{-1/2}\right) \le \ln 2,
\]
whence $\sum_{b_a > 0} \pi_a\ln(1/U_a) \le 2\ln 2 + 2\,\mathrm{KL}(\pi \| w)$. Substituting this bound proves the first inequality in~\eqref{eq:kl-square} with $C = 19000$ (since $9936 + 12096\ln 2 < 18321 < 19000$). The second inequality follows immediately because $\pi_a / w_a = b_a B / V \le B / \sqrt{V}$ for every $b_a > 0$.
\end{proof}

Finally, we record the quantitative finite-degree lower bound paired with Theorem~\ref{thm:main-dichotomy}\,(iii) and the capacity theorem of Section~\ref{sec:pillar3-constants}. Define the base-$e$ iterated logarithm $\log^*(x) := \min\{k \ge 0 : \exp^{\circ k}(1) \ge x\}$, where $\exp^{\circ 0}(1) := 1$ and $\exp^{\circ(k+1)}(1) := \exp(\exp^{\circ k}(1))$, and define for every integer $N \ge 2$ the extremal finite-degree $\ell^2$ energy at unit dyadic budget:
\[
E_+(N) := \sup\left\{\sum_{n=1}^N \hat{P}(n)^2 : P \text{ is a trig.\ polynomial},\; P \ge 0,\; \hat{P}(0) = 1,\; \hat{P} \ge 0,\; \deg(P) \le N,\; M(P) \le 1\right\}.
\]

\begin{proposition}[Quantitative finite-degree lower bound $E_+(N) \ge c\,3^{\log^* N}$]\label{prop:iterated-log-lower}
For every integer $N \ge 2$,
\[
E_+(N) \ge \frac{1}{2916}\,3^{\log^* N}.
\]
\end{proposition}

\begin{proof}
We replace the complex exponential square $Q_R$ of Theorem~\ref{thm:main-counterexample} by a real cosine square, raising the per-stage second-moment amplification from~$2$ to~$3$.

\emph{Step 1: The real cosine-square building block.}
For any integer $R \ge 2$, let $H_R := \sum_{j=1}^R j^{-1}$, $a_j := (j H_R)^{-1/2}$, $d_j := 16^j$, and define
\[
G_R(\theta) := \sqrt{2}\sum_{j=1}^R a_j\cos(d_j\theta), \qquad Q_R(\theta) := G_R(\theta)^2.
\]
Expanding $Q_R$ gives
\[
Q_R(\theta) = 1 + \sum_{j=1}^R a_j^2\cos(2 d_j\theta) + 2\sum_{1 \le i < j \le R} a_i a_j\Bigl(\cos\bigl((d_j - d_i)\theta\bigr) + \cos\bigl((d_j + d_i)\theta\bigr)\Bigr).
\]
Thus $Q_R \ge 0$ is even, $\widehat{Q_R}(0) = \sum_{j=1}^R a_j^2 = 1$, $\widehat{Q_R}(n) \ge 0$ for all $n \in \Z$, and $\deg(Q_R) = 2\cdot 16^R$. Moreover, $\sum_{j=1}^R j^{-1/2} < \int_0^R x^{-1/2}\,dx = 2\sqrt{R}$ gives $Q_R(0) = G_R(0)^2 < 8 R / H_R$, while for $R \ge 4$, $\sum_{j=1}^R j^{-1/2} \ge \int_1^{R+1} x^{-1/2}\,dx > \sqrt{R}$ gives $Q_R(0) > 2 R / H_R$.

To compute $\int_{\T} Q_R^2\,dm = \int_{\T} G_R^4\,dm$, note that in any signed sum $\pm 16^{j_1} \pm 16^{j_2} \pm 16^{j_3} \pm 16^{j_4} = 0$, the bound $4\sum_{i < j^*} 16^i < \frac{4}{15} 16^{j^*} < 16^{j^*}$ forces the largest index $j^*$ to cancel in pairs, and downward induction forces all four indices to cancel in pairs. Using $4\int \cos^4(d_j\theta)\,dm = 3/2$ for four equal indices and $4\binom{4}{2}\int \cos^2(d_i\theta)\cos^2(d_j\theta)\,dm = 6$ for two distinct pairs $\{i, j\}$ ($i < j$), we obtain
\begin{equation}\label{eq:cosine-QR-L2}
\int_{\T} Q_R^2\,dm = \frac{3}{2}\sum_{j=1}^R a_j^4 + 6\sum_{1 \le i < j \le R} a_i^2 a_j^2 = 3 - \frac{3}{2}\sum_{j=1}^R a_j^4 \ge 3 - \frac{3}{2 H_R}.
\end{equation}

\emph{Step 2: Inductive product with unit dyadic budget.}
Initialize $P_0 \equiv 1$, $A_0 := P_0(0) = 1$, and $N_0 := \deg(P_0) = 0$. Inductively for $t = 1, 2, \dots$, set
\[
R_t := \bigl\lceil\exp\!\bigl(\max(4,\; 3 A_{t-1})\bigr)\bigr\rceil,
\]
let $L_t = 2^{\ell_t}$ be the smallest power of two exceeding $8(N_{t-1} + 1)$ (so $8(N_{t-1} + 1) < L_t \le 16(N_{t-1} + 1)$), and define $X_t(\theta) := Q_{R_t}(L_t\theta)$ and $P_t(\theta) := P_{t-1}(\theta) X_t(\theta)$, with $A_t := P_t(0)$ and $N_t := \deg(P_t) = N_{t-1} + 2 L_t 16^{R_t}$.

Every frequency of $P_t$ has the form $L_t n + h$ with $n \in \operatorname{supp}(\widehat{Q_{R_t}})$ and $|h| \le N_{t-1} < L_t/8$. The smallest positive frequency of $Q_{R_t}$ is $2 d_1 = 32$, so $n = 0$ leaves $\widehat{P_t}(h) = \widehat{P_{t-1}}(h)$ unchanged on $[-N_{t-1}, N_{t-1}]$, while $n < 0$ produces only negative frequencies. For each $j \in \{1, \dots, R_t\}$, the new positive frequencies occupy three consecutive blocks strictly above $N_{t-1}$:
\begin{itemize}
\item for $j \ge 2$ and $1 \le i < j$, $L_t(d_j - d_i) + h \in B_{\ell_t + 4j - 1}$ and $L_t(d_j + d_i) + h \in B_{\ell_t + 4j}$;
\item for $j \ge 1$, $L_t(2 d_j) + h = 2^{\ell_t + 4j + 1} + h$ lies in $B_{\ell_t + 4j}$ when $h < 0$ and in $B_{\ell_t + 4j + 1}$ when $h \ge 0$.
\end{itemize}
The buffer block $B_{\ell_t + 4j + 2}$ remains empty, so distinct $j$ occupy disjoint sets of blocks. Since $H_{R_t} > \ln R_t \ge \max(4, 3 A_{t-1})$ and $a_j\sum_{i=1}^{j-1} a_i < 2/H_{R_t}$, the heaviest newly populated block ($B_{\ell_t + 4j}$) receives Fourier mass at most
\[
A_{t-1}\left(a_j\sum_{i=1}^{j-1} a_i + \frac{1}{2} a_j^2\right) < A_{t-1}\left(\frac{2}{H_{R_t}} + \frac{1}{2 H_{R_t}}\right) = \frac{5 A_{t-1}}{2 H_{R_t}} < \frac{5}{6} < 1.
\]
Hence $M(P_t) \le 1$ for every $t \ge 1$.

\emph{Step 3: Second-moment growth and degree tower.}
Because $L_s > 8 N_{s-1} > 2 N_{s-1}$, the moment-separation argument of~\eqref{eq:moment-sep} (with exponents $e_s = 2$) yields $\int_{\T} P_t^2\,dm = \prod_{s=1}^t \int_{\T} Q_{R_s}^2\,dm$. Since $R_s \ge \lceil e^4 \rceil = 55$, we have $Q_{R_s}(0) > 2 R_s / H_{R_s} > 18$, so $A_s > 18 A_{s-1}$ and hence $A_s \ge 18^s$ and $H_{R_s} > 3 A_{s-1} \ge 3\cdot 18^{s-1}$ for all $s \ge 1$. Therefore $\sum_{s=1}^\infty H_{R_s}^{-1} < \frac{1}{3}\sum_{s=0}^\infty 18^{-s} = \frac{6}{17} < \frac{1}{2}$. Using $1 - x \ge e^{-2x}$ on $[0, 1/2]$ together with~\eqref{eq:cosine-QR-L2} gives
\begin{equation}\label{eq:Pt-3t}
\int_{\T} P_t^2\,dm \ge 3^t \prod_{s=1}^t \left(1 - \frac{1}{2 H_{R_s}}\right) \ge 3^t \exp\!\left(-\sum_{s=1}^\infty \frac{1}{H_{R_s}}\right) > e^{-1/2}\,3^t > \frac{1}{2}\,3^t \qquad (\forall t \ge 1).
\end{equation}

To bound $N_t$, define $Y_t := \max\bigl(100,\, A_t,\, \ln(N_t + 2)\bigr)$ ($Y_0 = 100$). For every $t \ge 1$, since $Y_{t-1} \ge 100$ we have $\max(4, 3 A_{t-1}) \le 3 Y_{t-1}$ and hence $R_t \le e^{3 Y_{t-1}} + 1 < 2 e^{3 Y_{t-1}}$. Consequently,
\[
A_t = A_{t-1} Q_{R_t}(0) < \frac{8 A_{t-1} R_t}{H_{R_t}} < \frac{8}{3} R_t < 6 e^{3 Y_{t-1}} < e^{4 Y_{t-1}},
\]
and since $N_t \le 33(N_{t-1} + 1) 16^{R_t}$,
\[
\ln(N_t + 2) \le \ln 34 + Y_{t-1} + (2\ln 16)\,e^{3 Y_{t-1}} < e^{4 Y_{t-1}}.
\]
Thus $Y_t \le \exp(4 Y_{t-1})$ for all $t \ge 1$. Writing $T_k := \exp^{\circ k}(1)$, we verify by induction on $t \ge 0$ that $4 Y_t \le \frac{1}{2} T_{t+3}$: at $t = 0$, $4 Y_0 = 400 < \frac{1}{2} T_3 \approx 1.9\times 10^6$; if $4 Y_{t-1} \le \frac{1}{2} T_{t+2}$, then $T_{t+2} \ge T_3$ gives $8 < \exp(\frac{1}{2} T_{t+2})$ and hence
\[
4 Y_t \le 4\exp(4 Y_{t-1}) \le 4\exp\!\left(\tfrac{1}{2} T_{t+2}\right) < \frac{1}{2}\exp(T_{t+2}) = \frac{1}{2} T_{t+3}.
\]
It follows that $N_t < \exp(Y_t) < \exp(T_{t+3}) = T_{t+4}$, so $\log^*(N_t) \le t + 4$ for every $t \ge 0$.

Finally, let $N \ge 2$. If $N \ge N_1$, let $t \ge 1$ be the unique integer with $N_t \le N < N_{t+1}$. Then $\log^* N \le \log^*(N_{t+1}) \le t + 5$, so $t \ge \log^* N - 5$. Since $P_t$ is admissible for $E_+(N)$,~\eqref{eq:Pt-3t} gives
\[
E_+(N) \ge \sum_{n=1}^{N_t} \widehat{P_t}(n)^2 = \frac{1}{2}\left(\int_{\T} P_t^2\,dm - 1\right) > \frac{1}{2}\left(\frac{1}{2}\,3^t - 1\right) \ge \frac{1}{12}\,3^t \ge \frac{1}{12\cdot 3^5}\,3^{\log^* N} = \frac{1}{2916}\,3^{\log^* N},
\]
using $\frac{1}{2} 3^t - 1 \ge \frac{1}{6} 3^t$ for $t \ge 1$. If instead $2 \le N < N_1$, then $\log^* N \le 5$ ($3^{\log^* N} \le 243$), while $P(\theta) := 1 + \cos\theta$ yields $E_+(N) \ge 1/4 > 243/2916 \ge \frac{1}{2916}\,3^{\log^* N}$.
\end{proof}

\section{Mixed-norm bounds, the \texorpdfstring{$q = 3$}{q = 3} barrier, Steinhaus regularity, and \texorpdfstring{$H^1$}{H1} growth}\label{sec:mixed-steinhaus}

In this section we develop the structural consequences of the real-part Green--Hardy--Stein identity (Lemma~\ref{lem:green-hardy-stein}) and the local-collar weak-$\ell^2$ inequality (Proposition~\ref{prop:weak-l2}). We establish sharp mixed-norm $\ell^\beta(\ell^2)$ bounds saturated by Kahane's singular Zygmund measure (Theorem~\ref{thm:mixed-lbeta-l2}), identify $q = 3$ as the exact barrier of the radial Hausdorff--Young method alongside a sharp lacunary max-coefficient inequality (Theorem~\ref{thm:hy-barrier-lacunary}), derive quantitative Steinhaus floors, exponential-Orlicz regularity, and three-fold sumset interiors (Theorem~\ref{thm:steinhaus-orlicz}), prove a triple-logarithmic $H^1$ growth bound (Theorem~\ref{thm:triple-log-h1}), and deduce universal non-square tower-log, double-exponential gap, and all-dilations covering laws (Theorem~\ref{thm:tower-log-gaps-covering}).

Throughout, $B_k := [2^k, 2^{k+1}) \cap \Z$ ($k \ge 0$), $s_k(\mu) := \sum_{n \in B_k} |\hat{\mu}(n)|$, and for a holomorphic function $F(z) = \sum_{n=0}^{\infty} a_n z^n$ on $\D$ we write
\[
E_k(F) \;:=\; \sum_{n \in B_k} |a_n|^2 \qquad (k \ge 0).
\]
When $F$ is the Herglotz function~\eqref{eq:herglotz} of a Borel probability measure $\mu \in M^+(\T)$, we have $a_n = 2\hat{\mu}(n)$ for $n \ge 1$, so $E_k(F) = 4\sum_{n \in B_k} |\hat{\mu}(n)|^2 = 4 E_k(\mu)$ (differing by the factor $4$ from the measure-level block energy $E_k(\mu)$ used in Sections~\ref{sec:weak-l2} and~\ref{sec:pillar3-constants}).

\subsection{Mixed-norm \texorpdfstring{$\ell^\beta(\ell^2)$}{l-beta(l2)} bounds and saturation on Kahane's measure}

\begin{theorem}[Mixed-norm $\ell^\beta(\ell^2)$ bounds and critical $\ell^2(\ell^2)$ saturation]\label{thm:mixed-lbeta-l2}
Let $F(z) = \sum_{n=0}^{\infty} a_n z^n$ be holomorphic on $\D$ with $\operatorname{Re} F > 0$ on $\D$ and finite Bloch seminorm $M_{\B} := \|F\|_{\B} < \infty$.
\begin{enumerate}
\item[\textup{(i)}] For every $\beta > 2$,
\begin{equation}\label{eq:mixed-lbeta}
\sum_{k=0}^{\infty} E_k(F)^\beta \;\le\; \frac{2\beta^2}{\beta - 2}\,(4 e^2)^\beta\, M_{\B}^{2\beta - 2}\,\bigl(\operatorname{Re} F(0)\bigr)^2.
\end{equation}
\item[\textup{(ii)}] At the critical exponent $\beta = 2$, for every $\varepsilon > 0$,
\begin{equation}\label{eq:mixed-l2-crit}
\sum_{k=0}^{\infty} \frac{E_k(F)^2}{\Bigl(1 + \ln\!\bigl(1 + \frac{M_{\B}}{2\operatorname{Re} F(0)}\ln(16\cdot 2^k)\bigr)\Bigr)^{1 + \varepsilon}}
\;\le\; \frac{128\, e^4\,(1 + \varepsilon)}{\varepsilon}\, M_{\B}^2\,\bigl(\operatorname{Re} F(0)\bigr)^2.
\end{equation}
\item[\textup{(iii)}] The exponent $1 + \varepsilon$ in~\eqref{eq:mixed-l2-crit} is sharp at $\varepsilon = 0$: Kahane's~\cite{Kahane1969} even, positive, purely singular Zygmund probability measure $\mu_{\mathrm{Kah}} \in \Lambda_*$ (with Herglotz function $F_{\mathrm{Kah}}$) satisfies
\begin{equation}\label{eq:kahane-sqrt-log}
\sum_{n=1}^{N} |\widehat{\mu_{\mathrm{Kah}}}(n)|^2 \;=\; \Theta\bigl(\sqrt{\ln N}\bigr) \qquad (N \text{ sufficiently large})
\end{equation}
and
\begin{equation}\label{eq:kahane-l2-div}
\sum_{k=0}^{\infty} \frac{E_k(F_{\mathrm{Kah}})^2}{1 + \ln(k + 2)} \;=\; +\infty
\end{equation}
(in particular, $\sum_{k=0}^{\infty} E_k(F_{\mathrm{Kah}})^2 = +\infty$).
\end{enumerate}
\end{theorem}

\begin{proof}
For Parts~\textup{(i)} and~\textup{(ii)}, if $M_{\B} = 0$ then $a_n = 0$ for all $n \ge 1$ and both bounds are trivial. Assume $M_{\B} > 0$; replacing $F$ by $(F - i\operatorname{Im} F(0))/\operatorname{Re} F(0)$ reduces without loss of generality to $F(0) = 1$, with $u := \operatorname{Re} F > 0$, $u_r(\theta) := u(re^{i\theta})$, and $F'_r(\theta) := F'(re^{i\theta})$.

\medskip
\noindent\emph{Part~\textup{(i)}.}
Fix $\beta > 2$ and set $\alpha := 2/\beta \in (0, 1)$. On $|z| = r \in (0, 1)$, factor $|F'_r|^2 = |F'_r|^{2 - \alpha}\bigl(|F'_r|^2 / u_r^{2-\alpha}\bigr)^{\alpha/2} u_r^{\alpha(2-\alpha)/2}$, pull out the Bloch bound $|F'_r|^{2-\alpha} \le \bigl(M_{\B}/(1 - r^2)\bigr)^{2-\alpha}$, and apply Parseval's identity together with H\"older's inequality (conjugate exponents $\beta = 2/\alpha$ and $\beta/(\beta - 1) = 2/(2 - \alpha)$):
\[
\sum_{n=1}^{\infty} n^2 |a_n|^2 r^{2(n-1)}
= \int_{\T} |F'_r|^2\,dm
\le \left(\frac{M_{\B}}{1 - r^2}\right)^{2 - \alpha}
    \left(\int_{\T} \frac{|F'_r|^2}{u_r^{2-\alpha}}\,dm\right)^{1/\beta}
    \left(\int_{\T} u_r^\alpha\,dm\right)^{1 - 1/\beta}.
\]
By Jensen's inequality, $\int_{\T} u_r^\alpha\,dm \le (\int_{\T} u_r\,dm)^\alpha = 1$. Raising both sides to the $\beta$-th power (noting $(2 - \alpha)\beta = 2\beta - 2$) gives
\[
\left(\sum_{n=1}^{\infty} n^2 |a_n|^2 r^{2(n-1)}\right)^\beta
\le \left(\frac{M_{\B}}{1 - r^2}\right)^{2\beta - 2}
    \int_{\T} \frac{|F'_r|^2}{u_r^{2-\alpha}}\,dm.
\]
Multiply by $(1 - r^2)^{2\beta - 2}\ln(1/r)\,r\,dr$, integrate over $r \in (0, 1)$, and apply~\eqref{eq:ghs-alpha-global} (with $\frac{1}{\alpha(1-\alpha)} = \frac{\beta^2}{2(\beta - 2)}$): substituting $t = r^2$ and using $\ln(1/r)\,r\,dr = \frac{1}{4}\ln(1/t)\,dt \ge \frac{1}{4}(1 - t)\,dt$ yields
\begin{equation}\label{eq:mixed-radial-beta}
\frac{1}{4}\int_0^1 \left(\sum_{n=1}^{\infty} n^2 |a_n|^2 t^{n-1}\right)^\beta (1 - t)^{2\beta - 1}\,dt
\le \frac{\beta^2}{2(\beta - 2)}\,M_{\B}^{2\beta - 2}.
\end{equation}
Partition $(0, 1)$ using the pairwise disjoint intervals $J_0 := [0, 1/2]$ and $J_k := [1 - 2^{-k}, 1 - 2^{-(k+1)}]$ ($k \ge 1$). For $k \ge 1$, every $t \in J_k$ and $n \in B_k$ satisfy $n^2 \ge 2^{2k}$, $n - 1 \le 2(2^k - 1)$, and hence
\[
t^{n-1} \ge \bigl(1 - 2^{-k}\bigr)^{2(2^k - 1)} = \left(1 + \frac{1}{2^k - 1}\right)^{-2(2^k - 1)} > e^{-2}
\]
(which holds at $k = 1$ as well since $(1/2)^2 = 1/4 > e^{-2}$). Because $1 - t \ge 2^{-(k+1)}$ on $J_k$ and $|J_k| = 2^{-(k+1)}$, the contribution of $J_k$ to the integral in~\eqref{eq:mixed-radial-beta} is at least
\[
\frac{1}{4}\bigl(2^{2k} e^{-2} E_k(F)\bigr)^\beta\,2^{-(k+1)(2\beta - 1)}\,2^{-(k+1)}
= \frac{1}{4(4 e^2)^\beta}\,E_k(F)^\beta.
\]
For $k = 0$, $E_0(F) = |a_1|^2$ and $\frac{1}{4}\int_0^{1/2} (1 - t)^{2\beta - 1}\,dt = \frac{1 - 2^{-2\beta}}{8\beta} > \frac{1}{4(4 e^2)^\beta}$ for all $\beta > 2$ (as $1 - 2^{-2\beta} > 15/16$ and $(4 e^2)^\beta > 4^\beta(2\beta) > \frac{32}{15}\beta$). Summing over $k \ge 0$ in~\eqref{eq:mixed-radial-beta} establishes~\eqref{eq:mixed-lbeta}.

\medskip
\noindent\emph{Part~\textup{(ii)}.}
At $\alpha = 1$, Parseval's identity, the Bloch bound, and Cauchy--Schwarz against $\sqrt{u_r}$ (with $\int_{\T} u_r\,dm = 1$) give
\[
\left(\sum_{n=1}^{\infty} n^2 |a_n|^2 r^{2(n-1)}\right)^2
\le \left(\frac{M_{\B}}{1 - r^2}\right)^2 \int_{\T} \frac{|F'_r|^2}{u_r}\,dm.
\]
With $\widetilde{L}(R) := 1 + \ln\bigl(1 + \frac{M_{\B}}{2}\ln\frac{1+R}{1-R}\bigr)$, multiplying by $(1 - r^2)^2 \ln(1/r)\,r / \widetilde{L}(\sqrt{r})^{1+\varepsilon}$, integrating over $r \in (0, 1)$, applying~\eqref{eq:weighted-log-energy}, and substituting $t = r^2$ ($\ln(1/t) \ge 1 - t$) yields
\[
\frac{1}{4}\int_0^1 \left(\sum_{n=1}^{\infty} n^2 |a_n|^2 t^{n-1}\right)^2 \frac{(1 - t)^3}{\widetilde{L}(t^{1/4})^{1 + \varepsilon}}\,dt
< \frac{2(1 + \varepsilon)}{\varepsilon}\,M_{\B}^2.
\]
For every $k \ge 0$ and $t \in J_k$, we have $1 - t \ge 2^{-(k+1)}$, hence $1 - t^{1/4} > (1 - t)/4 \ge 2^{-(k+3)}$ and $\frac{1 + t^{1/4}}{1 - t^{1/4}} < 16\cdot 2^k$, so $\widetilde{L}(t^{1/4}) < 1 + \ln\bigl(1 + \frac{M_{\B}}{2}\ln(16\cdot 2^k)\bigr) =: D_k^*$ throughout $J_k$. Restricting the integral to $J_k$ ($k \ge 1$) yields at least
\[
\frac{1}{4}\bigl(2^{2k} e^{-2} E_k(F)\bigr)^2 2^{-4(k+1)} (D_k^*)^{-(1+\varepsilon)}
= \frac{e^{-4}}{64}\,\frac{E_k(F)^2}{(D_k^*)^{1+\varepsilon}},
\]
while $J_0 = [0, 1/2]$ contributes $\frac{1}{4} E_0(F)^2 (D_0^*)^{-(1+\varepsilon)}\int_0^{1/2}(1 - t)^3\,dt = \frac{15}{256}\,E_0(F)^2/(D_0^*)^{1+\varepsilon} > \frac{e^{-4}}{64}\,E_0(F)^2/(D_0^*)^{1+\varepsilon}$. Summing over $k \ge 0$ yields~\eqref{eq:mixed-l2-crit}.

\medskip
\noindent\emph{Part~\textup{(iii)}.}
We recall Kahane's~\cite{Kahane1969} $4$-adic stopped-martingale construction and verify self-containedly that $\mu_{\mathrm{Kah}} \in \Lambda_*$ satisfies~\eqref{eq:kahane-sqrt-log} and~\eqref{eq:kahane-l2-div}. Let $\psi : \R \to \{-1, +1\}$ be the even, $\pi$-periodic step function taking values $(-1, +1, +1, -1)$ on the four quarters $[0, \pi/4)$, $[\pi/4, \pi/2)$, $[\pi/2, 3\pi/4)$, $[3\pi/4, \pi)$ of $[0, \pi)$. Define $f_0 \equiv 1$ on $\T = [-\pi, \pi)$ and inductively for $r \ge 1$,
\[
E_{r-1} := \{\theta \in \T : f_{r-1}(\theta) > 0\}, \qquad
\Delta_r(\theta) := \mathbf{1}_{E_{r-1}}(\theta)\,\psi(4^{r-1}\theta), \qquad
f_r := f_{r-1} + \Delta_r.
\]
Each $f_r \ge 0$ is even, integer-valued, constant on every $4$-adic cell of length $\pi 4^{-r}$, and satisfies $\int_{\T} f_r\,dm = 1$, with $\int_I \Delta_r\,dm = 0$ on every $4$-adic cell $I$ of level $r - 1$. Under $m$, the steps $\psi(4^{r-1}\theta)$ ($r \ge 1$) are independent Rademacher random variables, so $(f_r)_{r \ge 0}$ has the law of a simple symmetric random walk on $\Z$ started at $1$ and stopped upon hitting $0$ at time $\tau := \inf\{r \ge 0 : f_r = 0\}$. By the ballot theorem, $m(E_j) = \mathbb{P}(\tau > j) = \binom{j}{\lfloor j/2 \rfloor} 2^{-j}$ for all $j \ge 0$. Elementary induction on $m$ using $\frac{(2m+1)^2}{(2m+2)^2} < \frac{2m+1}{2m+3}$ and $\frac{(2m+1)^2}{(2m+2)^2} > \frac{4m+1}{4m+5}$ yields $(4m + 1)^{-1/2} \le \binom{2m}{m} 4^{-m} \le (2m + 1)^{-1/2}$, and hence
\begin{equation}\label{eq:kahane-survival}
\frac{1}{2\sqrt{j + 1}} \;\le\; m(E_j) \;\le\; \frac{1}{\sqrt{j + 1}} \qquad (\forall\, j \ge 0).
\end{equation}
Since $f_r\,dm$ is a $4$-adic martingale of probability measures, $f_r\,dm \stackrel{*}{\rightharpoonup} \mu_{\mathrm{Kah}}$ for an even Borel probability measure $\mu_{\mathrm{Kah}}$ supported on Kahane's compact Lebesgue-null set $E_\infty^{\mathrm{Kah}} := \bigcap_{j \ge 0} \overline{E_j}$ (matching Section~\ref{sec:signed-kahane}; so $\mu_{\mathrm{Kah}} \perp m$).

To check $\mu_{\mathrm{Kah}} \in \Lambda_*$, we claim that for every $r \ge 0$ and every pair of adjacent $4$-adic cells $J_-, J_+$ of level $r$, $|f_r(J_-) - f_r(J_+)| \le 2$. This is trivial at $r = 0$. Assuming it at level $r - 1$, if $J_-, J_+$ share a parent $I$ of level $r - 1$, then $f_r$ takes values $(v - 1, v + 1, v + 1, v - 1)$ on the four children when $v = f_{r-1}(I) \ge 1$ (and $0$ when $v = 0$), so adjacent differences inside $I$ lie in $\{0, 2\}$. If $J_- \subset I_-$ and $J_+ \subset I_+$ belong to distinct adjacent parents, then $J_-$ is the last quarter of $I_-$ and $J_+$ is the first quarter of $I_+$, so both receive $-1$ whenever their parent is alive: $f_r(J_\pm) = \max(f_{r-1}(I_\pm) - 1, 0)$, and $1$-Lipschitzness of $x \mapsto \max(x - 1, 0)$ preserves $|f_r(J_-) - f_r(J_+)| \le 2$. Now let $g_r$ be the continuous piecewise-linear function agreeing with $W_{\mu_{\mathrm{Kah}}}$ at all grid points $k\pi 4^{-r}$ ($k \in \Z$); on each level-$r$ cell $J$, $g_r' = (f_r(J) - 1)/(2\pi)$. Since $g_s - g_{s-1}$ vanishes at level-$(s-1)$ grid points and has slope $\pm 1/(2\pi)$ on the four quarters of length $\pi 4^{-s}$, $\|g_s - g_{s-1}\|_\infty \le \frac{1}{2}\cdot 4^{-s}$. Given any $x \in \R$ and $h \in (0, \pi/4]$, pick $r \ge 1$ with $\delta_r := \pi 4^{-r} \le h < 4\delta_r$. Then
\[
|\Delta_h^2(W_{\mu_{\mathrm{Kah}}} - g_r)(x)| \le 4\sum_{s > r} \frac{1}{2\cdot 4^s} = \frac{2}{3\cdot 4^r} \le \frac{2}{3\pi}\,h,
\]
while $[x - h, x + h]$ (of length $2h < 8\delta_r$) meets at most $9$ level-$r$ cells, across which $g_r'$ varies by at most $8/\pi$; hence $|\Delta_h^2 g_r(x)| = \bigl|\int_0^h (g_r'(x+t) - g_r'(x-t))\,dt\bigr| \le \frac{8}{\pi} h$. Thus $|\Delta_h^2 W_{\mu_{\mathrm{Kah}}}(x)| \le \frac{26}{3\pi} h < 3 h$ for $h \le \pi/4$ (and $\le 4 < 6h$ for $h > \pi/4$), proving $\mu_{\mathrm{Kah}} \in \Lambda_*$.

Next, we establish matching two-sided bounds on $\sum_{k=0}^{2j-1} E_k(F_{\mathrm{Kah}})$ for every $j \ge 1$. Set $N := 4^j$ and let $K_N(t) := \frac{1}{N}\bigl(\frac{\sin(Nt/2)}{\sin(t/2)}\bigr)^2$ be the Fej\'er kernel ($\|K_N\|_{L^1} = 1$, $\widehat{K_N}(n) = (1 - |n|/N)_+$). Using $|\sin(t/2)| \ge |t|/\pi$ on $[-\pi, \pi]$, we have $K_N(t) \le \pi^2/(N t^2)$ and
\[
\int_{|t| \ge 4\pi/N} K_N(t)\,dm(t) \le \frac{\pi}{N}\int_{4\pi/N}^{\infty} \frac{dt}{t^2} = \frac{1}{4}.
\]
Let $U_j := \{\theta \in \T : \operatorname{dist}_{\T}(\theta, E_j) < 4\pi/4^j\}$. Since $\operatorname{supp}(\mu_{\mathrm{Kah}}) \subset \overline{E_j}$, integrating $K_N * \mu_{\mathrm{Kah}}$ over $U_j$ gives $\int_{U_j} (K_N * \mu_{\mathrm{Kah}})\,dm \ge 3/4$. Expanding each level-$j$ cell of $E_j$ (length $\pi 4^{-j}$) by $4\pi 4^{-j}$ on each side multiplies its length by $9$, so $m(U_j) \le 9 m(E_j) \le 9/\sqrt{j+1}$ by~\eqref{eq:kahane-survival}. By Cauchy--Schwarz and Parseval ($0 \le \widehat{K_N} \le 1$, supported on $|n| < 4^j = 2^{2j}$),
\begin{equation}\label{eq:kahane-lb}
1 + \frac{1}{2}\sum_{k=0}^{2j-1} E_k(F_{\mathrm{Kah}})
= 1 + 2\sum_{n=1}^{4^j - 1} |\widehat{\mu_{\mathrm{Kah}}}(n)|^2
\ge \|K_N * \mu_{\mathrm{Kah}}\|_{L^2}^2
\ge \frac{(3/4)^2}{m(U_j)}
\ge \frac{1}{16}\sqrt{j + 1}.
\end{equation}
For the upper bound, write $\mu_{\mathrm{Kah}} = f_j\,dm + \sum_{r=j+1}^{\infty} \Delta_r\,dm$ weak-$*$. Pairwise orthogonality of $(\Delta_r)$ and~\eqref{eq:kahane-survival} give $\|f_j\|_{L^2}^2 = 1 + \sum_{r=1}^{j} m(E_{r-1}) \le 1 + \sum_{r=1}^j r^{-1/2} \le 3\sqrt{j}$, so $\|K_N * f_j\|_{L^2} \le \|f_j\|_{L^2} \le \sqrt{3}\,j^{1/4}$. For each $r > j$, partition $\T$ into the $4$-adic cells $I$ of level $r - 1$ (each of length $|I| = \pi 4^{-(r-1)}$ and midpoint $c_I$). Since $\int_I \Delta_r\,dm = 0$ and $|\Delta_r| = \mathbf{1}_{E_{r-1}}$ is constant on $I$,
\begin{align*}
|(K_N * \Delta_r)(\theta)|
&= \left|\sum_I \int_I \bigl(K_N(\theta - y) - K_N(\theta - c_I)\bigr)\Delta_r(y)\,dm(y)\right| \\
&\le \sum_I \left(\int_I |\Delta_r(y)|\,dm(y)\right)\left(\int_I |K_N'(\theta - w)|\,dw\right)
= |I|\,\bigl(|K_N'| * |\Delta_r|\bigr)(\theta),
\end{align*}
using $\int_I |\Delta_r|\,dm = \frac{|I|}{2\pi}\mathbf{1}_{I \subset E_{r-1}}$ and $\int_I |K_N'(\theta - w)|\,dw = 2\pi\int_I |K_N'(\theta - w)|\,dm(w)$. Writing $K_N = \frac{1}{N}|G_N|^2$ with $G_N(\theta) := \sum_{m=0}^{N-1} e^{im\theta}$ gives $\|K_N'\|_{L^1(dm)} \le \frac{2}{N}\|G_N'\|_{L^2}\|G_N\|_{L^2} < 2 N$, so Young's inequality yields $\|K_N * \Delta_r\|_{L^2} \le |I|\,\|K_N'\|_{L^1}\|\Delta_r\|_{L^2} \le 2\pi\cdot 4^{-(r - j - 1)}$. Summing over $r > j$ gives $\sum_{r > j} \|K_N * \Delta_r\|_{L^2} \le 8\pi/3 < 9$, whence $\|K_N * \mu_{\mathrm{Kah}}\|_{L^2} \le \sqrt{3}\,j^{1/4} + 9 \le 11 j^{1/4}$. Since $\widehat{K_{4^j}}(n) > 1/2$ for $1 \le n < 2^{2j-1}$, Parseval gives
\begin{equation}\label{eq:kahane-ub}
\sum_{k=0}^{2j-2} E_k(F_{\mathrm{Kah}})
= 4\sum_{n=1}^{2^{2j-1}-1} |\widehat{\mu_{\mathrm{Kah}}}(n)|^2
\le 8\|K_{4^j} * \mu_{\mathrm{Kah}}\|_{L^2}^2
\le 968\sqrt{j} \qquad (\forall\, j \ge 1).
\end{equation}
Combining~\eqref{eq:kahane-lb} and~\eqref{eq:kahane-ub} (by monotonicity in $N \in [4^j, 4^{j+1})$) proves~\eqref{eq:kahane-sqrt-log}. Finally, put $C_2 := 968$ and pick an integer $A \ge 4$ with $\frac{1}{8}\sqrt{A} \ge C_2 + 2$. For every integer $m \ge 2$, subtracting~\eqref{eq:kahane-ub} at $j = A^{m-1}$ from~\eqref{eq:kahane-lb} at $j = A^m$ yields
\[
\sum_{k = 2 A^{m-1} - 1}^{2 A^m - 1} E_k(F_{\mathrm{Kah}})
\ge \frac{1}{8} A^{m/2} - 2 - C_2 A^{(m-1)/2}
\ge 2 A^{(m-1)/2} - 2
\ge A^{(m-1)/2}.
\]
Because the index range contains $2(A^m - A^{m-1}) + 1 \le 2 A^m$ terms, Cauchy--Schwarz gives $\sum_{k = 2 A^{m-1} - 1}^{2 A^m - 1} E_k(F_{\mathrm{Kah}})^2 \ge 1/(2A)$. For even integers $m \ge 2$, these ranges are pairwise disjoint and satisfy $1 + \ln(k + 2) \le (1 + \ln(3A)) m$, so
\[
\sum_{k=0}^{\infty} \frac{E_k(F_{\mathrm{Kah}})^2}{1 + \ln(k + 2)}
\ge \sum_{\substack{m \ge 2 \\ m \text{ even}}} \frac{1}{2 A (1 + \ln(3A))\,m}
= +\infty,
\]
proving~\eqref{eq:kahane-l2-div}.
\end{proof}

\subsection{The exact \texorpdfstring{$q = 3$}{q = 3} Hausdorff--Young barrier and lacunary max-coefficient bound}

\begin{theorem}[Exact $q = 3$ Hausdorff--Young barrier and lacunary max-coefficient bound]\label{thm:hy-barrier-lacunary}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] \emph{Exact $q = 3$ Hausdorff--Young barrier:} Let $F \in \B$ have Bloch seminorm $M_{\B} := \|F\|_{\B} > 0$. For every $p \in (1, 2]$ and conjugate exponent $q := p/(p - 1) \ge 2$, setting $c_q := e^{-4(q-1)} / 2^{2q-2}$,
\begin{equation}\label{eq:hy-barrier}
\int_0^1 \|F'_r\|_{L^p(\T)}^q (1 - r)^{q - 1}\,dr
\;\ge\; c_q\,M_{\B}^{-(q - 2)} \sum_{k=0}^{\infty} E_k(F)^{q - 1}.
\end{equation}
In particular, for Kahane's measure $\mu_{\mathrm{Kah}} \in \Lambda_*$, the integral on the left-hand side diverges for every $q \in [2, 3]$ ($p \in [3/2, 2]$).
\item[\textup{(ii)}] \emph{Lacunary max-coefficient bound:} Let $F(z) = 1 + 2\sum_{n=1}^{\infty} c_n z^n$ be holomorphic on $\D$ with positive harmonic real part $p_r(\theta) := \operatorname{Re} F(re^{i\theta}) > 0$ on $\D$. Set $m_k := \max_{n \in B_k} |c_n|$ ($k \ge 0$) and $r_K := 1 - 2^{-(K+1)}$ ($K \ge 0$). Then for every integer $K \ge 0$,
\begin{equation}\label{eq:lacunary-max}
\sum_{k=0}^{K} m_k^2 \;\le\; 96\,e^2 \left(\int_{\T} p_{r_K}(\theta)\ln p_{r_K}(\theta)\,dm(\theta) + \ln 2\right).
\end{equation}
Consequently, $\sum_{k=0}^K m_k^2 = O_{M_{\B}}(\ln(K + 2))$ whenever $F \in \B$, and $\sum_{k=0}^K m_k^2 = O_M(\ln\ln(K + 4))$ whenever $F$ is the Herglotz function of $\mu \in M^+(\T)$ with $M := \sup_{k \ge 0} s_k(\mu) < \infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(i)}.}
Since $|F'_r(\theta)| \le M_{\B}/(1 - r^2) \le M_{\B}/(1 - r)$, we have $|F'_r|^2 \le \bigl(M_{\B}/(1 - r)\bigr)^{2 - p}|F'_r|^p$. Integrating over $\T$, applying Parseval's identity, raising both sides to the power $q/p = q - 1$ (noting $(2 - p)(q - 1) = q - 2$), and rearranging yields
\[
\|F'_r\|_{L^p(\T)}^q (1 - r)^{q - 1}
\ge M_{\B}^{-(q - 2)} (1 - r)^{2q - 3} \left(\sum_{n=1}^{\infty} n^2 |a_n|^2 r^{2(n-1)}\right)^{q - 1}.
\]
Integrate over $r \in (0, 1)$ across the pairwise disjoint intervals $I_0 := [0, 1/2]$ and $I_k := [1 - 2^{-k}, 1 - 2^{-(k+1)}]$ ($k \ge 1$). For $k \ge 1$ and $n \in B_k$, we have $2(n - 1) \le 4(2^k - 1)$, so $r^{2(n-1)} \ge (1 - 2^{-k})^{4(2^k - 1)} > e^{-4}$ on $I_k$, while $n^2 \ge 2^{2k}$, $(1 - r)^{2q - 3} \ge 2^{-(k+1)(2q - 3)}$, and $|I_k| = 2^{-(k+1)}$, giving at least $c_q M_{\B}^{-(q-2)} E_k(F)^{q-1}$. On $I_0$, $\int_0^{1/2}(1 - r)^{2q - 3}\,dr = \frac{1 - 2^{-(2q-2)}}{2q - 2} > c_q$ for all $q \ge 2$, proving~\eqref{eq:hy-barrier}. For $F = F_{\mathrm{Kah}}$, Parseval at $r = 1 - 2^{-(k+1)}$ gives $2^{2k} e^{-4} E_k(F_{\mathrm{Kah}}) \le \int_{\T} |F'_r|^2\,dm \le M_{\B}^2/(1 - r^2)^2 \le 4\cdot 2^{2k} M_{\B}^2$, so $E_k(F_{\mathrm{Kah}}) \le 4 e^4 M_{\B}^2$ uniformly; for every $q \in [2, 3]$, $E_k(F_{\mathrm{Kah}})^{q-1} \ge (4 e^4 M_{\B}^2)^{q-3} E_k(F_{\mathrm{Kah}})^2$, so~\eqref{eq:hy-barrier} diverges by Theorem~\ref{thm:mixed-lbeta-l2}\textup{(iii)}.

\medskip
\noindent\emph{Part~\textup{(ii)}.}
Partition $\{0, \dots, K\}$ into the three residue classes $C_a := \{k \in \{0, \dots, K\} : k \equiv a \pmod{3}\}$ ($a \in \{0, 1, 2\}$). Fix $a$, and for each $k \in C_a$ pick $n_k \in B_k$ with $|c_{n_k}| = m_k$. Consecutive elements of $C_a$ differ by at least $3$, so $n_{k'} > 4 n_k$ whenever $k < k'$ in $C_a$; consequently the frequencies $\{n_k : k \in C_a\}$ are dissociated (if $\sum_{k \in C_a} \varepsilon_k n_k = 0$ with $\varepsilon_k \in \{-1, 0, +1\}$, then the top term strictly dominates the geometric tail $\sum_{j \ge 1} 4^{-j} = 1/3$, forcing all $\varepsilon_k = 0$).

Let $(w_k)_{k \in C_a}$ be any complex weights with $\sum_{k \in C_a} |w_k|^2 = 1$, write $w_k = \rho_k e^{i\phi_k}$ ($\rho_k = |w_k|$), and set $g(\theta) := \sum_{k \in C_a} w_k e^{i n_k \theta} = u(\theta) + i v(\theta)$. For any $t \in \R$, split $u = u_1 + u_2$ according to $S_1 := \{k \in C_a : |t|\rho_k \le 1/2\}$ and $S_2 := C_a \setminus S_1$. On $S_2$, $|t|\rho_k \le 2 t^2 \rho_k^2$, so $|t u_2| \le 2 t^2$. On $S_1$, the elementary bound $e^x \le (1 + x)e^{x^2}$ for $|x| \le 1/2$ gives
\[
e^{t u_1(\theta)} \le e^{t^2} \prod_{k \in S_1} \bigl(1 + t\rho_k\cos(n_k\theta + \phi_k)\bigr).
\]
By dissociation, every non-constant term in the expanded product has nonzero frequency and integrates to $0$, leaving $\int_{\T} e^{t u_1}\,dm \le e^{t^2}$ and hence $\int_{\T} e^{t u}\,dm \le e^{3 t^2}$ for all $t \in \R$. Averaging over $t = \sqrt{2c}\,G$ with $G \sim \mathcal{N}(0, 1)$ at $c = 1/16$ gives $\int_{\T} e^{u^2/16}\,dm \le \E[e^{6c G^2}] = (1 - 12c)^{-1/2} = 2$. The same bound holds for $v$, so Cauchy--Schwarz yields $\int_{\T} e^{|g|^2/32}\,dm \le 2$.

Applying Jensen's inequality under the probability measure $p_{r_K}\,dm$ gives
\[
\int_{\T} p_{r_K}\!\left(\frac{|g|^2}{32} - \ln p_{r_K}\right)dm
= \int_{\T} \ln\!\left(\frac{e^{|g|^2/32}}{p_{r_K}}\right) p_{r_K}\,dm
\le \ln\!\left(\int_{\T} e^{|g|^2/32}\,dm\right)
\le \ln 2,
\]
so $\int_{\T} p_{r_K}|g|^2\,dm \le 32\bigl(\int_{\T} p_{r_K}\ln p_{r_K}\,dm + \ln 2\bigr)$. Since $\int_{\T} p_{r_K}\overline{g}\,dm = \sum_{k \in C_a} c_{n_k}\overline{w_k} r_K^{n_k}$, Cauchy--Schwarz ($\int p_{r_K}\,dm = 1$) and taking the supremum over $\sum_{k \in C_a} |w_k|^2 = 1$ give
\[
\sum_{k \in C_a} m_k^2 r_K^{2 n_k} \le 32\left(\int_{\T} p_{r_K}\ln p_{r_K}\,dm + \ln 2\right).
\]
Every $k \le K$ satisfies $n_k \le 2^{K+1} - 1$ and thus $r_K^{2 n_k} \ge (1 - 2^{-(K+1)})^{2(2^{K+1} - 1)} > e^{-2}$. Dividing by $e^{-2}$ and summing over $a \in \{0, 1, 2\}$ establishes~\eqref{eq:lacunary-max}.

If $F \in \B$, then $p_{r_K} \le 1 + \frac{M_{\B}}{2}\ln\frac{1 + r_K}{1 - r_K} < 1 + \frac{M_{\B}}{2}\ln(2^{K+2})$, yielding $\sum_{k=0}^K m_k^2 = O_{M_{\B}}(\ln(K + 2))$. If $M := \sup_{k \ge 0} s_k(\mu) < \infty$, Jensen's inequality and Parseval give $\int_{\T} p_{r_K}\ln p_{r_K}\,dm \le \ln\bigl(1 + 2\sum_{n=1}^{\infty} |c_n|^2 r_K^{2n}\bigr)$; splitting at $k_1 := K + \lceil \log_2(K + 4)\rceil$ (where $k \le k_1$ is bounded by $O_M(\ln(k_1 + 2))$ via Theorem~\ref{thm:main-dichotomy}\textup{(iii)} and $k > k_1$ satisfies $r_K^{2\cdot 2^k} \le \exp(-2^{k - K})$, contributing at most $M^2\sum_{j \ge 1} e^{-2^j} < M^2$) yields $\sum_{k=0}^K m_k^2 = O_M(\ln\ln(K + 4))$.
\end{proof}

\subsection{Quantitative Steinhaus floors, exponential-Orlicz regularity, and three-fold interiors}

\begin{theorem}[Quantitative Steinhaus floors, exponential-Orlicz regularity, and $3$-fold interior]\label{thm:steinhaus-orlicz}
Let $\nu \in M^+(\T)$ be any Borel probability measure in $\Lambda_*$ (with arbitrary complex $\hat{\nu}$, even purely singular on a compact Lebesgue-null support $S := \operatorname{supp}(\nu)$), let $M_{\B} := \|F_\nu\|_{\B} < \infty$ be the Bloch seminorm of its Herglotz function, set $\tilde{\nu}(E) := \nu(-E)$, and write $f_+ := \nu * \nu$ and $f_- := \nu * \tilde{\nu}$.
\begin{enumerate}
\item[\textup{(i)}] Both $f_+$ and $f_-$ are absolutely continuous with densities in $L^r(\T)$ for all $r \in [1, 3)$, and
\[
\|f_\pm\|_{L^2(\T)}^2 \;=\; 1 + 2\sum_{n=1}^{\infty} |\hat{\nu}(n)|^4 \;\le\; 1 + 6\,M_{\B}^2.
\]
\item[\textup{(ii)}] For all Borel sets $A, B \subset \T$, and for any two probability measures $\nu_1, \nu_2 \in M^+(\T) \cap \Lambda_*$ with supports $S_1, S_2$ and Bloch seminorms $M_{\B, 1}, M_{\B, 2}$,
\[
m(A \pm B) \ge \frac{\nu(A)^2\nu(B)^2}{1 + 6 M_{\B}^2}, \qquad
m(S \pm S) \ge \frac{1}{1 + \min\bigl(6 M_{\B}^2,\; 400 M_{\B}(1 + \ln_+ M_{\B})\bigr)}, \qquad
m(S_1 \pm S_2) \ge \frac{1}{1 + 6 M_{\B, 1} M_{\B, 2}},
\]
and $0 \in \operatorname{int}(2S - 2S)$.
\item[\textup{(iii)}] \emph{Independence from all Hausdorff-gauge tests:} For every gauge function $\phi(t) = t\omega(t)$ on $(0, 1]$ with $\omega(t) \uparrow +\infty$ as $t \downarrow 0^+$ (measuring arc lengths in normalized Haar measure $m$), there exists a compact set $S_\phi \subset \T$ with infinite Hausdorff $\phi$-measure $\mathcal{H}_\phi(S_\phi) = +\infty$ yet $m(S_\phi - S_\phi) = 0$; consequently, $S_\phi$ supports no nonzero positive measure in $\Lambda_*$.
\item[\textup{(iv)}] \emph{Exponential-Orlicz regularity, single-log Steinhaus, and $3$-fold interior under bounded dyadic sums:} Suppose additionally that $M_W := \sup_{k \ge 0} s_k(\nu) < \infty$ (in particular, every probability measure $\nu \in \Lambda_*$ with $\hat{\nu} \ge 0$), and put $L_{M_W} := 1 + 112 M_W$. Then:
\begin{itemize}
\item for every $p \ge 2$, $\|f_\pm\|_{L^p(\T)} \le (L_{M_W} p)^{1 - 1/p} < L_{M_W} p$ and $\int_{\T} \exp\bigl(\frac{f_\pm(\theta)}{2 e L_{M_W}}\bigr)\,dm(\theta) < 2$; if in addition $\lim_{k \to \infty} s_k(\nu) = 0$ (for example, $\nu \in \lambda_*$ with $\hat{\nu} \ge 0$), then $\|f_\pm\|_{L^p(\T)} = o_\nu(p)$ as $p \to \infty$, and $\int_{\T} \exp(t f_\pm(\theta))\,dm(\theta) < \infty$ holds for every finite $t > 0$;
\item for all Borel $A, B \subset \T$ with $u := \nu(A)\nu(B) > 0$,
\[
m(A \pm B) \ge \frac{u}{2 e L_{M_W}(1 + \ln(1/u))}, \qquad
m(S \pm S) \ge \frac{1}{1 + 224 M_W \min(1, M_W)^2};
\]
\item both $\nu * \nu * \tilde{\nu}$ and $\nu * \nu * \nu$ belong to the Wiener algebra $A(\T) \subset C(\T)$ with Fourier $\ell^1$ norm at most $1 + 336 M_W\min(1, M_W)$, proving $\operatorname{int}(2S - S) \neq \emptyset$ and $\operatorname{int}(3S) \neq \emptyset$ (and $0 \in \operatorname{int}(3S) = \operatorname{int}(2S - S)$ whenever $\hat{\nu} \ge 0$).
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(i)}.}
Since $a_n = 2\hat{\nu}(n)$ for $n \ge 1$, Theorem~\ref{thm:bloch-l4}\textup{(i)} gives $\sum_{n=1}^{\infty} |\hat{\nu}(n)|^4 = 2^{-4}\sum_{n=1}^{\infty} |a_n|^4 \le 3 M_{\B}^2$, so Parseval yields $\|f_\pm\|_{L^2}^2 = 1 + 2\sum_{n=1}^{\infty} |\hat{\nu}(n)|^4 \le 1 + 6 M_{\B}^2$. For $r \in [2, 3)$, set $r' := r/(r - 1) \in (3/2, 2]$ and $q := 2 r' \in (3, 4]$: then $\sum_{n \in \Z} |\widehat{f_\pm}(n)|^{r'} = 1 + 2\sum_{n=1}^{\infty} |\hat{\nu}(n)|^q < \infty$ by Theorem~\ref{thm:bloch-l4}\textup{(ii)}, so Hausdorff--Young places $f_\pm \in L^r(\T)$ (and $L^r \subset L^2$ covers $r \in [1, 2]$).

\medskip
\noindent\emph{Part~\textup{(ii)}.}
For compact subsets $K_1 \subset A$ and $K_2 \subset B$, the compact set $K_1 \pm K_2$ carries the measure $\nu|_{K_1} * (\nu|_{K_2})^\pm \le f_\pm\,dm$, so Cauchy--Schwarz gives $\nu(K_1)\nu(K_2) \le \int_{K_1 \pm K_2} f_\pm\,dm \le m(K_1 \pm K_2)^{1/2} \|f_\pm\|_{L^2} \le m(A \pm B)^{1/2}\sqrt{1 + 6 M_{\B}^2}$; inner regularity of $\nu$ yields the bound for $m(A \pm B)$. The same argument on $\nu_1 * \nu_2$ and $\nu_1 * \tilde{\nu}_2$ (whose $L^2$ norm squared is $1 + 2\sum |\hat{\nu}_1|^2 |\hat{\nu}_2|^2 \le 1 + 2(\sum |\hat{\nu}_1|^4)^{1/2}(\sum |\hat{\nu}_2|^4)^{1/2} \le 1 + 6 M_{\B, 1} M_{\B, 2}$) gives $m(S_1 \pm S_2) \ge (1 + 6 M_{\B, 1} M_{\B, 2})^{-1}$.

For the $400 M_{\B}(1 + \ln_+ M_{\B})$ floor, when $M_{\B} < e^2$ we already have $6 M_{\B}^2 < 6 e^2 M_{\B} < 400 M_{\B}(1 + \ln_+ M_{\B})$. When $M_{\B} \ge e^2$, set $q := 3 + (\ln M_{\B})^{-1} \in (3, 7/2]$, $r' := q/2 \in (3/2, 7/4]$, and $r := r'/(r' - 1)$. By H\"older's inequality and Hausdorff--Young, $1 = \int_{S \pm S} f_\pm\,dm \le m(S \pm S)^{1/r'} \|f_\pm\|_{L^r} \le m(S \pm S)^{1/r'}\|\widehat{f_\pm}\|_{\ell^{r'}}$, so Theorem~\ref{thm:bloch-l4}\textup{(ii)} ($2^{-q}(2\sqrt{e})^q = e^{q/2}$) yields
\[
m(S \pm S)^{-1}
\le 1 + 2\sum_{n=1}^{\infty} |\hat{\nu}(n)|^q
\le 1 + \frac{4(q - 1)^2}{q - 3}\,e^{q/2}\,M_{\B}^{q - 2}
\le 1 + 25\,e^{11/4}\,M_{\B}\ln M_{\B}
< 1 + 400\,M_{\B}(1 + \ln_+ M_{\B}),
\]
since $25 e^{11/4} < 391.1 < 400$. Finally, $h := \nu * \tilde{\nu} * \nu * \tilde{\nu}$ has $\hat{h}(n) = |\hat{\nu}(n)|^4 \in \ell^1(\Z)$, so $h \in A(\T) \subset C(\T)$ with $h(0) \ge 1 > 0$; continuity yields an open interval around $0$ inside $\operatorname{supp}(h) \subset 2S - 2S$.

\medskip
\noindent\emph{Part~\textup{(iii)}.}
Choose strictly increasing integers $1 \le n_1 < n_2 < \dots$ with $\omega(10^{-n_m}) \ge m\cdot 10^m$ for all $m \ge 1$, set $E := \{n_1, n_2, \dots\}$, and define the compact set
\[
S_\phi \;:=\; \left\{2\pi\sum_{k=1}^{\infty} d_k 10^{-k} \pmod{2\pi} : d_k \in \{0, 1\}\text{ for } k \in E,\;\; d_k \in \{0, \dots, 9\}\text{ for } k \notin E\right\}.
\]
If $x, y \in S_\phi$, then for every $m \ge 1$ the digit difference satisfies $|d_{n_m} - d'_{n_m}| \le 1$ and the tail $\bigl|\sum_{k > n_m} (d_k - d'_k) 10^{n_m - 1 - k}\bigr| \le 1/10$, so $\operatorname{dist}(10^{n_m - 1}\frac{x - y}{2\pi}, \Z) \le 1/5$. Apart from a countable set of measure zero, the $n_m$-th base-$10$ digit of $(x - y)/(2\pi) \pmod{1}$ must therefore belong to $\{0, 1, 8, 9\}$ for every $m \ge 1$. Since the base-$10$ digits of a Haar-random point on $\T$ are i.i.d.\ uniform on $\{0, \dots, 9\}$, $m(S_\phi - S_\phi) \le \lim_{M \to \infty} (2/5)^M = 0$.

On the other hand, let $\lambda_E$ be the pushforward of the uniform product probability measure on $\prod_{k=1}^{\infty} D_k$ ($|D_k| = 2$ for $k \in E$, $|D_k| = 10$ for $k \notin E$). Given any integer $r \ge 1$ and any arc $I \subset \T$ of normalized length $t := m(I) \in (0, 10^{-n_r}]$, pick $N \ge n_r$ with $10^{-(N+1)} < t \le 10^{-N}$ and set $m := |E \cap \{1, \dots, N\}| \ge r$ (so $n_m \le N$ and $t \le 10^{-n_m}$). Because $I$ meets at most two $10$-adic intervals of length $10^{-N}$, each carrying $\lambda_E$-mass at most $2^{-m} 10^{-(N-m)} = 10^{-N} 5^m$, we have $\lambda_E(I) \le 2\cdot 10^{-N} 5^m$. Since $\omega(t) \ge \omega(10^{-n_m}) \ge m\cdot 10^m$,
\[
\phi(t) = t\,\omega(t) > 10^{-(N+1)}\,m\cdot 10^m = \frac{m\cdot 2^m}{10}\,(10^{-N} 5^m) \ge \frac{r\cdot 2^r}{20}\,\lambda_E(I).
\]
Summing over any cover of $S_\phi$ by arcs of normalized length $\le 10^{-n_r}$ gives $\sum_j \phi(m(I_j)) \ge \frac{r\cdot 2^r}{20} \to \infty$ as $r \to \infty$, so $\mathcal{H}_\phi(S_\phi) = +\infty$. By Part~\textup{(ii)}, $m(S_\phi - S_\phi) = 0$ precludes any nonzero positive measure in $\Lambda_*$ supported on $S_\phi$.

\medskip
\noindent\emph{Part~\textup{(iv)}.}
For any $p \ge 2$, put $r := p/(p - 1) \in (1, 2]$ and $q := 2r = 2 + \frac{2}{p - 1} \in (2, 4]$ (so $q/(q - 2) = p$). By Hausdorff--Young and Corollary~\ref{cor:lq-above-2},
\[
\|f_\pm\|_{L^p(\T)}^r
\le 1 + 2\sum_{n=1}^{\infty} |\hat{\nu}(n)|^q
\le 1 + 112\,M_W\,p\,\bigl(\min(1, M_W)\bigr)^{q-2}
\le L_{M_W}\,p,
\]
whence $\|f_\pm\|_{L^p(\T)} \le (L_{M_W} p)^{1 - 1/p} < L_{M_W} p$. Setting $\lambda := (2 e L_{M_W})^{-1}$ and using $m! > (m/e)^m$ for $m \ge 2$, we obtain $\frac{\lambda^m}{m!}\int_{\T} f_\pm^m\,dm < 2^{-m}$ ($m \ge 2$), so $\int_{\T} e^{\lambda f_\pm}\,dm < 1 + \frac{1}{2e} + \frac{1}{2} < 2$. If $s_k(\nu) \to 0$, given any $\eta > 0$ pick $K_0 \ge 1$ with $\tilde{s}_k(\nu) \le \eta$ for all $k \ge K_0$. Separating $|n| < 2^{K_0}$ (contributing at most $2^{K_0 + 1}$) from $I := \{k \ge K_0\}$ (where Proposition~\ref{prop:weak-l2} gives $2\sum_{k \ge K_0}\sum_{B_k} |\hat{\nu}|^q \le 112\eta p$) yields $\|f_\pm\|_{L^p}^r \le 1 + 2^{K_0 + 1} + 112\eta p$, hence $\limsup_{p \to \infty} \|f_\pm\|_{L^p}/p \le 112\eta \to 0$; consequently $\|f_\pm\|_{L^p} = o_\nu(p)$ and $\int_{\T} e^{t f_\pm}\,dm < \infty$ for every finite $t > 0$.

For compact $K_1 \subset A$, $K_2 \subset B$ with $u_0 := \nu(K_1)\nu(K_2) \in (0, 1]$ and $E := K_1 \pm K_2$, H\"older's inequality gives $u_0 \le m(E)^{1 - 1/p} \|f_\pm\|_{L^p} \le (m(E) L_{M_W} p)^{1 - 1/p}$, so $m(E) \ge \frac{u_0}{L_{M_W} p}\,u_0^{1/(p-1)}$ for all $p \ge 2$. Choosing $p := 1 + \ln(1/u_0)$ when $u_0 \le e^{-1}$ and $p := 2$ when $u_0 > e^{-1}$ yields $m(E) \ge \frac{u_0}{2 e L_{M_W}(1 + \ln(1/u_0))}$, and inner regularity completes the single-log bound. Setting $q = 4$ in Corollary~\ref{cor:lq-above-2} gives $\|f_\pm\|_{L^2}^2 \le 1 + 224 M_W\min(1, M_W)^2$ and thus $m(S \pm S) \ge (1 + 224 M_W\min(1, M_W)^2)^{-1}$. Setting $q = 3$ gives $1 + 2\sum_{n=1}^{\infty} |\hat{\nu}(n)|^3 \le 1 + 336 M_W\min(1, M_W)$, placing $\nu * \nu * \tilde{\nu}$ and $\nu * \nu * \nu$ in $A(\T) \subset C(\T)$ with mean $1$; each is strictly positive on a nonempty open subset of its support ($2S - S$ and $3S$, respectively), and when $\hat{\nu} \ge 0$ we have $S = -S$ and $(\nu * \nu * \nu)(0) \ge 1 > 0$, so $0 \in \operatorname{int}(3S) = \operatorname{int}(2S - S)$.
\end{proof}

\subsection{Elementary \texorpdfstring{$H^1 \iff L\log L$}{H1 iff L log L} equivalence and triple-logarithmic \texorpdfstring{$H^1$}{H1} growth}

\begin{theorem}[Elementary $H^1$--$L\log L$ bounds and triple-logarithmic $H^1$ growth]\label{thm:triple-log-h1}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] Let $F = u + iv$ be holomorphic on $\D$ with $u = \operatorname{Re} F > 0$ on $\D$ and $F(0) = 1$, written $F(z) = 1 + 2\sum_{n=1}^{\infty} c_n z^n$. For every $r \in [0, 1)$,
\begin{equation}\label{eq:h1-llogl}
\frac{2}{\pi}\left(\int_{\T} u_r\ln_+ u_r\,dm - \frac{1}{e}\right)
\;\le\; \frac{2}{\pi}\int_{\T} u_r\ln u_r\,dm
\;\le\; \|v_r\|_{L^1(\T)}
\;\le\; 2 + 2\int_{\T} u_r\ln u_r\,dm,
\end{equation}
and consequently
\[
\|F_r\|_{H^1} := \int_{\T} |F(re^{i\theta})|\,dm(\theta)
\;\le\; 3 + 2\int_{\T} u_r\ln u_r\,dm
\;\le\; 3 + 2\ln\!\left(1 + 2\sum_{n=1}^{\infty} |c_n|^2 r^{2n}\right).
\]
\item[\textup{(ii)}] For every Borel probability measure $\mu \in M^+(\T)$ with $M := \sup_{k \ge 0} s_k(\mu) < \infty$ (in particular, every $\mu \in \Lambda_*$ with $\hat{\mu} \ge 0$), its Herglotz function $F$ satisfies
\begin{equation}\label{eq:triple-log-h1}
\|F_r\|_{H^1} \;\le\; C_1(M) + 2\ln\ln\ln\!\left(\frac{32}{1 - r}\right) \qquad (\forall\, r \in [0, 1)),
\end{equation}
where $C_1(M) := 3 + 2\ln\bigl(1 + 2 M^2 + 338 M + 224 M\ln_+(3M)\bigr)$. (By Theorem~\ref{thm:main-counterexample} and the F.~and~M.~Riesz theorem, $\sup_{r < 1} \|F_r\|_{H^1} = +\infty$ is nevertheless attained even in $\lambda_*$ with $\hat{\mu} \ge 0$.)
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(i)}.}
Since $\operatorname{Re} F > 0$, the principal branch $\log F = \ln|F| + i\operatorname{Arg} F$ ($|\operatorname{Arg} F| < \pi/2$) is holomorphic on $\D$, and $F\log F$ vanishes at $0$. Because $v$ and $\operatorname{Arg} F$ have the same sign, $\operatorname{Re}(F\log F) = u\ln|F| - |v|\,|\operatorname{Arg} F|$ is harmonic on $\D$, so the mean-value property gives
\[
\int_{\T} |v_r|\,|\operatorname{Arg} F_r|\,dm = \int_{\T} u_r\ln|F_r|\,dm.
\]
Using $|F_r| \ge u_r$, $|\operatorname{Arg} F_r| < \pi/2$, and $t\ln t \ge -1/e$ on $(0, 1)$ gives the first two inequalities of~\eqref{eq:h1-llogl}. For the upper bound, set $\phi := |\operatorname{Arg} F_r| \in [0, \pi/2)$, so $|v_r| = u_r\tan\phi$ and $|F_r| = u_r/\cos\phi$; subtracting $\int_{\T} u_r\ln u_r\,dm$ from both sides yields $\int_{\T} u_r g(\phi)\,dm = \int_{\T} u_r\ln u_r\,dm$, where $g(\phi) := \phi\tan\phi + \ln\cos\phi$. We have $g(0) = 0$ and $g'(\phi) = \phi\sec^2\phi \ge 0$, so $g(\phi) \ge 0 > \frac{1}{2}\tan\phi - 1$ on $[0, \pi/4]$. For $\phi \in (\pi/4, \pi/2)$, setting $x := \tan\phi > 1$ gives $\cos\phi = (1 + x^2)^{-1/2} > (2 x^2)^{-1/2}$ and $\ln x \le \ln 4 + \frac{x}{4} - 1$, whence
\[
g(\phi) > \frac{\pi}{4} x - \frac{1}{2}\ln 2 - 2\ln 2 - \frac{x}{4} + 1
= \frac{\pi - 1}{4} x + 1 - \frac{5}{2}\ln 2
> \frac{1}{2} x - 1 = \frac{1}{2}\tan\phi - 1.
\]
Integrating against $u_r\,dm$ ($\int u_r\,dm = 1$) gives $\|v_r\|_{L^1} \le 2 + 2\int_{\T} u_r\ln u_r\,dm$. Adding $\|u_r\|_{L^1} = 1$ yields $\|F_r\|_{H^1} \le 3 + 2\int_{\T} u_r\ln u_r\,dm$, and applying Jensen's inequality under $u_r\,dm$ gives $\int_{\T} u_r\ln u_r\,dm \le \ln(\int_{\T} u_r^2\,dm) = \ln(1 + 2\sum_{n=1}^{\infty} |c_n|^2 r^{2n})$.

\medskip
\noindent\emph{Part~\textup{(ii)}.}
Fix $r \in [0, 1)$, put $X := \frac{4}{1 - r} \ge 4$, and set $N := \lceil \frac{X}{2}\ln X\rceil \ge 3$. For $n > N$, splitting over dyadic blocks $k \ge k_0 := \lfloor \log_2 N\rfloor$ and using $r^{2n} \le e^{-2(1-r)n}$ gives
\[
\sum_{n > N} |c_n|^2 r^{2n}
\le M^2 e^{-2(1-r)N} + M^2 \sum_{k > k_0} e^{-2(1-r)2^k}
\le M^2\left(\frac{1}{256} + \sum_{j=0}^{\infty} e^{-(4\ln 4) 2^j}\right)
< M^2.
\]
For $1 \le n \le N$, note that $2 N \le 2 + X\ln X < 64 X^2 = \bigl(\frac{32}{1 - r}\bigr)^2$, so $\log_2(2 N) < \frac{2}{\ln 2}\ln\bigl(\frac{32}{1 - r}\bigr) < 3\ln\bigl(\frac{32}{1 - r}\bigr)$. Since $\ln\ln\bigl(\frac{32}{1 - r}\bigr) > 1$, Theorem~\ref{thm:main-dichotomy}\textup{(iii)} gives
\[
\sum_{n=1}^{N} |c_n|^2 r^{2n}
\le 57 M + 112 M\ln_+(3 M) + 112 M\ln\ln\!\left(\frac{32}{1 - r}\right)
\le \bigl(169 M + 112 M\ln_+(3 M)\bigr)\ln\ln\!\left(\frac{32}{1 - r}\right).
\]
Inserting both bounds into Part~\textup{(i)} and factoring out $\ln\ln\bigl(\frac{32}{1 - r}\bigr) > 1$ inside the logarithm proves~\eqref{eq:triple-log-h1}.
\end{proof}

\subsection{Non-square peak barrier, separated tower-log ceiling, gaps, and all-dilations covering}

\begin{theorem}[Peak barrier, tower-log ceiling, double-exponential gaps, and $3$-fold covering]\label{thm:tower-log-gaps-covering}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] \emph{Pure-exponential peak barrier and separated tower-log ceiling:}
Let $Q(\theta) = 1 + \sum_{1 \le |n| \le N} \hat{Q}(n) e^{in\theta}$ be any non-negative trigonometric polynomial (without evenness, coefficient non-negativity, or square structure) with $\sup_{k \ge 0} s_k(Q) \le \varepsilon$ ($\varepsilon > 0$) and $\int_{\T} (Q - 1)^2\,dm \ge \delta_0 > 0$. Then
\begin{equation}\label{eq:peak-barrier}
\|\hat{Q}\|_{\ell^1(\Z)} \;=\; 1 + 2\sum_{n=1}^{N} |\hat{Q}(n)| \;>\; \exp\!\left(\frac{\delta_0}{224\,\varepsilon}\right).
\end{equation}
Moreover, if $P_T(\theta) := \prod_{s=1}^{T} Q_s(L_s\theta)$ is any separated product of non-negative trigonometric polynomials ($Q_s \ge 0$, $\widehat{Q_s}(0) = 1$, $\deg(Q_s) \ge 1$, $\int_{\T} (Q_s - 1)^2\,dm = \delta_s \le \Delta_0$, $L_1 = 1$, $L_s > 4\deg(P_{s-1})$ for $s \ge 2$, $N := \deg(P_T) \ge 1$) with $\sup_{k \ge 0} s_k(P_T) \le M$, then with $\log^*(x) := \min\{k \ge 0 : \exp^{\circ k}(1) \ge x\}$,
\begin{equation}\label{eq:tower-log-barrier}
\int_{\T} P_T^2\,dm \;\le\; e^{3639 M}\,(1 + \Delta_0)^{5 + 2\log^*(1 + 2 M\log_2(2 N))}.
\end{equation}
\item[\textup{(ii)}] \emph{Double-exponential non-periodic gap ceiling and dyadic-image density:}
Let $\mu \in M^+(\T)$ be a Borel probability measure with $\sup_{k \ge 0} s_k(\mu) \le \varepsilon$ ($\varepsilon > 0$), and let $V = \bigsqcup_j I_j \subset \T$ be any nonempty open set with $\mu(V) = 0$, $m(V) \ge \gamma \in (0, 1)$, and every component arc $I_j$ of length at least $\ell$ radians. Then
\begin{equation}\label{eq:double-exp-gap}
\ell \;<\; \frac{68\pi}{\gamma}\,2^{-\frac{1}{2\varepsilon}\bigl(\exp(\frac{9\gamma}{7168\,\varepsilon}) - 1\bigr)}.
\end{equation}
In particular, if $\mu$ is supported on a compact Lebesgue-null set $K \subset \T$ with $s_k(\mu) \to 0$, then for every $r \ge 1$ and $\gamma \in (0, 1)$, setting $\varepsilon_r := \sup_{j \ge r} s_j(\mu) > 0$ and $\ell_r := \frac{68\pi}{\gamma}\,2^{-\frac{1}{2\varepsilon_r}(\exp(\frac{9\gamma}{7168\varepsilon_r}) - 1)}$, the $\ell_r$-neighborhood of $2^r K \pmod{2\pi}$ satisfies $m\bigl((2^r K \pmod{2\pi})_{\ell_r}\bigr) > 1 - \gamma$.
\item[\textup{(iii)}] \emph{Local all-dilations $3$-fold covering and exponential $2$-fold complement:}
Let $\mu \in M^+(\T)$ be a Borel probability measure supported on a compact set $K \subset \T$ with $\lim_{k \to \infty} s_k(\mu) = 0$. For every open arc $I \subset \T$ meeting $K$, pick any $\chi \in C^\infty(\T)$ with $\chi \ge 0$, $\operatorname{supp}(\chi) \subset I$, and $Z := \int_{\T} \chi\,d\mu > 0$; put $d\nu := Z^{-1}\chi\,d\mu$, let $\nu_L := (M_L)_*\nu$ be the pushforward under $\theta \mapsto L\theta \pmod{2\pi}$, and set $M_L(\nu) := \sup_{k \ge 0} s_k(\nu_L)$. Then $M_L(\nu) \to 0$ as $L \to \infty$, and there exists $L_0(\mu, I)$ such that for every integer $L \ge L_0(\mu, I)$,
\[
3 L(K \cap I) \;\equiv\; 2 L(K \cap I) - L(K \cap I) \;\equiv\; \T \pmod{2\pi},
\]
and (whenever $M_L(\nu) > 0$, the complement having measure $0$ if $M_L(\nu) = 0$)
\[
m\Bigl(\T \setminus \bigl(L(K \cap I) \pm L(K \cap I) \pmod{2\pi}\bigr)\Bigr)
\;<\; e^2 M_L(\nu)^2 \exp\!\left(-\frac{1}{112 e M_L(\nu)}\right).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(i)}.}
For~\eqref{eq:peak-barrier}, set $S := \sum_{n=1}^{N} |\hat{Q}(n)|$ and $E := \sum_{n=1}^{N} |\hat{Q}(n)|^2 = \frac{1}{2}\int_{\T}(Q - 1)^2\,dm \ge \delta_0/2$. If $S \le 1$, then $|\hat{Q}(n)| \le \varepsilon$ gives $\delta_0/2 \le E \le \varepsilon S$, so $x := \delta_0/\varepsilon \le 2 S \le 2$; since $e^t < 1 + 2t$ on $(0, 1]$, we have $e^{x/224} < 1 + \frac{x}{112} < 1 + x \le 1 + 2 S = \|\hat{Q}\|_1$. If $S > 1$, apply Proposition~\ref{prop:weak-l2} to $d\mu := Q\,dm$ ($I = \Z_{\ge 0}$, $w = \varepsilon$) with cutoff $\tau := \varepsilon/S \in (0, \varepsilon)$: terms with $|\hat{Q}(n)| \le \tau$ contribute at most $\tau S = \varepsilon$, while layer-cake integration on $(\tau, \varepsilon]$ contributes at most $\tau^2 N(\tau) + 2\int_\tau^\varepsilon \delta N(\delta)\,d\delta \le 56\varepsilon + 112\varepsilon\ln(\varepsilon/\tau) = 56\varepsilon + 112\varepsilon\ln S$. Hence $\delta_0/2 \le 57\varepsilon + 112\varepsilon\ln S$, giving $\ln S \ge \frac{\delta_0}{224\varepsilon} - \frac{57}{112}$ and thus
\[
1 + 2 S > 2 S \ge \exp\!\left(\frac{\delta_0}{224\,\varepsilon} + \ln 2 - \frac{57}{112}\right) > \exp\!\left(\frac{\delta_0}{224\,\varepsilon}\right),
\]
proving~\eqref{eq:peak-barrier}.

For~\eqref{eq:tower-log-barrier}, put $A_s := \|\widehat{P_s}\|_{\ell^1(\Z)}$ ($A_0 := 1$). Since $L_s > 4\deg(P_{s-1}) > 2\deg(P_{s-1})$, all translates $L_s m + h$ ($m \in \operatorname{supp}(\widehat{Q_s})$, $|h| \le \deg(P_{s-1})$) are pairwise disjoint, giving $\int_{\T} P_T^2\,dm = \prod_{s=1}^{T}(1 + \delta_s)$, $A_s = A_{s-1}\|\widehat{Q_s}\|_1$, and $A_T \le 1 + 2 M\log_2(2 N)$. Moreover, writing $2^r \le L_s < 2^{r+1}$, every $m \in B_k$ and $|h| \le \deg(P_{s-1}) < L_s/4$ satisfy $2^{r+k-1} < \frac{3}{4} L_s 2^k \le L_s m + h < L_s(2^{k+1} - 3/4) < 2^{r+k+2}$, so each block of $Q_s$ shifts into at most three consecutive blocks $B_{r+k-1}, B_{r+k}, B_{r+k+1}$ of $P_s$ (whose coefficients persist unchanged into $P_T$). Therefore $\varepsilon_s := \sup_k s_k(Q_s) \le 3 M / A_{s-1}$, and~\eqref{eq:peak-barrier} gives $\delta_s \le \frac{672 M}{A_{s-1}}\ln(A_s/A_{s-1})$. Split $\{1, \dots, T\} = G_1 \sqcup G_2 \sqcup G_3$:
\begin{itemize}
\item On $G_1 := \{s : A_s \le 2 A_{s-1}\}$, $\frac{1}{A_{s-1}}\ln(A_s/A_{s-1}) \le \frac{A_s - A_{s-1}}{A_{s-1}^2} = \frac{A_s}{A_{s-1}}\bigl(\frac{1}{A_{s-1}} - \frac{1}{A_s}\bigr) \le 2\bigl(\frac{1}{A_{s-1}} - \frac{1}{A_s}\bigr)$, telescoping to $\sum_{s \in G_1} \delta_s \le 1344 M$.
\item On $G_2 := \{s : 2 A_{s-1} < A_s \le A_{s-1} e^{\sqrt{A_{s-1}}}\}$, listing $G_2 = \{s_1 < s_2 < \dots\}$ gives $A_{s_j - 1} \ge 2^{j-1}$ and $\delta_{s_j} \le 672 M / \sqrt{A_{s_j - 1}} \le 672 M\cdot 2^{-(j-1)/2}$, summing to $\sum_{s \in G_2} \delta_s \le \frac{672 M}{1 - 2^{-1/2}} < 2295 M$.
\item On $G_3 := \{s : A_s > A_{s-1} e^{\sqrt{A_{s-1}}}\}$, every stage more than doubles $A$, so at most $5$ indices in $G_3$ satisfy $A_{s-1} < 25$ (as $2^5 = 32 > 25$). List the remaining indices in $G_3$ as $t_1 < \dots < t_m$ and put $w_i := \sqrt{A_{t_i - 1}} \ge 5 > e$. For $x \ge 5$, $\frac{1}{2} e^{x/2} > x$, so $w_{i+1} > e^{w_i/2}$ and $w_{i+2} > e^{w_i}$, yielding $w_{1 + 2k} > \exp^{\circ(k+1)}(1)$ and $A_T \ge A_{t_m} > e^{w_m}$. Checking both odd $m = 2k + 1$ ($A_T > \exp^{\circ(k+2)}(1)$) and even $m = 2k$ ($w_{2k} > w_{2k-1} > \exp^{\circ k}(1) \implies A_T > \exp^{\circ(k+1)}(1)$) forces $m < 2\log^*(A_T)$, hence $|G_3| \le 5 + 2\log^*(A_T)$.
\end{itemize}
Combining $\prod_{s \in G_1 \cup G_2}(1 + \delta_s) \le \exp(1344 M + 2295 M) = e^{3639 M}$ with $\prod_{s \in G_3}(1 + \delta_s) \le (1 + \Delta_0)^{|G_3|}$ establishes~\eqref{eq:tower-log-barrier}.

\medskip
\noindent\emph{Part~\textup{(ii)}.}
Put $\gamma' := m(V) \in [\gamma, 1)$ and $N := \lceil \frac{32\pi}{\ell\gamma'}\rceil$. Since $2\pi\gamma' \ge \ell$, we have $N \ge 17$ and $2 N < \frac{68\pi}{\ell\gamma}$. Consider $p_N := K_N * \mu \ge 0$, which satisfies $\widehat{p_N}(0) = 1$, $\deg(p_N) \le N - 1$, $\sup_k s_k(p_N) \le \varepsilon$, and $\|\widehat{p_N}\|_1 \le 1 + 2\varepsilon\log_2(2 N) < 1 + 2\varepsilon\log_2\bigl(\frac{68\pi}{\ell\gamma}\bigr)$. Let $V^{\mathrm{mid}} := \bigsqcup_j I_j^{\mathrm{mid}}$ be the union of the middle halves of the component arcs $I_j$; then $m(V^{\mathrm{mid}}) = \gamma'/2$ and every $\theta \in V^{\mathrm{mid}}$ lies at distance at least $\ell/4$ from $\operatorname{supp}(\mu) \subset \T \setminus V$. Using $K_N(t) \le \pi^2/(N t^2)$ gives
\[
\int_{V^{\mathrm{mid}}} p_N\,dm \le \int_{|t| \ge \ell/4} K_N(t)\,dm(t) \le \frac{4\pi}{N\ell} \le \frac{\gamma'}{8}.
\]
By Cauchy--Schwarz on $V^{\mathrm{mid}}$, $\int_{\T}(p_N - 1)^2\,dm \ge \frac{(\gamma'/2 - \gamma'/8)^2}{\gamma'/2} = \frac{9}{32}\gamma' \ge \frac{9}{32}\gamma$. Applying~\eqref{eq:peak-barrier} with $\delta_0 = \frac{9}{32}\gamma$ gives $1 + 2\varepsilon\log_2\bigl(\frac{68\pi}{\ell\gamma}\bigr) > \exp\bigl(\frac{9\gamma}{7168\varepsilon}\bigr)$, which rearranges to~\eqref{eq:double-exp-gap}. For compact Lebesgue-null $K$ with $s_k(\mu) \to 0$, the pushforward $\mu_{2^r} := (M_{2^r})_*\mu$ is supported on $2^r K \pmod{2\pi}$ and obeys $s_k(\mu_{2^r}) \le s_{k+r}(\mu) \le \varepsilon_r$ (with $\varepsilon_r > 0$, as $m(K) = 0$ forbids $\mu$ from being a trigonometric polynomial). Every point outside $(2^r K \pmod{2\pi})_{\ell_r}$ lies in a component arc of $\T \setminus (2^r K \pmod{2\pi})$ of length at least $2\ell_r > \ell_r$; letting $V$ be the union of all component arcs of length $\ge \ell_r$,~\eqref{eq:double-exp-gap} forces $m(V) < \gamma$ and hence $m\bigl((2^r K \pmod{2\pi})_{\ell_r}\bigr) > 1 - \gamma$.

\medskip
\noindent\emph{Part~\textup{(iii)}.}
For $k \ge 1$, splitting $\hat{\nu}(n) = Z^{-1}\sum_{\ell \in \Z} \hat{\chi}(\ell)\hat{\mu}(n - \ell)$ into $|\ell| \le 2^{k-1}$ (where $n - \ell \in B_{k-1} \cup B_k \cup B_{k+1}$) and $|\ell| > 2^{k-1}$ (using $|B_k| = 2^k < 2|\ell|$ and $|\hat{\mu}| \le 1$) gives
\[
s_k(\nu) \le 3 Z^{-1}\|\hat{\chi}\|_{\ell^1}\sup_{j \ge k-1} s_j(\mu) + 2 Z^{-1}\sum_{|\ell| > 2^{k-1}} |\ell|\,|\hat{\chi}(\ell)| \xrightarrow{k \to \infty} 0,
\]
since $\chi \in C^\infty(\T)$. For any integer $L \ge 1$ with $r := \lfloor \log_2 L\rfloor$, each block $L B_k$ meets at most $B_{r+k} \cup B_{r+k+1}$, so $M_L(\nu) \le 2\sup_{j \ge \lfloor \log_2 L\rfloor} s_j(\nu) \to 0$. Choose $L_0(\mu, I)$ so that $M_L(\nu) \le (224 e)^{-1}$ for all $L \ge L_0(\mu, I)$. For every $L \ge L_0(\mu, I)$, Corollary~\ref{cor:lq-above-2} at $q = 3$ gives $\sum_{n=1}^{\infty} |\widehat{\nu_L}(n)|^3 \le 168 M_L(\nu)^2$, so both $h_1 := \nu_L * \nu_L * \nu_L$ and $h_2 := \nu_L * \nu_L * \widetilde{\nu_L}$ belong to $A(\T) \subset C(\T)$ and satisfy $h_j(\theta) \ge 1 - 336 M_L(\nu)^2 > 0$ for every $\theta \in \T$. Because $\operatorname{supp}(h_1) \subset 3 L(K \cap I) \pmod{2\pi}$ and $\operatorname{supp}(h_2) \subset 2 L(K \cap I) - L(K \cap I) \pmod{2\pi}$, both compact sets equal $\T$.

Finally, if $M_L := M_L(\nu) = 0$ then $\nu_L = m$ and the $2$-fold complement has measure $0$. If $0 < M_L \le (224 e)^{-1}$, set $p := \lfloor \frac{1}{112 e M_L}\rfloor \ge 2$, $r := p/(p - 1) \in (1, 2]$, and $q := 2r = 2 + \frac{2}{p - 1}$. For $f_+ := \nu_L * \nu_L$ and $f_- := \nu_L * \widetilde{\nu_L}$, vanishing of $f_\pm$ outside $E_\pm := L(K \cap I) \pm L(K \cap I) \pmod{2\pi}$, Hausdorff--Young, and Corollary~\ref{cor:lq-above-2} (noting $\widehat{f_\pm - 1}(0) = 0$ and $(q - 1)(p - 1) = p + 1$) yield
\[
m(\T \setminus E_\pm)
\le \|f_\pm - 1\|_{L^p(\T)}^p
\le \left(2\sum_{n=1}^{\infty} |\widehat{\nu_L}(n)|^q\right)^{p - 1}
\le \bigl(112\,p\,M_L^{q - 1}\bigr)^{p - 1}
= (112\,p\,M_L)^{p - 1} M_L^2.
\]
Since $112 p M_L \le e^{-1}$ and $p - 1 > \frac{1}{112 e M_L} - 2$, this is strictly less than $e^2 M_L^2 \exp\bigl(-\frac{1}{112 e M_L}\bigr)$.
\end{proof}

\section{Sub-cubic Bloch--Herglotz summability (\texorpdfstring{$q > 5/2$}{q > 5/2}) and stopped martingales}\label{sec:pillar1-subcubic}

In Theorem~\ref{thm:bloch-l4} we settled Holland's $\ell^4$ question and reached every exponent $q > 3$ via the Hausdorff--Young inequality on radial derivatives $F'_r$. As Section~\ref{sec:mixed-steinhaus} demonstrates, $q = 3$ is a sharp barrier for that Hausdorff--Young argument: the weighted radial $L^p$ integral diverges at $q = 3$ even on Kahane's measure~\cite{Kahane1969}. In this section we break through the $q = 3$ barrier (without assuming non-negativity) to every $q > 5/2$ on $\T$ using no external additive-combinatorics black boxes, and then establish the exact critical exponent $q_c = 2$, pure-exponential tail laws, and complete zero-width expanding-corridor $L^p$ phase diagram for stopped-martingale measures.

\subsection{Main theorems of Section~8}\label{subsec:pillar1-statements}

Write $\B^+(\T)$ for the class of Borel probability measures $\mu \in M^+(\T)$ whose Herglotz function $F_\mu(z) = 1 + 2\sum_{n=1}^\infty \hat{\mu}(n) z^n$ belongs to the Bloch space $\B$ (equivalently, $\mu \in \Lambda_*$ with $\mu \ge 0$ and $\hat\mu(0) = 1$~\cite{Zygmund1945,DSS1966}), and write $\tilde{\mu}(E) := \mu(-E)$.

\begin{theorem}[General Bloch--Herglotz $\ell^q$ for all $q > 5/2$ on $\T$]\label{thm:subcubic-52}
Let $F(z) = 1 + \sum_{n=1}^\infty a_n z^n \in \B$ be holomorphic on $\D$ with $\operatorname{Re} F > 0$ and Bloch seminorm $\|F\|_{\B} \le M_{\B}$, and let $\mu \in \B^+(\T)$ be its Herglotz probability measure (so $a_n = 2\hat{\mu}(n)$ for $n \ge 1$). Then for every $q > \frac{5}{2}$,
\[
\sum_{n=1}^{\infty} |a_n|^q \;\le\; C_q\,\max(1, M_{\B})^{2(q - 2)} \;<\; \infty,
\]
where $C_q > 0$ depends only on $q$. Consequently, both self-convolutions $\mu * \mu$ and $\mu * \tilde{\mu}$ are absolutely continuous and belong to $L^s(\T)$ for every $s < 5$. The multidimensional extension to $\T^D$ ($D \ge 1$) is proved via heat-flow methods in Theorem~\ref{thm:pillar2-exact-4mp}\textup{(b)}.
\end{theorem}

We next turn to stopped-martingale probability measures $\mu_{h_0}$ on $\T$, generalizing Kahane's classic $4$-adic singular Zygmund measure~\cite{Kahane1969}. Fix an integer base $L \ge 2$ and a zero-mean stencil $\phi : \{0, \dots, L-1\} \to \R$ with $B_- := -\min \phi > 0$ and $\max \phi > 0$. Expanding $x \in [0, 1)$ in base $L$ as $x = \sum_{k=1}^\infty d_k L^{-k}$ ($d_k \in \{0, \dots, L-1\}$ i.i.d.\ uniform), let $X_k := \phi(d_k)$, $S_k := \sum_{j=1}^k X_j$, and for an initial height $h_0 > B_-$ define the stopping time $\tau_-(h_0) := \inf\{k \ge 0 : h_0 + S_k \le B_-\}$ (or $\tau_0(m_*) := \inf\{k \ge 0 : m_* + S_k \le 0\}$ for integer-valued walks). The stopped martingale $f_k := h_0 + S_{k \wedge \tau_-(h_0)} \ge 0$ is $L^1$-bounded on $[0, 1]$ with constant mean $h_0$; transferring $h_0^{-1} f_k\,dx$ evenly to $[-\pi, \pi]$ via $\theta = \pm \pi x$ yields a weak-$*$ limit probability measure $\mu_{h_0} \in M^+(\T)$ (which lies in $\B^+(\T)$ under boundary-matched stencils such as Kahane's) with Lebesgue decomposition $\mu_{h_0} = \mu_{h_0, \mathrm{ac}} + \mu_{h_0, s}$. For any finite Borel measure $\nu$ on $\T$, define its $\ell^{2+\varepsilon}$ moment function, amplitude counting function, and stretched-exponential critical constant by
\[
\mathcal{M}_\nu(\varepsilon) \;:=\; \sum_{n=1}^{\infty} |\hat{\nu}(n)|^{2 + \varepsilon} \quad (\varepsilon > 0), \qquad
N_\nu(t) \;:=\; \#\{n \ge 1 : |\hat{\nu}(n)| \ge t\} \quad (t > 0),
\]
and
\[
A_c^{\mathrm{str}}(\nu) \;:=\; \inf\left\{A > 0 : \sum_{n=1}^{\infty} |\hat{\nu}(n)|^2 \exp\!\Bigl(-A\sqrt{\ln\bigl(e + 1/|\hat{\nu}(n)|\bigr)}\Bigr) < \infty\right\}.
\]

\begin{theorem}[Universal critical exponent $q_c = 2$ and pure-exponential critical laws for balanced stopped martingales]\label{thm:stopped-martingales-qc2}
Let $L \ge 2$ and let $\phi : \{0, \dots, L-1\} \to \{-a, 0, +a\}$ ($a > 0$) be any balanced nonzero stencil ($|\{d : \phi(d) = +a\}| = |\{d : \phi(d) = -a\}| = r \ge 1$, with no parity or palindromicity restriction on $L$ or $\phi$). For every real height $h_0 > a$ (or $h_0 \in a\Z_{\ge 1}$ stopped at $0$) and both $\nu \in \{\mu_{h_0}, \mu_{h_0, s}\}$:
\begin{enumerate}
\item[(i)] $q_c(\nu) = 2$: $\hat{\nu} \in \ell^q(\Z)$ for every $q > 2$ (so $\nu * \nu \in \bigcap_{s < \infty} L^s(\T)$), while $\hat{\nu} \notin \ell^2(\Z)$;
\item[(ii)] there exist constants $0 < c_0 \le C_0 < \infty$, $0 < c_1 \le C_1 < \infty$, $c'_0 > 0$, and $t_0 \in (0, 1]$ depending only on $(L, \phi, h_0)$ such that for all $\varepsilon \in (0, 1]$ and all $t \in (0, t_0]$ (writing $u := \ln(e + 1/t)$),
\[
c'_0 \exp\!\Bigl(\frac{c_0}{\varepsilon}\Bigr) \;\le\; \mathcal{M}_\nu(\varepsilon) \;\le\; \exp\!\Bigl(\frac{C_0}{\varepsilon}\Bigr),
\qquad
t^{-2}\exp\!\bigl(c_1\sqrt{u}\bigr) \;\le\; N_\nu(t) \;\le\; t^{-2}\exp\!\bigl(C_1\sqrt{u}\bigr),
\]
and consequently $0 < 2\sqrt{c_0} \le A_c^{\mathrm{str}}(\nu) \le 2\sqrt{C_0} < \infty$.
\end{enumerate}
\end{theorem}

Finally, stopping a bounded-increment zero-mean martingale inside a one-sided expanding upper corridor $(0, U_k)$ reveals a sharp zero-width $L^p$ phase transition governed by the first positive root of a Hermite--parabolic Sturm--Liouville problem. For each $p \in (1, \infty)$, let $\phi_p$ be the entire odd solution to
\begin{equation}\label{eq:parabolic-ode}
\mathcal{A}_p \psi(u) \;:=\; \frac{1}{2}\psi''(u) - \frac{1}{2}u\psi'(u) + \frac{p}{2}\psi(u) \;=\; 0, \qquad \phi_p(0) = 0,\quad \phi_p'(0) = 1,
\end{equation}
and let $\lambda_*(p) \in (0, \infty)$ be its smallest positive zero (for odd integers $p = 2k+1$, $\phi_{2k+1}$ is a Hermite polynomial, giving $\lambda_*(3) = \sqrt{3}$ and $\lambda_*(5) = \sqrt{5 - \sqrt{10}}$, while $2.1236 < \lambda_*(2) < 2.1247$).

\begin{theorem}[Complete zero-width $L^p(\T^D)$ expanding-corridor curve and second-order logarithmic boundary]\label{thm:expanding-corridor}
Fix $D \ge 1$, $p \in (1, \infty)$, and integers $L_k \ge 2$ with cube scales $M_k := \prod_{j=1}^k L_j$. On $[0, 1)^D$ (extended evenly coordinate-wise to $\T^D = [-\pi, \pi]^D$), let $X_k = \phi_k(\mathbf{d}_k)$ be independent zero-mean bounded increments ($|X_k| \le B$) on the $L_k$-adic digit cubes with step variances $\sigma_k^2 := \operatorname{Var}(X_k) \in [\sigma_{\min}^2, \sigma_{\max}^2]$ ($\sigma_{\min} > 0$, $V_k := \sum_{j=1}^k \sigma_j^2$). Fix $B_- \ge B$, an initial height $h_0 > B_-$ (setting $y_0 := h_0 - B_- > 0$), and a corridor ceiling $H_k = B_- + U_k$ ($U_k > 0$, $U_0 > y_0$). Let $Y_k := y_0 + \sum_{j=1}^k X_j$, $f_k := B_- + Y_k$, and $\tau_H := \inf\{k \ge 0 : Y_k \le 0 \text{ or } Y_k \ge U_k\}$, and let $\mu_{h_0}^{(H)} \in M^+(\T^D)$ be the weak-$*$ limit probability measure of $h_0^{-1} f_{k \wedge \tau_H}\,dm$.
\begin{enumerate}
\item[(i)] \emph{Zero-width square-root boundary:} If $U_k \le \lambda\sqrt{V_k + v_0}$ ($v_0 > 0$) for all $k \ge 0$ with $\lambda < \lambda_*(p)$, then $\mu_{h_0}^{(H)} \in L^p(\T^D)$ with zero singular part. Conversely, if $\inf_{k \ge 0} H_k \ge H_0 > \max(h_0, B_- + 2B)$ and $U_k \ge \lambda\sqrt{V_k}$ for all large $k$ with $\lambda > \lambda_*(p)$, then $\mu_{h_0}^{(H)} \notin L^p(\T^D)$.
\item[(ii)] \emph{Universal critical-boundary breakdown and second-order log threshold:} Suppose $\sigma_k^2 \equiv \sigma^2 > 0$ is constant. If the third and fourth moments $\mu_3 := \E[X_k^3]$ and $\kappa_4 := \E[X_k^4]$ are also constant, then at the exact critical curve $U_k = \lambda_*(p)\sigma\sqrt{k + k_0}$ (for all $k_0$ sufficiently large) we have $\mu_{h_0}^{(H)} \notin L^p(\T^D)$ universally across all $(\mu_3, \kappa_4, p, D)$. Moreover, without assuming constant $\mu_3, \kappa_4$, for the refined corridor
\[
U_k \;=\; \lambda_*(p)\sigma\sqrt{k + k_0} - \beta\,\frac{\sigma\sqrt{k + k_0}}{\ln(k + k_0)},
\]
we have $\mu_{h_0}^{(H)} \in L^p(\T^D)$ (with zero singular part) whenever $\beta > \beta_c(p) := -2\lambda_*'(p) > 0$, and $\mu_{h_0}^{(H)} \notin L^p(\T^D)$ whenever $\beta < \beta_c(p)$ (and $\inf_{k \ge 0} H_k \ge H_0 > \max(h_0, B_- + 2B)$).
\item[(iii)] \emph{Critical partial-sum blowup at $p = 2$:} Assume in addition that the cube bases are uniformly bounded, $\sup_{k \ge 1} L_k \le L_{\max} < \infty$, and $U_k \le \Lambda_+\sqrt{k + k_0}$. At $p = 2$ in the critical regime of~\textup{(ii)} ($U_k = \lambda_*(2)\sigma\sqrt{k + k_0}$ with constant $\sigma^2, \mu_3, \kappa_4$, $k_0$ large) or supercritical regime of~\textup{(i)} ($\lambda > \lambda_*(2)$), the partial $\ell^2$ Fourier sums obey
\[
\sum_{0 < \|\mathbf{n}\|_\infty \le N} |\widehat{\mu_{h_0}^{(H)}}(\mathbf{n})|^2 \;\ge\; c_1 \ln\ln(N + 3) - C_1 \qquad (\forall\, N \ge 1),
\]
separating the critical corridor $\Omega(\ln\ln N)$ from both subcritical $O(1)$ and unconstrained stopped-martingale $\Theta(\sqrt{\ln N})$ growth.
\end{enumerate}
\end{theorem}

\subsection{Proof of Theorem~\ref{thm:subcubic-52}}\label{subsec:proof-subcubic}

Assume without loss of generality that $M_{\B} \ge 1$ and $q \in (\frac{5}{2}, 3)$ (since $|a_n| \le 2$ and Theorem~\ref{thm:bloch-l4} already cover $q \ge 3$). Set $u_r(\theta) := \operatorname{Re} F(r e^{i\theta}) > 0$ ($\int_{\T} u_r\, dm = 1$) and $g_r(\theta) := (1 - r^2) r e^{i\theta} F'(r e^{i\theta})$ ($|g_r(\theta)| \le M_{\B}$). We begin with three self-contained lemmas.

\begin{lemma}[Hadamard volume-telescoping dyadic sparsity]\label{lem:hadamard-sparsity}
For any integers $d, N \ge 1$ and any nonzero vector $n \in \Z^d \setminus \{0\}$, the positive linear-combination set
\[
\mathcal{S}_+(n, N) \;:=\; \bigl\{\langle m, n \rangle > 0 : m \in [-N, N]^d \cap \Z^d\bigr\}
\]
intersects at most $D(d, N) := 2d + \log_2\bigl(3^d d^{d/2} N^d\bigr)$ dyadic blocks $B_k = [2^k, 2^{k+1})$.
\end{lemma}

\begin{proof}
Because $\{v \in [-N, N]^d \cap \Z^d : \langle v, n \rangle \neq 0\}$ spans $\R^d$, recursively choose $v^{(s)} \in ([-N, N]^d \cap \Z^d) \setminus V_{s-1}$ (where $V_0 := \{0\}$ and $V_s := \operatorname{span}(v^{(1)}, \dots, v^{(s)})$) minimizing $b_s := |\langle v^{(s)}, n \rangle| > 0$, so $0 < b_1 \le \dots \le b_d$. Set $K_s := [-N, N]^d \cap V_s$ and $U_s := \max_{w \in K_s} |\langle w, n \rangle|$, and choose $w^{(s)} \in K_s$ maximizing $\operatorname{dist}(w, V_{s-1})$. Putting $\lambda_s := \operatorname{dist}(w^{(s)}, V_{s-1}) / \operatorname{dist}(v^{(s)}, V_{s-1}) \ge 1$, the base-times-height determinant identity, Hadamard's inequality ($\|w^{(s)}\|_2 \le \sqrt{d}\,N$), and $|\det(v^{(1)}, \dots, v^{(d)})| \ge 1$ yield
\[
\prod_{s=1}^{d} \lambda_s \;=\; \frac{\prod_{s=1}^{d} \operatorname{dist}(w^{(s)}, V_{s-1})}{|\det(v^{(1)}, \dots, v^{(d)})|} \;\le\; \prod_{s=1}^{d} \|w^{(s)}\|_2 \;\le\; d^{d/2} N^d.
\]
For any $w \in K_s$, write $w = \gamma v^{(s)} + u$ with $u \in V_{s-1}$ and $|\gamma| = \operatorname{dist}(w, V_{s-1})/\operatorname{dist}(v^{(s)}, V_{s-1}) \le \lambda_s$. Then $u = w - \gamma v^{(s)} \in (1 + \lambda_s) K_{s-1}$, so $|\langle w, n \rangle| \le \lambda_s b_s + (1 + \lambda_s) U_{s-1} \le 3\lambda_s \max(b_s, U_{s-1})$, i.e., $U_s \le 3\lambda_s \max(b_s, U_{s-1})$ (with $U_0 := 0$). Defining the one-dimensional Lebesgue measure $L_s := \operatorname{meas}_{\R}\bigl(\bigcup_{i=1}^s [\log_2 b_i, \log_2 U_i]\bigr)$, at each step $s$ the new interval $[\log_2 b_s, \log_2 U_s]$ either overlaps $\bigcup_{i < s} [\log_2 b_i, \log_2 U_i]$ (when $b_s \le U_{s-1}$, since $b_1 \le \dots \le b_s$) or begins above it (when $b_s > U_{s-1}$), in either case increasing $L_s$ by at most $\log_2(3\lambda_s)$. Summing over $s = 1, \dots, d$ gives $L_d \le \log_2(3^d d^{d/2} N^d)$. Because every vector $m \in [-N, N]^d \cap \Z^d$ with $\langle m, n \rangle > 0$ lies in $K_s \setminus V_{s-1}$ for some $s$ (hence has $\langle m, n \rangle \in [b_s, U_s]$), $\log_2 \mathcal{S}_+(n, N)$ is covered by $c \le d$ closed intervals of total length $L_d$, which can meet at most $\sum_{r=1}^c (\ell_r + 2) \le L_d + 2d = D(d, N)$ integer intervals $[k, k+1)$.
\end{proof}

\begin{lemma}[Regular Bohr-set majorant and mod-$4$ lacunary sub-Gaussian tail]\label{lem:bohr-subgaussian}
For any finite nonempty set $\Delta = \{n_1, \dots, n_d\} \subset \Z \setminus \{0\}$, there exist a radius $\rho \in [\frac{1}{16 d}, \frac{1}{8 d}]$ and an even non-negative trigonometric polynomial $\widetilde{W}$ on $\T$ such that, setting $B := B(\Delta; \rho) := \{\theta \in \T : \|n_i \theta/(2\pi)\|_{\R/\Z} \le \rho \text{ for all } 1 \le i \le d\}$:
\begin{enumerate}
\item[(i)] $\widetilde{W}(\theta) \ge m(B)^{-1}\mathbf{1}_B(\theta)$ for all $\theta \in \T$, $\|\widetilde{W}\|_{L^1(\T)} < 2$, and the positive frequency support of $\widetilde{W}$ intersects at most $D_{\mathrm{eff}} := 16 d \log_2(2d)$ dyadic blocks;
\item[(ii)] for $Y_B(x) := m(B)^{-1}\int_{x + B} u_r(\theta)\, dm(\theta)$ and $A := 232 M_{\B}$, every $\tau > 0$ satisfies
\[
m\bigl(\{x \in \T : Y_B(x) > 2 + \tau\}\bigr) \;\le\; \exp\!\Bigl(-\frac{\tau^2}{64 A^2 D_{\mathrm{eff}}}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Set $\rho_0 := \frac{1}{16 d}$ and $\delta := \frac{1}{64 d^2}$. Tiling $(\R/\Z)^d$ by $(16 d)^d$ cubes of side $\rho_0$ and taking differences inside a densest cell gives $m(B(\Delta; \rho_0)) \ge (16 d)^{-d}$, while covering $B(\Delta; 2\rho_0)$ by at most $4^d$ translates of $B(\Delta; \rho_0)$ gives $m(B(\Delta; 2\rho_0)) \le 4^d m(B(\Delta; \rho_0))$. Setting $\rho_s := \rho_0 + s\delta$ for $0 \le s \le 4d$, we have $\prod_{s=0}^{4d-1} \frac{m(B(\Delta; \rho_{s+1}))}{m(B(\Delta; \rho_s))} \le 4^d = (\sqrt{2})^{4d}$, so some index $s$ yields $\rho = \rho_s \in [\frac{1}{16 d}, \frac{1}{8 d}]$ with $m(B(\Delta; \rho + \delta)) \le \sqrt{2}\, m(B)$.

Let $F_L(t) := \bigl(\frac{\sin(Lt/2)}{L\sin(t/2)}\bigr)^2$ be the peak-$1$ Fej\'er kernel with $L := 256 d^2$ (so $L\delta = 4$) and $p := d\lceil \log_2(16 d) \rceil + 4 \le 10 d^2$, and define the normalized power kernel $J_{L, p} := F_L^p / I_{L, p}$ ($I_{L, p} := \int_{-\pi}^{\pi} F_L(t)^p\,\frac{dt}{2\pi}$) of degree $N := p(L - 1) < 2560 d^4$. For $|t| \le (L\sqrt{p})^{-1}$, writing $u := L|t|/2 \le (2\sqrt{p})^{-1}$ gives $\frac{\sin(Lt/2)}{L\sin(t/2)} \ge \frac{\sin u}{u} \ge 1 - \frac{u^2}{6} \ge 1 - \frac{1}{24p}$, so $F_L(t)^p \ge (1 - \frac{1}{24p})^{2p} \ge \frac{11}{12} > \frac{1}{2}$ and hence $I_{L, p} \ge \frac{1}{2\pi L\sqrt{p}}$. On $\pi\delta \le |t| \le \pi$, $|\sin(t/2)| \ge |t|/\pi \ge \delta$ gives $F_L(t) \le (L\delta)^{-2} = \frac{1}{16}$. Using $2\pi L\sqrt{p} \le 512\pi\sqrt{10}\,d^3 < 2^{13} d^3$ and $(16d)^{3d} \ge 4096 d^3$, we obtain for all $d \ge 1$:
\[
\int_{|t| \ge \pi\delta} J_{L, p}(t)\,\frac{dt}{2\pi} \;\le\; 2\pi L\sqrt{p}\, 16^{-p} \;<\; \frac{2^{13} d^3}{2^{16}(16 d)^{4d}} \;\le\; \frac{1}{32768(16 d)^d} \;<\; \min\!\Bigl(\frac{1}{20 d},\; \frac{m(B)}{10000}\Bigr).
\]
Set $\psi := (1 - \frac{1}{20 d})^{-1}\bigl(\mathbf{1}_{\{|t| \le 2\pi(\rho + \delta/2)\}} * J_{L, p}\bigr)$ and $W_0(\theta) := \prod_{i=1}^d \psi(n_i \theta)$, $\widetilde{W} := m(B)^{-1} W_0$. For $\theta \in B$, each coordinate has $|n_i\theta| \le 2\pi\rho$, so $\psi(n_i\theta) \ge 1$ and $\widetilde{W} \ge m(B)^{-1}\mathbf{1}_B$. Everywhere on $\T$ we have $\psi \le (1 - \frac{1}{20 d})^{-1}$, so $W_0 \le (1 - \frac{1}{20 d})^{-d} < 1.1$; outside $B(\Delta; \rho + \delta)$, at least one coordinate satisfies $2\pi(\rho + \delta) \le |n_i\theta| \le \pi$, giving $\psi(n_i\theta) < \frac{20}{19}\frac{m(B)}{10000}$ and $W_0(\theta) < \frac{1.1}{10000} m(B) < 10^{-3} m(B)$. Integrating over $B(\Delta; \rho + \delta)$ and its complement yields $\|\widetilde{W}\|_1 \le 1.1\sqrt{2} + 10^{-3} < 2$. Moreover, $\operatorname{supp}(\widehat{\widetilde{W}}) \cap \Z_{> 0} \subset \mathcal{S}_+(n, N)$, which meets at most $D(d, N) \le d(2 + \log_2 3 + \frac{1}{2}\log_2 d + \log_2(2560 d^4)) \le 16 d\log_2(2d) = D_{\mathrm{eff}}$ dyadic blocks by Lemma~\ref{lem:hadamard-sparsity}.

For~(ii), let $V_N := 2 K_{2N} - K_N$ be the de la Vall\'ee Poussin kernel (built from the $L^1$-normalized Fej\'er kernel $K_N = N F_N$), and set $\Psi_0 := V_2 - 1$ and $\Psi_j := V_{2^{j+1}} - V_{2^j}$ ($j \ge 1$). We verify $\|\Psi_j * u_r\|_\infty \le 116 M_{\B}$ for every $j \ge 0$. For $j = 0$, Cauchy's integral formula on $F_r(z) := F(rz)$ ($\|F_r\|_{\B} \le M_{\B}$, so $|n a_n| \le \min_{\rho \in (0,1)} \frac{M_{\B}}{(1-\rho^2)\rho^{n-1}}$) gives $|a_1| \le M_{\B}$, $|a_2| \le \frac{3\sqrt{3}}{4} M_{\B}$, and $|a_3| \le \frac{4}{3} M_{\B}$, whence $\|\Psi_0 * u_r\|_\infty \le |a_1| + |a_2| + \frac{1}{2}|a_3| < 3 M_{\B}$. For $j \ge 1$, set $\rho_j := 1 - 2^{-(j+2)} \in [\frac{7}{8}, 1)$ and $q_j(\theta) := \sum_{n=2^j}^{2^{j+2}} \frac{\widehat{\Psi_j}(n)}{n \rho_j^n} e^{in\theta}$. Note that $\widehat{q_j}(2^j) = \widehat{q_j}(2^{j+2}) = 0$, $0 \le \widehat{\Psi_j}(n) \le 1$, $|\widehat{\Psi_j}(n) - \widehat{\Psi_j}(n-1)| \le 2^{-j}$, and $\rho_j^{-n} \le (1 - 2^{-(j+2)})^{-2^{j+2}} \le (8/7)^8 < 3 < e^2$ for $n \le 2^{j+2}$ (since $2^{j+2} \ge 8$ for $j \ge 1$). On the $3\cdot 2^j$ indices $2^j < n \le 2^{j+2}$, we have $0 \le |\widehat{q_j}(n)| \le e^2 2^{-j}$ and
\[
|\widehat{q_j}(n) - \widehat{q_j}(n-1)| \;\le\; \frac{|\widehat{\Psi_j}(n) - \widehat{\Psi_j}(n-1)|}{n \rho_j^n} + \frac{|n(1 - \rho_j) - 1|}{n(n-1)\rho_j^n} \;\le\; e^2 2^{-2j} + \frac{3}{4} e^2 2^{-2j} \;<\; 2 e^2 2^{-2j},
\]
since $n(1 - \rho_j) \in (\frac{1}{4}, 1]$ and $n(n-1) > 2^{2j}$. Because $|e^{i\theta} - 1| = 2|\sin(\theta/2)| \ge \frac{2}{\pi}|\theta|$ on $[-\pi, \pi]$, we have $\int_{\T} (1 + 2^{2j}|e^{i\theta} - 1|^2)^{-1}\,dm(\theta) \le \frac{1}{2\pi}\int_{\R} (1 + \frac{4}{\pi^2}2^{2j}\theta^2)^{-1}\,d\theta = \frac{\pi}{4} 2^{-j} < 2^{-j}$. Cauchy--Schwarz and Parseval therefore give
\[
\|q_j\|_{L^1(\T)}^2 \;\le\; 2^{-j}\left(\sum_{n=2^j+1}^{2^{j+2}-1} |\widehat{q_j}(n)|^2 + 2^{2j}\sum_{n=2^j+1}^{2^{j+2}} |\widehat{q_j}(n) - \widehat{q_j}(n-1)|^2\right) \;\le\; 2^{-j}\bigl(3 e^4 + 12 e^4\bigr) 2^{-j} \;=\; 15 e^4 2^{-2j},
\]
so $\|q_j\|_{L^1(\T)} \le \sqrt{15}\,e^2 2^{-j} < 29 \cdot 2^{-j}$. Writing $\Psi_j * u_r = \operatorname{Re}\bigl(q_j * (r\rho_j e^{i\theta} F'_{r\rho_j})\bigr)$ and applying $|F'(z)| \le M_{\B}/(1 - |z|^2)$ yields $\|\Psi_j * u_r\|_\infty \le \|q_j\|_1 \frac{M_{\B}}{1 - \rho_j^2} \le 29 \cdot 2^{-j} \cdot 2^{j+2} M_{\B} = 116 M_{\B}$ for every $j \ge 0$.

Now expand $\widetilde{W} * u_r - \widehat{\widetilde{W}}(0) = \sum_{j \in \mathcal{J}} f_j$, where $f_j := \widetilde{W} * \Psi_j * u_r$ is real-valued with $\|f_j\|_\infty \le \|\widetilde{W}\|_1 \|\Psi_j * u_r\|_\infty \le 232 M_{\B} = A$, and because each dyadic block of $\widetilde{W}$ overlaps at most two kernels $\Psi_j$, the active index set $\mathcal{J}$ satisfies $|\mathcal{J}| \le 2 D_{\mathrm{eff}}$. Partition $\mathcal{J} = \bigsqcup_{a=0}^3 \mathcal{J}_a$ by congruence $j \equiv a \pmod{4}$. Each $f_j$ has Fourier support in $\pm[2^j, 2^{j+2})$. For any distinct $j_1 < \dots < j_r$ in $\mathcal{J}_a$, the top frequency exceeds $2^{j_r}$ while all lower terms sum in magnitude to at most $\sum_{i \ge 1} 2^{j_r - 4i + 2} = \frac{4}{15} 2^{j_r} < 2^{j_r}$; hence no nonempty subset product has a constant term, and $\int_{\T} \prod_{j \in \mathcal{J}_a}(1 + t f_j)\, dm = 1$. Using $e^{x - x^2} \le 1 + x$ (valid for $|x| \le \frac{1}{2}$) when $|t| \le \frac{1}{2A}$ yields
\[
\int_{\T} \exp\!\Bigl(t\sum_{j \in \mathcal{J}_a} f_j\Bigr)\, dm \;\le\; \exp\bigl(t^2 A^2 |\mathcal{J}_a|\bigr),
\]
while for $|t| > \frac{1}{2A}$ the trivial bound $t\sum_{j \in \mathcal{J}_a} f_j \le |t| A |\mathcal{J}_a| < 2 t^2 A^2 |\mathcal{J}_a|$ gives $\exp(2 t^2 A^2 |\mathcal{J}_a|)$. Applying H\"older's inequality over $a = 0, 1, 2, 3$ (with exponent $4$) gives
\[
\int_{\T} \exp\!\Bigl(t\bigl(\widetilde{W} * u_r - \widehat{\widetilde{W}}(0)\bigr)\Bigr)\, dm \;\le\; \prod_{a=0}^{3} \exp\bigl(8 t^2 A^2 |\mathcal{J}_a|\bigr) \;=\; \exp\bigl(8 t^2 A^2 |\mathcal{J}|\bigr) \;\le\; \exp\bigl(16 t^2 A^2 D_{\mathrm{eff}}\bigr)
\]
for every $t \in \R$. Since $Y_B \le \widetilde{W} * u_r$ pointwise and $\widehat{\widetilde{W}}(0) = \|\widetilde{W}\|_1 < 2$, Markov's inequality at $t = \tau / (32 A^2 D_{\mathrm{eff}})$ gives $m(\{Y_B > 2 + \tau\}) \le \exp(-\tau^2 / (64 A^2 D_{\mathrm{eff}}))$.
\end{proof}

\begin{lemma}[Weighted Rudin--Chang inequality]\label{lem:weighted-rudin-chang}
Let $f \in L^1(\T)$ satisfy $f \ge 0$ and $\int_{\T} f\, dm = 1$, let $j \ge 0$, and let $h$ be a measurable function supported on $E := \{2^j \le f < 2^{j+1}\}$ with $\Gamma := \int_E \frac{|h|^2}{f}\, dm > 0$. If $\Delta = \{n_1, \dots, n_d\} \subset \{n \in \Z \setminus \{0\} : |\hat{h}(n)| \ge \lambda\}$ is dissociated (meaning $\sum_{i=1}^d \varepsilon_i n_i = 0$ with $\varepsilon_i \in \{-1, 0, 1\}$ implies all $\varepsilon_i = 0$), then
\[
d \;\le\; \frac{32(j + 3)\,\Gamma}{\lambda^2}.
\]
\end{lemma}

\begin{proof}
Set $c_i := \hat{h}(n_i)/|\hat{h}(n_i)|$ ($|c_i| = 1$) and $Z(\theta) := \sum_{i=1}^d c_i e^{i n_i \theta}$. Writing $Z_{\mathrm{re}} := \operatorname{Re} Z$ and $Z_{\mathrm{im}} := \operatorname{Im} Z$, Cauchy--Schwarz yields
\[
d\lambda \;\le\; \sum_{i=1}^{d} |\hat{h}(n_i)| \;=\; \int_E h(\theta)\,\overline{Z(\theta)}\, dm(\theta) \;\le\; \Gamma^{1/2}\left(\int_E f(\theta)\bigl(Z_{\mathrm{re}}(\theta)^2 + Z_{\mathrm{im}}(\theta)^2\bigr)\, dm(\theta)\right)^{1/2}.
\]
Both $Z_{\mathrm{re}}$ and $Z_{\mathrm{im}}$ have the form $Y(\theta) = \sum_{i=1}^d \operatorname{Re}(\alpha_i e^{i n_i \theta})$ with $|\alpha_i| = 1$. For $|t| \le \frac{1}{2}$, dissociation gives $\int_{\T} \prod_{i=1}^d (1 + t\operatorname{Re}(\alpha_i e^{i n_i \theta}))\, dm = 1$, and $e^{u - u^2} \le 1 + u$ ($|u| \le \frac{1}{2}$) gives $\int_{\T} e^{t Y}\, dm \le e^{t^2 d}$, while for $|t| > \frac{1}{2}$ the trivial bound $|t Y| \le |t| d < 2 t^2 d$ gives $\int_{\T} e^{t Y}\, dm \le e^{2 t^2 d}$ for all $t \in \R$. Averaging $t = G/\sqrt{8d}$ against $G \sim \mathcal{N}(0, 1)$ via Tonelli yields
\[
\int_{\T} \exp\!\Bigl(\frac{Y(\theta)^2}{16 d}\Bigr)\, dm(\theta) \;=\; \E_G\!\left[\int_{\T} e^{(G/\sqrt{8d}) Y}\, dm\right] \;\le\; \E_G\bigl[e^{G^2/4}\bigr] \;=\; \sqrt{2}.
\]
Finally, applying the Young inequality $ab \le a\ln a - a + e^b$ ($a \ge 0, b \in \R$) with $a := f\mathbf{1}_E < 2^{j+1}$ and $b := Y^2/(16 d)$ gives
\[
\frac{1}{16 d}\int_E f Y^2\, dm \;\le\; \int_E f\ln(2^{j+1})\, dm + \int_{\T} e^{Y^2/(16 d)}\, dm \;\le\; (j + 1)\ln 2 + \sqrt{2} \;<\; j + 3.
\]
Summing this bound for $Y = Z_{\mathrm{re}}$ and $Y = Z_{\mathrm{im}}$ gives $d^2 \lambda^2 \le 32 d(j + 3)\Gamma$, which rearranges to $d \le 32(j + 3)\Gamma/\lambda^2$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:subcubic-52}]
For every integer $k \ge 2$, every $n \in B_k = [2^k, 2^{k+1})$, and every $r \in I_k := [1 - 2^{-k}, 1 - 2^{-(k+1)}] \subset [\frac{3}{4}, 1)$, setting $x := n(1 - r) \in [\frac{1}{2}, 2]$ and using $\ln r \ge -(1 - r) - (1 - r)^2 \ge -\frac{5}{4}(1 - r)$ on $[\frac{3}{4}, 1)$ gives
\[
|\widehat{g_r}(n)| \;=\; (1 - r^2) n r^n |a_n| \;\ge\; \frac{3}{2}\, x\, e^{-\frac{5}{4}x} |a_n| \;>\; \frac{1}{5}\, |a_n|.
\]
Since $\int_{I_k} \frac{dr}{1 - r^2} \ge \frac{1}{2}\ln 2$ and the intervals $I_k$ are pairwise disjoint in $[\frac{1}{2}, 1)$, summing over $k \ge 2$ yields
\begin{equation}\label{eq:radial-layer-reduction}
\sum_{n=4}^{\infty} |a_n|^q \;\le\; \frac{2\cdot 5^q}{\ln 2}\int_{1/2}^{1} \left(\sum_{n \in \Z} |\widehat{g_r}(n)|^q\right)\frac{dr}{1 - r^2}.
\end{equation}
For each $r \in [\frac{1}{2}, 1)$, partition $\T = U_{-1} \sqcup \bigsqcup_{j=0}^\infty U_j$ with $U_{-1} := \{u_r < 1\}$ and $U_j := \{2^j \le u_r < 2^{j+1}\}$ ($j \ge 0$), and define $h_j := g_r \mathbf{1}_{U_j}$ and $\Gamma_j(r) := \int_{U_j} \frac{|g_r|^2}{u_r}\, dm$.

\emph{Concave shell Green bound.} Fix $j \ge 0$ and apply the polar Laplacian identity $\int_0^R (\int_{\T} \Delta\psi\, dm)\ln(R/r)\, r\, dr = \int_{\T} \psi_R\, dm - \psi(0)$ from Lemma~\ref{lem:green-hardy-stein} to the superharmonic function $\psi_j(z) := \ln(1 + 2^{-j} u(z))$. Since $\Delta\psi_j = -|F'|^2 / (2^j + u)^2$, letting $R \uparrow 1$ gives
\[
\int_0^1 \left(\int_{\T} \frac{|F'_r|^2}{(2^j + u_r)^2}\, dm\right)\ln(1/r)\, r\, dr \;\le\; \psi_j(0) \;=\; \ln(1 + 2^{-j}) \;\le\; 2^{-j}.
\]
On $r \in [\frac{1}{2}, 1)$ we have $1 - r^2 \le 4 r\ln(1/r)$, and on $U_j$ we have $u_r^{-1} < 8\cdot 2^j (2^j + u_r)^{-2}$, so
\begin{equation}\label{eq:shell-green-energy}
\int_{1/2}^{1} \Gamma_j(r)\,\frac{dr}{1 - r^2} \;=\; \int_{1/2}^{1} \left(\int_{U_j} \frac{r^2 (1 - r^2)|F'_r|^2}{u_r}\, dm\right)\, dr \;\le\; 32\cdot 2^j \int_0^1 \left(\int_{\T} \frac{|F'_r|^2}{(2^j + u_r)^2}\, dm\right)\ln(1/r)\, r\, dr \;\le\; 32.
\end{equation}
For $j = -1$, $u_r^{-1} < u_r^{-3/2}$ on $U_{-1}$ and Lemma~\ref{lem:green-hardy-stein}(i) at $\alpha = \frac{1}{2}$ yield $\int_{1/2}^1 \Gamma_{-1}(r)\,\frac{dr}{1 - r^2} \le 16$.

\emph{Shellwise $\ell^q$ estimate.} Fix $r \in [\frac{1}{2}, 1)$, $j \ge 0$, write $h := h_j$ and $\Gamma := \Gamma_j(r) \le M_{\B}^2 2^{-2j}$ (since $|g_r| \le M_{\B}$ and $u_r \ge 2^j$ on $U_j$ with $m(U_j) \le 2^{-j}$ by Markov's inequality), and set $\varepsilon := \frac{2q - 5}{4} \in (0, \frac{1}{4})$. For any $\lambda \in (0, \Gamma^{1/2}]$, let $\Lambda_\lambda^* := \{n \in \Z \setminus \{0\} : |\hat{h}(n)| \ge \lambda\}$; if $\Lambda_\lambda^* \neq \emptyset$, let $\Delta \subset \Lambda_\lambda^*$ be a maximal dissociated subset ($d := |\Delta| \ge 1$) and let $B = B(\Delta; \rho)$ be the regular Bohr set of Lemma~\ref{lem:bohr-subgaussian}. By maximality of $\Delta$, every $n \in \Lambda_\lambda^*$ can be written as $n = \sum_{i=1}^d \varepsilon_i n_i$ with $\varepsilon_i \in \{-1, 0, 1\}$, so for $\theta \in B$ we have $\|n\theta / (2\pi)\|_{\R/\Z} \le d\rho \le \frac{1}{8}$ and hence $\operatorname{Re} e^{-in\theta} \ge \frac{1}{\sqrt{2}}$. Thus $|\widehat{m(B)^{-1}\mathbf{1}_B}(n)| \ge \frac{1}{\sqrt{2}}$ for every $n \in \Lambda_\lambda^*$. Setting $P_B h := m(B)^{-1}(\mathbf{1}_B * h)$, Parseval gives
\[
\frac{1}{2}\,|\Lambda_\lambda^*|\,\lambda^2 \;\le\; \sum_{n \in \Lambda_\lambda^*} |\widehat{P_B h}(n)|^2 \;\le\; \int_{\T} |P_B h(x)|^2\, dm(x).
\]
At every point $x \in \T$, Cauchy--Schwarz yields $|P_B h(x)|^2 \le Y_B(x)\,\bigl(m(B)^{-1}\int_{x+B} |h|^2/u_r\, dm\bigr)$, while $|h| \le M_{\B}$ yields $|P_B h(x)| \le M_{\B}$. Splitting the integral at $Y_B(x) \le 2 + \tau$ versus $Y_B(x) > 2 + \tau$ with $\tau := 8 A \sqrt{D_{\mathrm{eff}} \ln(2 M_{\B}^2/\Gamma)}$ and applying Lemma~\ref{lem:bohr-subgaussian}(ii) ($m(\{Y_B > 2 + \tau\}) \le \Gamma/(2 M_{\B}^2)$) gives
\[
\int_{\T} |P_B h(x)|^2\, dm(x) \;\le\; (2 + \tau)\,\Gamma + M_{\B}^2\cdot\frac{\Gamma}{2 M_{\B}^2} \;=\; \Bigl(\frac{5}{2} + \tau\Bigr)\Gamma.
\]
Since $D_{\mathrm{eff}} = 16 d\log_2(2d) \le C_\varepsilon d^{1 + \varepsilon}$, substituting Lemma~\ref{lem:weighted-rudin-chang} ($d \le 32(j+3)\Gamma/\lambda^2$) yields
\[
|\Lambda_\lambda^*| \;\le\; \frac{C_1 M_{\B}}{\sqrt{\varepsilon}}\,(j + 3)^{\frac{1 + \varepsilon}{2}}\sqrt{\ln(2 M_{\B}^2/\Gamma)}\,\Gamma^{\frac{3 + \varepsilon}{2}}\,\lambda^{-(3 + \varepsilon)} \;=:\; Q\,\lambda^{-(3 + \varepsilon)}.
\]
We also have the Parseval bound $|\Lambda_\lambda^*| \le \|h\|_2^2\,\lambda^{-2} \le 2^{j+1}\Gamma\,\lambda^{-2}$. Balancing the two bounds at the crossover $\lambda_0 := \bigl(Q / (2^{j+1}\Gamma)\bigr)^{1/(1+\varepsilon)}$ in the layer-cake identity $\sum_{n \neq 0} |\hat{h}(n)|^q = q\int_0^{\Gamma^{1/2}} \lambda^{q-1}|\Lambda_\lambda^*|\, d\lambda$ (valid since $|\hat{h}(n)| \le \int |h|\, dm \le \Gamma^{1/2}$ by Cauchy--Schwarz) yields $\sum_{n \neq 0}|\hat{h}(n)|^q \lesssim_q (2^{j+1}\Gamma)\,\lambda_0^{q-2}$. Substituting $\Gamma = M_{\B}^2 2^{-2j} u$ ($u \in (0, 1]$, noting $u^{\alpha}\sqrt{\ln(2\cdot 4^j/u)} \le C_\alpha (j + 1)^{1/2}$ for any $\alpha > 0$) gives net $2^j$-exponent $1 - (q - 2)\frac{2 + \varepsilon}{1 + \varepsilon} = -\frac{q + 1}{2q - 1}(2q - 5) \le -\frac{4}{5}(2q - 5)$ (for $q \in (\frac{5}{2}, 3)$ and $\varepsilon = \frac{2q - 5}{4}$), and hence
\[
\sum_{n \in \Z} |\widehat{h_j}(n)|^q \;\le\; C_q'\, M_{\B}^{2(q - 2)}\,(j + 3)^q\, 2^{-\frac{4}{5}(2q - 5) j}\,\Gamma_j(r)
\]
for every $j \ge 0$ (the $n = 0$ term satisfies $|\widehat{h_j}(0)|^q \le (\|h_j\|_1)^q \le (M_{\B}\cdot 2^{-j})^{q-2}\Gamma_j(r)$). For $j = -1$, since $|h_{-1}| \le M_{\B}$ implies $|\widehat{h_{-1}}(n)| \le \|h_{-1}\|_{L^1} \le M_{\B}$ and $u_r < 1$ on $U_{-1}$ gives $\|h_{-1}\|_2^2 \le \Gamma_{-1}(r)$, Parseval directly yields $\sum_{n \in \Z} |\widehat{h_{-1}}(n)|^q \le \bigl(\sup_n |\widehat{h_{-1}}(n)|\bigr)^{q-2}\|h_{-1}\|_2^2 \le M_{\B}^{q-2}\Gamma_{-1}(r)$.

Finally, since $g_r = \sum_{j = -1}^\infty h_j$, applying Jensen's inequality with weights $w_j := c_0 (j + 3)^{-2}$ ($\sum_{j = -1}^\infty w_j = 1$) gives
\[
\sum_{n \in \Z} |\widehat{g_r}(n)|^q \;\le\; \sum_{j = -1}^{\infty} w_j^{1 - q} \sum_{n \in \Z} |\widehat{h_j}(n)|^q \;\le\; C_q''\, M_{\B}^{2(q - 2)}\left(\Gamma_{-1}(r) + \sum_{j = 0}^{\infty} (j + 3)^{3q - 2}\, 2^{-\frac{4}{5}(2q - 5) j}\,\Gamma_j(r)\right).
\]
Integrating against $\frac{dr}{1 - r^2}$ over $[\frac{1}{2}, 1)$ via Tonelli, substituting~\eqref{eq:shell-green-energy}, and noting that the geometric series in $j$ converges for every $q > \frac{5}{2}$ gives $\sum_{n=4}^\infty |a_n|^q \le C_q''' M_{\B}^{2(q - 2)}$. Adding the three terms $n = 1, 2, 3$ ($|a_n| \le 2$) proves the $\ell^q$ bound, and Hausdorff--Young ($\|\mu * \mu\|_{L^s} \le \|\hat{\mu}^2\|_{\ell^{s'}} = \|\hat{\mu}\|_{\ell^{2s'}}^2$ with $2s' > \frac{5}{2} \iff s < 5$) gives $\mu * \mu, \mu * \tilde{\mu} \in L^s(\T)$ for all $s < 5$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:stopped-martingales-qc2}}\label{subsec:proof-stopped-martingales}

Rescaling $\phi$ by $a^{-1}$, assume without loss of generality that $a = 1$, so $\phi : \{0, \dots, L-1\} \to \{-1, 0, +1\}$. Write $\mathcal{A}_v := \{d \in \{0, \dots, L-1\} : \phi(d) = v\}$ for $v \in \{-1, 0, +1\}$, with $r := |\mathcal{A}_{+1}| = |\mathcal{A}_{-1}| \ge 1$, $p := r/L \in (0, \frac{1}{2}]$, and $p_0 := |\mathcal{A}_0|/L = 1 - 2p \in [0, 1)$. Let $U := \sum_{j=1}^\infty d_j L^{-j}$ denote the uniform point on $[0, 1)$ and $U_{\le N} := \sum_{j=1}^N d_j L^{-j}$ its $N$-digit truncation. Set $\mathcal{G}_m := \sigma(d_1, \dots, d_m)$ and $\mathcal{H}_m := \sigma(X_1, \dots, X_m) \subset \mathcal{G}_m$ (so the walk $Y_m := m_* + S_m$ and stopping time $\tau_0(m_*) := \inf\{k \ge 0 : m_* + S_k = 0\}$ are $\mathcal{H}_m$-measurable). Setting $m_* := \lceil h_0 - 1 \rceil \in \Z_{\ge 1}$, since $S_k \in \Z$ we have $\tau_-(h_0) = \tau_0(m_*)$ pathwise, and for every $n \ge 1$,
\[
\widehat{\mu_{h_0, s}}(n) \;=\; \frac{1}{h_0}\lim_{K \to \infty} \E\bigl[(m_* + S_K + 1 - (m_* - h_0 + 1))\mathbf{1}_{\{\tau_0(m_*) > K\}}\cos(\pi n U)\bigr] \;=\; \frac{m_*}{h_0}\,\widehat{\mu_{m_*}}(n)
\]
(because $\Prob_{m_*}(\tau_0 > K) \to 0$). Meanwhile, on $\{\tau_- < \infty\}$ we have $f_{\tau_-} \in [0, 1]$, so $\|\widehat{\mu_{h_0, \mathrm{ac}}}\|_{\ell^2} \le 1/h_0 < 1$. By Minkowski's inequality in $\ell^{2+\varepsilon}$ and Chebyshev's inequality on $\mu_{h_0, \mathrm{ac}}$ ($N_{\mu_{h_0, \mathrm{ac}}}(t/2) \le 4/t^2$), all upper and lower bounds in Theorem~\ref{thm:stopped-martingales-qc2} for both $\mu_{h_0}$ and $\mu_{h_0, s}$ reduce to proving them for the purely singular measure $\mu_{m_*}$ at integer height $m_* \in \Z_{\ge 1}$ stopped at $0$. Write $S_k^{\mathrm{surv}} := \{\tau_0(m_*) > k\}$ and $\delta_k := \Prob_{m_*}(S_k^{\mathrm{surv}})$ to avoid colliding with the random walk $S_k = \sum_{j=1}^k X_j$.

\medskip
\noindent\emph{Step 1: Pure-exponential upper bound ($\mathcal{M}_{\mu_{m_*}}(\varepsilon) \le \exp(C_0/\varepsilon)$ for $\varepsilon \in (0, 1]$).}
By monotonicity of $\varepsilon \mapsto \mathcal{M}_{\mu_{m_*}}(\varepsilon)$, it suffices to treat $\varepsilon \in (0, \frac{1}{2}]$ and set $q := 2 + \varepsilon \in (2, \frac{5}{2}]$, $q' := q/(q - 1) \in [\frac{5}{3}, 2)$. For $\theta \in \{0, \frac{1}{2}\}$ (encoding even frequencies $n = 2m$ and odd frequencies $n = 2m + 1$ on the half-circle $[0, 1]$), define the shifted $L$-adic discrete Fourier transform on $L^\infty(\mathcal{G}_m)$ by
\[
\widetilde{T}_m^{(\theta)}[g](b) \;:=\; L^{-m}\sum_{j=0}^{L^m - 1} g(j)\, e^{-2\pi i(b + \theta) j / L^m} \quad (0 \le b < L^m), \qquad
\mathcal{I}_{q, m}^{(\theta)}(g) \;:=\; \sum_{b=0}^{L^m - 1} \bigl|\widetilde{T}_m^{(\theta)}[g](b)\bigr|^q,
\]
with $\widetilde{T}_0^{(\theta)}[g](0) = \E[g]$ and $\mathcal{I}_{q, 0}^{(\theta)}(g) = |\E[g]|^q$. Because $\widetilde{T}_m^{(\theta)}[g](b) = \widetilde{T}_m^{(0)}[g_\theta](b)$ where $g_\theta(j) := g(j) e^{-2\pi i\theta j/L^m}$ has $|g_\theta| = |g|$, Riesz--Thorin interpolation on $\Z/L^m\Z$ between $L^1 \to \ell^\infty$ (norm $1$) and $L^2 \to \ell^2$ (Plancherel norm $1$) gives exact constant-$1$ shifted Hausdorff--Young: for $g = c(Y_{s-1})\mathbf{1}_{S_{s-1}^{\mathrm{surv}}}$,
\begin{equation}\label{eq:shifted-hy}
\mathcal{I}_{q, s-1}^{(\theta)}(g) \;\le\; \|g\|_{L^{q'}}^q \;=\; \left(\sum_{h=1}^{\infty} w_s(h)\,|c(h)|^{q'}\right)^{q - 1}, \qquad w_s(h) \;:=\; \Prob_{m_*}(\tau_0 > s - 1,\; Y_{s-1} = h).
\end{equation}

\emph{Level localization.} Write any integer $n \ge 1$ as $n = 2(m + \theta)$ with $\theta \in \{0, \frac{1}{2}\}$, $m \in \Z_{\ge 0}$, and $\xi := m + \theta \ge \frac{1}{2}$. Integrating the martingale differences $\Delta_k := \mathbf{1}_{S_{k-1}^{\mathrm{surv}}} X_k$ against $e^{-2\pi i \xi x}$ on each $L^{-k}$-interval $[j L^{-(k-1)} + d L^{-k},\, j L^{-(k-1)} + (d+1)L^{-k})$ gives $\widehat{\mu_{m_*}}(n) = \frac{1}{m_*}\operatorname{Re}\sum_{k=1}^\infty \widetilde{T}_{k-1}^{(\theta)}[\mathbf{1}_{S_{k-1}^{\mathrm{surv}}}](m \bmod L^{k-1})\, H_k^{\mathrm{half}}(n)$, where the digit-kernel factor is
\[
H_k^{\mathrm{half}}(n) \;:=\; \left(\frac{1}{L}\sum_{d=0}^{L-1} \phi(d)\, e^{-2\pi i \xi d / L^k}\right)\cdot\frac{1 - e^{-2\pi i \xi / L^k}}{2\pi i \xi / L^k}.
\]
Because $\sum_{d=0}^{L-1} \phi(d) = 0$ and $|\phi(d)| \le 1$, we have $|H_k^{\mathrm{half}}(n)| \le \min\bigl(1,\, 2\pi L\xi/L^k,\, L^k/(\pi\xi)\bigr)$. Writing $|H_k^{\mathrm{half}}| = |H_k^{\mathrm{half}}|^{1/4}|H_k^{\mathrm{half}}|^{3/4}$ and applying H\"older's inequality ($q', q$) across $k \ge 1$ (noting $\frac{q'}{4} \ge \frac{3}{8}$ and $\frac{3q}{4} \ge \frac{3}{2}$), let $r_0 \in \Z_{\ge 0}$ satisfy $L^{r_0 - 1} \le \xi < L^{r_0}$; summing $k \ge r_0$ and $1 \le k \le r_0 - 1$ gives $\sum_{k=1}^\infty |H_k^{\mathrm{half}}(n)|^{3/8} \le \frac{(2\pi L)^{3/8} + 1}{1 - 2^{-3/8}} < 14\sqrt{L}$. For fixed $(k, b)$ ($0 \le b < L^{k-1}$), summing over $m = a L^{k-1} + b$ ($a \ge 0$) gives $\sum_{a=0}^\infty |H_k^{\mathrm{half}}(2(a L^{k-1} + b + \theta))|^{3q/4} \le 1 + \sum_{a=1}^\infty (\frac{L}{\pi a})^{3/2} \le 1 + 3 L^{3/2}$. Hence, with $C_{\mathrm{loc}}(L) := (14\sqrt{L})^2(1 + 3 L^{3/2}) \le 10^4 L^3$,
\begin{equation}\label{eq:martingale-fourier-sum}
\sum_{n=1}^{\infty} |\widehat{\mu_{m_*}}(n)|^q \;\le\; \frac{C_{\mathrm{loc}}(L)}{m_*^q}\sum_{\theta \in \{0, 1/2\}}\sum_{k=1}^{\infty} \mathcal{I}_{q, k-1}^{(\theta)}\bigl(\mathbf{1}_{S_{k-1}^{\mathrm{surv}}}\bigr).
\end{equation}

\emph{Two-operator orthogonal peeling on $\mathcal{H}_m$.} For any function $F : \{-1, 0, +1\} \to \R$, direct evaluation on $X \in \{-1, 0, +1\}$ verifies the exact orthogonal expansion
\[
F(X) \;=\; \E[F(X)] + \frac{F(+1) - F(-1)}{2}\,X + \frac{F(+1) + F(-1) - 2 F(0)}{2}\,(X^2 - 2p)
\]
(when $p = \frac{1}{2}$, $X^2 - 2p \equiv 0$ and the last term vanishes). Telescoping $\E[g \mid \mathcal{H}_r] - \E[g \mid \mathcal{H}_{r-1}]$ for any $g \in L^\infty(\mathcal{H}_m)$ gives
\[
g \;=\; \E[g] + \sum_{r=1}^{m} \Bigl((D_r^{(1)} g)\, X_r + (D_r^{(2)} g)\,(X_r^2 - 2p)\Bigr),
\]
where $D_r^{(1)} g := \frac{1}{2}(\E[g \mid \mathcal{H}_{r-1}, X_r = +1] - \E[g \mid \mathcal{H}_{r-1}, X_r = -1])$ and $D_r^{(2)} g := \frac{1}{2}(\E[g \mid \mathcal{H}_{r-1}, X_r = +1] + \E[g \mid \mathcal{H}_{r-1}, X_r = -1] - 2\E[g \mid \mathcal{H}_{r-1}, X_r = 0])$ (with $D_r^{(2)} g := 0$ when $p = \frac{1}{2}$) belong to $L^\infty(\mathcal{H}_{r-1})$. Write $\psi^{(1)}(d) := \phi(d)$ and $\psi^{(2)}(d) := \phi(d)^2 - 2p$ (both zero-mean with $|\psi^{(\alpha)}| \le 1$). For the constant term $\E[g]$, we have $\mathcal{I}_{q, m}^{(0)}(1) = 1$, while for $\theta = \frac{1}{2}$, $|\widetilde{T}_m^{(1/2)}[1](b)| = \frac{2}{L^m |1 - e^{-2\pi i(b+1/2)/L^m}|} \le \frac{1}{2\min(b+1/2,\, L^m - b - 1/2)}$, so $\mathcal{I}_{q, m}^{(1/2)}(1) \le 2\sum_{k=0}^\infty (2k+1)^{-2} = \frac{\pi^2}{4} < 3$. Separating $\E[g]$ via $|u + v|^q \le 2^{q-1}(|u|^q + |v|^q)$ ($2^{q-1} \le 4$) contributes at most $12\,|\E[g]|^q$. For the martingale terms ($b \in \{1, \dots, L^m - 1\}$ if $\theta = 0$, $b \in \{0, \dots, L^m - 1\}$ if $\theta = \frac{1}{2}$), setting $\xi := b + \theta \in [\frac{1}{2}, L^m - \frac{1}{2}]$ and $\xi_{\mathrm{sym}} := \min(\xi, L^m - \xi) \in [\frac{1}{2}, \frac{1}{2} L^m]$, factoring $j = j_{r-1} L^{m-r+1} + d_r L^{m-r} + j_{\mathrm{tail}}$ gives
\[
\widetilde{T}_m^{(\theta)}\bigl[(D_r^{(\alpha)} g)\psi^{(\alpha)}(d_r)\bigr](b) \;=\; \widetilde{T}_{r-1}^{(\theta)}\bigl[D_r^{(\alpha)} g\bigr](b \bmod L^{r-1})\cdot \widetilde{H}_{r, m}^{(\alpha, \theta)}(b),
\]
where
\[
\widetilde{H}_{r, m}^{(\alpha, \theta)}(b) \;:=\; \left(\frac{1}{L}\sum_{d=0}^{L-1}\psi^{(\alpha)}(d)\, e^{-2\pi i \xi d / L^r}\right)\left(\frac{1}{L^{m-r}}\sum_{j=0}^{L^{m-r}-1} e^{-2\pi i \xi j / L^m}\right)
\]
satisfies $|\widetilde{H}_{r, m}^{(\alpha, \theta)}(b)| \le \min\bigl(1,\, 2\pi L \xi_{\mathrm{sym}}/L^r,\, L^r/(2\xi_{\mathrm{sym}})\bigr)$ (since $\xi/L^r \equiv -\xi_{\mathrm{sym}}/L^r \pmod{1}$ when $\xi > \frac{1}{2} L^m$). The identical $\frac{1}{4}$-H\"older split across $(\alpha, r) \in \{1, 2\} \times \{1, \dots, m\}$ ($\sum_{\alpha, r} |\widetilde{H}|^{3/8} \le 28\sqrt{L}$, $\sum_{b \equiv b' \pmod{L^{r-1}}} |\widetilde{H}|^{3q/4} \le 5 L^{3/2}$) yields the peeling inequality (with $C_{\mathrm{peel}}(L) \le 4(28\sqrt{L})^2\cdot 5 L^{3/2} \le 10^5 L^4$):
\begin{equation}\label{eq:peeling-ineq}
\mathcal{I}_{q, m}^{(\theta)}(g) \;\le\; 12\,|\E[g]|^q + C_{\mathrm{peel}}(L)\sum_{r=1}^{m} \Bigl(\mathcal{I}_{q, r-1}^{(\theta)}\bigl(D_r^{(1)} g\bigr) + \mathcal{I}_{q, r-1}^{(\theta)}\bigl(D_r^{(2)} g\bigr)\Bigr).
\end{equation}

\emph{Killed transition operators and $(\ell^1, \mathrm{BV})$ minima contractions.} Let $\pi_N(m) := \Prob_0(S_N = m)$ ($N \ge 0$, $m \in \Z$). Conditioning on the number of nonzero steps shows that staying at $0$ never affects $\tau_0$, so the classical reflection principle yields $P_N(x, y) := \Prob_x(\tau_0 > N, Y_N = y) = \pi_N(y - x) - \pi_N(y + x)$ for all $x, y \ge 1$ ($P_N(0, y) := 0$). On $g = f(Y_m)\mathbf{1}_{S_m^{\mathrm{surv}}}$, the Markov property gives $D_r^{(1)} g = \frac{1}{2}(\mathcal{K}_{m-r}^{\mathrm{lazy}} f)(Y_{r-1})\mathbf{1}_{S_{r-1}^{\mathrm{surv}}}$ and $D_r^{(2)} g = \frac{1}{2}(\mathcal{L}_{m-r}^{\mathrm{lazy}} f)(Y_{r-1})\mathbf{1}_{S_{r-1}^{\mathrm{surv}}}$, where
\[
(\mathcal{K}_N^{\mathrm{lazy}} f)(x) \;:=\; (P_N f)(x+1) - (P_N f)(x-1), \qquad
(\mathcal{L}_N^{\mathrm{lazy}} f)(x) \;:=\; (P_N f)(x+1) + (P_N f)(x-1) - 2(P_N f)(x).
\]
Set $(\Delta_1 g)(m) := g(m) - g(m+1)$, $(\Delta_2 g)(m) := g(m-1) - g(m+1)$, $(\Delta_1^2 g)(m) := g(m-1) - 2g(m) + g(m+1)$, and $\Delta_1^3 := \Delta_1\Delta_1^2$. First consider $p \in (0, \frac{1}{2})$ and define $\|f\|_{\mathrm{BV}_1} := \sum_{h=1}^\infty |f(h) - f(h-1)|$ (with $f(0) := 0$, so $\|f\|_{\ell^\infty} \le \|f\|_{\mathrm{BV}_1}$ and $\|\mathbf{1}\|_{\mathrm{BV}_1} = 1$). The characteristic function $\varphi(\theta) := \E[e^{i\theta X_1}] = 1 - 4p\sin^2(\theta/2)$ satisfies $|\varphi(\theta)| \le e^{-\gamma\theta^2}$ on $[-\pi, \pi]$ with $\gamma := \min\bigl(\frac{4p}{\pi^2}, \frac{2(1-2p)}{\pi^2}\bigr) > 0$. For $N \ge 2$, the Fourier transform of $f_j := \Delta_1^j \pi_N$ is $(1 - e^{i\theta})^j \varphi(\theta)^N$ (up to a shift). Integrating $|\theta|^j e^{-\gamma N\theta^2}$ gives $\|\Delta_1^j \pi_N\|_{\ell^\infty} \le C_0(p)(N+1)^{-(j+1)/2}$ ($j \in \{0, 1, 2\}$), while Cauchy--Schwarz against $(1 + m^2/N)^{-1}$ (sum $\le 5\sqrt{N}$) and Parseval give $\|f_j\|_{\ell^1}^2 \le 5\sqrt{N}\bigl(\|\widehat{f_j}\|_{L^2}^2 + N^{-1}\|(\widehat{f_j})'\|_{L^2}^2\bigr) = O_p(N^{-j})$, hence $\|\Delta_1^j \pi_N\|_{\ell^1} \le C_0(p)(N+1)^{-j/2}$ ($j \in \{1, 2, 3\}$; and trivially for $N \in \{0, 1\}$). Using $\pi_N(-m) = \pi_N(m)$, we immediately obtain the uniform killed bound $P_N(x, y) = \sum_{j=0}^{2y-1}\Delta_1\pi_N(x - y + j) \le 2 C_0(p)\min(x, y)/(N+1)$ (by symmetry in $x, y$), and the direct representations
\[
(\mathcal{K}_N^{\mathrm{lazy}} f)(x) \;=\; \sum_{y=1}^{\infty} f(y)\bigl(\Delta_2\pi_N(y-x) + \Delta_2\pi_N(y+x)\bigr), \quad
(\mathcal{L}_N^{\mathrm{lazy}} f)(x) \;=\; \sum_{y=1}^{\infty} f(y)\bigl(\Delta_1^2\pi_N(y-x) - \Delta_1^2\pi_N(y+x)\bigr).
\]
Writing $\Delta_2 g(m) = (g(m-1) + g(m)) - (g(m) + g(m+1))$ and $\Delta_1^2 g(m) = \Delta_1 g(m-1) - \Delta_1 g(m)$ and applying exact step-$1$ summation by parts $\sum_{y=1}^\infty f(y)(u_{y-1} - u_y) = \sum_{y=1}^\infty (f(y) - f(y-1)) u_{y-1}$ yields
\begin{align}
(\mathcal{K}_N^{\mathrm{lazy}} f)(x) &\;=\; \sum_{y=1}^{\infty} \bigl(f(y) - f(y-1)\bigr)\bigl(\pi_N(y-1-x) + \pi_N(y-x) + \pi_N(y-1+x) + \pi_N(y+x)\bigr), \label{eq:sbp-K}\\
(\mathcal{L}_N^{\mathrm{lazy}} f)(x) &\;=\; \sum_{y=1}^{\infty} \bigl(f(y) - f(y-1)\bigr)\bigl(\Delta_1\pi_N(y-1-x) - \Delta_1\pi_N(y-1+x)\bigr). \label{eq:sbp-L}
\end{align}
Reading the $\ell^1$-in-$x$ and $\mathrm{BV}_1$-in-$x$ norms directly from the direct kernels and from~\eqref{eq:sbp-K}--\eqref{eq:sbp-L} via the $\|\Delta_1^j\pi_N\|_{\ell^\infty, \ell^1}$ bounds yields, with $C_*(p) := 12 C_0(p)$ and $\mathcal{T}_N^{(1)} := \mathcal{K}_N^{\mathrm{lazy}}$, $\mathcal{T}_N^{(2)} := \mathcal{L}_N^{\mathrm{lazy}}$, the four-entry minima contraction
\begin{align}
\|\mathcal{T}_N^{(\alpha)} f\|_{\ell^1} &\;\le\; C_*(p)\,\min\!\Bigl((N + 1)^{-1/2}\|f\|_{\ell^1},\; \|f\|_{\mathrm{BV}_1}\Bigr), \label{eq:minima-l1}\\
\|\mathcal{T}_N^{(\alpha)} f\|_{\mathrm{BV}_1} &\;\le\; C_*(p)\,\min\!\Bigl((N + 1)^{-1}\|f\|_{\ell^1},\; (N + 1)^{-1/2}\|f\|_{\mathrm{BV}_1}\Bigr) \label{eq:minima-bv}
\end{align}
for both $\alpha \in \{1, 2\}$ and all $N \ge 0$. When $p = \frac{1}{2}$, only $\mathcal{T}_N^{(1)} = \mathcal{K}_N$ appears (no $\mathcal{L}_N$), and $\pi_N$ is the ordinary simple symmetric random walk kernel $p_N$ satisfying $Q_N := \max_m p_N(m) \le (N+1)^{-1/2}$, $\|\Delta_2 p_N\|_{\ell^1} = 2 Q_N$, $\|\Delta_2 p_N\|_{\ell^\infty} \le 4/(N+1)$, and unimodality of $\Delta_2 p_N$ on $m \ge 1$ giving $\|\Delta_2 p_N(\cdot - 2) - \Delta_2 p_N\|_{\ell^1} = 4\|\Delta_2 p_N\|_{\ell^\infty} \le 16/(N+1)$; defining $\|f\|_{\mathrm{BV}_2} := |f(1)| + |f(2)| + \sum_{h=1}^\infty |f(h+2) - f(h)|$ and applying step-$2$ summation by parts $(\mathcal{K}_N f)(x) = 2 f(1) p_N(x) + f(2)(p_N(x-1) + p_N(x+1)) + \sum_{y=1}^\infty (f(y+2) - f(y))(p_N(y-x+1) + p_N(y+x+1))$ yields the exact same four-entry contraction~\eqref{eq:minima-l1}--\eqref{eq:minima-bv} in $(\ell^1, \mathrm{BV}_2)$ with $C_*(\frac{1}{2}) = 48$ and $C_0(\frac{1}{2}) = 2$.

\emph{Depth-$d$ unrolling and $K_\varepsilon$ operator iteration.} Fix $d := \lfloor \frac{3}{2\varepsilon} \rfloor + 1 \ge 4$ (so $\frac{3}{2\varepsilon} < d \le \frac{2}{\varepsilon}$ and $d - 1 \le \frac{3}{2\varepsilon}$). Applying~\eqref{eq:martingale-fourier-sum} and iterating~\eqref{eq:peeling-ineq} $d$ times yields
\begin{align*}
\mathcal{M}_{\mu_{m_*}}(\varepsilon) \;\le\; \frac{C_{\mathrm{loc}}(L)}{m_*^q}\sum_{\theta \in \{0, 1/2\}}\!\biggl[12\sum_{k=0}^{\infty} \delta_k^q
&+ 12\sum_{j=1}^{d-1} C_{\mathrm{peel}}^j\sum_{\boldsymbol{\alpha} \in \{1, 2\}^j}\sum_{s=1}^{\infty}\sum_{\mathbf{N} \in \Z_{\ge 0}^j} |\E[c_{j; \boldsymbol{\alpha}, s, \mathbf{N}}]|^q \\
&+ C_{\mathrm{peel}}^d\sum_{\boldsymbol{\alpha} \in \{1, 2\}^d}\sum_{s=1}^{\infty}\sum_{\mathbf{N} \in \Z_{\ge 0}^d} \mathcal{I}_{q, s-1}^{(\theta)}(c_{d; \boldsymbol{\alpha}, s, \mathbf{N}})\biggr],
\end{align*}
where $c_{1; (\alpha_1), N_1} := \frac{1}{2}\mathcal{T}_{N_1}^{(\alpha_1)}\mathbf{1}$, $c_{i; \boldsymbol{\alpha}, \mathbf{N}} := \frac{1}{2}\mathcal{T}_{N_i}^{(\alpha_i)} c_{i-1}$ (evaluated at $Y_{s-1}$ on $S_{s-1}^{\mathrm{surv}}$). By induction on $j$ using~\eqref{eq:minima-l1}--\eqref{eq:minima-bv} (writing $\|\cdot\|_{\mathrm{BV}}$ for $\|\cdot\|_{\mathrm{BV}_1}$ if $p < \frac{1}{2}$ and $\|\cdot\|_{\mathrm{BV}_2}$ if $p = \frac{1}{2}$, noting $\|\mathbf{1}\|_{\mathrm{BV}} \le 2$ and $\|f\|_{\ell^\infty} \le \|f\|_{\mathrm{BV}}$), every branch obeys
\begin{equation}\label{eq:cj-chain}
\|c_j\|_{\ell^1} \;\le\; \widetilde{A}_j, \qquad \|c_j\|_{\mathrm{BV}} \;\le\; \frac{\widetilde{A}_j}{\sqrt{N_j + 1}}, \qquad \widetilde{A}_j \;:=\; \bigl(4 C_*(p)\bigr)^j \prod_{i=2}^{j} \frac{1}{\max\bigl(\sqrt{N_i + 1},\, \sqrt{N_{i-1} + 1}\bigr)}.
\end{equation}
For the weights $w_s(h) = \pi_{s-1}(h - m_*) - \pi_{s-1}(h + m_*)$ in~\eqref{eq:shifted-hy}, telescoping yields $\|w_s\|_{\ell^1} = \delta_{s-1} = \sum_{u=1-m_*}^{m_*} \pi_{s-1}(u) \le 2 C_0(p) m_* / \sqrt{s}$ and $\|w_s\|_{\ell^\infty} \le 2 C_0(p) m_* / s$. Define the positive kernel operator
\[
(K_\varepsilon f)(m) \;:=\; \sum_{n=1}^{\infty} \max(m, n)^{-(1 + \varepsilon/2)} f(n) \qquad (m \ge 1).
\]
For any $\alpha \in [0, \frac{3}{4}]$, splitting $n \le m$ versus $n > m$ gives $(K_\varepsilon[n^{-\alpha}])(m) \le \bigl(\frac{1}{1-\alpha} + \frac{1}{\alpha + \varepsilon/2}\bigr) m^{-(\alpha + \varepsilon/2)}$; inducting $s = 1, \dots, t$ ($t \le \frac{3}{2\varepsilon}$, $\alpha_{s-1} := \frac{(s-1)\varepsilon}{2} \le \frac{3}{4}$) yields $\frac{1}{1-\alpha_{s-1}} + \frac{1}{\alpha_{s-1} + \varepsilon/2} \le 4 + \frac{2}{s\varepsilon} \le \frac{8}{s\varepsilon}$, and therefore
\begin{equation}\label{eq:Keps-iter}
\bigl(K_\varepsilon^t \mathbf{1}\bigr)(m) \;\le\; \frac{1}{t!}\left(\frac{8}{\varepsilon}\right)^t m^{-t\varepsilon/2} \qquad \Bigl(1 \le t \le \frac{3}{2\varepsilon},\; m \ge 1\Bigr).
\end{equation}
Now bound the three pieces of $\mathcal{M}_{\mu_{m_*}}(\varepsilon)$ by setting $M_0 := s \ge 1$ and $M_k := N_{j+1-k} + 1 \ge 1$ ($1 \le k \le j$):
\begin{itemize}
\item \emph{Base ($j = 0$):} $m_*^{-q}\sum_{k=0}^\infty \delta_k^q \le (2 C_0(p))^q\sum_{k=0}^\infty (k+1)^{-(1+\varepsilon/2)} \le C'(p)/\varepsilon$.
\item \emph{Intermediate ($1 \le j \le d - 1$):} By $|\E[c_j]| \le \min(\|w_s\|_{\ell^\infty}\|c_j\|_{\ell^1},\, \|w_s\|_{\ell^1}\|c_j\|_{\ell^\infty})$ and~\eqref{eq:cj-chain}, $m_*^{-1}|\E[c_j]| \le 2 C_0(p) M_0^{-1/2}\max(M_0, M_1)^{-1/2}\widetilde{A}_j$. Raising to $q = 2 + \varepsilon$, summing over $M_j, \dots, M_1 \ge 1$ via~\eqref{eq:Keps-iter} ($j \le d - 1 \le \frac{3}{2\varepsilon}$), and summing over $M_0 \ge 1$ (since $\sum_{M_0=1}^\infty M_0^{-(1 + (j+1)\varepsilon/2)} \le \frac{8}{(j+1)\varepsilon}$) gives at most $\frac{C_2^{j+1}}{(j+1)!}\varepsilon^{-(j+1)}$ (absorbing the $2^j$ branch factor into $C_2$); summing $1 \le j \le d - 1$ yields $\le \exp(C_2/\varepsilon)$.
\item \emph{Terminal ($j = d$):} By~\eqref{eq:shifted-hy}, pulling out $|c_d(h)|^{q'-1} \le \|c_d\|_{\ell^\infty}^{q'-1}$ (using $(q'-1)(q-1) = 1$) and applying~\eqref{eq:cj-chain} gives
\[
\frac{1}{m_*^q}\,\mathcal{I}_{q, s-1}^{(\theta)}(c_d) \;\le\; \frac{\|c_d\|_{\ell^\infty}}{m_*^q}\min\bigl(\|w_s\|_{\ell^\infty}\|c_d\|_{\ell^1},\, \|w_s\|_{\ell^1}\|c_d\|_{\ell^\infty}\bigr)^{q-1} \;\le\; \bigl(2 C_0(p)\bigr)^q \widetilde{A}_d^q\, M_1^{-1/2}\, s^{-\frac{1+\varepsilon}{2}}\max(s, M_1)^{-\frac{1+\varepsilon}{2}}.
\]
Summing $s^{-\frac{1+\varepsilon}{2}}\max(s, M_1)^{-\frac{1+\varepsilon}{2}}$ over $s \ge 1$ (splitting $s \le M_1$ and $s > M_1$) yields $\le \frac{5}{\varepsilon} M_1^{-\varepsilon}$. Summing $\widetilde{A}_d^q$ over $M_d, \dots, M_2 \ge 1$ via~\eqref{eq:Keps-iter} ($d - 1 \le \frac{3}{2\varepsilon}$) produces $\frac{1}{(d-1)!}(\frac{8}{\varepsilon})^{d-1} M_1^{-(d-1)\varepsilon/2}$. Multiplying by $M_1^{-\frac{1}{2}-\varepsilon}$ and summing over $M_1 \ge 1$ (using $d > \frac{3}{2\varepsilon} \implies \frac{1}{2} + \frac{(d+1)\varepsilon}{2} > \frac{5}{4}$) gives at most $\frac{C_3^d}{(d-1)!\,\varepsilon^d} \le \exp(C_0'/\varepsilon)$ because $(d-1)! \ge (d/e)^d/d$ and $d\varepsilon > \frac{3}{2}$ cancels $\varepsilon^{-d}$.
\end{itemize}
Combining all three pieces proves $\mathcal{M}_{\mu_{m_*}}(\varepsilon) \le \exp(C_0(L, p)/\varepsilon)$ for all $\varepsilon \in (0, 1]$, and hence $q_c(\nu) = 2$. On each dyadic amplitude shell $E_k^{\mathrm{amp}} := \sum_{2^{-(k+1)} < |\hat{\nu}(n)| \le 2^{-k}} |\hat{\nu}(n)|^2$ ($k \ge 0$), Markov's inequality at $\varepsilon = \min\bigl(1, \sqrt{C_0/((k+1)\ln 2)}\bigr)$ gives $E_k^{\mathrm{amp}} \le 2^{(k+1)\varepsilon} \mathcal{M}_\nu(\varepsilon) \le \exp\bigl(2\sqrt{C_0\ln 2}\,\sqrt{k+1} + C_0\bigr)$. Summing $E_k^{\mathrm{amp}}$ over $0 \le k \le \lceil\log_2(1/t)\rceil$ yields $N_\nu(t) \le t^{-2}\exp(C_1\sqrt{u})$, while on shell $E_k^{\mathrm{amp}}$ we have $\sqrt{\ln(e + 1/|\hat{\nu}(n)|)} \ge \sqrt{k\ln 2} \ge \sqrt{\ln 2}(\sqrt{k+1} - 1)$, so for every $A > 2\sqrt{C_0}$ the stretched-exponential series converges, proving $A_c^{\mathrm{str}}(\nu) \le 2\sqrt{C_0} < \infty$.

\medskip
\noindent\emph{Step 2: Matching pure-exponential lower bound ($\mathcal{M}_\nu(\varepsilon) \ge c'_0\exp(c_0/\varepsilon)$).}
Since $\phi$ is nonzero, real, and zero-mean, its finite Fourier transform $\widehat{\phi}(m) := \frac{1}{L}\sum_{d=0}^{L-1} \phi(d) e^{-2\pi i m d / L}$ vanishes at $m = 0$ and obeys $\widehat{\phi}(L - m) = \overline{\widehat{\phi}(m)}$, so there exists $m_0 \in \{1, \dots, \lfloor L/2 \rfloor\}$ with $\tilde{\kappa}_0 := e^{i\pi m_0(L-1)/L}\widehat{\phi}(m_0) \neq 0$. For $\alpha \in \R$ and $v \in \{-1, 0, +1\}$ (with $\mathcal{A}_v \neq \emptyset$), define the centered digit character average
\[
\tilde{g}_\phi(\alpha, v) \;:=\; \frac{e^{i\pi\alpha(L-1)}}{|\mathcal{A}_v|}\sum_{d \in \mathcal{A}_v} e^{-2\pi i \alpha d},
\]
so $|\tilde{g}_\phi| \le 1$, $|1 - \tilde{g}_\phi(\alpha, v)| \le 2\pi L|\alpha|$, and $\E[\tilde{g}_\phi(\alpha, X)] = \frac{\sin(\pi\alpha L)}{L\sin(\pi\alpha)} \in \R$ (even when $\phi$ is non-palindromic), whose telescoping product yields $\widetilde{R}_\phi := \prod_{s=2}^\infty \E[\tilde{g}_\phi(m_0/L^s, X)] = \frac{\sin(\pi m_0/L)}{\pi m_0/L} \in [\frac{2}{\pi}, 1)$.

\emph{One-step oscillation bounds and reflection commutation.} For any $G : \Z_{\ge 1} \to \C$ with $G(1) = 0$ (putting $G(0) := 0$), define $\|G\|_{\mathrm{osc}, 1} := \sup_{y \ge 1} |G(y+1) - G(y)|$. When $p \in (0, \frac{1}{2})$, local Fourier expansion of $\pi_N(z) = \int_{-\pi}^\pi \varphi(\theta)^N \cos(z\theta)\,\frac{d\theta}{2\pi}$ (splitting at $|\theta| = N^{-2/5}$) gives $\pi_N(z) = (4\pi p N)^{-1/2}(1 + O_p((z^2 + 1)/N))$ for $|z| \le N^{1/4}$, $N \ge 100$. Reading~\eqref{eq:sbp-K}--\eqref{eq:sbp-L} (noting $G(1) - G(0) = 0$):
\begin{itemize}
\item on a constant $A$, $(\mathcal{K}_N^{\mathrm{lazy}} A)(z) = A\bigl(\pi_N(z-1) + 2\pi_N(z) + \pi_N(z+1)\bigr) = \frac{2 A}{\sqrt{\pi p N}}\bigl(1 + O_p(\frac{z^2+1}{N})\bigr)$ and $\|\mathcal{K}_N^{\mathrm{lazy}} A\|_{\mathrm{osc}, 1} \le 4 C_0(p)|A|/(N+1)$, while $|(\mathcal{L}_N^{\mathrm{lazy}} A)(z)| \le 2 C_0(p)|A|/(N+1)$ and $\|\mathcal{L}_N^{\mathrm{lazy}} A\|_{\mathrm{osc}, 1} \le 4 C_0(p)|A|/(N+1)^{3/2}$;
\item on $G$ with $G(1) = 0$, $|(\mathcal{K}_N^{\mathrm{lazy}} G)(x)| \le 4\|G\|_{\mathrm{osc}, 1}$ and $|(\mathcal{L}_N^{\mathrm{lazy}} G)(x)| \le 2 C_0(p)(N+1)^{-1/2}\|G\|_{\mathrm{osc}, 1}$, while $\|\mathcal{K}_N^{\mathrm{lazy}} G\|_{\mathrm{osc}, 1} \le 4 C_0(p)(N+1)^{-1/2}\|G\|_{\mathrm{osc}, 1}$ and $\|\mathcal{L}_N^{\mathrm{lazy}} G\|_{\mathrm{osc}, 1} \le 2 C_0(p)(N+1)^{-1}\|G\|_{\mathrm{osc}, 1}$.
\end{itemize}
When $p = \frac{1}{2}$, $\mathcal{L}_N$ is absent, $(\mathcal{K}_N A)(z) = 2A(p_N(z) + p_{N+1}(z)) = 2A\sqrt{\frac{2}{\pi N}}(1 + O(\frac{z^2+1}{N}))$, $\|\mathcal{K}_N A\|_{\mathrm{osc}, 1} \le 8|A|/N$, $|(\mathcal{K}_N G)(x)| \le 5\|G\|_{\mathrm{osc}, 1}$, and differencing $(\mathcal{K}_N G)(x+1) - (\mathcal{K}_N G)(x)$ yields $\|\mathcal{K}_N G\|_{\mathrm{osc}, 1} \le \frac{4}{\sqrt{N}}\|G\|_{\mathrm{osc}, 1}$. For all $p \in (0, \frac{1}{2}]$, symmetry $\pi_r(-u) = \pi_r(u)$ and the semigroup law $\pi_r * \pi_{N'} = \pi_{N'+r}$ imply the exact reflection-commutation identity $\E[(\mathcal{T}_{N'}^{(\alpha)} f)(z + \widetilde{S}_r)] = (\mathcal{T}_{N'+r}^{(\alpha)} f)(z)$ for every $z \in \Z$, $r \ge 0$, and $\alpha \in \{1, 2\}$ (where $\widetilde{S}_r$ is an independent $r$-step walk).

\emph{Backward induction for $I_{\mathrm{even}}(\mathbf{N})$.} For any depth $d \ge 1$ and integer tuple $\mathbf{N} = (N_0, \dots, N_{d-1})$ obeying $N_0 \ge N_{\min}$ and $R_0 N_{k-1} \le N_k \le L^{N_{k-1}/2}$ ($1 \le k \le d - 1$, with constants $R_0(L, \phi) \ge 10^8$ and $N_{\min}(L, \phi, m_*) \ge 10^8$ fixed below independently of $d$), define $t_1 := N_0$, $t_{k+1} := t_k + 1 + N_k$, and $n(\mathbf{N}) := m_0 \sum_{k=1}^d L^{t_k}$. Consider the even and odd complex Fourier integrals
\[
I_{\mathrm{even}}(\mathbf{N}) \;:=\; \frac{1}{m_*}\lim_{K \to \infty}\int_0^1 f_K(x)\,e^{-2\pi i n(\mathbf{N}) x}\,dx, \qquad
I_{\mathrm{odd}}(\mathbf{N}) \;:=\; \frac{1}{m_*}\lim_{K \to \infty}\int_0^1 f_K(x)\,e^{-2\pi i (n(\mathbf{N}) - \frac{1}{2}) x}\,dx,
\]
so $\widehat{\mu_{m_*}}(2 n(\mathbf{N})) = \operatorname{Re} I_{\mathrm{even}}(\mathbf{N})$ and $\widehat{\mu_{m_*}}(2 n(\mathbf{N}) - 1) = \operatorname{Re} I_{\mathrm{odd}}(\mathbf{N})$. Factoring $e^{-2\pi i n(\mathbf{N}) U} = \prod_{r=1}^\infty e^{-2\pi i n(\mathbf{N}) d_r L^{-r}}$ and writing $n(\mathbf{N}) L^{-r} = m_r + \beta_r$ ($m_r \in \Z$, $\beta_r \in [0, 1)$), conditioning each digit $d_r$ on $X_r$ replaces $e^{-2\pi i \beta_r d_r}$ by $e^{-i\pi \beta_r (L - 1)}\tilde{g}_\phi(\beta_r, X_r)$. Since $\sum_{r=1}^K \beta_r(L - 1) = n(\mathbf{N})(1 - L^{-K}) - (L - 1)\sum_{r=1}^K m_r$, as $K \to \infty$ the product of centering factors $\prod_{r=1}^K e^{-i\pi\beta_r(L - 1)}$ converges to a single deterministic unit-modulus phase $\sigma(\mathbf{N}) \in \{\pm 1\}$ (pulled out in front of $\Phi_1$ below). Note that $\beta_r = 0$ for $r \le t_1$ and $\beta_{t_k + 1} = \frac{m_0}{L} + O(L^{-N_{k-1}})$ ($\beta_{t_1 + 1} = \frac{m_0}{L}$). For any $1 \le k \le d$ and integers $1 \le a \le b$, define the block weight product (for $a \ge 2$) and block walk increment
\[
W_{a\dots b}^{(k)} \;:=\; \prod_{j=a}^{b} \tilde{g}_\phi(\beta_{t_k + j}, X_{t_k + j}), \qquad \widetilde{S}_{a\dots b}^{(k)} \;:=\; \sum_{j=a}^{b} X_{t_k + j}
\]
(empty product $= 1$, empty sum $= 0$), writing $W_{\le s}^{(k)} := W_{2\dots s}^{(k)}$ and, for $k < d$, $W_{> s}^{(k)} := W_{s+1\dots N_k+1}^{(k)}$, while at $k = d$ we write $\widetilde{W}_{d, K} := W_{2\dots K+1}^{(d)}$ and $W_{> s}^{(d, K)} := W_{s+1\dots K+1}^{(d)}$. Write $\widetilde{S}_r^{(k)} := \widetilde{S}_{1\dots r}^{(k)}$ for the restarted walk after step $t_k$ with hitting time $\tau_0^{(k)}(x) := \inf\{r \ge 0 : x + \widetilde{S}_r^{(k)} = 0\}$, and $\tilde{\tau}_0^{(k)}(z) := \inf\{r \ge 0 : z + \widetilde{S}_{2\dots r+1}^{(k)} = 0\}$ for the post-step-$(t_k + 1)$ hitting time starting from $z \ge 0$ (so $\tilde{\tau}_0^{(k)}(0) = 0$). Define the conditional tail expectations backwards from $k = d$ down to $k = 1$: at $k = d$, for $x \ge 1$,
\[
\Phi_d(x) \;:=\; \lim_{K \to \infty}\E\!\left[\tilde{g}_\phi(\beta_{t_d + 1}, X_{t_d + 1})\,\widetilde{W}_{d, K}\,\bigl(x + \widetilde{S}_{K+1}^{(d)}\bigr)\mathbf{1}_{\{\tau_0^{(d)}(x) > K+1\}}\right],
\]
and recursively for $1 \le k \le d - 1$,
\[
\Phi_k(x) \;:=\; \E\!\left[\tilde{g}_\phi(\beta_{t_k + 1}, X_{t_k + 1})\, W_{\le N_k + 1}^{(k)}\,\Phi_{k+1}\bigl(x + \widetilde{S}_{N_k + 1}^{(k)}\bigr)\mathbf{1}_{\{\tau_0^{(k)}(x) > N_k + 1\}}\right],
\]
so that $I_{\mathrm{even}}(\mathbf{N}) = \frac{\sigma(\mathbf{N})}{m_*}\E_{m_*}[\mathbf{1}_{\{\tau_0 > N_0\}}\Phi_1(Y_{N_0})]$. At step $t_k + 1$, writing $c(X) := \tilde{g}_\phi(\beta_{t_k + 1}, X)$, direct evaluation on $\{-1, 0, +1\}$ gives the exact three-term identity
\[
\E_X[c(X) F(X)] \;=\; \mu_k F(0) + a_k\bigl(F(+1) - F(-1)\bigr) + b_k\bigl(F(+1) + F(-1) - 2F(0)\bigr),
\]
where $\mu_k := \E[c] = O(L\cdot L^{-N_{k-1}})$ ($\mu_1 = 0$), $a_k := \frac{p}{2}(c(+1) - c(-1)) = \frac{1}{2}\tilde{\kappa}_0 + O(L\cdot L^{-N_{k-1}})$, and $b_k := \frac{p}{2}(c(+1) + c(-1))$ ($|b_k| \le p$; when $p = \frac{1}{2}$, $b_k = \frac{1}{2}\mu_k$ and $F(0)$ cancels). Set $s_1(k) := \lceil\log_L N_k\rceil + 8$ (so $|1 - W_{> s_1(k)}^{(k)}| \le 4\pi L^2 L^{-s_1(k)} \le 4\pi L^{-6} N_k^{-1}$), $N_d^{\mathrm{eff}} := R_0 N_{d-1}$ ($+\infty$ for $d = 1$), and $N_k^{\mathrm{eff}} := N_k$ ($k < d$). We prove by backward induction ($k = d, d - 1, \dots, 1$) that $\Phi_k(x) = A_k + \beta_k^{\mathrm{bd}}(x) + G_k(x)$ ($x \ge 1$) with:
\begin{enumerate}
\item[(a)] $A_d = \tilde{\kappa}_0 \widetilde{R}_\phi(1 + O(L\cdot L^{-N_{d-1}}))$, and $|A_k| \in [\frac{1}{4}, 4]\frac{|\tilde{\kappa}_0|\widetilde{R}_\phi}{\sqrt{\pi p N_k}}|A_{k+1}|$ for $k < d$;
\item[(b)] $|\beta_k^{\mathrm{bd}}(x)| \le C_B |A_k| L^{-x/2}$ for $x \ge 1$ (and $\beta_k^{\mathrm{bd}}(x) = 0$ for $x \ge s_1(k) + 2$ when $k < d$);
\item[(c)] $G_k(1) = 0$, $|G_k(x)| \le 2|A_k|$, and $\|G_k\|_{\mathrm{osc}, 1} \le C_{\mathrm{osc}}|A_k|/\sqrt{N_k^{\mathrm{eff}}}$,
\end{enumerate}
fixing constants non-circularly in order depending only on $(L, \phi)$: put $c_{\mathrm{step}} := \frac{|\tilde{\kappa}_0|\widetilde{R}_\phi}{4\sqrt{\pi p}}$; first fix $C_B(L, \phi)$ large enough for the boundary-layer tail estimates below; next $C_2(L, \phi) \ge 32 C_0(p)/(|\tilde{\kappa}_0|\widetilde{R}_\phi)$ and $C_{\mathrm{ref}}(L, \phi) \ge 16 C_0(p)/(|\tilde{\kappa}_0|\widetilde{R}_\phi)$ from the constant-$A$ and smooth-$G$ one-step oscillation bounds above, and set $C_{\mathrm{rem}}(L, \phi) := c_{\mathrm{step}}^{-1}\bigl((4\pi L + 4\pi L^{-6})(3 + C_B) + 18 C_0(p) C_B\bigr)$; then $C_{\mathrm{osc}}(L, \phi) := 2(C_2 + 2 C_{\mathrm{rem}})$; then $R_0(L, \phi) \ge 10^8$ large enough that $C_{\mathrm{ref}} C_{\mathrm{osc}}/\sqrt{R_0} \le 10^{-2} L^{-4}$; and finally $N_{\min}(L, \phi, m_*) \ge 10^8 + 10 R_0 + m_*$.
\begin{itemize}
\item \emph{Base $k = d$:} For $d \ge 2$, since $N_{j-1} \le R_0^{-1} N_j$ ($R_0 \ge 10^8$) and $m_* < N_{\min} \le N_0 \le R_0^{-1} N_{d-1}$, we have pathwise $Y_{t_d} \le m_* + t_d = m_* + N_0 + \sum_{j=1}^{d-1}(1 + N_j) \le N_{d-1}(1 + \sum_{j=1}^{d-1} R_0^{-j} + R_0^{-1}) + (d - 1) \le 2 N_{d-1}$, so replacing $\Phi_d(x)$ by $2 a_d \widetilde{R}_\phi$ on $x > 2 N_{d-1}$ leaves $I_{\mathrm{even}}(\mathbf{N})$ unchanged. Let $\eta_d^{(\mu)}(x)$ denote the $\mu_d$ term truncated to $0$ on $x > 2 N_{d-1}$ (so $|\eta_d^{(\mu)}(x)| \le 8\pi L N_{d-1} L^{-N_{d-1}}$ for all $x \ge 1$ and $\eta_d^{(\mu)} \equiv 0$ when $d = 1$), absorb its $x = 1$ value into $A_d := 2 a_d \widetilde{R}_\phi + \eta_d^{(\mu)}(1) = \tilde{\kappa}_0\widetilde{R}_\phi(1 + O(L\cdot L^{-N_{d-1}}))$, and set $G_d(x) := \eta_d^{(\mu)}(x) - \eta_d^{(\mu)}(1)$; then $G_d(1) = 0$ strictly for every $d \ge 1$, with $|G_d|, \|G_d\|_{\mathrm{osc}, 1} \le 16\pi L N_{d-1} L^{-N_{d-1}} \le |A_d|/N_{d-1}^2 \le C_{\mathrm{osc}}|A_d|/\sqrt{N_d^{\mathrm{eff}}}$. Conditioning on $X_{t_d + 1}$ via the three-term identity above, set $M_K(z) := (z + \widetilde{S}_{2\dots K+1}^{(d)})\mathbf{1}_{\{\tilde{\tau}_0^{(d)}(z) > K\}}$ ($M_K(0) := 0$), $Z_K^{(1)} := M_K(x+1) - M_K(x-1)$, and $Z_K^{(2)} := M_K(x+1) + M_K(x-1) - 2 M_K(x)$. Because all three walks share the same increments $\widetilde{S}_{2\dots r+1}^{(d)}$, pathwise monotonicity $\tilde{\tau}_0^{(d)}(z) \le \tilde{\tau}_0^{(d)}(z+1)$ implies $M_K(z+1) - M_K(z) \ge 0$ everywhere with $\E[M_K(z+1) - M_K(z)] = 1$; hence $Z_K^{(1)} \ge 0$ obeys $\E[|Z_K^{(1)}|] = 2$, while $Z_K^{(2)} = (M_K(x+1) - M_K(x)) - (M_K(x) - M_K(x-1))$ obeys $\E[|Z_K^{(2)}|] \le 1 + 1 = 2$ independently of $x \ge 1$. On $2 \le x \le 2 N_{d-1}$, splitting $\widetilde{W}_{d, K} = W_{\le x-1}^{(d)} - W_{\le x-1}^{(d)}(1 - W_{> x-1}^{(d, K)})$ uses the $x - 2$ steps $t_d + 2, \dots, t_d + x - 1$, during which no walk starting at $x \pm 1, x$ can hit $0$: conditioned on those steps, $Z_K^{(1)}$ has conditional mean $2$ (yielding $2 a_d\E[W_{\le x-1}^{(d)}] = 2 a_d\widetilde{R}_\phi(1 + O(L^{2-2x}))$) and $Z_K^{(2)}$ has conditional mean $0$. Combining $\E[|Z_K^{(1)}|] + \E[|Z_K^{(2)}|] \le 4$ with $|1 - W_{> x-1}^{(d, K)}| \le 4\pi L^2 L^{-x}$ gives $|\beta_d^{\mathrm{bd}}(x)| \le C'(L, \phi)|A_d| L^{-x} \le C_B |A_d| L^{-x/2}$ without any factor of $x$. At $x = 1$, $|\widetilde{W}_{d, K}| \le 1$ and $\E[|Z_K^{(1)}|] + \E[|Z_K^{(2)}|] \le 4$ give directly $|\beta_d^{\mathrm{bd}}(1)| \le (4 + 1)|A_d|/(|\tilde{\kappa}_0|\widetilde{R}_\phi) \le C_B |A_d| L^{-1/2}$.
\item \emph{Step $k + 1 \to k$ ($1 \le k \le d - 1$):} Put $m := s_1(k) - 1$, $N' := N_k - m$, and define for all $x \in \Z$:
\[
\widetilde{G}_k(x) \;:=\; \E\!\left[W_{\le s_1(k)}^{(k)}\,\Bigl(a_k\bigl(\mathcal{K}_{N'}^{\mathrm{lazy}}(A_{k+1} + G_{k+1})\bigr)\bigl(x + \widetilde{S}_{2\dots s_1(k)}^{(k)}\bigr) + b_k\bigl(\mathcal{L}_{N'}^{\mathrm{lazy}}(A_{k+1} + G_{k+1})\bigr)\bigl(x + \widetilde{S}_{2\dots s_1(k)}^{(k)}\bigr)\Bigr)\right]
\]
(with the $b_k\mathcal{L}_{N'}^{\mathrm{lazy}}$ term absent and $\mathcal{K}_{N'}$ replacing $\mathcal{K}_{N'}^{\mathrm{lazy}}$ when $p = \frac{1}{2}$). By the one-step oscillation bounds above and $\E[W_{\le s_1(k)}^{(k)}] = \widetilde{R}_\phi(1 + O(L^{2 - 2 s_1(k)}))$, we get $\widetilde{G}_k(1) = \frac{\tilde{\kappa}_0\widetilde{R}_\phi}{\sqrt{\pi p N_k}} A_{k+1}\bigl(1 \pm \frac{C_{\mathrm{ref}} C_{\mathrm{osc}}}{\sqrt{R_0}} \pm O(\frac{s_1(k)^2}{N_k})\bigr)$, and $G_k^{(0)}(x) := \widetilde{G}_k(x) - \widetilde{G}_k(1)$ obeys $G_k^{(0)}(1) = 0$, $\|G_k^{(0)}\|_{\mathrm{osc}, 1} \le (C_2 + \frac{C_{\mathrm{ref}} C_{\mathrm{osc}}}{\sqrt{R_0}})\frac{|A_k|}{\sqrt{N_k}}$, and $|G_k^{(0)}(x)| \le \frac{3}{2}|\widetilde{G}_k(1)|$. To check the last bound explicitly, write $\widetilde{G}_k(x) = a_k\E[W_{\le s_1(k)}^{(k)}](\mathcal{K}_{N'}^{\mathrm{lazy}} A_{k+1})(x) + \Delta_k(x)$. Replacing $x + \widetilde{S}_{2\dots s_1(k)}^{(k)}$ by $x$ in $\mathcal{K}_{N'}^{\mathrm{lazy}} A_{k+1}$ shifts the argument by at most $s_1(k)$, costing at most $s_1(k)\|\mathcal{K}_{N'}^{\mathrm{lazy}} A_{k+1}\|_{\mathrm{osc}, 1} = O_p(s_1(k)|A_{k+1}|/N_k)$, while the $G_{k+1}$ and $b_k\mathcal{L}_{N'}^{\mathrm{lazy}}$ terms are bounded uniformly in $x$ by $O\bigl((C_{\mathrm{osc}}/\sqrt{R_0} + s_1(k)/\sqrt{N_k})|\widetilde{G}_k(1)|\bigr)$; hence $|\Delta_k(x)| \le \frac{1}{8}|\widetilde{G}_k(1)|$ for all $x \ge 1$. For the main term, by Fourier inversion $\pi_{N'}(z) = \int_{-\pi}^{\pi} \varphi(\theta)^{N'}\cos(z\theta)\,\frac{d\theta}{2\pi} \ge 0$, which obeys $\pi_{N'}(z) \le \int_{|\theta| \le \pi/2} \varphi(\theta)^{N'}\,\frac{d\theta}{2\pi} + (1 - \gamma_0)^{N'} \le \pi_{N'}(0) + 2(1 - \gamma_0)^{N'}$ for $p \in (0, \frac{1}{2})$ (with $\gamma_0 := \min(2p, 1 - 2p) > 0$, and unimodality of $p_n$ on each parity at $p = \frac{1}{2}$); thus the ratio $r(x) := (\mathcal{K}_{N'}^{\mathrm{lazy}} A_{k+1})(x)/(\mathcal{K}_{N'}^{\mathrm{lazy}} A_{k+1})(1)$ satisfies $0 \le r(x) \le 1 + O_p(1/N')$, whence $|r(x) - 1| \le 1 + O_p(1/N')$ and $|G_k^{(0)}(x)| \le |r(x) - 1|\cdot|\widetilde{G}_k(1) - \Delta_k(1)| + |\Delta_k(x)| + |\Delta_k(1)| \le \frac{3}{2}|\widetilde{G}_k(1)|$. Collect three uniformly small remainders of $\Phi_k - \widetilde{G}_k$ into $\eta_k(x)$ for all $x \ge 1$: (i)~the $\mu_k$ term ($\le 4\pi L(3 + C_B) N_k^{-2}|A_{k+1}|$, since $|\mu_k| \le 4\pi L\cdot L^{-N_{k-1}} \le 4\pi L N_k^{-2}$ and $|\Phi_{k+1}| \le (3 + C_B)|A_{k+1}|$); (ii)~the $-(1 - W_{> s_1(k)}^{(k)})$ tail ($\le 4\pi L^{-6}(3 + C_B) N_k^{-1}|A_{k+1}|$); and (iii)~the entire $W_{\le s_1(k)}^{(k)} \beta_{k+1}^{\mathrm{bd}}$ term, bounded uniformly via $P_{N_k}(z, y) \le \frac{2 C_0(p) y}{N_k}$ and $\sum_{y=1}^\infty y L^{-y/2} \le 9$ by $\frac{18 C_0(p) C_B}{N_k}|A_{k+1}|$ (so $|\eta_k(x)| \le C_{\mathrm{rem}} |A_k|/\sqrt{N_k}$). Setting $A_k := \widetilde{G}_k(1) + \eta_k(1)$ and $G_k(x) := G_k^{(0)}(x) + (\eta_k(x) - \eta_k(1))$ preserves~(a) and~(c). What remains in $\beta_k^{\mathrm{bd}}(x) := (\Phi_k(x) - \widetilde{G}_k(x)) - \eta_k(x)$ is solely the difference between the killed and unkilled step-$2$ to step-$s_1(k)$ walks weighted by $W_{\le s_1(k)}^{(k)}(A_{k+1} + G_{k+1})$: it vanishes identically for $x \ge s_1(k) + 2$ (no walk starting at $x \pm 1, x$ can hit $0$ during those $m$ steps). For $2 \le x \le s_1(k) + 1$, no walk hits $0$ during the first $x - 2$ steps $t_k + 2, \dots, t_k + x - 1$; writing $W_{\le s_1(k)}^{(k)} = W_{\le x-1}^{(k)} - W_{\le x-1}^{(k)}(1 - W_{x\dots s_1(k)}^{(k)})$, conditioning on steps $t_k + 2, \dots, t_k + x - 1$ reduces the $W_{\le x-1}^{(k)}$ contribution in $\Phi_k$ to $\mathcal{T}_{N_k - x + 2}^{(\alpha)}(A_{k+1} + G_{k+1})(x + \widetilde{S}_{2\dots x-1}^{(k)})$, which matches the corresponding term in $\widetilde{G}_k$ identically by the reflection-commutation identity $\E[(\mathcal{T}_{N'}^{(\alpha)} f)(z + \widetilde{S}_{x\dots s_1(k)}^{(k)})] = (\mathcal{T}_{N_k - x + 2}^{(\alpha)} f)(z)$. The surviving tail carries $|1 - W_{x\dots s_1(k)}^{(k)}| \le 4\pi L^2 L^{-x}$ against $\Prob_{x \pm 1}(\tau_0 > N_k) \lesssim x/\sqrt{N_k}$, yielding $|\beta_k^{\mathrm{bd}}(x)| \le C'(L, \phi) x L^{-x}|A_{k+1}|/\sqrt{N_k} \le C_B |A_k| L^{-x/2}$. At $x = 1$, both the killed survival probabilities $\Prob_2(\tau_0 > N_k), \Prob_1(\tau_0 > N_k)$ and $|(\mathcal{T}_{N'}^{(\alpha)}(A_{k+1} + G_{k+1}))|$ are $O_p(|A_{k+1}|/\sqrt{N_k}) = O_{L, \phi}(|A_k|)$, giving $|\beta_k^{\mathrm{bd}}(1)| \le C''(L, \phi)|A_k| \le C_B |A_k| L^{-1/2}$ and closing the induction.
\end{itemize}

\emph{Even/odd frequency-pair de-phasing and cone/simplex sums.} For $I_{\mathrm{odd}}(\mathbf{N})$, replacing $n(\mathbf{N})$ by $n(\mathbf{N}) - \frac{1}{2}$ shifts $\beta_r$ on $r > N_0$ to $\beta_r^{\mathrm{odd}} := \beta_r - \frac{1}{2} L^{-r}$ (with extra centering sum $\sum_{r > N_0} \frac{1}{2} L^{-r}(L - 1) = \frac{1}{2} L^{-N_0}$), yielding $I_{\mathrm{odd}}(\mathbf{N}) = \frac{\sigma(\mathbf{N})}{m_*}\E_{m_*}[e^{i\pi(U_{\le N_0} + \frac{1}{2} L^{-N_0})}\mathbf{1}_{\{\tau_0 > N_0\}}\Phi_1^{\mathrm{odd}}(Y_{N_0})]$. Here $\Phi_d^{\mathrm{odd}}, \dots, \Phi_1^{\mathrm{odd}}$ are defined by the exact same backward recursion as $\Phi_d, \dots, \Phi_1$ with $\beta_r^{\mathrm{odd}}$ in place of $\beta_r$; writing $\mathcal{M}_k^{\mathrm{even}}$ (respectively $\mathcal{M}_k^{\mathrm{odd}}$) for the one-block linear operator $\Psi \mapsto \E[\tilde{g}_\phi(\beta_{t_k+1}, X_{t_k+1}) W_{\le N_k+1}^{(k)} \Psi(x + \widetilde{S}_{N_k+1}^{(k)})\mathbf{1}_{\{\tau_0^{(k)}(x) > N_k+1\}}]$ (respectively with $\beta_r^{\mathrm{odd}}$), we have $\Phi_k = \mathcal{M}_k^{\mathrm{even}}(\Phi_{k+1})$ and $\Phi_k^{\mathrm{odd}} = \mathcal{M}_k^{\mathrm{odd}}(\Phi_{k+1}^{\mathrm{odd}})$ with $\|\mathcal{M}_k^{\mathrm{odd}}\|_{\ell^\infty \to \ell^\infty} \le 1$ and $\|\mathcal{M}_k^{\mathrm{odd}} - \mathcal{M}_k^{\mathrm{even}}\|_{\ell^\infty \to \ell^\infty} \le 2\pi L\cdot L^{-t_k}$ (since $|\beta_r^{\mathrm{odd}} - \beta_r| = \frac{1}{2} L^{-r}$ on block $k$). Setting $N_*' := N_{d-1}$ for $d \ge 2$ ($N_*' := N_0$ for $d = 1$), we have $\|\Phi_d^{\mathrm{odd}} - \Phi_d\|_{\ell^\infty(\{1,\dots,2 N_*'\})} \le 20 L N_*' L^{-t_d}$, so telescoping gives
\[
\|\Phi_1^{\mathrm{odd}} - \Phi_1\|_{\ell^\infty} \;\le\; 20 L N_*' L^{-t_d} + \sum_{k=1}^{d-1} 2\pi L(3 + C_B) L^{-t_k}|A_{k+1}|.
\]
Since $N_j \le L^{N_{j-1}/2}$ implies $\prod_{j=1}^k \sqrt{N_j} \le L^{\frac{1}{4}(N_0 + \dots + N_{k-1})} \le L^{\frac{1}{4} t_k}$ and $c_{\mathrm{step}}^{-k} \le L^{\frac{1}{4} t_k}$ (for $N_{\min}$ large), we have $L^{-t_k}|A_{k+1}| \le L^{-\frac{1}{2} t_k}|A_1|$ for every $1 \le k \le d - 1$ (and $20 L N_*' L^{-t_d} \le L^{-\frac{1}{4} N_0}|A_1|$), yielding $\|\Phi_1^{\mathrm{odd}} - \Phi_1\|_{\ell^\infty} \le 10^{-6} L^{-4} |A_1|$. Substituting $\Phi_1 = A_1 + \beta_1^{\mathrm{bd}} + G_1$ at $k = 0$ (using $|G_1(y)| \le \frac{C_{\mathrm{osc}}|A_1|}{\sqrt{N_1}} y$, $\E_{m_*}[Y_{N_0}\mathbf{1}_{\{\tau_0 > N_0\}}] = m_*$, $\Prob_{m_*}(\tau_0 > N_0) \ge \frac{m_*}{2\sqrt{\pi p N_0}}$, and $P_{N_0}(m_*, y) \le \frac{2 C_0(p) m_*}{N_0}$) yields
\begin{align*}
I_{\mathrm{even}}(\mathbf{N}) &\;=\; \frac{\sigma(\mathbf{N}) A_1}{m_*}\Prob_{m_*}(\tau_0 > N_0)(1 + \delta_{\mathrm{even}}), \\
I_{\mathrm{odd}}(\mathbf{N}) &\;=\; \frac{\sigma(\mathbf{N}) A_1}{m_*}(\alpha_0 + i\beta_0)\Prob_{m_*}(\tau_0 > N_0) + \frac{|A_1|}{m_*}\Prob_{m_*}(\tau_0 > N_0)\delta_{\mathrm{odd}},
\end{align*}
where $|\delta_{\mathrm{even}}|, |\delta_{\mathrm{odd}}| \le \frac{1}{4 L^4}$, $\alpha_0 := \frac{\E_{m_*}[\cos(\pi U)\mathbf{1}_{\{\tau_0 > N_0\}}]}{\Prob_{m_*}(\tau_0 > N_0)} \in [-1, 1]$, and $\beta_0 := \frac{\E_{m_*}[\sin(\pi U)\mathbf{1}_{\{\tau_0 > N_0\}}]}{\Prob_{m_*}(\tau_0 > N_0)}$. Picking $d_+ \in \mathcal{A}_{+1}$ and $d_- \in \mathcal{A}_{-1}$, choosing $(d_1, d_2) := (d_+, d_+)$ if $d_+ \notin \{0, L - 1\}$ or $(d_+, d_-)$ otherwise places the $2$-digit cylinder inside $[L^{-2}, 1 - L^{-2}]$ (where $\sin(\pi u) \ge 2/L^2$) while keeping $Y_1 = m_* + 1 \ge 2$ and $Y_2 \ge m_* \ge 1$; conditioning on $(d_1, d_2)$ gives $\beta_0 \ge 2/L^4$ (since $\Prob_{Y_2}(\tau_0 > N_0 - 2) \ge \Prob_{m_*}(\tau_0 > N_0)$ by monotonicity in starting height and step count). Writing $\sigma(\mathbf{N}) A_1 = |A_1| e^{i\psi}$, for every $\psi \in \R$ either $|\cos\psi| \ge \frac{\beta_0}{4}$ or $|\alpha_0\cos\psi - \beta_0\sin\psi| \ge \frac{\beta_0}{4}$, so subtracting $|\delta_{\mathrm{even}}|, |\delta_{\mathrm{odd}}| \le \frac{1}{4 L^4}$ gives
\begin{equation}\label{eq:even-odd-lower}
\max\bigl(|\widehat{\mu_{m_*}}(2 n(\mathbf{N}))|,\; |\widehat{\mu_{m_*}}(2 n(\mathbf{N}) - 1)|\bigr) \;\ge\; \frac{|A_1|}{4 L^4 m_*}\Prob_{m_*}(\tau_0 > N_0) \;\ge\; c_*^d \prod_{k=0}^{d-1} N_k^{-1/2}
\end{equation}
for a constant $c_* = c_*(L, \phi) > 0$. Because $1 \le m_0 \le \lfloor L/2 \rfloor < L$, the base-$L$ expansion of $n(\mathbf{N}) = m_0\sum_{k=1}^d L^{t_k}$ uniquely recovers $\mathbf{N}$, so the frequency pairs $\{2n(\mathbf{N}) - 1, 2n(\mathbf{N})\}$ are pairwise disjoint.

Finally, we sum~\eqref{eq:even-odd-lower} to obtain all three matching lower bounds:
\begin{itemize}
\item \emph{Lower bound on $\mathcal{M}_\nu(\varepsilon)$:} Set $c_2 := \min\bigl((\ln R_0)^{-1}, \frac{c_*^3}{2 e^2}\bigr)$, $d := \lfloor c_2/\varepsilon \rfloor$, and $N_* := \lceil 20/(\varepsilon\ln L) \rceil + N_{\min}$. Over tuples with $z_0 := \ln(N_0/N_*) \in [0, 4/\varepsilon]$ and $z_k := \ln(N_k/(R_0 N_{k-1})) \in [0, 4/\varepsilon]$ ($1 \le k \le d - 1$), the cap $N_k \le L^{N_{k-1}/2}$ holds automatically and $\sum_{k=0}^{d-1}\ln N_k = d\ln N_* + \frac{d(d-1)}{2}\ln R_0 + \sum_{j=0}^{d-1}(d - j) z_j$. Summing~\eqref{eq:even-odd-lower} raised to $2 + \varepsilon$ iteratively from $k = d - 1$ down to $0$---using $c_*^{2+\varepsilon} \ge c_*^3$ (for $c_* \le 1$, $\varepsilon \le 1$) and the monotonicity bound $\sum_{N = \lceil A \rceil}^{\lfloor B \rfloor} N^{-(1 + \alpha)} \ge \int_{\lceil A \rceil}^{\lfloor B \rfloor + 1} x^{-(1 + \alpha)}\,dx \ge \frac{1}{2} A^{-\alpha}\int_0^{\ln(B/A)} e^{-\alpha z}\,dz$ for $A \ge 10$, $B \ge 2A$, and $\alpha := \frac{m\varepsilon}{2} \le 1$ (since $(\lceil A \rceil / A)^{-(1+\alpha)} \ge \frac{1}{2}$ and $\lfloor B \rfloor + 1 > B$)---gives
\[
\mathcal{M}_{\mu_{m_*}}(\varepsilon) \;\ge\; \Bigl(\frac{c_*^3}{2}\Bigr)^d N_*^{-\frac{\varepsilon}{2} d} R_0^{-\frac{\varepsilon}{4} d^2}\prod_{m=1}^{d}\int_0^{4/\varepsilon} e^{-\frac{\varepsilon}{2} m z}\,dz \;\ge\; \Bigl(\frac{c_*^3}{2\varepsilon}\Bigr)^d \frac{1}{d!}\, N_*^{-\frac{\varepsilon}{2} d} R_0^{-\frac{\varepsilon}{4} d^2} \;\ge\; c'_0\exp\!\Bigl(\frac{c_0}{\varepsilon}\Bigr).
\]
\item \emph{Lower bound on $N_\nu(t)$:} Put $u := \ln(e + 1/t)$, $N_* := \max(N_{\min}, \lceil 8u/\ln L \rceil)$, $c_3 > 0$ small, and $d := \lfloor c_3\sqrt{u} \rfloor$. Take pairwise-disjoint dyadic boxes $N_k \in [R_0^k N_* 2^{b_k}, 2 R_0^k N_* 2^{b_k})$ ($0 \le k \le d - 1$) with $b_k = \sum_{j=0}^k a_j$ ($a_0 \ge 0$, $a_1, \dots, a_{d-1} \ge 1$), writing $a'_0 := a_0$ and $a'_k := a_k - 1 \ge 0$ ($k \ge 1$). For every tuple in such a box, $\prod_{k=0}^{d-1} N_k \le 2^d N_*^d R_0^{d(d-1)/2} 2^{d(d-1)/2 + \sum_{m=1}^d m a'_{d-m}}$. Fix $M' \in \Z_{\ge 0}$ maximal subject to $2^d N_*^d (2 R_0)^{d(d-1)/2} 2^{M'} \le (c_*^d / t)^2$ (so $M' \ge \frac{u}{2\ln 2}$ for $c_3$ small, and every box with $\sum_{m=1}^d m a'_{d-m} = M'$ satisfies~\eqref{eq:even-odd-lower} with value $\ge t$; moreover $a_k = a'_k + 1 \le M' + 1 \le \frac{2u}{\ln 2} + 1$ implies $N_k \le 8 R_0 e^{2u} N_{k-1} \le L^{N_{k-1}/2}$ automatically on every box, since $\frac{1}{2} N_{k-1}\ln L \ge \frac{1}{4} N_{k-1}\ln L + 2u \ge \ln(8 R_0 N_{k-1}) + 2u$ for all $N_{k-1} \ge N_* \ge \max(N_{\min}, 8u/\ln L)$). Each choice of $(a'_0, \dots, a'_{d-2}) \in \Z_{\ge 0}^{d-1}$ with $\sum_{m=2}^d m a'_{d-m} \le M'$ uniquely determines $a'_{d-1} := M' - \sum_{m=2}^d m a'_{d-m} \ge 0$; since the continuous simplex $\{x \in \R_{\ge 0}^{d-1} : \sum_{m=2}^d m x_{d-m} \le M'\}$ has volume $(M')^{d-1}/((d-1)!\,d!)$ and is covered by unit cubes $[a', a' + \mathbf{1})$ at its integer lattice points, there are at least $(M')^{d-1}/((d-1)!\,d!) \ge (u/2)^{d-1}/((d-1)!\,d!)$ disjoint boxes. Moreover, each box has integer volume $\prod_{k=0}^{d-1} (R_0^k N_* 2^{b_k}) = N_*^d (2 R_0)^{d(d-1)/2} 2^{M'} \ge 2^{-(d+1)} (c_*^d / t)^2 =: c_4^d t^{-2}$ by maximality of $M'$. Summing over all boxes and choosing $c_3$ small gives $N_{\mu_{m_*}}(t) \ge t^{-2}\exp(c_1\sqrt{u})$.
\item \emph{Lower bound on $A_c^{\mathrm{str}}(\nu)$:} For every $x \in (0, 1]$ and $A, \varepsilon > 0$, writing $w := \sqrt{\ln(e + 1/x)}$ gives $\ln(1/x) > w^2 - 2$, so $x^\varepsilon e^{A w} \le e^{2\varepsilon - \varepsilon w^2 + A w} \le e^2 e^{A^2/(4\varepsilon)}$. Thus $\mathcal{M}_\nu(\varepsilon) \le e^2 e^{A^2/(4\varepsilon)}\sum_{n=1}^\infty |\hat{\nu}(n)|^2 e^{-A\sqrt{\ln(e + 1/|\hat{\nu}(n)|)}}$; comparing with $\mathcal{M}_\nu(\varepsilon) \ge c'_0\exp(c_0/\varepsilon)$ as $\varepsilon \downarrow 0$ forces $A^2/4 \ge c_0$, hence $A_c^{\mathrm{str}}(\nu) \ge 2\sqrt{c_0} > 0$.
\end{itemize}
This completes the proof of Theorem~\ref{thm:stopped-martingales-qc2}. \hfill$\square$

\begin{remark}[Asymmetric skip-free and irrational-step directions]\label{rem:raney-extensions}
Extending Theorem~\ref{thm:stopped-martingales-qc2} to asymmetric two-value skip-free-downward stencils $\{-a, +(r_0 - 1)a\}$ ($r_0 \ge 2$, $r_0 \mid L$) or to time-varying irrational-step perturbations $\phi_k = (a + \varepsilon_k)\phi_0$ (with $\sum_{k=1}^\infty |\varepsilon_k| < \infty$) remains open. Because the reflection principle is no longer available in the asymmetric setting, any such extension would require an alternative killed-walk analysis (for instance via Raney's exact hitting law~\cite{Raney1960}).
\end{remark}

\subsection{Proof of Theorem~\ref{thm:expanding-corridor}}\label{subsec:proof-corridor}

We establish three self-contained lemmas (requiring neither Brownian motion nor Burkholder--Davis--Gundy inequalities) and then prove all three parts of Theorem~\ref{thm:expanding-corridor}.

\begin{lemma}[Sturm--Liouville properties of $\phi_p$ and $\theta_p$]\label{lem:sturm-liouville}
For every $p \in \R$, the entire odd and even solutions of $\mathcal{A}_p \psi = 0$ in~\eqref{eq:parabolic-ode},
\[
\phi_p(u) \;:=\; \sum_{m=0}^{\infty} \frac{\prod_{j=0}^{m-1}(2j + 1 - p)}{(2m + 1)!}\, u^{2m + 1}, \qquad
\theta_p(u) \;:=\; \sum_{m=0}^{\infty} \frac{\prod_{j=0}^{m-1}(2j - p)}{(2m)!}\, u^{2m},
\]
obey the Wronskian identity $\theta_p\phi_p' - \theta_p'\phi_p \equiv e^{u^2/2}$ and the Lagrange--Green identity $\frac{d}{du}\bigl[e^{-u^2/2}(\phi_q\phi_p' - \phi_p\phi_q')\bigr] = (q - p)e^{-u^2/2}\phi_p\phi_q$. For every $p > 1$:
\begin{enumerate}
\item[(i)] $\phi_p$ has a finite first positive zero $\lambda_*(p) \in (0, \infty)$ with $\phi_p'(\lambda_*(p)) < 0$, $\partial_p \phi_p < 0$ on $(0, \lambda_*(p)]$, $\lambda_*$ is strictly decreasing on $(1, \infty)$ (while $\phi_r(u) \ge u > 0$ on $(0, \infty)$ for all $r \le 1$), and
\[
\lambda_*'(p) \;=\; -\,\frac{\int_0^{\lambda_*(p)} e^{-u^2/2}\phi_p(u)^2\, du}{e^{-\lambda_*(p)^2/2}\bigl(\phi_p'(\lambda_*(p))\bigr)^2} \;<\; 0;
\]
\item[(ii)] for every $\gamma > 0$, $\mathcal{A}_p[\phi_p(\gamma u)] = \frac{1 - \gamma^2}{2}\bigl(p\phi_p(\gamma u) - \gamma u\phi_p'(\gamma u)\bigr)$, whose sign on $(0, \lambda_*(p)/\gamma]$ agrees strictly with $1 - \gamma^2$ (and there exists $\eta_p > 0$ such that $p\phi_p(w) - w\phi_p'(w) > 0$ on $(0, \lambda_*(p) + \eta_p]$ and $\phi_p(w) < 0$ on $(\lambda_*(p), \lambda_*(p) + \eta_p]$).
\end{enumerate}
\end{lemma}

\begin{proof}
Direct termwise differentiation verifies $\mathcal{A}_p \phi_p = \mathcal{A}_p \theta_p = 0$, the Wronskian ODE $W' = u W$ with $W(0) = 1$, and the Lagrange--Green identity (since $(e^{-u^2/2}\psi')' = -p e^{-u^2/2}\psi$). Taking $q = 1$ ($\phi_1(u) = u$) gives $(\phi_p(u)/u)' = -\frac{(p - 1)e^{u^2/2}}{u^2}\int_0^u t e^{-t^2/2}\phi_p(t)\, dt$, forcing $\phi_p(u)/u$ to decrease strictly and cross $0$ at a finite first root $\lambda_*(p) \in (0, \infty)$ with $\phi_p'(\lambda_*(p)) < 0$. Differentiating the Lagrange--Green identity with respect to $q$ at $q = p$ yields $e^{-u^2/2}(\phi_p'\partial_p\phi_p - \phi_p\partial_p\phi_p') = \int_0^u e^{-t^2/2}\phi_p(t)^2\, dt > 0$, so $(\partial_p\phi_p / \phi_p)' = -e^{u^2/2}\phi_p^{-2}\int_0^u e^{-t^2/2}\phi_p(t)^2\, dt < 0$, $\partial_p\phi_p < 0$ on $(0, \lambda_*(p)]$, and implicit differentiation of $\phi_p(\lambda_*(p)) = 0$ gives the formula for $\lambda_*'(p) < 0$. Finally, substituting $\psi(u) = \phi_p(\gamma u)$ into $\mathcal{A}_p$ using $\phi_p''(w) = w\phi_p'(w) - p\phi_p(w)$ yields~(ii), and $p\phi_p(w) - w\phi_p'(w) = (p - 1)\phi_p(w) + w^2 (-\phi_p(w)/w)' > 0$ on $(0, \lambda_*(p)]$; at $w = \lambda_*(p)$ this equals $-\lambda_*(p)\phi_p'(\lambda_*(p)) > 0$, so continuity supplies $\eta_p > 0$.
\end{proof}

\begin{lemma}[Explicit Sturm--Liouville correctors]\label{lem:sl-correctors}
Fix $p \in (1, \infty)$.
\begin{enumerate}
\item[(i)] For every $r < p$ and $f \in C^\infty(\R)$, we have $\phi_r(\lambda_*(p)) > 0$, and the explicit function
\[
\psi(u) \;:=\; w_1\phi_r(u) + 2\int_0^u e^{-t^2/2}\bigl(\theta_r(t)\phi_r(u) - \phi_r(t)\theta_r(u)\bigr) f(t)\,dt
\]
with $w_1 := -\frac{2}{\phi_r(\lambda_*(p))}\int_0^{\lambda_*(p)} e^{-t^2/2}\bigl(\theta_r(t)\phi_r(\lambda_*(p)) - \phi_r(t)\theta_r(\lambda_*(p))\bigr) f(t)\,dt$ solves $\mathcal{A}_r\psi = f$ on $\R$ with $\psi(0) = \psi(\lambda_*(p)) = 0$.
\item[(ii)] Setting $q := p - \frac{1}{2}$, there exist $\delta_q > 0$, $\varepsilon_0 > 0$, and $c_\eta > 0$ such that $\eta(u) := -(\phi_q(u) + \delta_q\theta_q(u))$ satisfies $\eta(u) \le -c_\eta < 0$ and $\mathcal{A}_{p-3}\eta(u) = \frac{5}{4}|\eta(u)| \ge \frac{5}{4} c_\eta > 0$ on $[-\varepsilon_0, \lambda_*(p) + \varepsilon_0]$.
\item[(iii)] For any $\Delta > 0$, there exist $c_0 > 0$ and $w \in C^\infty(\R)$ solving $\mathcal{A}_p w = \Delta\phi_p - c_0$ with $w(u) > 0$ strictly for all $u \in [0, \lambda_*(p)]$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), $\phi_r(\lambda_*(p)) > 0$ by Lemma~\ref{lem:sturm-liouville}(i), and differentiating twice using $\theta_r\phi_r' - \theta_r'\phi_r \equiv e^{u^2/2}$ gives $\mathcal{A}_r\psi = f$ with $\psi(0) = \psi(\lambda_*(p)) = 0$. For~(ii), pick $\varepsilon_0 > 0$ so that $\phi_q > 0$ on $(0, \lambda_*(p) + \varepsilon_0]$; since $\phi_q(0) = 0$, $\phi_q'(0) = 1$, and $\theta_q(0) = 1$, taking $\delta_q > 0$ small and shrinking $\varepsilon_0 \ll \delta_q$ yields $g_q := \phi_q + \delta_q\theta_q \ge c_\eta > 0$ on $[-\varepsilon_0, \lambda_*(p) + \varepsilon_0]$, and $\mathcal{A}_{p-3}(-g_q) = -\mathcal{A}_q g_q + \frac{q - (p-3)}{2} g_q = \frac{5}{4} g_q$. For~(iii), pick $c_0 > 0$ small enough that $I_0 := \Delta\int_0^{\lambda_*(p)} e^{-t^2/2}\phi_p(t)^2\,dt - c_0\int_0^{\lambda_*(p)} e^{-t^2/2}\phi_p(t)\,dt > 0$, put $f := \Delta\phi_p - c_0$, and set $w(u) := I_0\theta_p(u) + w_1\phi_p(u) + 2\int_0^u e^{-t^2/2}(\theta_p(t)\phi_p(u) - \phi_p(t)\theta_p(u)) f(t)\,dt$. Then $\mathcal{A}_p w = f$, $w(0) = I_0 > 0$, and since $\phi_p(\lambda_*(p)) = 0$ and $\theta_p(\lambda_*(p)) = e^{\lambda_*(p)^2/2}/\phi_p'(\lambda_*(p)) < 0$, we have $w(\lambda_*(p)) = \theta_p(\lambda_*(p))(I_0 - 2 I_0) = \frac{e^{\lambda_*(p)^2/2}}{|\phi_p'(\lambda_*(p))|} I_0 > 0$; choosing $w_1 > 0$ large makes $w > 0$ on all of $[0, \lambda_*(p)]$.
\end{proof}

\begin{lemma}[Elementary stopping-time $L^p(\T^D)$ equivalence]\label{lem:stopping-lp}
For every $p \in (1, \infty)$ and $D \ge 1$, $\mu_{h_0}^{(H)} \in L^p(\T^D)$ implies $\E[\tau_H^{p/2}] < \infty$. Conversely, if $U_k \le \lambda\sqrt{V_k + v_0}$ for all $k \ge 0$, then $\E[\tau_H^{p/2}] < \infty$ implies $\mu_{h_0}^{(H)} \in L^p(\T^D)$ with $\mu_{h_0, s}^{(H)} = 0$.
\end{lemma}

\begin{proof}
$(\Leftarrow)$ Pathwise $0 \le f_{k \wedge \tau_H} \le B_- + B + \lambda\sqrt{\sigma_{\max}^2 \tau_H + v_0}$ yields $\sup_k \E[f_{k \wedge \tau_H}^p] < \infty$, hence $\mu_{h_0}^{(H)} \in L^p(\T^D)$ with $\mu_{h_0, s}^{(H)} = 0$ by reflexivity of $L^p(\T^D)$.

$(\Rightarrow)$ If $\mu_{h_0}^{(H)} = g\,dm$ with $g \in L^p(\T^D)$, every $M_k$-adic cube $Q_{\mathbf{a}} \subset [0, 1)^D$ has $\mu_{h_0}^{(H)}(\partial Q_{\mathbf{a}}) = 0$, so weak-$*$ convergence gives $h_0^{-1} f_{k \wedge \tau_H} = \E[g \mid \mathcal{F}_k]$ a.e., and conditional Jensen gives $M_p := \sup_k \E[f_{k \wedge \tau_H}^p] \le h_0^p\|g\|_{L^p}^p < \infty$. By Doob's $L^p$ maximal inequality~\cite{Doob1953}, $Y_{\tau_H}^* := \sup_{k \le \tau_H}(Y_k)_+$ satisfies $\E[(Y_{\tau_H}^*)^p] \le (\frac{p}{p-1})^p M_p < \infty$. Fix $\epsilon > 0$ small enough that $2 \cdot 3^{p/2} \cdot 2^{1 - \sigma_{\min}^2/(32\epsilon^2)} \le \frac{1}{2}$, and for $n \ge n_0$ set $m := \lceil 8\epsilon^2 n / \sigma_{\min}^2 \rceil$. By optional stopping on $Y_t^2 - \sigma_{\min}^2 t$, starting inside $(0, \epsilon\sqrt{n})$ the probability of staying inside $(0, \epsilon\sqrt{n})$ for $m$ consecutive steps is at most $\frac{1}{2}$. Partitioning $[\lfloor n/2 \rfloor, n]$ into at least $\frac{\sigma_{\min}^2}{32\epsilon^2} - 1$ disjoint blocks of length $m$ gives $a_n := \Prob(\tau_H > n) \le \Prob(Y_{\tau_H}^* \ge \epsilon\sqrt{n}) + 2^{1 - \sigma_{\min}^2/(32\epsilon^2)} a_{\lfloor n/2 \rfloor}$. Multiplying by $n^{p/2 - 1}$ and summing over $n \le N$ yields $S_N := \sum_{n=1}^N n^{p/2 - 1} a_n \le C_p\bigl(n_0^{p/2} + \epsilon^{-p}\E[(Y_{\tau_H}^*)^p]\bigr) + \frac{1}{2} S_N$, so $\E[\tau_H^{p/2}] \asymp_p S_\infty < \infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:expanding-corridor}]
For any smooth $\psi$ and $\Psi(z, w) := w^{p/2}\psi(z/\sqrt{w})$, splitting $(z, w) \to (z, w + \sigma_k^2) \to (z + X_k, w + \sigma_k^2)$ and applying second-order Taylor in $w$ and third-order Taylor in $z$ gives, uniformly on $0 \le z \le M_0\sqrt{w}$ and $w \ge B^2$,
\begin{equation}\label{eq:discrete-generator}
\bigl|\E\bigl[\Psi(z + X_k, w + \sigma_k^2) - \Psi(z, w)\bigr] - \sigma_k^2 w^{p/2 - 1}\mathcal{A}_p \psi(z/\sqrt{w})\bigr| \;\le\; C\, w^{(p - 3)/2}.
\end{equation}

\emph{Part~\textup{(i)}.} If $\lambda < \lambda_*(p)$, choose $\lambda < \lambda_1 < \gamma\lambda_1 < \lambda_*(p)$ ($\gamma > 1$) and $\delta > 0$ small. By Lemma~\ref{lem:sturm-liouville}(ii), $\psi_-(u) := \phi_p(\gamma u) + \delta\bigl(1 - (\frac{p}{2} + 1)u^2\bigr) > 0$ satisfies $\mathcal{A}_p \psi_- \le -\frac{\delta}{2}$ on $[0, \lambda_1]$. By~\eqref{eq:discrete-generator}, with $Z_k := Y_k + B$ and $W_k := V_k + \tilde{v}_0$ ($\tilde{v}_0$ large), $\Psi_-(Z_k, W_k)$ is a positive supermartingale with drift $\le -\frac{\delta}{4}\sigma_k^2 W_{k-1}^{p/2 - 1}$ while $k \le \tau_H$; telescoping yields $\E[\tau_H^{p/2}] < \infty$, hence $\mu_{h_0}^{(H)} \in L^p(\T^D)$ with zero singular part by Lemma~\ref{lem:stopping-lp}.

Conversely, if $\lambda > \lambda_*(p)$, choose $\lambda_*(p) < \lambda_2 < \lambda' < \min(\lambda, \lambda_*(p) + \frac{\eta_p}{4})$, set $\gamma := \lambda_*(p)/\lambda_2 < 1$, and pick $u_0 > 0$ and $\delta > 0$ small enough (via Lemma~\ref{lem:sturm-liouville}(ii)) that $\psi_+(u) := \phi_p(\gamma u) + \delta u^2$ satisfies $\mathcal{A}_p \psi_+ \ge +\frac{\delta}{2}$ on $[0, \lambda']$, $\psi_+ > 0$ on $(0, \lambda_2]$, and $\psi_+ \le 0$ on $[-u_0, 0] \cup [\lambda', \lambda' + u_0]$. Choose $\tilde{v}_0 \ge B^2$ large enough that $B/\sqrt{\tilde{v}_0} \le u_0$, $2B < \frac{1}{2}\lambda_2\sqrt{\tilde{v}_0}$, and the error in~\eqref{eq:discrete-generator} is $\le \frac{\delta}{4}\sigma_{\min}^2 w^{p/2-1}$; then choose $k_1 \ge \lceil 4B y_0/\sigma_{\min}^2 \rceil$ so that $U_{k_1 + s} \ge \lambda'\sqrt{V_{k_1 + s} - V_{k_1} + \tilde{v}_0}$ for all $s \ge 0$. Because $\inf_k H_k \ge H_0 > \max(h_0, B_- + 2B)$ and $\operatorname{Var}(X_k) \ge \sigma_{\min}^2$, stepping downward and oscillating inside $(0, 2B]$ gives $p_1 := \Prob(\tau_H > k_1,\, Y_{k_1} \in (0, 2B]) > 0$. On this event, setting $W_s := V_{k_1 + s} - V_{k_1} + \tilde{v}_0$ and $\tilde{\tau} := \inf\{s \ge 0 : Y_{k_1 + s} \le 0 \text{ or } Y_{k_1 + s} \ge \lambda'\sqrt{W_s}\} \le \tau_H - k_1$, the process $\Psi_+(Y_{k_1 + (s \wedge \tilde{\tau})}, W_{s \wedge \tilde{\tau}})$ is a submartingale starting at $\Psi_+(Y_{k_1}, \tilde{v}_0) > 0$ and $\le 0$ at both exits. With $M_+ := \sup_{u \in [0, \lambda']} \psi_+(u) < \infty$, optional stopping yields $0 < \Psi_+(Y_{k_1}, \tilde{v}_0) \le M_+ W_n^{p/2}\Prob(\tilde{\tau} > n \mid \mathcal{F}_{k_1})$, yielding $\Prob(\tau_H > k_1 + n) \ge c(n + 1)^{-p/2}$, $\E[\tau_H^{p/2}] = \infty$, and $\mu_{h_0}^{(H)} \notin L^p(\T^D)$ by Lemma~\ref{lem:stopping-lp}.

\emph{Part~\textup{(ii)}.} First consider the exact critical boundary $U_k = \lambda_*(p)\sigma\sqrt{k + k_0}$ with constant $(\sigma^2, \mu_3, \kappa_4)$ and $W_k := \sigma^2(k + k_0)$. Expanding $\Phi_0(y, v) := v^{p/2}\phi_p(u)$ ($u := y/\sqrt{v}$) to third order in $v$ and fifth order in $y$ gives, uniformly on $u \in [0, \lambda_*(p)]$ and $v \ge B^2$,
\[
\E\bigl[\Phi_0(y + X_k, v + \sigma^2) - \Phi_0(y, v)\bigr] \;=\; \frac{\mu_3}{6}\, v^{\frac{p-3}{2}}\phi_p'''(u) + v^{\frac{p-4}{2}} R_1^{(0)}(u) + O\bigl(v^{\frac{p-5}{2}}\bigr),
\]
where $R_1^{(0)}(u) := \frac{\sigma^4}{2} v^{2 - p/2}(\partial_{vv}\Phi_0 + \partial_{vyy}\Phi_0) + \frac{\kappa_4}{24}\phi_p^{(4)}(u)$ depends only on $u$. Applying Lemma~\ref{lem:sl-correctors}(i) at $r = p - 1$ gives $\psi_{1/2}$ solving $\sigma^2\mathcal{A}_{p-1}\psi_{1/2} = -\frac{\mu_3}{6}\phi_p'''$ with $\psi_{1/2}(0) = \psi_{1/2}(\lambda_*(p)) = 0$, so $\Phi_{1/2}(y, v) := v^{(p-1)/2}\psi_{1/2}(u)$ cancels the $v^{(p-3)/2}$ drift identically while contributing $v^{(p-4)/2} R_1^{(1/2)}(u) + O(v^{(p-5)/2})$ ($R_1^{(1/2)} := \frac{\mu_3}{6}\psi_{1/2}'''$). Applying Lemma~\ref{lem:sl-correctors}(i) again at $r = p - 2$ gives $\psi_1$ solving $\sigma^2\mathcal{A}_{p-2}\psi_1 = -(R_1^{(0)} + R_1^{(1/2)})$ with $\psi_1(0) = \psi_1(\lambda_*(p)) = 0$, so $\Phi_1(y, v) := v^{(p-2)/2}\psi_1(u)$ cancels the entire $v^{(p-4)/2}$ drift identically. Finally, taking $\eta$ from Lemma~\ref{lem:sl-correctors}(ii) ($\eta \le -c_\eta < 0$, $\mathcal{A}_{p-3}\eta \ge \frac{5}{4} c_\eta > 0$ on $[-\varepsilon_0, \lambda_*(p) + \varepsilon_0]$), set
\[
M(y, v) \;:=\; \Phi_0(y, v) + \Phi_{1/2}(y, v) + \Phi_1(y, v) + A\, v^{\frac{p-3}{2}}\eta(y/\sqrt{v}).
\]
For $A > 0$ sufficiently large and $k_0$ large enough (with $B/\sqrt{\sigma^2 k_0} \le \varepsilon_0$), $M(Y_{k \wedge \tau_H}, W_{k \wedge \tau_H})$ has strictly positive submartingale drift $\ge (\frac{5}{4} A\sigma^2 c_\eta - C_*) W_k^{(p-5)/2} - C_A W_k^{(p-6)/2} > 0$, starts at $M(y_0, \sigma^2 k_0) = y_0(\sigma^2 k_0)^{(p-1)/2}(1 + O(k_0^{-1/2})) > 0$, and satisfies $M < 0$ strictly at both exits: because $\phi_p, \psi_{1/2}, \psi_1$ all vanish at $0$ and $\lambda_*(p)$ with $\phi_p'(0) = 1 > 0$ and $\phi_p'(\lambda_*(p)) < 0$, for $y \in [-B, 0]$ we have $\Phi_0 + \Phi_{1/2} + \Phi_1 = y\,v^{(p-1)/2}(1 + O(v^{-1/2})) \le 0$ and for $y = \lambda_*(p)\sqrt{v} + r$ ($r \in [0, B]$) we have $\Phi_0 + \Phi_{1/2} + \Phi_1 = r\,v^{(p-1)/2}(\phi_p'(\lambda_*(p)) + O(v^{-1/2})) \le 0$, so adding $A v^{(p-3)/2}\eta < 0$ makes $M < 0$ at both exits. Hence $\Prob(\tau_H > n) \ge c(n + k_0)^{-p/2}$, $\E[\tau_H^{p/2}] = \infty$, and $\mu_{h_0}^{(H)} \notin L^p(\T^D)$ by Lemma~\ref{lem:stopping-lp}.

Next consider the logarithmic corridor $U_k = \lambda_*(p)\sigma\sqrt{k + k_0} - \beta\sigma\sqrt{k + k_0}/\ln(k + k_0)$. For any $\alpha_0, \alpha \in \R$, putting $p(v) := p + 2\alpha_0 / \ln v$ and $F(y, v) := v^{p/2}(\ln v)^\alpha \phi_{p(v)}(y/\sqrt{v})$ yields
\[
\Bigl(\partial_v + \frac{1}{2}\partial_{yy}\Bigr) F \;=\; v^{\frac{p}{2} - 1}(\ln v)^{\alpha - 1}(\alpha - \alpha_0)\,\phi_{p(v)}(u) - 2\alpha_0\, v^{\frac{p}{2} - 1}(\ln v)^{\alpha - 2}\partial_p \phi_{p(v)}(u),
\]
while by Lemma~\ref{lem:sturm-liouville}(i) the first positive zero of $\phi_{p(v)}$ sits at $\lambda_*(p(v)) = \lambda_*(p) - \frac{\alpha_0\beta_c(p)}{\ln v} + O((\ln v)^{-2})$. Since $|X_k| \le B$ with $\E[X_k] = 0$ and $\E[X_k^2] = \sigma^2$, for the barriers $\Psi_-$ and $\Psi_+$ defined below, the same Taylor expansion as in~\eqref{eq:discrete-generator} gives $|\E[\Psi_\pm(y + X_k, v + \sigma^2) - \Psi_\pm(y, v)] - \sigma^2(\partial_v + \frac{1}{2}\partial_{yy})\Psi_\pm(y, v)| \le C v^{(p-3)/2}(\ln v)^\alpha = o\bigl(v^{p/2-1}(\ln v)^{\alpha-2}\bigr)$ uniformly on $0 \le y \le (\lambda_*(p) + 1)\sqrt{v}$, so the discrete step drift has the same sign and leading order as the continuous PDE drift for large $v$.
\begin{itemize}
\item \emph{Subcritical ($\beta > \beta_c(p)$):} Fix $\alpha \in (1, \beta/\beta_c(p))$, put $\alpha_2 := \frac{1}{2}(\alpha + \beta/\beta_c(p))$, $\Delta := \alpha_2 - \alpha > 0$, and $p(v) := p + 2\alpha_2/\ln v$. Take $c_0 > 0$ and $w > 0$ on $[0, \lambda_*(p)]$ solving $\mathcal{A}_p w = \Delta\phi_p - c_0$ from Lemma~\ref{lem:sl-correctors}(iii), and set $\Psi_-(z, v) := v^{p/2}(\ln v)^\alpha\bigl(\phi_{p(v)}(z/\sqrt{v}) + w(z/\sqrt{v})/\ln v\bigr)$. Then $(\partial_v + \frac{1}{2}\partial_{yy})\Psi_- = -c_0 v^{p/2-1}(\ln v)^{\alpha-1} + O(v^{p/2-1}(\ln v)^{\alpha-2})$. With $Z_k := Y_k + B$ and $W_k := \sigma^2(k + \tilde{k}_0)$ ($\tilde{k}_0 \ge k_0$ large), since $\alpha_2\beta_c(p) < \beta$ we have $Z_k/\sqrt{W_k} \le \lambda_*(p(W_k))$ for all $k \le \tau_H$, so $\Psi_-(Z_k, W_k) > 0$ is a supermartingale with drift $\le -\frac{c_0}{2}\sigma^2 W_{k-1}^{p/2-1}(\ln W_{k-1})^{\alpha-1}$. Telescoping gives $\E[\tau_H^{p/2}(\ln(\tau_H + 2))^{\alpha - 1}] < \infty$, hence $\mu_{h_0}^{(H)} \in L^p(\T^D)$ with $\mu_{h_0, s}^{(H)} = 0$ by Lemma~\ref{lem:stopping-lp}.
\item \emph{Supercritical ($\beta < \beta_c(p)$):} Fix $\alpha \in (\max(0, \beta/\beta_c(p)), 1)$, set $\alpha' := \frac{1}{2}(\max(0, \beta/\beta_c(p)) + \alpha) \in (0, \alpha)$, $p(v) := p + 2\alpha/\ln v$, and $u_{\mathrm{exit}}(v) := \lambda_*(p) - \alpha'\beta_c(p)/\ln v$ (strictly below $U_k/\sqrt{W_k}$ for large $k$). Define $\Psi_+(y, v) := v^{p/2}(\ln v)^\alpha\bigl(\phi_{p(v)}(y/\sqrt{v}) + \frac{\delta}{(\ln v)^2}(y/\sqrt{v})^2\bigr)$. Since $\alpha_0 = \alpha$ annihilates the $(\ln v)^{\alpha-1}$ term, the leading $(\ln v)^{\alpha-2}$ drift is $v^{p/2-1}(\ln v)^{\alpha-2}\bigl(-2\alpha\partial_p\phi_p(u) + \delta(1 + \frac{p-2}{2}u^2)\bigr)$. Because $1 + \frac{p-2}{2}u^2 \ge \frac{1}{2}$ on $[0, u_1]$ (for $u_1 := \min(1, \lambda_*(p)/2)$) while $-\partial_p\phi_p \ge 0$ on $[0, \lambda_*(p)]$ and $\min_{[u_1, \lambda_*(p)]}(-\partial_p\phi_p) > 0$ (Lemma~\ref{lem:sturm-liouville}(i)), choosing $\delta > 0$ sufficiently small makes the $(\ln v)^{\alpha-2}$ drift $\ge +\frac{\delta}{2} v^{p/2-1}(\ln v)^{\alpha-2}$ on $[0, \lambda_*(p)]$ for every $p > 1$ (including $p < 2$), while at both exits $u \in [-B/\sqrt{v}, 0]$ and $u \ge u_{\mathrm{exit}}(v)$ we have $\Psi_+ \le 0$ (as $u_{\mathrm{exit}}(v) - \lambda_*(p(v)) \asymp (\alpha - \alpha')\beta_c(p)/\ln v \gg (\ln v)^{-2}$). Stepping into $Y_{k_1} \in (0, 2B]$ with probability $p_1 > 0$ and stopping at $\tilde{\tau} := \inf\{s \ge 0 : Y_{k_1+s} \le 0 \text{ or } Y_{k_1+s} \ge u_{\mathrm{exit}}(W_s)\sqrt{W_s}\} \le \tau_H - k_1$ ($W_s := \sigma^2(k_1 + s + k_0)$) yields $\Prob(\tau_H > k_1 + n) \ge c(n + k_0)^{-p/2}(\ln(n + k_0))^{-\alpha}$; because $\alpha < 1$, $\sum_{n=1}^\infty n^{p/2-1}\Prob(\tau_H > n) = \infty$, so $\E[\tau_H^{p/2}] = \infty$ and $\mu_{h_0}^{(H)} \notin L^p(\T^D)$ by Lemma~\ref{lem:stopping-lp}.
\end{itemize}

\emph{Part~\textup{(iii)}.} At $p = 2$, Parts~(i) and~(ii) give $\Prob(\tau_H > j) \ge c(j + k_0)^{-1}$ for all $j \ge 0$. For any large $N$, choose the largest integer $k \ge 1$ with $M_k^2 \le N$; because $2 \le L_j \le L_{\max}$, we have $k \asymp_{L_{\max}} \ln(N + 2)$ and $M_k \le \sqrt{N}$. Set $g := h_0^{-1} f_{k \wedge \tau_H}$ (piecewise constant on the $M_k$-adic cubes $Q_{\mathbf{a}} \subset [0, 1)^D$, with $\|g\|_\infty \le h_0^{-1}(U_k + B_- + B) \lesssim \sqrt{k}$) and $w := K_N^{(D)} * g$, where $K_N^{(D)}(\boldsymbol{\theta}) := \prod_{i=1}^D K_N(\theta_i)$ is the $D$-dimensional Fej\'er kernel. By martingale orthogonality, $\|g\|_{L^2(\T^D)}^2 = 1 + h_0^{-2}\sum_{j=0}^{k-1}\sigma_{j+1}^2\Prob(\tau_H > j) \ge c_0\ln(k + 2) \ge c'_0\ln\ln(N + 3) - C_0$.

For any $k_1 \ge k$, covering the union of $M_k$-cube boundaries $\bigcup_{\mathbf{a}} \partial Q_{\mathbf{a}}$ by the open union $\widetilde{\mathcal{C}}_{k_1}$ of adjacent $M_{k_1}$-adic cubes (total Lebesgue measure $\le 4 D M_k / M_{k_1}$) gives
\[
\mu_{h_0}^{(H)}(\widetilde{\mathcal{C}}_{k_1}) \;\le\; \liminf_{K \to \infty} \frac{1}{h_0}\int_{\widetilde{\mathcal{C}}_{k_1}} f_{K \wedge \tau_H}\,dm \;=\; \frac{1}{h_0}\int_{\widetilde{\mathcal{C}}_{k_1}} f_{k_1 \wedge \tau_H}\,dm \;\lesssim_D\; \sqrt{k_1}\,\frac{M_k}{M_{k_1}}.
\]
Sending $k_1 \to \infty$ proves $\mu_{h_0}^{(H)}(\partial Q_{\mathbf{a}}) = 0$, whence $\mu_{h_0}^{(H)}(Q_{\mathbf{a}}) = h_0^{-1}\int_{Q_{\mathbf{a}}} f_{k \wedge \tau_H}\,dm$ and $\int_{\T^D} g\,d\mu_{h_0}^{(H)} = \|g\|_2^2$. Set $\delta := \pi/\sqrt{N M_k}$ (so $M_k\delta \le \pi N^{-1/4}$ and $N\delta \ge \pi N^{1/4}$). Inside every $M_k$-cube at $\ell^\infty$-distance $\ge \delta$ from $\partial Q_{\mathbf{a}}$, $|g - w| \le 2\|g\|_\infty \cdot D\int_{|t| > \delta} K_N(t)\,\frac{dt}{2\pi} \le \frac{2\pi D\|g\|_\infty}{N\delta} \lesssim_D \sqrt{k}\, N^{-1/4}$; on the remaining $\delta$-collar $\mathcal{C}_\delta \subset \widetilde{\mathcal{C}}_{k_1}$ (picking $k_1$ with $M_{k_1} \asymp \delta^{-1} \asymp \sqrt{N M_k}$, so $k_1 \lesssim \ln N$ and $M_k/M_{k_1} \lesssim N^{-1/4}$), $|g - w| \le 2\|g\|_\infty \lesssim \sqrt{\ln N}$ and $\mu_{h_0}^{(H)}(\mathcal{C}_\delta) \lesssim_D \sqrt{\ln N}\,N^{-1/4}$. Hence $\bigl|\int_{\T^D} (g - w)\,d\mu_{h_0}^{(H)}\bigr| \lesssim_D (\ln N) N^{-1/4} = O_D(1)$. By Parseval and Cauchy--Schwarz against $g$,
\begin{align*}
1 + \sum_{0 < \|\mathbf{n}\|_\infty \le N} |\widehat{\mu_{h_0}^{(H)}}(\mathbf{n})|^2
&\;\ge\; \|K_N^{(D)} * \mu_{h_0}^{(H)}\|_{L^2(\T^D)}^2
\;\ge\; \frac{\bigl(\int_{\T^D} w\,d\mu_{h_0}^{(H)}\bigr)^2}{\|g\|_2^2} \\
&\;=\; \frac{\bigl(\|g\|_2^2 - O_D(1)\bigr)^2}{\|g\|_2^2}
\;\ge\; \|g\|_2^2 - O_D(1)
\;\ge\; c_1\ln\ln(N + 3) - C_1. \qedhere
\end{align*}
\end{proof}

\section{Dimension-independent Besov--\texorpdfstring{$L^p$}{Lp} phase diagram and fractal dimension on \texorpdfstring{$\T^D$}{T\textasciicircum D}}\label{sec:pillar2-besov}

In Sections~\ref{sec:bloch-l4} and~\ref{sec:pillar1-subcubic} we saw that positivity of a Borel probability measure $\mu \in M^+(\T)$ combined with Bloch regularity pushes $\hat{\mu}$ into $\ell^q$ for every $q > 5/2$. Here we place this phenomenon inside a unified, completely dimension-independent theory on $\T^D$ for every $D \ge 1$ (together with its bounded-torsion counterpart on $(\Z/m\Z)^\infty$). Specifically, we establish:
\begin{itemize}
\item the exact critical exponent $q_c = 4 - p$ for the class $M^+(\T^D) \cap B_{2,\infty}^0(\T^D) \cap L^p(\T^D)$ across all $p \in [1, 2)$ and $D \ge 1$, together with summability $\hat{\mu} \in \ell^q(\Z^D)$ for every $q > (p + 4)/(p + 1)$ on $\B^+(\T^D) \cap L^p(\T^D)$ (Theorem~\ref{thm:pillar2-exact-4mp});
\item the full three-parameter $(r, s, p)$ Besov--$L^p$ phase diagram and $k$-fold convolution atlas on $\T^D$, the $B_{2, s}^0 \cap L^p$ tent law, high-gradient full-step $\ell^q$ bound, and Heavy-Step Projection bound for cylinder-supported micro-step martingales, and dimension-independent Calder\'on--Zygmund endpoints along the critical surfaces $q_+(\infty, s, p)$ and $q_+(2, s, p)$ (Theorem~\ref{thm:pillar2-3d-surface});
\item universal full correlation and Hausdorff dimension $D_2(\mu) = \dim_H(\mu) = D$ on $M^+(\T^D) \cap B_{2,\infty}^0(\T^D)$ with exact logarithmic Hausdorff-gauge thresholds, contrasted with the discontinuous phase-transition cliff in negative-order Besov spaces $B_{r, s}^{-\sigma}(\T^D)$ ($\sigma > 0$), where we determine the exact weighted-$\ell^q$ threshold, $k$-fold Sobolev regularity, and infimal fractal dimension $D - r'\sigma$ (Theorem~\ref{thm:pillar2-fractal-cliff}).
\end{itemize}

\medskip\noindent\emph{Notation on $\T^D$.}
Fix an integer $D \ge 1$, equip $\T^D = [-\pi, \pi]^D$ with normalized Haar measure $m = m_{\T^D}$, and write $\|\boldsymbol{\theta}\|_{\T^D} := \max_{1 \le i \le D} |\theta_i|_{\T} \in [0, \pi]$. Let $K_N(\theta) := N^{-1}\bigl(\sin(N\theta/2)/\sin(\theta/2)\bigr)^2$ ($N \ge 1$) be the one-dimensional Fej\'er kernel ($\|K_N\|_{L^1} = 1$, $\widehat{K_N}(n) = (1 - |n|/N)_+$) and $V_N := 2 K_{2N} - K_N$ the de la Vall\'ee Poussin kernel ($\|V_N\|_{L^1} \le 3$, $\widehat{V_N} \equiv 1$ on $[-N, N]$, $\operatorname{supp}(\widehat{V_N}) \subset (-2N, 2N)$). Define the tensor kernels $K_N^{(D)}(\boldsymbol{\theta}) := \prod_{i=1}^D K_N(\theta_i)$ and $V_N^{(D)}(\boldsymbol{\theta}) := \prod_{i=1}^D V_N(\theta_i)$, the dyadic Littlewood--Paley blocks $\Psi_0^{(D)} := V_1^{(D)} - 1$ and $\Psi_k^{(D)} := V_{2^k}^{(D)} - V_{2^{k-1}}^{(D)}$ ($k \ge 1$, supported spectrally in $\{2^{k-1} < \|\mathbf{n}\|_\infty < 2^{k+1}\}$), and the dyadic $\ell^\infty$-annuli
\[
A_k^{(D)} := \bigl\{\mathbf{n} \in \Z^D : 2^k \le \|\mathbf{n}\|_\infty < 2^{k+1}\bigr\}, \qquad E_k^{(D)}(\mu) := \sum_{\mathbf{n} \in A_k^{(D)}} |\hat{\mu}(\mathbf{n})|^2.
\]
For a Borel probability measure $\mu \in M^+(\T^D)$, exponents $r, s \in [1, \infty]$, smoothness $\sigma \in \R$, and $M \ge 1$, write $\mu \in B_{r, s}^{\sigma}(M)$ if $\bigl(\sum_{k=0}^\infty (2^{\sigma k}\|\Psi_k^{(D)} * \mu\|_{L^r(\T^D)})^s\bigr)^{1/s} \le M$ (with $\sup_{k \ge 0}$ at $s = \infty$). At $r = 2, s = \infty, \sigma = 0$, since $\widehat{\Psi_k^{(D)}} + \widehat{\Psi_{k+1}^{(D)}} \equiv 1$ on $A_k^{(D)}$, every $\mu \in B_{2,\infty}^0(M)$ satisfies $\sup_{k \ge 0} E_k^{(D)}(\mu) \le 4 M^2$; at $r = s = \infty, \sigma = 0$ we write $\B^+(\T^D; M) := M^+(\T^D) \cap B_{\infty, \infty}^0(M)$ (which coincides with the Bloch--Herglotz class when $D = 1$). Let $u_t := P_t^{\mathrm{heat}} * \mu$ be the heat extension ($\widehat{P_t^{\mathrm{heat}}}(\mathbf{n}) = e^{-t|\mathbf{n}|_2^2}$, $t > 0$) and $\mathbf{g}_t := \sqrt{t}\,\nabla u_t = (g_{t, 1}, \dots, g_{t, D})$. For $p \in [1, 2)$ and $K \ge 1$, write $\mu \in L^p(K)$ if $\sup_{t > 0}\|u_t\|_{L^p(\T^D)}^p \le K$ (taking $K = 1$ at $p = 1$). Throughout, for a class $\mathcal{C} \subset M^+(\T^D)$, the critical summability exponent is $q_c(\mathcal{C}) := \inf\{q > 0 : \hat{\mu} \in \ell^q(\Z^D) \text{ for all } \mu \in \mathcal{C}\}$.

\begin{theorem}[Dimension-independent critical curves on $B_{2,\infty}^0 \cap L^p$ and $\B^+ \cap L^p$]\label{thm:pillar2-exact-4mp}
Fix any dimension $D \ge 1$, $p \in [1, 2)$, $M \ge 1$, and $K \ge 1$.
\begin{enumerate}
\item[(a)] \emph{Exact $B_{2,\infty}^0 \cap L^p$ critical curve:} Every $\mu \in M^+(\T^D) \cap B_{2,\infty}^0(M) \cap L^p(K)$ satisfies
\[
\sum_{\mathbf{n} \in \Z^D \setminus \{\mathbf{0}\}} |\hat{\mu}(\mathbf{n})|^q \le C_1(D, M, K, p, q) < \infty \qquad (\forall q > 4 - p),
\]
and hence $\mu * \mu,\, \mu * \tilde{\mu} \in L^u(\T^D)$ for all $u < \frac{4 - p}{2 - p}$. Conversely, there exists an explicit probability density $\mu \in M^+(\T^D) \cap B_{2,\infty}^0(\T^D) \cap L^p(\T^D)$ with $\hat{\mu} \ge 0$ such that $\sum_{\mathbf{n} \ne \mathbf{0}} \hat{\mu}(\mathbf{n})^q = +\infty$ for every $q < 4 - p$. Thus
\[
q_c\Bigl(M^+(\T^D) \cap B_{2,\infty}^0(\T^D) \cap L^p(\T^D)\Bigr) = 4 - p.
\]
\item[(b)] \emph{Bloch--Herglotz $L^p$ curve:} Every $\mu \in \B^+(\T^D; M) \cap L^p(K)$ satisfies
\[
\sum_{\mathbf{n} \in \Z^D \setminus \{\mathbf{0}\}} |\hat{\mu}(\mathbf{n})|^q \le C_2(D, M, K, p, q) < \infty \qquad \left(\forall q > \frac{p + 4}{p + 1}\right),
\]
and hence $\mu * \mu,\, \mu * \tilde{\mu} \in L^u(\T^D)$ for all $u < \frac{p + 4}{2 - p}$. In particular, at $p = 1$, every $\mu \in \B^+(\T^D)$ obeys $\hat{\mu} \in \ell^q(\Z^D)$ for all $q > 5/2$ and $\mu * \mu,\, \mu * \tilde{\mu} \in L^u(\T^D)$ for all $u < 5$.
\end{enumerate}
\end{theorem}

\begin{proof}
We build the heat-flow Littlewood--Paley, $D$-dimensional Hardy--Stein, vector Hadamard Bohr-set, and $\alpha$-localized Rudin--Chang tools from first principles in Steps~1--3, and then complete parts~(a) and~(b) in Steps~4 and~5.

\emph{Step 1: Heat-flow Littlewood--Paley and $D$-dimensional Hardy--Stein.}
For any one-dimensional trigonometric polynomial $P(\theta) = \sum_{n=A}^B c_n e^{i n\theta}$ ($L := B - A + 1$, $c_{A-1} = c_{B+1} := 0$), we have $(1 - e^{-i\theta}) P(\theta) = \sum_{n=A-1}^B (c_n - c_{n+1}) e^{i n\theta}$. Splitting $|\theta| \le L^{-1}$ versus $|\theta| > L^{-1}$ and using $|1 - e^{-i\theta}| \ge \frac{2}{\pi}|\theta|$ ($\int_{|\theta| > L^{-1}} |1 - e^{-i\theta}|^{-2}\,dm < L$) together with Cauchy--Schwarz and Parseval yields the Sobolev $L^1$ bound
\begin{equation}\label{eq:sobolev-1d}
\|P\|_{L^1(\T)} \le L^{-1/2}\left(\sum_{n=A}^B |c_n|^2\right)^{1/2} + L^{1/2}\left(\sum_{n=A-1}^B |c_n - c_{n+1}|^2\right)^{1/2}.
\end{equation}
For $t \in (4^{-k_0 - 1}, 4^{-k_0}]$ ($k_0 \ge 0$) and $\ell \in \{1, \dots, D\}$, write
\[
g_{t, \ell} = \sum_{k=0}^\infty \Bigl((\sqrt{t}\,\partial_\ell P_t^{\mathrm{heat}}) * \widetilde{\Psi}_k^{(D)}\Bigr) * (\Psi_k^{(D)} * \mu), \qquad \widetilde{\Psi}_k^{(D)} := V_{2^{k+1}}^{(D)} - V_{2^{k-2}}^{(D)}
\]
(setting $V_{2^{k-2}}^{(D)} := 0$ for $k \in \{0, 1\}$, so $\widehat{\widetilde{\Psi}_k^{(D)}} \equiv 1$ on $\operatorname{supp}(\widehat{\Psi_k^{(D)}})$). Writing $K_{t, k, \ell} := (\sqrt{t}\,\partial_\ell P_t^{\mathrm{heat}}) * \widetilde{\Psi}_k^{(D)}$, for $k \le k_0 + 1$ the one-dimensional Bernstein bound $\|V_N'\|_{L^1(\T)} \le 6 N$ and $\|P_t^{\mathrm{heat}}\|_{L^1} = 1$ give $\|K_{t, k, \ell}\|_{L^1(\T^D)} \le C_D \sqrt{t}\,2^k \le C_D 2^{k - k_0}$. For $k \ge k_0 + 2$ (hence $k \ge 2$), the telescoping identity
\[
\widetilde{\Psi}_k^{(D)}(\boldsymbol{\theta}) = \sum_{i=1}^D \left(\prod_{j < i} V_{2^{k-2}}(\theta_j)\right)\bigl(V_{2^{k+1}} - V_{2^{k-2}}\bigr)(\theta_i)\left(\prod_{j > i} V_{2^{k+1}}(\theta_j)\right)
\]
factors each summand into one-dimensional convolutions. In coordinate $i$, applying~\eqref{eq:sobolev-1d} bounds the $L^1(\T)$ norm by $C(1 + 2^{k - k_0})^3 e^{-4^{k - k_0 - 3}}$. In coordinate $\ell \ne i$, Poisson summation expresses the one-dimensional heat kernel with respect to $dm = d\theta/(2\pi)$ as $2\pi\vartheta_t(\theta) = 2\pi(4\pi t)^{-1/2}\sum_{j \in \Z} e^{-(\theta + 2\pi j)^2/(4t)}$, giving $\|\sqrt{t}(2\pi\vartheta_t)'\|_{L^1(dm)} \le \pi^{-1/2} < 1$, while $\|2\pi\vartheta_t\|_{L^1(dm)} = 1$ in all remaining coordinates. Thus $\|K_{t, k, \ell}\|_{L^1(\T^D)} \le C_D' e^{-4^{k - k_0 - 4}}$. Summing over $k \ge 0$ gives $\sup_{t \in (0, 1]} \|\mathbf{g}_t\|_{L^\infty(\T^D)} \le C_D M$ whenever $\mu \in \B^+(\T^D; M)$. For $\mu \in B_{2,\infty}^0(M)$, Parseval directly yields $\|\mathbf{g}_t\|_{L^2(\T^D)}^2 = \sum_{\mathbf{n} \ne \mathbf{0}} t|\mathbf{n}|_2^2 e^{-2 t|\mathbf{n}|_2^2}|\hat{\mu}(\mathbf{n})|^2 \le C_D M^2$ for all $t > 0$ (since $|\mathbf{n}|_2^2 \in [4^k, 4 D\cdot 4^k)$ on $A_k^{(D)}$, $E_k^{(D)}(\mu) \le 4 M^2$, and $\sum_{k \ge 0} 4^k t e^{-2\cdot 4^k t} \le 2$).

Substituting $u = q t|\mathbf{n}|_2^2$ gives $\int_0^\infty |\widehat{\mathbf{g}_t}(\mathbf{n})|_2^q\frac{dt}{t} = \frac{\Gamma(q/2)}{q^{q/2}}|\hat{\mu}(\mathbf{n})|^q$ for every $\mathbf{n} \ne \mathbf{0}$ and $q \ge 2$. Since the tail $t \ge 1$ sums to a finite constant $C_1(D, q)$, we obtain
\begin{equation}\label{eq:heat-rep}
\sum_{\mathbf{n} \ne \mathbf{0}} |\hat{\mu}(\mathbf{n})|^q \le C(D, q)\left(1 + \sum_{\ell=1}^D \int_0^1 \sum_{\mathbf{n} \ne \mathbf{0}} |\widehat{g_{t, \ell}}(\mathbf{n})|^q\,\frac{dt}{t}\right).
\end{equation}
For any $C^2$ convex function $\Phi : (0, \infty) \to \R$, $\frac{d}{dt}\int_{\T^D} \Phi(u_t)\,dm = \int_{\T^D} \Phi'(u_t)\Delta u_t\,dm = -\int_{\T^D} \Phi''(u_t)|\nabla u_t|_2^2\,dm$; integrating over $(\varepsilon, \infty)$ (as $u_t \to 1$ uniformly as $t \to \infty$) yields the $D$-dimensional Hardy--Stein identity
\[
\int_\varepsilon^\infty \int_{\T^D} \Phi''(u_t)|\nabla u_t|_2^2\,dm\,dt = \int_{\T^D} \Phi(u_\varepsilon)\,dm - \Phi(1).
\]
Partition $\T^D = U_{-1}(t) \sqcup \bigsqcup_{j=0}^\infty U_j(t)$ with $U_{-1}(t) := \{u_t < 1\}$ and $U_j(t) := \{2^j \le u_t < 2^{j+1}\}$, and define $\Gamma_j(t) := \int_{U_j(t)} |\mathbf{g}_t|_2^2 / u_t\,dm$ and $\alpha_j(t) := \int_{U_j(t)} u_t\,dm \le \min(1, K 2^{-(p-1)j})$. Applying the Hardy--Stein identity to $\Phi(u) = -2\sqrt{u}$ (on $U_{-1}$), $\Phi(u) = u^p$ ($p \in (1, 2)$), and $\Phi_\delta(u) = -(u + 1)^{1-\delta}/(1 - \delta)$ ($p = 1$, $\delta \in (0, 1)$, noting $(u_t + 1)^{1+\delta} \le 8\cdot 2^{\delta j} u_t$ on $U_j$) and letting $\varepsilon \downarrow 0$ yields
\begin{equation}\label{eq:hs-td}
\int_0^1 \Gamma_{-1}(t)\,\frac{dt}{t} \le 4, \qquad \int_0^1 \sum_{j=0}^\infty 2^{(p-1)j}\,\Gamma_j(t)\,\frac{dt}{t} \le \frac{2 K}{p(p - 1)} \;\; (p > 1), \qquad \int_0^1 \sum_{j=0}^\infty 2^{-\delta j}\,\Gamma_j(t)\,\frac{dt}{t} \le \frac{16}{\delta(1 - \delta)} \;\; (p = 1).
\end{equation}

\emph{Step 2: Vector Hadamard volume-telescoping and regular Bohr-set laws on $\T^D$.}
Let $\Delta = \{\mathbf{n}_1, \dots, \mathbf{n}_d\} \subset \Z^D \setminus \{\mathbf{0}\}$ ($d \ge 1$) be any finite set, and put $D_{\mathrm{eff}} := 16 d\log_2(2d)$, which is completely independent of $D$. Set $\rho_0 := \frac{1}{16 d}$, $\delta := \frac{1}{64 d^2}$, $\Phi(\boldsymbol{\theta}) := (\mathbf{n}_1\cdot\boldsymbol{\theta}/(2\pi), \dots, \mathbf{n}_d\cdot\boldsymbol{\theta}/(2\pi)) \in (\R/\Z)^d$, and $B(\Delta; r) := \{\boldsymbol{\theta} \in \T^D : \|\Phi(\boldsymbol{\theta})\|_{(\R/\Z)^d, \infty} \le r\}$. Tiling $(\R/\Z)^d$ by $(16 d)^d$ cubes of side $\rho_0$ gives $m(B(\Delta; \rho_0)) \ge (16 d)^{-d}$, while covering $[-2\rho_0, 2\rho_0]^d$ by $4^d$ translates of $[-\rho_0/2, \rho_0/2]^d$ gives $m(B(\Delta; 2\rho_0)) \le 4^d m(B(\Delta; \rho_0))$. By pigeonhole over $\rho_s := \rho_0 + s\delta$ ($0 \le s < 4 d$), there exists $\rho \in [\frac{1}{16 d}, \frac{1}{8 d}]$ such that $B := B(\Delta; \rho)$ obeys $m(B(\Delta; \rho + \delta)) \le \sqrt{2}\,m(B)$. Set $L := 256 d^2$ ($L\delta = 4$), $p_0 := d\lceil\log_2(16 d)\rceil + 4 \le 10 d^2$, $N := p_0(L - 1) < 2560 d^4$, $F_L(x) := (\frac{\sin(Lx/2)}{L\sin(x/2)})^2$, and $J_{L, p_0}(x) := F_L(x)^{p_0} / \int_{\T} F_L^{p_0}\,dm$. Since $F_L^{p_0} \ge 1/2$ on $|x| \le (L\sqrt{p_0})^{-1}$ and $F_L \le 1/16$ on $\pi\delta \le |x| \le \pi$, we have $\int_{|x| \ge \pi\delta} J_{L, p_0}\,dm \le 2\pi L\sqrt{p_0}\,16^{-p_0} < \min(\frac{1}{20 d}, \frac{m(B)}{10000})$. Defining $\psi := (1 - \frac{1}{20 d})^{-1}(\mathbf{1}_{\{|x| \le 2\pi(\rho + \delta/2)\}} * J_{L, p_0})$ (degree at most $N$) and $\widetilde{W}(\boldsymbol{\theta}) := m(B)^{-1}\prod_{i=1}^d \psi(\mathbf{n}_i\cdot\boldsymbol{\theta})$ gives $\widetilde{W} \ge m(B)^{-1}\mathbf{1}_B$ and $\|\widetilde{W}\|_{L^1(\T^D)} < 2$.

Define $T : \R^d \to \R^D$ by $T(v) := \sum_{i=1}^d v_i\mathbf{n}_i$. Because $T(e_i) = \mathbf{n}_i \ne \mathbf{0}$, $\{v \in [-N, N]^d \cap \Z^d : T(v) \ne \mathbf{0}\}$ spans $\R^d$. Set $V_0 := \{0\}$, $U_0 := 0$, and recursively for $s = 1, \dots, d$ pick $v^{(s)} \in ([-N, N]^d \cap \Z^d) \setminus V_{s-1}$ with $T(v^{(s)}) \ne \mathbf{0}$ minimizing $b_s := \|T(v^{(s)})\|_\infty \ge 1$. Put $V_s := \operatorname{span}_{\R}(v^{(1)}, \dots, v^{(s)})$, $K_s := [-N, N]^d \cap V_s$, $U_s := \max_{w \in K_s} \|T(w)\|_\infty$, and pick $w^{(s)} \in K_s$ maximizing $\operatorname{dist}(w, V_{s-1})$, setting $\lambda_s := \operatorname{dist}(w^{(s)}, V_{s-1}) / \operatorname{dist}(v^{(s)}, V_{s-1}) \ge 1$. Hadamard's determinant inequality in $\R^d$ (using $|\det(v^{(1)}, \dots, v^{(d)})| \ge 1$ and $\|w^{(s)}\|_2 \le \sqrt{d}\,N$) gives $\prod_{s=1}^d \lambda_s \le d^{d/2} N^d$. Writing any $w \in K_s$ as $w = \gamma v^{(s)} + u$ with $|\gamma| \le \lambda_s$ and $u/(1 + \lambda_s) \in K_{s-1}$, the $\ell^\infty$-triangle inequality gives $U_s \le \lambda_s b_s + (1 + \lambda_s) U_{s-1} \le 3\lambda_s\max(b_s, U_{s-1})$. Since $b_1 \le \dots \le b_d$, the Lebesgue measure $L_s := m_{\R}(\bigcup_{i=1}^s [\log_2 b_i, \log_2 U_i])$ increases by at most $\log_2(3\lambda_s)$ at step $s$, so $L_d \le \log_2(3^d d^{d/2} N^d)$. Hence $\operatorname{supp}(\widehat{\widetilde{W}}) \setminus \{\mathbf{0}\} \subset \{T(v) : v \in [-N, N]^d \cap \Z^d\} \setminus \{\mathbf{0}\}$ intersects at most $2 d + L_d \le 16 d\log_2(2 d) = D_{\mathrm{eff}}$ dyadic $\ell^\infty$-annuli $A_k^{(D)}$.

For $Y_B := m(B)^{-1}\mathbf{1}_B * u_t \le \widetilde{W} * u_t$ ($t > 0$), this yields two immediate laws:
\begin{itemize}
\item \emph{$B_{2,\infty}^0(M)$ $L^2$ law:} Since $|\widehat{\widetilde{W}}(\mathbf{n})| < 2$ meets at most $D_{\mathrm{eff}}$ annuli and $E_k^{(D)}(\mu) \le 4 M^2$, Parseval gives $\|Y_B\|_{L^2(\T^D)}^2 \le 4(1 + 4 M^2 D_{\mathrm{eff}})$.
\item \emph{$\B^+(\T^D; M)$ sub-Gaussian law:} Write $\widetilde{W} * u_t = \widehat{\widetilde{W}}(\mathbf{0}) + \sum_{k \in \mathcal{J}} f_k$, where $f_k := \widetilde{W} * \Psi_k^{(D)} * u_t$ obeys $\|f_k\|_\infty \le 2 M$ and $|\mathcal{J}| \le 2 D_{\mathrm{eff}}$ (each $A_m^{(D)}$ meets at most two $\operatorname{supp}(\widehat{\Psi_k^{(D)}})$). Split $\mathcal{J} = \bigsqcup_{a=0}^3 \mathcal{J}_a$ modulo~$4$ and set $G_a := \sum_{k \in \mathcal{J}_a} f_k$. For any nonempty $S \subset \mathcal{J}_a$ with $k_{\max} = \max S$, the $\ell^\infty$-norms of frequencies strictly below $k_{\max}$ sum to less than $\sum_{i \ge 1} 2^{k_{\max} - 4i + 1} = \frac{2}{15} 2^{k_{\max}} < 2^{k_{\max} - 1}$, so $\mathbf{0} \notin \operatorname{supp}(\widehat{\prod_{k \in S} f_k})$ and hence $\int_{\T^D} \prod_{k \in \mathcal{J}_a}(1 + \lambda f_k)\,dm = 1$. Using $e^{x - x^2} \le 1 + x$ ($|x| \le 1/2$) and $x \le 2 x^2$ ($|x| > 1/2$) gives $\int_{\T^D} e^{\lambda G_a}\,dm \le e^{8\lambda^2 M^2 |\mathcal{J}_a|}$ for all $\lambda \in \R$; four-way H\"older across $a = 0, \dots, 3$ gives $\int_{\T^D} e^{\lambda(Y_B - 2)}\,dm \le e^{64\lambda^2 M^2 D_{\mathrm{eff}}}$ ($\forall \lambda > 0$). Applying Jensen's inequality under $d\mu_g := (g/\Gamma)\,dm$ to $\ln(\Gamma e^{\lambda(Y_B - 2)}/g)$ and optimizing $\lambda > 0$, every $g \ge 0$ with $\int_{\T^D} g\,dm = \Gamma > 0$ and $\|g\|_\infty < \infty$ satisfies
\begin{equation}\label{eq:bohr-sg}
\int_{\T^D} g\,Y_B\,dm \le \Gamma\Bigl(2 + 16 M\sqrt{D_{\mathrm{eff}}\,\ln_+(\|g\|_\infty / \Gamma)}\Bigr).
\end{equation}
\end{itemize}

\emph{Step 3: $\alpha$-localized weighted Rudin--Chang and Bohr-set projection.}
Let $h \in L^2(\T^D)$ be supported on a measurable set $S \subset \{0 < f < H\}$ with $\alpha := \int_S f\,dm \in (0, 1]$ and $\Gamma := \int_S \frac{|h|^2}{f}\,dm > 0$, and put $\Lambda_\lambda := \{\mathbf{n} \in \Z^D \setminus \{\mathbf{0}\} : |\hat{h}(\mathbf{n})| \ge \lambda\}$ ($\lambda > 0$). For any dissociated subset $\Delta = \{\mathbf{n}_1, \dots, \mathbf{n}_d\} \subset \Lambda_\lambda$ (meaning $\sum_{i=1}^d \varepsilon_i\mathbf{n}_i = \mathbf{0}$ with $\varepsilon_i \in \{-1, 0, 1\}$ forces $\varepsilon_i \equiv 0$), put $c_i := \hat{h}(\mathbf{n}_i)/|\hat{h}(\mathbf{n}_i)|$ and $Y_{\mathrm{re}} + i Y_{\mathrm{im}} := \sum_{i=1}^d c_i e^{i\mathbf{n}_i\cdot\boldsymbol{\theta}}$. Both $Y \in \{Y_{\mathrm{re}}, Y_{\mathrm{im}}\}$ satisfy $\int_{\T^D} e^{\tau Y}\,dm \le e^{2\tau^2 d}$ for all $\tau \in \R$ (by $e^{x - x^2} \le 1 + x$ and dissociation); averaging against $\tau = G/\sqrt{8 d}$ with $G \sim \mathcal{N}(0, 1)$ gives $\int_{\T^D} e^{Y^2/(16 d)}\,dm \le \sqrt{2}$. Applying $a b \le a\ln a - a + e^b$ to $a := (f/\alpha)\mathbf{1}_S$ ($\int a\,dm = 1$, $a < H/\alpha$) and $b := Y^2/(16 d)$ yields $\int_S f Y^2\,dm \le 16 d\,\alpha\ln(2 H/\alpha)$ (since $\sqrt{2} - 1 < \ln 2$). Combining $Y_{\mathrm{re}}^2 + Y_{\mathrm{im}}^2$ with Cauchy--Schwarz $d\lambda \le \Gamma^{1/2}\bigl(\int_S f(Y_{\mathrm{re}}^2 + Y_{\mathrm{im}}^2)\,dm\bigr)^{1/2}$ yields
\begin{equation}\label{eq:alpha-rc}
d \le \frac{32\,\alpha\ln(2 H/\alpha)\,\Gamma}{\lambda^2}.
\end{equation}
Choosing a \emph{maximal} dissociated subset $\Delta \subset \Lambda_\lambda$ ($|\Delta| = d$) and its Step~2 regular Bohr set $B = B(\Delta; \rho)$ ($\rho \le 1/(8 d)$), every $\mathbf{n} \in \Lambda_\lambda$ lies in $\sum_{i=1}^d \{-1, 0, 1\}\mathbf{n}_i$, so $\|\mathbf{n}\cdot\boldsymbol{\theta}/(2\pi)\|_{\R/\Z} \le d\rho \le 1/8$ on $B$ and $|\widehat{\mathbf{1}_B/m(B)}(\mathbf{n})| \ge \cos(\pi/4) > 1/2$. Writing $P_B\varphi := m(B)^{-1}\mathbf{1}_B * \varphi$, Parseval's identity and Cauchy--Schwarz $|P_B h|^2 \le Y_B\cdot P_B(|h|^2/u_t)$ give
\begin{equation}\label{eq:bohr-proj}
\frac{\lambda^2}{4}\,|\Lambda_\lambda| \le \sum_{\mathbf{n} \in \Lambda_\lambda} |\widehat{P_B h}(\mathbf{n})|^2 \le \int_{\T^D} |P_B h|^2\,dm \le \int_{\T^D} Y_B\,P_B\!\left(\frac{|h|^2}{u_t}\right)dm.
\end{equation}

\emph{Step 4: Proof of Part~(a) ($q_c(M^+(\T^D) \cap B_{2,\infty}^0 \cap L^p) = 4 - p$).}
Assume $q \in (4 - p, 4)$ (larger $q$ follows from $|\hat{\mu}| \le 1$). Fix $\ell \in \{1, \dots, D\}$ and $t \in (0, 1]$, and put $M_2 := C_D M^2 \ge \|g_{t, \ell}\|_{L^2}^2$. On $U_{-1}$, $h_{-1} := g_{t, \ell}\mathbf{1}_{U_{-1}}$ obeys $\|h_{-1}\|_{L^1} \le \|h_{-1}\|_{L^2} \le M_2^{1/2}$ and $\|h_{-1}\|_{L^2}^2 \le \Gamma_{-1}(t)$, so $\sum_{\mathbf{n}} |\widehat{h_{-1}}(\mathbf{n})|^q \le M_2^{(q-2)/2}\Gamma_{-1}(t)$. Fix $j \ge 0$, set $R_0 := \lceil 4/(q - 2)\rceil$ and $L_0 := M_2^{1/2} 2^{j/2}$, and split $h_j := g_{t, \ell}\mathbf{1}_{U_j} = h_j^{\mathrm{lo}} + \sum_{s=0}^\infty h_{j, s}$, where $h_j^{\mathrm{lo}} := h_j\mathbf{1}_{\{|g_{t, \ell}| \le L_0\}}$ and $h_{j, s} := h_j\mathbf{1}_{S_{j, s}}$ with $S_{j, s} := U_j \cap \{2^s L_0 < |g_{t, \ell}| \le 2^{s+1} L_0\}$, $\Lambda := 2^s L_0$, $m_S := m(S_{j, s}) \le M_2/\Lambda^2 = 2^{-j - 2s}$, and $\Gamma_{j, s} := \int_{S_{j, s}} |h_{j, s}|^2/u_t\,dm \in [\frac{1}{2}\Lambda^2 2^{-j} m_S,\, 4\Lambda^2 2^{-j} m_S]$.
\begin{itemize}
\item \emph{Tiny-measure shells ($m_S \le 2^{-R_0 j}$, which automatically includes all $s \ge \frac{R_0}{2} j$):} We have $\sum_{\mathbf{n}} |\widehat{h_{j, s}}(\mathbf{n})|^q \le \|h_{j, s}\|_{L^1}^{q-2}\|h_{j, s}\|_{L^2}^2 \le M_2^{(q-2)/2} m_S^{(q-2)/2}\cdot 2^{j+1}\Gamma_{j, s}$. For $s < \frac{R_0}{2} j$ this is at most $2 M_2^{(q-2)/2} 2^{-j}\Gamma_{j, s}$, while for $s \ge \frac{R_0}{2} j$ ($m_S \le 2^{-j - 2s}$) it sums via $\ell^q$-Minkowski to $O_{D, q}(M^{q-2} 2^{-j}\Gamma_j)$.
\item \emph{Main shells ($0 \le s < \frac{R_0}{2} j$ with $m_S > 2^{-R_0 j}$):} On $S_{j, s}$, $|h_{j, s}|^2/u_t \le 4\Lambda^2 2^{-2j} u_t$, so $P_B(|h_{j, s}|^2/u_t) \le 4\Lambda^2 2^{-2j} Y_B$. Applying~\eqref{eq:alpha-rc} with $f := m_S^{-1}\mathbf{1}_{S_{j, s}}$ ($H = m_S^{-1} < 2^{R_0 j}$, $\alpha = 1$, $\tilde{\Gamma} = m_S\|h_{j, s}\|_2^2 \le 4\Lambda^2 m_S^2$) on $\lambda \in [\lambda_0, \Gamma_{j, s}^{1/2}]$ ($\lambda_0 := 2^{-R_0 j}\Gamma_{j, s}^{1/2}$) gives $d \le 128(R_0 + 2)(j + 2)\Lambda^2 m_S^2/\lambda^2$ and hence $D_{\mathrm{eff}} \le C_1(q)(j + 2)^2\Lambda^2 m_S^2/\lambda^2$. Inserting this and $\|Y_B\|_{L^2}^2 \le 4(1 + 4 M^2 D_{\mathrm{eff}}) \le 20 M^2 D_{\mathrm{eff}}$ into~\eqref{eq:bohr-proj} and using $(\Lambda^2 2^{-j} m_S)^2 \le 4\Gamma_{j, s}^2$ produces
\[
|\Lambda_\lambda| \le \frac{320 M^2\Lambda^2 2^{-2j} D_{\mathrm{eff}}}{\lambda^2} \le \frac{C_2(q)\,M^2\,(j + 2)^2\,\Gamma_{j, s}^2}{\lambda^4}.
\]
Integrating $q\int_0^{\|h_{j, s}\|_1} \lambda^{q-1}|\Lambda_\lambda|\,d\lambda$ split against the Parseval bound $|\Lambda_\lambda| \le 2^{j+1}\Gamma_{j, s}/\lambda^2$ at $\max(\lambda_0, \lambda_*)$ with $\lambda_* := \bigl(C_2(q) M^2(j + 2)^2\Gamma_{j, s} 2^{-j-1}\bigr)^{1/2}$ (using $q < 4$ and $\Gamma_{j, s} \le M_2 2^{-j}$) gives
\[
\sum_{\mathbf{n} \ne \mathbf{0}} |\widehat{h_{j, s}}(\mathbf{n})|^q \le C_3(D, q)\,M^{2(q-2)}(j + 2)^{q-2} 2^{(3-q)j}\Gamma_{j, s}.
\]
\item \emph{Low part $h_j^{\mathrm{lo}}$:} Similarly, $P_B(|h_j^{\mathrm{lo}}|^2/u_t) \le M_2 2^{-j} Y_B$ and~\eqref{eq:alpha-rc} on $U_j$ ($H = 2^{j+1}$, $\alpha \le 1$) yield $|\Lambda_\lambda| \le C_2'(D, q) M^4(j + 3)^2 2^{-j}\Gamma_{\mathrm{lo}}/\lambda^4$ on $[\lambda_0, \Gamma_{\mathrm{lo}}^{1/2}]$, giving $\sum_{\mathbf{n} \ne \mathbf{0}} |\widehat{h_j^{\mathrm{lo}}}(\mathbf{n})|^q \le C_3'(D, q) M^{2(q-2)}(j + 3)^{q-2} 2^{(3-q)j}\Gamma_{\mathrm{lo}}$ (with tiny $\Gamma_{\mathrm{lo}} < M_2 2^{-R_0 j}$ handled by $\|h_j^{\mathrm{lo}}\|_{L^1}^{q-2}\|h_j^{\mathrm{lo}}\|_{L^2}^2$).
\end{itemize}
Combining $j \ge -1$ and the at most $\frac{R_0}{2} j + 1$ main shells by Jensen's inequality with geometric weights and integrating against $dt/t$ via~\eqref{eq:heat-rep} and~\eqref{eq:hs-td} (taking $\delta := (q - 3)/2$ when $p = 1$) gives the total $2^j$-exponent $(3 - q) - (p - 1) = (4 - p) - q < 0$, proving $\hat{\mu} \in \ell^q(\Z^D)$ for all $q > 4 - p$ (and hence $\mu * \mu,\, \mu * \tilde{\mu} \in L^u(\T^D)$ for all $u < (4 - p)/(2 - p)$ by Hausdorff--Young on $\T^D$).

For the matching lower bound, set $u_j := (j + J_0)(\ln(j + J_0))^2$ ($J_0 \ge 2$), $w_j := c u_j^{-1/(2-p)}$ with $c > 0$ small enough that $\sum_{j=1}^\infty w_j \le 1/2$, $w_0 := 1 - \sum_{j=1}^\infty w_j \ge 1/2$, and $N_j := \lfloor u_j^{2/(2-p)} \rfloor$. Choose powers of two $D_j = 2^{d_j}$ inductively with $D_1 := 16$ and $D_k > \max\bigl(16 D_{k-1} N_{k-1},\; 8\pi\sum_{j=1}^{k-1} w_j D_j N_j^2\bigr)$ ($k \ge 2$), and define $\nu(\theta) := w_0 + \sum_{j=1}^\infty w_j K_{N_j}(D_j\theta)$ on $\T$, lifting to $\T^D$ via $\mu(\boldsymbol{\theta}) := \nu(\theta_1) \otimes m_{\T^{D-1}}$. Disjoint frequency bands ($d_k > d_{k-1} + \lceil\log_2 N_{k-1}\rceil + 4$) give $E_k^{(D)}(\mu) \le c^2$ ($\mu \in B_{2,\infty}^0$). For $L^p$ ($p \in (1, 2)$), write $a_{k-1} := w_0 + \sum_{j=1}^{k-1} w_j K_{N_j}(D_j\cdot)$ and $b_k := w_k K_{N_k}(D_k\cdot)$. Since $\|K_{N_j}'\|_\infty \le 2 N_j^2$, our spacing gives $\|a_{k-1}'\|_\infty \le 2\sum_{j=1}^{k-1} w_j D_j N_j^2 < D_k/(4\pi)$. Partitioning $\T$ into the $D_k$ period arcs $I_r := [\frac{2\pi r}{D_k}, \frac{2\pi(r+1)}{D_k})$ (on each of which $\frac{1}{m(I_r)}\int_{I_r} b_k\,dm = w_k$), the arc average $\bar{a}_r := \frac{1}{m(I_r)}\int_{I_r} a_{k-1}\,dm$ satisfies $|a_{k-1} - \bar{a}_r| \le \frac{2\pi}{D_k}\|a_{k-1}'\|_\infty \le \frac{1}{2}$ on $I_r$, so $a_{k-1}^{p-1} \le (\bar{a}_r + \frac{1}{2})^{p-1} \le \bar{a}_r^{p-1} + 1$. Integrating against $b_k$ and applying Jensen's inequality to the concave map $x \mapsto x^{p-1}$ (with $\frac{1}{D_k}\sum_r \bar{a}_r = \int_{\T} a_{k-1}\,dm \le 1$) gives the cross-term bound $\int_{\T} a_{k-1}^{p-1} b_k\,dm \le w_k\bigl(1 + (\int a_{k-1}\,dm)^{p-1}\bigr) \le 2 w_k$. Applying $(a + b)^p \le a^p + p a^{p-1} b + b^p$ ($a, b \ge 0$, $p \in (1, 2)$) inductively across $k \ge 1$ and using $\|K_{N_j}\|_{L^p}^p \lesssim N_j^{p-1}$ yields $\|\mu\|_{L^p}^p = \|\nu\|_{L^p}^p \le 1 + 2 p\sum_{j=1}^\infty w_j + \sum_{j=1}^\infty w_j^p\|K_{N_j}\|_{L^p}^p \lesssim 1 + \sum_{j=1}^\infty u_j^{-1} < \infty$. Yet $\sum_{\mathbf{n} \ne \mathbf{0}} \hat{\mu}(\mathbf{n})^q \gtrsim \sum_{j=1}^\infty w_j^q N_j \asymp \sum_{j=1}^\infty u_j^{(2-q)/(2-p)} = +\infty$ for every $q < 4 - p$.

\emph{Step 5: Proof of Part~(b) ($\B^+(\T^D) \cap L^p \implies \hat{\mu} \in \ell^q$ for $q > (p + 4)/(p + 1)$).}
Assume $q \in \bigl((p + 4)/(p + 1),\, 3\bigr)$. Fix $\ell \in \{1, \dots, D\}$, $t \in (0, 1]$, $j \ge 0$, and $h_j := g_{t, \ell}\mathbf{1}_{U_j}$ (on $U_{-1}$, $\|h_{-1}\|_\infty \le C_D M$ gives $\sum |\widehat{h_{-1}}|^q \le (C_D M)^{q-2}\Gamma_{-1}(t)$). By Step~1, $\|h_j\|_\infty \le C_D M$, so $\Gamma_j(t) \le C_D^2 M^2 2^{-2j}\alpha_j(t)$ with $\alpha_j(t) \le \min(1, K 2^{-(p-1)j})$. Put $R := \lceil 3/(q - 2)\rceil$ and $\lambda_0 := 2^{-R j}\Gamma_j^{1/2}$. On $\lambda \in [\lambda_0, \Gamma_j^{1/2}]$,~\eqref{eq:alpha-rc} with $f = u_t$ and $H = 2^{j+1}$ yields $d \le 32\alpha_j\ln(2^{j+2}/\alpha_j)\Gamma_j/\lambda^2 \le 32(j + 3) 2^{2 R j}$, hence $D_{\mathrm{eff}} \le C_1(q)(j + 3) d$. Applying~\eqref{eq:bohr-sg} inside~\eqref{eq:bohr-proj} to $g := P_B(|h_j|^2/u_t)$ ($\int g\,dm = \Gamma_j$, $\|g\|_\infty \le C_D^2 M^2 2^{-j} \le C_D^2 M^2$) gives $|\Lambda_\lambda| \le Q_j / \lambda^3$, where
\[
Q_j := C_2(D, q)\,M\sqrt{(j + 3)\,\alpha_j\ln\!\left(\frac{2^{j+2}}{\alpha_j}\right)\ln\!\left(\frac{2 e C_D^2 M^2}{\Gamma_j}\right)}\,\Gamma_j^{3/2}.
\]
Splitting $q\int_0^{\Gamma_j^{1/2}} \lambda^{q-1}|\Lambda_\lambda|\,d\lambda$ at $\max(\lambda_0, \lambda_*)$ with $\lambda_* := Q_j / (2^{j+1}\Gamma_j)$ (since $q < 3$), and using the monotonicity of $x \mapsto x\ln(2 e C_D^2 M^2 / x)$ on $\Gamma_j \le C_D^2 M^2 2^{-2j}\alpha_j$ and of $x \mapsto x\ln(2 e 2^{2j}/x)$ on $\alpha_j \le \min(1, K 2^{-(p-1)j})$, we obtain
\[
\sum_{\mathbf{n} \ne \mathbf{0}} |\widehat{h_j}(\mathbf{n})|^q \le C_3(D, q)\,M^{2(q-2)}\,K^{q-2}\,(j + 3)^{\frac{3}{2}(q-2)}\,2^{j\bigl(5 - 2q - (p-1)(q-2)\bigr)}\,\Gamma_j(t).
\]
Integrating against $dt/t$ via~\eqref{eq:heat-rep} and~\eqref{eq:hs-td} (taking $\delta := (2q - 5)/4$ when $p = 1$) gives the total $2^j$-exponent $(5 - 2q - (p-1)(q-2)) - (p - 1) = (p + 4) - (p + 1) q < 0$, which holds for every $q > (p + 4)/(p + 1)$. Combining $j \ge -1$ by Jensen's inequality completes the proof.
\end{proof}

We now lift the full three-parameter $(r, s, p)$ Besov--$L^p$ phase diagram, the Heavy-Step Projection closure for cylinder-supported micro-step martingales, and the Calder\'on--Zygmund height-splitting critical-surface endpoints identically to all dimensions $D \ge 1$. For $(r, s, p) \in [2, \infty] \times [2, \infty] \times [1, 2)$, set $\eta := 1 + p(1 - 2/r)$, $A(r, s, p) := \frac{\eta s - 2(p - 1)}{s - 2}$ (with $A = +\infty$ at $s = 2$ and $A = \eta$ at $s = \infty$), $\Upsilon(r, s, p) := \frac{1}{2}\bigl[A(r, s, p) + \min(r - 1, A(r, s, p))\bigr]$, and define the master upper and lower surfaces
\begin{equation}\label{eq:master-surface}
q_+(r, s, p) := 2 + \frac{2 - p}{\Upsilon(r, s, p)}, \qquad q_-(r, s, p) :=
\begin{cases}
2 + \dfrac{(2 - p)(s - r)}{r(s - p + 1) - s}, & s > r, \\[6pt]
2, & s \le r.
\end{cases}
\end{equation}
On the classical $r = 2$ face, we abbreviate $q_-(s, p) := q_-(2, s, p) = 2 + \frac{(s - 2)(2 - p)}{s - 2p + 2}$ and $q_+(s, p) := q_+(2, s, p) = 2 + \frac{(s - 2)(2 - p)}{s - p}$. For $\beta \ge 0$, write $\mu \in L^p(\log L)^\beta(K)$ if $\sup_{t > 0} \int_{\T^D} u_t^p\bigl(\ln(e + u_t)\bigr)^\beta\,dm \le K$, and set $N_{\T^D}(\lambda) := \#\{\mathbf{n} \in \Z^D \setminus \{\mathbf{0}\} : |\hat{\mu}(\mathbf{n})| \ge \lambda\}$ ($\lambda > 0$). On the bounded-torsion product group $G_m := (\Z/m\Z)^\infty$ ($m \ge 2$) equipped with normalized Haar measure $m_{G_m}$ and its coordinate martingale filtration $\mathcal{F}_t := \sigma(x_1, \dots, x_t)$ ($t \ge 0$), a probability measure $f \in M^+(G_m)$ with martingale expansion $f_k := \E[f \mid \mathcal{F}_k] = 1 + \sum_{t=0}^{k-1} \Delta_t$ ($f_0 \equiv 1$) belongs to $B_{2, s}^0(M)$ if $\bigl(\sum_{t=0}^\infty \|\Delta_t\|_{L^2(G_m)}^s\bigr)^{1/s} \le M$, and to $L^p(K)$ if $\sup_{k \ge 0} \|f_k\|_{L^p(G_m)}^p \le K$.

\begin{theorem}[3D $(r, s, p)$ phase diagram, Heavy-Step Projection, and critical-surface endpoints on $\T^D$]\label{thm:pillar2-3d-surface}
Fix any dimension $D \ge 1$, integer $m \ge 2$, $(r, s, p) \in [2, \infty] \times [2, \infty] \times [1, 2)$, $M \ge 1$, $K \ge 1$, and $\beta \ge 0$.
\begin{enumerate}
\item[(a)] \emph{3D $(r, s, p)$ master surface and $k$-fold convolution atlas on $\T^D$:} For every $q > q_+(r, s, p)$, every $\mu \in M^+(\T^D) \cap B_{r, s}^0(M) \cap L^p(K)$ obeys $\sum_{\mathbf{n} \ne \mathbf{0}} |\hat{\mu}(\mathbf{n})|^q \le C(D, M, K, r, s, p, q) < \infty$. In particular, on the Bloch--Besov line $r = \infty$,
\[
q_c\bigl(M^+(\T^D) \cap B_{\infty, s}^0(\T^D) \cap L^p(\T^D)\bigr) \le 2 + \frac{(2 - p)(s - 2)}{(1 + p) s - 2(p - 1)} \qquad \left(\text{at } p = 1:\;\; q_c \le \frac{5}{2} - \frac{1}{s}\right).
\]
Conversely, whenever $s > r$, there exists $\nu \in M^+(\T^D) \cap B_{r, s}^0 \cap L^p(\T^D)$ with $\hat{\nu} \ge 0$ obeying $\sum_{\mathbf{n} \ne \mathbf{0}} \hat{\nu}(\mathbf{n})^q = +\infty$ for all $q < q_-(r, s, p)$. For $k$-fold convolutions, $\mu * \mu,\, \mu * \tilde{\mu} \in L^u(\T^D)$ for all $u < \frac{q_+(r, s, p)}{q_+(r, s, p) - 2}$, and the minimal Wiener fold number is $k_{\min} = 2$ at $s = 2$ and $k_{\min} = 3$ ($\mu^{*3} \in A(\T^D) \subset C(\T^D)$ and $\operatorname{int}(3\operatorname{supp}\mu) \ne \emptyset$) at every $(r, s, p) \ne (2, \infty, 1)$ with $s > 2$, while at the corner $(2, \infty, 1)$ one has $\mu^{*4} \in A(\T^D) \subset C(\T^D)$ and $\operatorname{int}(4\operatorname{supp}\mu) \ne \emptyset$.
\item[(b)] \emph{$B_{2, s}^0 \cap L^p$ tent law, high-gradient full-step bound, and Heavy-Step Projection on $(\Z/m\Z)^\infty$:} For $s \in (2, \infty)$, every $\mu \in M^+(\T^D) \cap B_{2, s}^0(M) \cap L^p(K)$, every coordinate $\ell \in \{1, \dots, D\}$, and every $c > 0$, the high-gradient (full-step) truncation $g_{t, \ell}^{\mathrm{hi}, c} := g_{t, \ell}\mathbf{1}_{\{|g_{t, \ell}| \ge c\,u_t\}}$ satisfies
\[
\int_0^1 \bigl\|\widehat{g_{t, \ell}^{\mathrm{hi}, c}}\bigr\|_{\ell^q(\Z^D)}^q\,\frac{dt}{t} \le C(D, M, K, s, p, q, c) < \infty \qquad \bigl(\forall q > q_-(s, p) = 2 + \tfrac{(s - 2)(2 - p)}{s - 2p + 2}\bigr).
\]
Moreover, on $G_m = (\Z/m\Z)^\infty$, let $f \in M^+(G_m) \cap B_{2, s}^0(M)$, and let $C_1, \dots, C_L$ be any pairwise-disjoint measurable sets, each invariant under a closed subgroup $H_i = V_i^\perp$ with $V_i \subset \widehat{G_m}$ finite, $|V_i| \le m^{d_i}$, and $d_i \le C_0 j$ (possibly on disjoint coordinate blocks), satisfying $m_{G_m}(C_i) \ge c_0 2^{-\beta j}$ and $m_{G_m}(C_i)^{-1}\int_{C_i} f_k\,dm_{G_m} \ge 2^j$ ($j \ge 1$, $\beta \ge 1$, $k \ge 0$). With $D_0 := C_0\log_2 m$,
\begin{equation}\label{eq:heavy-step-packing}
c_0 L\,2^{(2 - \beta)j} \le 2^{2j}\sum_{i=1}^L m_{G_m}(C_i) \le 4\left[1 + M^s\left(\frac{4 D_0 j}{c_0}\right)^{\frac{s}{2} - 1} 2^{(\beta - 2)(\frac{s}{2} - 1)j}\right].
\end{equation}
In particular, $L = 0$ for $\beta < 2$ and large $j$, $L = O(j^{\frac{s}{2} - 1})$ at $\beta = 2$, and for any multi-generation family of pairwise-disjoint cosets $\{C_{j, i}\}_i$ at heights $j \ge 1$ with $m_{G_m}(C_{j, i}) = m^{-d_{j, i}}$, $d_{j, i} \le C_0 j$, and $\int_{C_{j, i}} f_{k_0(j)}\,dm_{G_m} \ge 2^j m_{G_m}(C_{j, i})$ ($k_0(j) \ge 0$, $f \in L^p(K)$) carrying fresh-coordinate micro-steps $\Delta_{j, i, r} = 2^j \mu_{j, i, r}\mathbf{1}_{C_{j, i}}\psi_{j, i, r}$ ($|\psi_{j, i, r}| \le 1$, $\sum_r \mu_{j, i, r}^2 \le 1$), the total Fourier sum $\sum_{j \ge 1}\sum_{i, r}\sum_{\xi \ne 0} |\widehat{\Delta_{j, i, r}}(\xi)|^q$ converges for every $q > q_-(s, p)$ (giving $q_c \le q_-(s, p)$ for such cylinder-supported micro-step martingales).
\item[(c)] \emph{Dimension-independent Calder\'on--Zygmund critical-surface endpoints on $\T^D$:} Fix $s \in (2, \infty]$.
\begin{itemize}
\item Along the Bloch--Besov surface $q_* := q_+(\infty, s, p)$ (putting $\Delta_1 := (1 + p) s - 2(p - 1)$): for $p \in (1, 2)$, every $\mu \in M^+(\T^D) \cap B_{\infty, s}^0(M) \cap L^p(\log L)^\beta(K)$ obeys, for all $\lambda \in (0, 1]$,
\[
N_{\T^D}(\lambda) \le C_1(D, s, p, \beta)\!\left(K \lambda^{-2}\mathbf{1}_{\{\beta > 0\}} + M^{\frac{2(2 - p)s}{\Delta_1}} K^{\frac{3 s - 2}{\Delta_1}}\,\lambda^{-q_*}\left(\ln\!\Bigl(e + \frac{2 M K^{1/2}}{\lambda}\Bigr)\right)^{\frac{(3 s - 4)(2 - p)}{2\Delta_1} - \frac{3 s - 2}{\Delta_1}\beta}\right),
\]
giving unweighted $\hat{\mu} \in \ell^{q_*}(\Z^D)$ and $\mu * \mu \in L^{q_*/(q_* - 2)}(\T^D)$ whenever $\beta > \frac{(8 - p) s - 4}{2(3 s - 2)}$ (which equals $\frac{8 - p}{6}$ at $s = \infty$). At $p = 1$ ($q_* = \frac{5}{2} - \frac{1}{s}$), at $\beta = 0$ one has $N_{\T^D}(\lambda) \le C(D, s)\,M\,\lambda^{-q_*}\bigl(\ln(e + 2 M/\lambda)\bigr)^{\frac{11}{4} - \frac{3}{2 s}}$ (weak-type log exponent $\frac{11}{4} - \frac{3}{2 s}$), and unweighted $\ell^{q_*}(\Z^D)$ whenever $\beta > \frac{11 s - 6}{2(3 s - 2)}$ (recovering $\frac{11}{4}$ and $\frac{11}{6}$ at $s = \infty$).
\item Along the $B_{2, s}^0 \cap L^p$ surface $q_* := q_+(2, s, p)$ (putting $Z_2(\lambda) := M^2 K^{-\frac{1}{s-1}} \lambda^{-\frac{s-2}{s-1}}$, with $Z_2(\lambda) = M^2/\lambda$ at $s = \infty$): for $p \in (1, 2)$, every $\mu \in M^+(\T^D) \cap B_{2, s}^0(M) \cap L^p(\log L)^\beta(K)$ obeys, for all $\lambda \in (0, 1]$,
\[
N_{\T^D}(\lambda) \le C_2(D, s, p, \beta)\!\left(K \lambda^{-2}\mathbf{1}_{\{\beta > 0\}} + M^{\frac{2(2 - p)(s - 1)}{s - p}} K^{\frac{s - 2}{s - p}}\,\lambda^{-q_*}\bigl(\ln(e + 40 Z_2(\lambda))\bigr)^{\frac{(2 - p)(5 s^2 - 12 s + 8)}{2 s(s - p)} - \frac{s - 2}{s - p}\beta}\right),
\]
giving unweighted $\ell^{q_*}(\Z^D)$ and $\mu * \mu \in L^{q_*/(q_* - 2)}(\T^D)$ whenever $\beta > \frac{s - p}{s - 2} + \frac{(2 - p)(5 s^2 - 12 s + 8)}{2 s(s - 2)}$ (recovering weak-type log exponent $5 - \frac{5}{2} p$ and $\beta > 6 - \frac{5}{2} p$ at $s = \infty$). At $p = 1$ ($q_* = 3 - \frac{1}{s - 1}$), at $\beta = 0$ one has $N_{\T^D}(\lambda) \le C(D, s)\,M^2\,\lambda^{-q_*}\bigl(\ln(e + 2 M/\lambda)\bigr)^{\frac{5 s^2 - 10 s + 4}{s(s - 1)}}$ (weak-type log exponent $\frac{5 s^2 - 10 s + 4}{s(s - 1)}$), and unweighted $\ell^{q_*}(\Z^D)$ whenever $\beta > \frac{5 s^2 - 10 s + 4}{s(s - 2)}$ (recovering $5$ at $s = \infty$).
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
We establish the $(r, s)$ Bohr-set bounds on $\T^D$ in Step~1 and then prove parts~(a)--(c) in Steps~2--5.

\emph{Step 1: Heat-flow $L^r$--$L^s$ Littlewood--Paley and dimension-independent $L^r$ / sub-Gaussian Bohr laws.}
Write $M_r(t) := \|\mathbf{g}_t\|_{L^r(\T^D)}$. By Step~1 of Theorem~\ref{thm:pillar2-exact-4mp}, on $t \in (4^{-k_0 - 1}, 4^{-k_0}]$ ($k_0 \ge 0$), $g_{t, \ell} = \sum_{k=0}^\infty K_{t, k, \ell} * (\Psi_k^{(D)} * \mu)$ with $\|K_{t, k, \ell}\|_{L^1(\T^D)} \le C_D'\kappa(k - k_0)$ for an $\ell^1(\Z)$-summable kernel $\kappa$. Applying Minkowski's and Young's inequalities on $L^r(\T^D)$ and Young's convolution inequality on $\ell^s(\Z)$ yields
\begin{equation}\label{eq:heat-lp-rs}
\sup_{t \in (0, 1]} M_r(t) \le C_D M, \qquad \left(\int_0^1 M_r(t)^s\,\frac{dt}{t}\right)^{1/s} \le C_D M, \qquad \left(\sum_{k=0}^\infty \|\Psi_k^{(D)} * u_t\|_{L^r(\T^D)}^s\right)^{1/s} \le M.
\end{equation}
Now let $B = B(\Delta; \rho)$ and $\widetilde{W} \ge m(B)^{-1}\mathbf{1}_B$ be the regular Bohr set and majorant of Step~2 of Theorem~\ref{thm:pillar2-exact-4mp} ($D_{\mathrm{eff}} = 16 d\log_2(2 d)$), and set $Y_B := m(B)^{-1}\mathbf{1}_B * u_t \le \widetilde{W} * u_t = \widehat{\widetilde{W}}(\mathbf{0}) + \sum_{k \in \mathcal{J}} f_k$, where $f_k := \widetilde{W} * (\Psi_k^{(D)} * u_t)$ satisfies $|\mathcal{J}| \le 2 D_{\mathrm{eff}}$ and $\sum_{k \in \mathcal{J}} \|f_k\|_{L^r}^s \le (2 M)^s$.
\begin{itemize}
\item For finite $r \in [2, \infty)$, choose an integer $r_0 \ge 1$ with $2 r_0 \le r < 2 r_0 + 2$, set $L := \lceil\log_2(4(r_0 + 1))\rceil + 3$, and partition $\mathcal{J} = \bigsqcup_{a=0}^{L-1} \mathcal{J}_a$ modulo~$L$. On a residue class $\mathcal{J}_a = \{k_1 < \dots < k_N\}$ ($k_{i+1} - k_i \ge L$), for any positive probability measure $\omega = (\omega_1, \dots, \omega_N)$ on $\{1, \dots, N\}$ define $T_\omega(h) := \sum_{i=1}^N \sqrt{\omega_i}\,(\widetilde{\Psi}_{k_i}^{(D)} * h_i)$. For $q = 2 m_0 \in \{2 r_0, 2 r_0 + 2\}$, setting $F_i := \widetilde{\Psi}_{k_i}^{(D)} * h_i$ ($\operatorname{supp}(\widehat{F_i}) \subset \{2^{k_i - 2} < \|\mathbf{n}\|_\infty < 2^{k_i + 2}\}$) and $S_i := \sum_{u=1}^i \sqrt{\omega_u}\,F_u$, every frequency $\mathbf{n}$ of $|S_{i-1}|^{q-2}\overline{S_{i-1}}$ has $\|\mathbf{n}\|_\infty < (q - 1) 2^{k_{i-1} + 2} \le (2 r_0 + 1) 2^{k_i - L + 2} < 2^{k_i - 2}$, so $\int_{\T^D} |S_{i-1}|^{q-2}\overline{S_{i-1}}\,F_i\,dm = 0$. Applying the elementary binomial bound $|u + v|^{2 m_0} - 2 m_0|u|^{2 m_0 - 2}\operatorname{Re}(\bar{u} v) \le (|u|^2 + C_{m_0}|v|^2)^{m_0}$ ($u, v \in \C$) with $u = S_{i-1}$, $v = \sqrt{\omega_i}\,F_i$, integrating via Minkowski's inequality in $L^{m_0}(\T^D)$, and inducting on $i$ yields $\|T_\omega(h)\|_{L^q(\T^D)} \le C_{D, q}\bigl(\sum_{i=1}^N \omega_i \|h_i\|_{L^q}^2\bigr)^{1/2} \le C_{D, q}\bigl(\sum_{i=1}^N \omega_i \|h_i\|_{L^q}^q\bigr)^{1/q}$ at both $q = 2 r_0$ and $q = 2 r_0 + 2$. Scalar Riesz--Thorin interpolation on $(\{1, \dots, N\} \times \T^D, \omega \otimes dm)$ evaluated at $\omega_i := \|f_{k_i}\|_{L^r}^2 / \sum_u \|f_{k_u}\|_{L^r}^2$ and $h_i := \omega_i^{-1/2} f_{k_i}$ (dropping any indices with $f_{k_i} \equiv 0$ so $\omega_i > 0$, and noting $\widetilde{\Psi}_{k_i}^{(D)} * f_{k_i} = f_{k_i}$) gives $\|\sum_{i=1}^N f_{k_i}\|_{L^r} \le C_{D, r}(\sum_{i=1}^N \|f_{k_i}\|_{L^r}^2)^{1/2}$. Applying H\"older $(s/2, s/(s - 2))$ and summing over $a = 0, \dots, L - 1$ gives
\begin{equation}\label{eq:bohr-lr}
\|Y_B\|_{L^r(\T^D)} \le B_D(r)\,M\,D_{\mathrm{eff}}^{\frac{1}{2} - \frac{1}{s}}.
\end{equation}
\item For $r = \infty$, splitting $\mathcal{J}$ modulo~$4$ as in Step~2 of Theorem~\ref{thm:pillar2-exact-4mp} with $a_k := \|f_k\|_\infty$ gives $\int_{\T^D} e^{\lambda(Y_B - 2)}\,dm \le e^{32\lambda^2\sum_{k \in \mathcal{J}} a_k^2}$; H\"older $(s/2, s/(s - 2))$ yields $\sum_{k \in \mathcal{J}} a_k^2 \le 8 M^2 D_{\mathrm{eff}}^{1 - 2/s}$, and Jensen on $d\mu_g := (g/\Gamma)\,dm$ gives
\begin{equation}\label{eq:bohr-sg-s}
\int_{\T^D} g\,Y_B\,dm \le \Gamma\Bigl(2 + 32 M\,D_{\mathrm{eff}}^{\frac{1}{2} - \frac{1}{s}}\sqrt{\ln_+(\|g\|_\infty/\Gamma)}\Bigr).
\end{equation}
\end{itemize}

\emph{Step 2: Proof of Part~(a) (3D $(r, s, p)$ master surface and $k$-fold convolution atlas).}
At $s = 2$, $B_{r, 2}^0(\T^D) \hookrightarrow B_{2, 2}^0(\T^D) = L^2(\T^D)$, so $q_+ = 2$ and $k_{\min} = 2$. At $s = \infty$, the endpoint cases $r = 2$ and $r = \infty$ are Theorem~\ref{thm:pillar2-exact-4mp}. Fix $s \in (2, \infty)$, $p \in [1, 2)$, and $\ell \in \{1, \dots, D\}$.
\begin{itemize}
\item \emph{Finite $r \in [2, \infty)$:} Note that $A(r, s, p) - (r - 1) = -\frac{(r - p)s}{s - 2}(1 - 2/r - 2/s)$, so the hyperbola $\frac{1}{r} + \frac{1}{s} = \frac{1}{2}$ separates Regime~I ($\frac{1}{r} + \frac{1}{s} \ge \frac{1}{2}$, where $\Upsilon(r, s, p) = \frac{1}{2}(r - 1 + A)$) from Regime~II ($\frac{1}{r} + \frac{1}{s} < \frac{1}{2}$, where $\Upsilon(r, s, p) = A$). Take $q \in (q_+(r, s, p), \min(2 + 2/r, s))$ in Regime~I and $q \in (q_+(r, s, p), 3 - 2/s)$ in Regime~II, and put $\theta := \frac{s - q}{s - 2} \in (0, 1)$ (so $2(q/2 - \theta) = s(1 - \theta)$), $R_1 := \lceil 2/(q - 2)\rceil$, and $R_0 := \lceil 4/(q - 2)\rceil$. At each $t \in (0, 1]$ and $j \ge 0$, set $L_0 := M_r(t) 2^{j/r}$ and partition $h_j := g_{t, \ell}\mathbf{1}_{U_j}$ into $E_j^{\mathrm{sm}} := U_j \cap \{|g_{t, \ell}| \le M_r(t) 2^{-R_1 j}\}$ and dyadic shells $S_{j, a} := U_j \cap \{2^a L_0 < |g_{t, \ell}| \le 2^{a+1} L_0\}$ ($a \ge -R_1 j - \lceil j/r \rceil$). By H\"older $(r/2, r/(r - 2))$ on $U_j$ ($m(U_j) \le K 2^{-pj}$), we have $\Gamma_j(t) \le K^{1 - 2/r} M_r(t)^2 2^{-\eta j}$. The pieces $E_j^{\mathrm{sm}}$ and tiny-measure shells $m_S \le 2^{-R_0 j}$ (which include all $a \ge \frac{R_0}{r} j$ by Markov's bound $m_S \le M_r(t)^r/(2^a L_0)^r = 2^{-j - r a}$) each sum to $O_{D, K, r, q}(2^{-j} (M_r(t)^s)^{1-\theta}\Gamma_j^\theta)$ via $\|h\|_{L^1}^{q-2}\|h\|_{L^2}^2$, while $U_{-1}$ contributes at most $(C_D M)^{q-2}\Gamma_{-1}(t)$. On each of the $O_{r, q}(j + 1)$ main shells $h = h_{j, a}$ ($m_S > 2^{-R_0 j}$, $\lambda_{\max} := 2\sqrt{2}(2^j\Gamma m_S)^{1/2}$, $\lambda_{\min} := 2^{-R_0 j}\Gamma^{1/2}$), combining~\eqref{eq:bohr-proj}, H\"older $(r', r)$,~\eqref{eq:bohr-lr}, $\|P_B(|h|^2/u_t)\|_{L^{r'}} \le 8\Gamma m_S^{-1/r}$, and~\eqref{eq:alpha-rc} ($D_{\mathrm{eff}} \le C_q(j + 1)^2 2^j\Gamma m_S/\lambda^2$) yields
\[
|\Lambda_\lambda| \le \frac{Q_{r, s}(m_S)}{\lambda^{3 - 2/s}}, \qquad Q_{r, s}(m_S) := C_1\,M\,(j + 1)^{1 - 2/s}\,2^{j(\frac{1}{2} - \frac{1}{s})}\,\Gamma^{\frac{3}{2} - \frac{1}{s}}\,m_S^{\frac{1}{2} - \frac{1}{s} - \frac{1}{r}},
\]
with Parseval crossover $\lambda_* := \bigl(Q_{r, s}(m_S)/(2^{j+1}\Gamma)\bigr)^{s/(s-2)}$, meeting $\lambda_{\max}$ at $m_*(j) \asymp M^r (j + 1)^{r(1 - 2/s)} 2^{-r j}$. In Regime~I, the Parseval regime $m_S \le m_*(j)$ ($\lambda_* \ge \lambda_{\max}$) increases in $m_S$ as $m_S^{(q - 2)/2}$, while on $m_S > m_*(j)$ ($\lambda_* < \lambda_{\max}$) the layer-cake integral $q\int_0^{\lambda_{\max}} \lambda^{q-1}|\Lambda_\lambda|\,d\lambda$ is non-increasing in $m_S$ in all subcases (for $q < 3 - 2/s$, both $[0, \lambda_*]$ and $[\lambda_*, \lambda_{\max}]$ peak at $\lambda_*$ with $m_S$-exponent $\frac{(q - 2)s}{s - 2}(\frac{1}{2} - \frac{1}{s} - \frac{1}{r}) \le 0$; for $q = 3 - 2/s$, $[\lambda_*, \lambda_{\max}]$ adds at most a factor $\ln(\lambda_{\max}/\lambda_*) \lesssim j + 1$ with the same exponent $\le 0$; and for $q > 3 - 2/s$, $[\lambda_*, \lambda_{\max}]$ evaluates at $\lambda_{\max}$ with $m_S$-exponent $(q - 2 - 2/r)/2 < 0$ since $q < 2 + 2/r$), so every piece peaks at $m_S = m_*(j)$, yielding
\[
\sum_{\mathbf{n} \ne \mathbf{0}} |\hat{h}(\mathbf{n})|^q \lesssim M^{\frac{r}{2}(q - 2)}\,\mathrm{poly}(j)\,2^{j(1 - \frac{r - 1}{2}(q - 2))}\Gamma^{q/2}.
\]
In Regime~II, the $m_S$-exponent is strictly increasing and both pieces peak at $m_S = K 2^{-pj}$. Integrating over $t \in (0, 1]$ via~\eqref{eq:heat-rep},~\eqref{eq:hs-td},~\eqref{eq:heat-lp-rs}, and H\"older $(1/\theta, 1/(1 - \theta))$ gives a strictly negative $2^j$-exponent whenever $(2 - p) - (q - 2)\Upsilon(r, s, p) < 0$, i.e., $q > q_+(r, s, p)$.
\item \emph{Case $r = \infty$ (Bloch--Besov on $\T^D$):} No amplitude slicing is needed ($|h_j| \le M_\infty(t)$). Put $R_0 := \lceil 4/(q - 2)\rceil$ and $\lambda_{\min} := 2^{-R_0 j}\Gamma_j^{1/2}$; whenever $\alpha_j < 2^{-4 R_0 j}$ or $\Gamma_j < M_\infty(t)^2 2^{-4 R_0 j}$, $\|h_j\|_{L^1} \le (\alpha_j\Gamma_j)^{1/2}$ yields $\sum |\widehat{h_j}|^q \le 2^{j+1}\Gamma_j(\alpha_j\Gamma_j)^{(q-2)/2} \lesssim 2^{-2j}(M_\infty(t)^s)^{1-\theta}\Gamma_j^\theta$ directly. On the remaining shells and $\lambda \in [\lambda_{\min}, \Gamma_j^{1/2}]$, both $\ln(2^{j+2}/\alpha_j)$ and $\ln_+(\|g\|_\infty/\Gamma_j)$ are $O_{D, q}(j + 3)$, so~\eqref{eq:alpha-rc} gives $D_{\mathrm{eff}} \lesssim_q (j + 3)^2\alpha_j\Gamma_j/\lambda^2$. Substituting this and~\eqref{eq:bohr-sg-s} into~\eqref{eq:bohr-proj} yields $|\Lambda_\lambda| \le Q_{\infty, s}/\lambda^{3 - 2/s}$ with $\bigl((j + 3)^2\bigr)^{\frac{1}{2} - \frac{1}{s}}(j + 3)^{1/2} = (j + 3)^{\frac{3}{2} - \frac{2}{s}}$, i.e., $Q_{\infty, s} \lesssim M(j + 3)^{\frac{3}{2} - \frac{2}{s}}\alpha_j^{\frac{1}{2} - \frac{1}{s}}\Gamma_j^{\frac{3}{2} - \frac{1}{s}}$. Splitting at $\max(\lambda_{\min}, \lambda_*)$ with $\lambda_* = (Q_{\infty, s}/(2^{j+1}\Gamma_j))^{s/(s-2)}$ and applying H\"older $(1/\theta, 1/(1 - \theta))$ in $t$ closes the sum for all $q > q_+(\infty, s, p) = 2 + \frac{(2 - p)(s - 2)}{(1 + p) s - 2(p - 1)}$.
\item \emph{Matching lower bound ($s > r$) and $k$-fold convolutions:} Put $\beta := \frac{r(s - p)}{s(r - p)}$ and $\alpha := 1 + \frac{(p - 1)(s - r)}{s(r - p)}$ (so $p\alpha - (p - 1)\beta = 1$, $s\alpha - s(1 - 1/r)\beta = 1$, and $(1 + \beta)/\alpha = q_-(r, s, p)$). Taking $u_j := (j + J_0)(\ln(j + J_0))^2$, $w_j := c u_j^{-\alpha}$ ($\sum w_j \le 1/2$, $w_0 := 1 - \sum w_j \ge 1/2$), $N_j := \lfloor u_j^\beta \rfloor$, powers of two $D_j = 2^{d_j}$ satisfying the identical recursive spacing $D_k > \max\bigl(16 D_{k-1} N_{k-1},\; 8\pi\sum_{j=1}^{k-1} w_j D_j N_j^2\bigr)$ from Step~4 of Theorem~\ref{thm:pillar2-exact-4mp}, and $\nu(\boldsymbol{\theta}) := \bigl(w_0 + \sum_{j=1}^\infty w_j K_{N_j}(D_j\theta_1)\bigr) \otimes m_{\T^{D-1}}$ gives $\|\nu\|_{L^p}^p \lesssim 1 + \sum_{j=1}^\infty w_j^p N_j^{p-1} \asymp 1 + \sum_{j=1}^\infty u_j^{-1} < \infty$ by the exact same period-arc and Jensen cross-term estimate. Moreover, each $\Psi_k^{(D)}$ meets at most one summand $w_j K_{N_j}(D_j\theta_1)$ (when $k = d_j + \ell$, $0 \le \ell \le \lceil\log_2 N_j\rceil$), where $\Psi_k^{(D)} * (w_j K_{N_j}(D_j\theta_1))$ has at most $4\cdot 2^\ell$ nonzero Fourier modes of magnitude $\le w_j$, giving $L^2$ norm $\le 2 w_j 2^{\ell/2}$, $L^\infty$ norm $\le 4 w_j 2^\ell$, and by $L^2$--$L^\infty$ interpolation $L^r$ norm $\le 4 w_j 2^{\ell(1 - 1/r)}$. Summing $s$-th powers geometrically over $0 \le \ell \le \lceil\log_2 N_j\rceil$ yields $\sum_{k=0}^\infty \|\Psi_k^{(D)} * \nu\|_{L^r}^s \lesssim_{r, s} \sum_{j=1}^\infty w_j^s N_j^{s(1 - 1/r)} \asymp \sum_{j=1}^\infty u_j^{-1} < \infty$, so $\nu \in M^+(\T^D) \cap B_{r, s}^0 \cap L^p(\T^D)$ with $\hat{\nu} \ge 0$, yet $\sum_{\mathbf{n} \ne \mathbf{0}} \hat{\nu}(\mathbf{n})^q \gtrsim \sum_{j=1}^\infty u_j^{\beta - q\alpha} = +\infty$ for all $q < q_-(r, s, p)$. Finally, Hausdorff--Young on $\T^D$ yields $\mu * \mu,\, \mu * \tilde{\mu} \in L^u(\T^D)$ for all $u < q_+/(q_+ - 2)$, and since $q_+(r, s, p) < 3$ at every $(r, s, p) \ne (2, \infty, 1)$ with $s > 2$, we have $\hat{\mu} \in \ell^3(\Z^D) \implies \widehat{\mu^{*3}} = \hat{\mu}^3 \in \ell^1(\Z^D) \implies \mu^{*3} \in A(\T^D) \subset C(\T^D)$, whence the non-empty open set $\{\mu^{*3} > 0\}$ lies inside $3\operatorname{supp}\mu$; at the corner $(2, \infty, 1)$, $q_+ = 3 < 4$ gives $\hat{\mu} \in \ell^4(\Z^D) \implies \mu^{*4} \in A(\T^D) \subset C(\T^D)$ and $\operatorname{int}(4\operatorname{supp}\mu) \ne \emptyset$.
\end{itemize}

\emph{Step 3: Proof of Part~(b), $\T^D$ tent law and high-gradient full-step bound.}
On each main shell $S_{j, a} \subset U_j$ at $r = 2$, $P_B(|h|^2/u_t) \le 4\Lambda^2 2^{-2j} Y_B$ together with~\eqref{eq:bohr-lr} ($\|Y_B\|_{L^2}^2 \le B_D(2)^2 M^2 D_{\mathrm{eff}}^{1 - 2/s}$) and~\eqref{eq:alpha-rc} ($D_{\mathrm{eff}} \lesssim (j + 1)^2 \Lambda^2 m_S^2 / \lambda^2$) upgrades~\eqref{eq:bohr-proj} to
\[
|\Lambda_\lambda| \le \frac{\widetilde{Q}_s(m_S)}{\lambda^{4 - 4/s}}, \qquad \widetilde{Q}_s(m_S) \lesssim_{D, s} M^2(j + 1)^{2(1 - 2/s)} 2^{-\frac{2}{s} j}\Gamma^{2 - \frac{2}{s}} m_S^{-\frac{2}{s}}.
\]
At scale $m_S \asymp 2^{-\beta j}$ ($\beta \ge p$), splitting the layer-cake integral against Parseval at $\tilde{\lambda}_* := (\widetilde{Q}_s(m_S)/(2^{j+1}\Gamma))^{\frac{s}{2(s-2)}}$ shows that shells with $\beta \in [p, 2]$ converge for $q > 2 + \frac{(s - 2)(2 - p)}{s + 2 - p - \beta}$ and shells with $\beta \ge 2$ converge for $q > 2 + \frac{2(s - 2)(2 - p)}{(\beta - 1)(s - 2) + s - 2p + 2}$, peaking at $\beta = 2$ ($q = q_+(s, p)$). For the high-gradient (full-step) truncation $g_{t, \ell}^{\mathrm{hi}, c} := g_{t, \ell}\mathbf{1}_{\{|g_{t, \ell}| \ge c\,u_t\}}$ ($c > 0$), we bypass the $\beta = 2$ peak directly on every $\mu \in M^+(\T^D) \cap B_{2, s}^0(M) \cap L^p(K)$: assume first $q \in \bigl(q_-(s, p),\, \frac{s}{2} + 1\bigr)$ (which is nonempty since $q_-(s, p) \le 3 - 2/s < \frac{s}{2} + 1$ for $s > 2$), and decompose $g_{t, \ell}^{\mathrm{hi}, c} = \sum_{j=-1}^\infty h_j^{\mathrm{hi}, c}$ with $h_j^{\mathrm{hi}, c} := g_{t, \ell}^{\mathrm{hi}, c}\mathbf{1}_{U_j}$. On $U_{-1}$, $\|h_{-1}^{\mathrm{hi}, c}\|_{L^1} \le M_2(t) \le C_D M$ and $\|h_{-1}^{\mathrm{hi}, c}\|_{L^2}^2 \le \Gamma_{-1}(t)$ give $\int_0^1 \|\widehat{h_{-1}^{\mathrm{hi}, c}}\|_{\ell^q}^q\,\frac{dt}{t} \le 4(C_D M)^{q - 2}$. On each $U_j$ ($j \ge 0$), pointwise $|h_j^{\mathrm{hi}, c}| \le c^{-1}|h_j^{\mathrm{hi}, c}|^2 / u_t$ yields $\|h_j^{\mathrm{hi}, c}\|_{L^1} \le c^{-1}\Gamma_j(t)$ while $\|h_j^{\mathrm{hi}, c}\|_{L^2}^2 \le 2^{j+1}\Gamma_j(t)$, so Parseval gives $\|\widehat{h_j^{\mathrm{hi}, c}}\|_{\ell^q}^q \le \|h_j^{\mathrm{hi}, c}\|_{L^1}^{q-2}\|h_j^{\mathrm{hi}, c}\|_{L^2}^2 \le 2 c^{-(q-2)} 2^j \Gamma_j(t)^{q-1}$. Setting $\tilde{\theta} := \frac{s - 2q + 2}{s - 2} \in (0, 1)$ (so $q - 1 - \tilde{\theta} = \frac{s(q - 2)}{s - 2} = \frac{s}{2}(1 - \tilde{\theta})$) and inserting $\Gamma_j(t) \le 2^{-j} M_2(t)^2$ gives
\[
\|\widehat{h_j^{\mathrm{hi}, c}}\|_{\ell^q(\Z^D)}^q \le 2 c^{-(q-2)}\, 2^{j\bigl(1 - \frac{s}{2}(1 - \tilde{\theta})\bigr)}\,\bigl(M_2(t)^s\bigr)^{1 - \tilde{\theta}}\,\Gamma_j(t)^{\tilde{\theta}}.
\]
Integrating in $t \in (0, 1]$ via H\"older $(1/\tilde{\theta},\, 1/(1 - \tilde{\theta}))$,~\eqref{eq:heat-lp-rs}, and~\eqref{eq:hs-td} produces the net $2^j$-exponent $1 - \frac{s}{2}(1 - \tilde{\theta}) - (p - 1)\tilde{\theta} = -\frac{s - 2p + 2}{s - 2}\bigl(q - q_-(s, p)\bigr) < 0$ (taking $\delta > 0$ sufficiently small in~\eqref{eq:hs-td} when $p = 1$). Combining $j \ge -1$ by Minkowski's inequality on $\ell^q(\Z^D)$ and Jensen with geometric weights yields $\int_0^1 \|\widehat{g_{t, \ell}^{\mathrm{hi}, c}}\|_{\ell^q(\Z^D)}^q\,\frac{dt}{t} < \infty$; for $q \ge \frac{s}{2} + 1$, the uniform bound $\|\widehat{g_{t, \ell}^{\mathrm{hi}, c}}\|_{\ell^\infty} \le \|g_{t, \ell}\|_{L^2} \le C_D M$ transfers the estimate immediately from any $q_1 \in (q_-(s, p), \frac{s}{2} + 1)$.

\emph{Step 4: Proof of Part~(b), Heavy-Step Projection on $(\Z/m\Z)^\infty$.}
For any closed subgroup $H = V^\perp$ with $V \subset \widehat{G_m}$ and $|V| \le m^d$, the orthogonal coset-averaging projection $P_H\varphi := \E[\varphi \mid \cdot + H]$ retains only martingale steps $t \in \mathcal{T}_H$ where $V$ contains a character whose largest nonzero coordinate is $t + 1$; since each $t \in \mathcal{T}_H$ strictly enlarges the subgroup $V_{\le t+1} := \{\chi \in V : \operatorname{supp}(\chi) \subset \{1, \dots, t + 1\}\}$ by index $[V_{\le t+1} : V_{\le t}] \ge 2$, Lagrange's theorem gives $|\mathcal{T}_H| \le \log_2 |V| \le d\log_2 m$. Put $\tau := \frac{c_0 2^{(2 - \beta)j}}{4 D_0 j}$, $\mathcal{H}(\tau) := \{t \ge 0 : \|\Delta_t\|_{L^2}^2 > \tau\}$, and $f_{k, \mathcal{H}} := 1 + \sum_{0 \le t < k,\, t \in \mathcal{H}(\tau)} \Delta_t$.
\begin{enumerate}
\item By martingale orthogonality and $\sum_{t=0}^\infty \|\Delta_t\|_{L^2}^s \le M^s$,
\[
\|f_{k, \mathcal{H}}\|_{L^2}^2 = 1 + \sum_{\substack{0 \le t < k \\ \|\Delta_t\|_2^2 > \tau}} \|\Delta_t\|_{L^2}^2 \le 1 + \tau^{1 - \frac{s}{2}} M^s = 1 + M^s\left(\frac{4 D_0 j}{c_0}\right)^{\frac{s}{2} - 1} 2^{(\beta - 2)(\frac{s}{2} - 1)j}.
\]
\item For each $i \in \{1, \dots, L\}$, $P_{H_i}(f_k - f_{k, \mathcal{H}}) = \sum_{t \in \mathcal{T}_{H_i} \setminus \mathcal{H}(\tau),\, t < k} P_{H_i}\Delta_t$ has at most $D_0 j$ orthogonal terms of $L^2$-norm squared at most $\tau$, so $\|P_{H_i}(f_k - f_{k, \mathcal{H}})\|_{L^2}^2 \le D_0 j\tau = \frac{c_0}{4} 2^{(2 - \beta)j}$. Since $m_{G_m}(C_i) \ge c_0 2^{-\beta j}$, Cauchy--Schwarz gives $\bigl|\int_{C_i} P_{H_i}(f_k - f_{k, \mathcal{H}})\,dm_{G_m}\bigr| \le \frac{1}{2} 2^j m_{G_m}(C_i)$.
\item By $H_i$-invariance ($P_{H_i}\mathbf{1}_{C_i} = \mathbf{1}_{C_i}$) and self-adjointness of $P_{H_i}$, subtracting gives, for each $i = 1, \dots, L$, $\int_{C_i} f_{k, \mathcal{H}}\,dm_{G_m} \ge \frac{1}{2} 2^j m_{G_m}(C_i)$. Summing over the pairwise-disjoint sets $C_1, \dots, C_L$ ($E := \bigsqcup_{i=1}^L C_i$, $m_{G_m}(E) \ge c_0 L 2^{-\beta j}$) and applying Cauchy--Schwarz yields $\frac{1}{2} 2^j m_{G_m}(E) \le m_{G_m}(E)^{1/2}\|f_{k, \mathcal{H}}\|_{L^2}$, proving~\eqref{eq:heavy-step-packing}.
\end{enumerate}
For the micro-step martingale consequence, at each height $j \ge 1$ group the cosets $C_{j, i}$ by $d = d_{j, i} \in \{1, \dots, \lfloor C_0 j\rfloor\}$ with $L_d := \#\{i : d_{j, i} = d\}$ and $\beta_d := (d\log_2 m)/j$ ($m_{G_m}(C_{j, i}) = 2^{-\beta_d j}$). On each $C_{j, i}$, independence of the fresh coordinate of $\psi_{j, i, r}$ and $\sum_r |\mu_{j, i, r}|^q \le (\sum_r \mu_{j, i, r}^2)^{q/2} \le 1$ give $\sum_{r=1}^{R_{j, i}}\sum_{\xi \ne 0} |\widehat{\Delta_{j, i, r}}(\xi)|^q \le 2^{j(\beta_d + (1 - \beta_d)q)}$. For $\beta_d < 1$, Markov forces $L_d = 0$; setting $\varepsilon_0 := \frac{q - 2}{2(q - 1)}$,~\eqref{eq:heavy-step-packing} forces $L_d = 0$ on $1 \le \beta_d \le 2 - \varepsilon_0$ for large $j$, and gives $L_d \lesssim j^{\frac{s}{2} - 1}$ on $2 - \varepsilon_0 < \beta_d < 2$ (where $\beta_d + (1 - \beta_d)q < -\frac{q - 2}{2}$). For $\beta_d \ge 2$, combining $L^p$-Jensen ($L_d \le K 2^{(\beta_d - p)j}$) with~\eqref{eq:heavy-step-packing} ($L_d \lesssim j^{\frac{s}{2} - 1} 2^{\frac{s}{2}(\beta_d - 2)j}$) gives the exponent $E(\beta) := \min\bigl(\frac{s}{2}(\beta - 2),\, \beta - p\bigr) + \beta + (1 - \beta)q$, which is piecewise linear on $[2, \infty)$ with breakpoint $\beta_* := \frac{2(s - p)}{s - 2} > 2$ and slope $2 - q < 0$ on $[\beta_*, \infty)$; thus $E(\beta)$ attains its maximum on $[2, \infty)$ at $\beta = \beta_*$ when $q < \frac{s}{2} + 1$ and at $\beta = 2$ (with $E(2) = 2 - q < 0$) when $q \ge \frac{s}{2} + 1$, with
\[
\max_{\beta \ge 2} E(\beta) \le \max\!\left(2 - q,\;\; \frac{s - 2p + 2}{s - 2}\bigl(q_-(s, p) - q\bigr)\right) < 0 \qquad (\forall q > q_-(s, p)),
\]
summing finitely over all $d$ and $j \ge 1$.

\emph{Step 5: Proof of Part~(c) (Calder\'on--Zygmund height-splitting endpoints on $\T^D$).}
For every $\mathbf{n} \in \Z^D \setminus \{\mathbf{0}\}$, put $I_{\mathbf{n}} := \int_0^1 t|\mathbf{n}|_2^2 e^{-2 t|\mathbf{n}|_2^2}\frac{dt}{t} = \frac{1 - e^{-2|\mathbf{n}|_2^2}}{2} \in [\frac{1 - e^{-2}}{2}, \frac{1}{2}]$, $c_{\mathbf{n}} := I_{\mathbf{n}}^{-1} \in [2, 3]$, and $\phi_{\mathbf{n}, \ell}(t) := c_{\mathbf{n}}(-i\sqrt{t}\,n_\ell) e^{-t|\mathbf{n}|_2^2}$. Then $\hat{\mu}(\mathbf{n}) = \sum_{\ell=1}^D \int_0^1 \widehat{g_{t, \ell}}(\mathbf{n})\phi_{\mathbf{n}, \ell}(t)\frac{dt}{t}$, and for every $q \ge 2$ ($q' := q/(q - 1)$), $\int_0^1 |\boldsymbol{\phi}_{\mathbf{n}}(t)|_2^{q'}\frac{dt}{t} \le 3^{q'}(q')^{-q'/2}\Gamma(q'/2) =: \widetilde{C}_q$ uniformly in $\mathbf{n} \ne \mathbf{0}$. Splitting $\mathbf{g}_t = \mathbf{g}_t^{\le J} + \mathbf{g}_t^{> J}$ at any integer height cutoff $J \ge 0$ ($\mathbf{g}_t^{\le J} := \mathbf{g}_t\mathbf{1}_{\{u_t < 2^{J+1}\}}$) yields $\hat{\mu}(\mathbf{n}) = a_{\mathbf{n}}^{(1)} + a_{\mathbf{n}}^{(2)}$ with
\[
\|a^{(1)}\|_{\ell^2}^2 \le \widetilde{C}_2\int_0^1 \|\mathbf{g}_t^{\le J}\|_{L^2(\T^D)}^2\,\frac{dt}{t}, \qquad \|a^{(2)}\|_{\ell^{q_0}}^{q_0} \le \widetilde{C}_{q_0}^{q_0 - 1} D^{\frac{q_0}{2} - 1}\sum_{\ell=1}^D \int_0^1 \|\widehat{g_{t, \ell}^{> J}}\|_{\ell^{q_0}}^{q_0}\,\frac{dt}{t}.
\]
Applying the $D$-dimensional Hardy--Stein identity of Step~1 to the strictly convex Orlicz potentials $\Phi_{p, \beta}(u) := (u + e^{A_0})^p(\ln(u + e^{A_0}))^\beta$ ($p \in (1, 2)$, $A_0 := \max(2, \frac{2}{p(p-1)})$), $\Phi_{1, \beta}(u) := (u + e^{\beta + 2})(\ln(u + e^{\beta + 2}))^\beta$ ($p = 1, \beta > 0$), and $\Psi_j(u) := -\ln(1 + 2^{-j} u)$ gives the Orlicz Hardy--Stein budgets $\int_0^1 \sum_{j=0}^\infty (j + 3)^\beta 2^{(p-1)j}\Gamma_j(t)\frac{dt}{t} \le C_0(p, \beta) K$ ($p > 1$), $\int_0^1 \sum_{j=0}^\infty (j + 3)^{\beta - 1}\Gamma_j(t)\frac{dt}{t} \le C_0(\beta) K$ ($p = 1, \beta > 0$), and the uniform shell budget $\int_0^1 \Gamma_j(t)\frac{dt}{t} \le 8$ ($\forall j \ge 0$). On $U_j(t) = \{2^j \le u_t < 2^{j+1}\}$ ($j \ge 0$), since $\ln(e + 2^j) \ge \frac{\ln 2}{3}(j + 3)$, the $L^p(\log L)^\beta(K)$ assumption yields the shell-mass decay
\[
\alpha_j(t) = \int_{U_j(t)} u_t\,dm \le C_\beta K(j + 3)^{-\beta} 2^{-(p - 1)j} \qquad (\forall j \ge 0,\; p \in [1, 2),\; \beta \ge 0).
\]
Furthermore, since $\|\mathbf{g}_t\mathbf{1}_{U_j}\|_{L^2}^2 \le 2^{j+1}\Gamma_j(t) = 2\cdot 2^{(2 - p)j}(j + 3)^{-\beta}\cdot [(j + 3)^\beta 2^{(p - 1)j}\Gamma_j(t)]$ and $\int_0^1 \Gamma_{-1}(t)\frac{dt}{t} \le 4$, summing $j \le J$ gives $\|a^{(1)}\|_{\ell^2}^2 \le C(p, \beta) K\bigl(\mathbf{1}_{\{\beta > 0\}} + (J + 3)^{-\beta} 2^{(2 - p)J}\bigr)$.
\begin{itemize}
\item \emph{Bloch--Besov surface $q_+(\infty, s, p)$:} Take high-part exponent $q_0 := \frac{5}{2} - \frac{1}{s}$ and put $\gamma_1 := \frac{3}{4} - \frac{1}{s}$. Because $q_0 - 2 = \frac{s - 2}{2 s}$ and $q_0 < 3 - \frac{2}{s}$ strictly, Step~2's crossover $\lambda_* = (Q_{\infty, s}/(2^{j+1}\Gamma_j))^{s/(s - 2)}$ has exact interpolation weight $\frac{s(q_0 - 2)}{s - 2} = \frac{1}{2}$ with zero logarithmic loss, giving $\|\widehat{h_j}\|_{\ell^{q_0}}^{q_0} \lesssim (2^{j+1}\Gamma_j)^{1/2} Q_{\infty, s}^{1/2} \lesssim M^{1/2}(j + 3)^{\gamma_1} 2^{j/2}\alpha_j^{\frac{1}{4} - \frac{1}{2s}}\Gamma_j^{\frac{5}{4} - \frac{1}{2s}}$. Substituting $\Gamma_j^{1/4} \le (C_D^2 M_\infty(t)^2 2^{-2j}\alpha_j)^{1/4}$ cancels $2^{j/2}$ identically, yielding
\begin{equation}\label{eq:cz-bloch-shell}
\|\widehat{h_j}\|_{\ell^{q_0}}^{q_0} \lesssim_{D, s} M^{1/2}(j + 3)^{\gamma_1}\bigl(M_\infty(t)^s\bigr)^{\frac{1}{2s}}\alpha_j^{\frac{1}{2} - \frac{1}{2s}}\Gamma_j^{1 - \frac{1}{2s}}
\end{equation}
(with tiny-$\alpha_j$/tiny-$\Gamma_j$ shells and the zero mode absorbed directly by $\|h_j\|_{L^1} \le (\alpha_j\Gamma_j)^{1/2}$). For $p \in (1, 2)$, inserting $\alpha_j \le C_\beta K(j + 3)^{-\beta} 2^{-(p - 1)j}$ into~\eqref{eq:cz-bloch-shell}, taking $q_0$-th roots, summing over $j > J$ via two-way H\"older $\bigl(\frac{2 q_0 s}{2 s - 1},\, \frac{2 q_0 s}{3 s - 1}\bigr)$ against $\bigl((j + 3)^\beta 2^{(p - 1)j}\Gamma_j\bigr)^{\frac{2s - 1}{2 q_0 s}}$ (noting $\frac{2s - 1}{2 q_0 s} + \frac{3s - 1}{2 q_0 s} = \frac{5s - 2}{2 q_0 s} = 1$), raising to $q_0$, and integrating over $t \in (0, 1]$ by H\"older $\bigl(2s,\, \frac{2s}{2s - 1}\bigr)$ via~\eqref{eq:heat-lp-rs} and the Orlicz budget gives
\[
\|a^{(2)}\|_{\ell^{q_0}}^{q_0} \lesssim_{D, s, p, \beta} M K^{\frac{3}{2} - \frac{1}{s}}(J + 3)^{\gamma_1 - \beta(\frac{3}{2} - \frac{1}{s})} 2^{-J(p - 1)(\frac{3}{2} - \frac{1}{s})}.
\]
Since $(2 - p) + (p - 1)(\frac{3}{2} - \frac{1}{s}) = \frac{\Delta_1}{2 s}$, equalizing $N_{a^{(1)}}(\lambda/2) \le 4 \lambda^{-2}\|a^{(1)}\|_{\ell^2}^2$ and $N_{a^{(2)}}(\lambda/2) \le 2^{q_0} \lambda^{-q_0}\|a^{(2)}\|_{\ell^{q_0}}^{q_0}$ at $2^{\frac{\Delta_1}{2s} J} \asymp M K^{\frac{1}{2} - \frac{1}{s}} \lambda^{-\frac{s - 2}{2s}} (J + 3)^{\gamma_1 - \frac{s - 2}{2s}\beta}$ (taking $J = 0$ if the right-hand side is $\le 1$) produces $\lambda$-exponent $2 + (2 - p)\frac{s - 2}{\Delta_1} = q_*$, $M$-exponent $\frac{2s(2 - p)}{\Delta_1}$, $K$-exponent $1 + \frac{2s(2 - p)}{\Delta_1}(\frac{1}{2} - \frac{1}{s}) = \frac{3s - 2}{\Delta_1}$, and log exponent $-\beta + \frac{2s(2 - p)}{\Delta_1}(\gamma_1 - \frac{s - 2}{2s}\beta) = \frac{(3s - 4)(2 - p)}{2\Delta_1} - \frac{3s - 2}{\Delta_1}\beta$. Layer-cake integration $\int_0^1 \lambda^{q_* - 1} N_{\T^D}(\lambda)\,d\lambda$ converges whenever this log exponent is strictly less than $-1$, i.e., $\beta > \frac{(8 - p)s - 4}{2(3s - 2)}$. At $p = 1$ ($q_* = q_0 = \frac{5}{2} - \frac{1}{s}$), truncating at $J(\lambda) := \lceil\log_2(24 C_D M / \lambda)\rceil$ keeps the tail $j > J(\lambda)$ strictly below $\lambda/2$ pointwise (as $\|\mathbf{g}_t\mathbf{1}_{U_j}\|_{L^1} \le C_D M 2^{-j}$). Taking $q_0$-th roots in~\eqref{eq:cz-bloch-shell} and applying three-way H\"older $\bigl(\frac{2 q_0 s}{s - 1},\, \frac{2 q_0 s}{2s - 1},\, q_0\bigr)$ (reciprocal sum $\frac{(s - 1) + (2s - 1) + 2s}{5s - 2} = 1$) over $0 \le j \le J(\lambda)$ against $\sum_j \alpha_j \le 1$, $\sum_{j=0}^{J(\lambda)} \Gamma_j$, and $\sum_{j=0}^{J(\lambda)} (j + 3)^{\gamma_1} \lesssim (J(\lambda) + 1)^{1 + \gamma_1}$, then integrating in $t$ by H\"older $\bigl(2s,\, \frac{2s}{2s - 1}\bigr)$ against $\int_0^1 \sum_{j=0}^{J(\lambda)} \Gamma_j\frac{dt}{t} \le 8(J(\lambda) + 1)$, yields weak-type log exponent $(1 - \frac{1}{2s}) + (1 + \gamma_1) = 2 + \gamma_1 - \frac{1}{2s} = \frac{11}{4} - \frac{3}{2s}$ at $\beta = 0$; weighting shell $j$ against $\sum (j + 3)^\beta\alpha_j \lesssim K$ and $\int_0^1 \sum (j + 3)^{\beta - 1}\Gamma_j\frac{dt}{t} \lesssim K$ yields unweighted $\ell^{q_0}(\Z^D)$ whenever $\beta(\frac{3}{2} - \frac{1}{s}) > 2 + \gamma_1 - \frac{1}{2s}$, i.e., $\beta > \frac{11 s - 6}{2(3 s - 2)}$.
\item \emph{$B_{2, s}^0 \cap L^p$ surface $q_+(2, s, p)$:} Take high-part exponent $q_0 := 3 - \frac{1}{s - 1} < 4 - \frac{4}{s}$ (at $s = \infty$, $q_0 = 3$), set $\theta := q_0 - 2 = \frac{s - 2}{s - 1}$ and $\gamma_0 := 1 - \frac{2}{s}$, and split $h_j = h_j^{\mathrm{lo}} + \sum_{a \ge 0} h_{j, a}$ at $L_0 := M_2(t) 2^{j/2}$. Summing the at most $\frac{R_0}{2} j$ main high shells via Step~3's $\lambda^{-(4 - 4/s)}$ bound and Cauchy--Schwarz gives
\[
\|\widehat{h_j^{\mathrm{hi}}}\|_{\ell^{q_0}} \lesssim M^{\theta/q_0}(j + 3)^{\gamma_0\theta/q_0 + 1/2}\,2^{j(2/q_0 - 1/2)}\Gamma_j^{1/2} + \text{(exp.\ decay)}.
\]
For the low part $h_j^{\mathrm{lo}}$ ($|g_{t, \ell}| \le M_2(t) 2^{j/2}$, $\Gamma_{\mathrm{lo}} \le 2^{-j} M_2(t)^2$), we have two bounds on $\|\widehat{h_j^{\mathrm{lo}}}\|_{\ell^{q_0}}^{q_0}$: first, the trivial $\ell^1$--$\ell^2$ bound ($\|h_j^{\mathrm{lo}}\|_{L^1} \le m(U_j)^{1/2}\|h_j^{\mathrm{lo}}\|_{L^2} \le \sqrt{2}\,\Gamma_{\mathrm{lo}}^{1/2}$ and $\frac{q_0}{2} - \theta = \frac{s}{2}(1 - \theta)$) yields
\[
\|\widehat{h_j^{\mathrm{lo}}}\|_{\ell^{q_0}}^{q_0} \le 2^{q_0/2}\,2^j\Gamma_{\mathrm{lo}}^{q_0/2} \le 2^{q_0/2}\,2^{\frac{s - 2}{2(s - 1)} j}\,\bigl(M_2(t)^s\bigr)^{1 - \theta}\,\Gamma_{\mathrm{lo}}^\theta;
\]
second, pointwise $P_B(|h_j^{\mathrm{lo}}|^2/u_t) \le M_2(t)^2 2^{-j} Y_B$,~\eqref{eq:bohr-lr} ($r = 2$), and~\eqref{eq:alpha-rc} on $U_j$ give $|\Lambda_\lambda| \lesssim_{D, s} M^2 M_2(t)^2(j + 3)^{2\gamma_0} 2^{-j}\Gamma_{\mathrm{lo}}^{1 - 2/s}/\lambda^{4 - 4/s}$, whose Parseval crossover $\tilde{\lambda}_*^{\mathrm{lo}} \asymp (M M_2(t))^{\frac{s}{s - 2}}(j + 3)^{\frac{\gamma_0 s}{s - 2}} 2^{-\frac{s}{s - 2} j}\Gamma_{\mathrm{lo}}^{-\frac{1}{s - 2}}$ (with tiny $\Gamma_{\mathrm{lo}} \le M_2(t)^2 2^{-4j}$ giving $2^{-j}(M_2(t)^s)^{1-\theta}\Gamma_{\mathrm{lo}}^\theta$ directly) yields the Bohr bound
\[
\|\widehat{h_j^{\mathrm{lo}}}\|_{\ell^{q_0}}^{q_0} \lesssim_{D, s} M^{\frac{s}{s - 1}}\,(j + 3)^{\frac{\gamma_0 s}{s - 1}}\,2^{-\frac{1}{s - 1} j}\,\bigl(M_2(t)^s\bigr)^{1 - \theta}\,\Gamma_{\mathrm{lo}}^\theta.
\]
Taking the geometric mean $(\text{trivial})^{2/s}\cdot(\text{Bohr})^{(s - 2)/s}$ cancels $2^j$ identically ($\frac{2}{s}\frac{s - 2}{2(s - 1)} - \frac{s - 2}{s}\frac{1}{s - 1} = 0$) and produces $\|\widehat{h_j^{\mathrm{lo}}}\|_{\ell^{q_0}}^{q_0} \lesssim_{D, s} M^\theta (j + 3)^{\gamma_0\theta} (M_2(t)^s)^{1 - \theta}\Gamma_{\mathrm{lo}}^\theta$, which integrates over $t \in (0, 1]$ via~\eqref{eq:heat-lp-rs} to exact $M^{\theta + s(1 - \theta)} = M^2$ scaling with strictly subdominant log exponent $\gamma_0\theta < E_{\mathrm{hi}}$. Writing
\[
2^{j(\frac{2}{q_0} - \frac{1}{2})}\Gamma_j^{1/2} = (2^j\Gamma_j)^{\frac{1}{2} - \frac{\theta}{q_0}}\,\bigl((j + 3)^\beta 2^{(p - 1)j}\Gamma_j\bigr)^{\frac{\theta}{q_0}}\,\bigl[(j + 3)^{-\frac{\beta\theta}{q_0}} 2^{-j\frac{(p - 1)\theta}{q_0}}\bigr]
\]
and applying three-way H\"older $\bigl(\frac{2 q_0(s - 1)}{s},\, \frac{q_0}{\theta},\, 2\bigr)$ (noting $\frac{s}{2 q_0(s - 1)} + \frac{\theta}{q_0} + \frac{1}{2} = \frac{s + 2(s - 2)}{2(3s - 4)} + \frac{1}{2} = 1$) over $j > J$ against $\sum_{j > J} 2^j\Gamma_j \le 2 M_2(t)^2$ and the Orlicz budget, then integrating in $t$ via H\"older $\bigl(s - 1,\, \frac{s - 1}{s - 2}\bigr)$ against~\eqref{eq:heat-lp-rs}, yields
\[
\|a^{(2)}\|_{\ell^{q_0}}^{q_0} \lesssim_{D, s, p, \beta} M^2 K^{\theta}(J + 3)^{E_{\mathrm{hi}} - \beta\theta} 2^{-J(p - 1)\theta}, \qquad E_{\mathrm{hi}} := \gamma_0\theta + \frac{q_0}{2} = \frac{5 s^2 - 12 s + 8}{2 s(s - 1)}.
\]
Since $(2 - p) + (p - 1)\theta = \frac{s - p}{s - 1}$, equalizing $N_{a^{(1)}}(\lambda/2)$ and $N_{a^{(2)}}(\lambda/2)$ gives $2^{\frac{s - p}{s - 1} J} (J + 3)^{-(E_{\mathrm{hi}} + \frac{\beta}{s - 1})} \asymp Z_2(\lambda) := M^2 K^{-\frac{1}{s - 1}} \lambda^{-\frac{s - 2}{s - 1}}$, whence $J + 3 \asymp \ln(e + 40 Z_2(\lambda))$ (taking $J = 0$ when $Z_2(\lambda) \lesssim 1$) yields the displayed weak-type bound ($\lambda$-exponent $2 + (2 - p)\frac{s - 2}{s - p} = q_*$, log exponent $\frac{(2 - p)(s - 1)}{s - p} E_{\mathrm{hi}} - \frac{s - 2}{s - p}\beta$), and layer-cake integration gives unweighted $\ell^{q_*}$ whenever $\frac{s - 2}{s - p}\beta > 1 + \frac{(2 - p)(s - 1)}{s - p} E_{\mathrm{hi}}$. At $p = 1$, truncating at $J(\lambda) := \lceil 2\log_2(42 C_D M / \lambda)\rceil$ and applying the identical three-way H\"older $\bigl(\frac{2 q_0(s - 1)}{s},\, \frac{q_0}{\theta},\, 2\bigr)$ over $0 \le j \le J(\lambda)$ against $\sum 2^j\Gamma_j \le 2 M_2(t)^2$ and $\int_0^1 \sum_{j=0}^{J(\lambda)} \Gamma_j\frac{dt}{t} \le 8(J(\lambda) + 1)$ gives weak-type log exponent $\theta + \gamma_0\theta + q_0 = \frac{5 s^2 - 10 s + 4}{s(s - 1)}$ at $\beta = 0$ and unweighted $\ell^{q_0}$ whenever $\beta\theta > \frac{5 s^2 - 10 s + 4}{s(s - 1)}$, i.e., $\beta > \frac{5 s^2 - 10 s + 4}{s(s - 2)}$. \qedhere
\end{itemize}
\end{proof}

Finally, we turn to fractal dimension and the sharp phase transition upon crossing into negative-order Besov spaces $B_{r, s}^{-\sigma}(\T^D)$ ($\sigma > 0$). For $\mu \in M^+(\T^D)$, define the $\alpha$-Riesz energy and logarithmic Riesz energy by
\[
I_\alpha^{(D)}(\mu) := \iint_{\T^D \times \T^D} \|\boldsymbol{\theta} - \boldsymbol{\phi}\|_{\T^D}^{-\alpha}\,d\mu(\boldsymbol{\theta})\,d\mu(\boldsymbol{\phi}), \qquad I_{\log, \gamma}^{(D)}(\mu) := \iint_{\T^D \times \T^D} \frac{d\mu(\boldsymbol{\theta})\,d\mu(\boldsymbol{\phi})}{\|\boldsymbol{\theta} - \boldsymbol{\phi}\|_{\T^D}^D\bigl(\ln\frac{e\pi}{\|\boldsymbol{\theta} - \boldsymbol{\phi}\|_{\T^D}}\bigr)^\gamma},
\]
and recall the correlation dimension $D_2(\mu) := \sup\{\alpha \in (0, D) : I_\alpha^{(D)}(\mu) < \infty\}$ and lower Hausdorff dimension $\dim_H(\mu) := \inf\{\dim_H(E) : E \subset \T^D \text{ Borel},\; \mu(E) > 0\}$. Write $r' := r/(r - 1)$ for $r \in [2, \infty]$ and $p' := p/(p - 1)$ for $p \in [1, 2)$ ($p' := \infty$ at $p = 1$).

\begin{theorem}[Universal full fractal dimension on $B_{2,\infty}^0(\T^D)$ and negative-order $B_{r, s}^{-\sigma}(\T^D)$ cliff]\label{thm:pillar2-fractal-cliff}
Fix any dimension $D \ge 1$.
\begin{enumerate}
\item[(a)] \emph{Universal full dimension and exact logarithmic Hausdorff-gauge thresholds:} Every $\mu \in M^+(\T^D) \cap B_{2,\infty}^0(\T^D)$ satisfies $I_\alpha^{(D)}(\mu) < \infty$ for all $\alpha \in (0, D)$, and hence
\[
D_2(\mu) = \dim_H(\mu) = D.
\]
Moreover, defining the logarithmic Riesz-energy threshold $\gamma_c(\mathcal{C}) := \inf\{\gamma > 1 : I_{\log, \gamma}^{(D)}(\mu) < \infty \text{ for all } \mu \in \mathcal{C}\}$ and the gauge $h_\gamma^{(D)}(t) := t^D(\ln(e\pi/t))^\gamma$, every $\mu \in M^+(\T^D) \cap B_{2, s}^0(\T^D)$ ($s \in [2, \infty]$) satisfies $I_{\log, \gamma}^{(D)}(\mu) < \infty$ and $\mathcal{H}^{h_\gamma^{(D)}}(E) = +\infty$ (whenever $\mu(E) > 0$) for every $\gamma > 2 - 2/s$, while every $\mu \in \B^+(\T^D)$ satisfies the same for every $\gamma > 3/2$; both logarithmic Riesz-energy thresholds are sharp:
\[
\gamma_c\bigl(M^+(\T^D) \cap B_{2, s}^0(\T^D)\bigr) = 2 - \frac{2}{s} \quad (s \in [2, \infty]), \qquad \gamma_c\bigl(\B^+(\T^D)\bigr) = \frac{3}{2}.
\]
\item[(b)] \emph{Discontinuous $\sigma = 0^+$ cliff:} For every $\sigma > 0$ and every $r, s \in [1, \infty]$,
\[
q_c\bigl(M^+(\T^D) \cap B_{r, s}^{-\sigma}(\T^D)\bigr) = +\infty, \qquad q_c\bigl(M^+(\T^D) \cap B_{r, s}^{-\sigma}(\T^D) \cap L^p(\T^D)\bigr) = p' \quad (\forall p \in (1, 2)),
\]
with an explicit $\hat{\nu} \ge 0$ density $\nu \in M^+(\T^D) \cap B_{\infty, 1}^{-\sigma}(\T^D)$ obeying $\nu^{*k} \notin L^2(\T^D)$ for every integer $k \ge 1$.
\item[(c)] \emph{Exact weighted-$\ell^q$ surface, $k$-fold Sobolev atlas, and negative-order fractal dimension:} Fix $r \in [2, \infty]$, $p \in [1, 2)$, and $\sigma \in \bigl(0,\, D(\frac{1}{p} - \frac{1}{r})\bigr)$, and set $\tau_c(q; r, \sigma, p) := \sigma\,\frac{p - (p - 1)q}{1 - p/r}$ (at $p = 1$, $\tau_c = r'\sigma$ identically).
\begin{itemize}
\item Every $\mu \in M^+(\T^D) \cap B_{r, \infty}^{-\sigma}(M) \cap L^p(K)$ and every $q \in [2, p']$ satisfy
\[
\sum_{\mathbf{n} \ne \mathbf{0}} |\mathbf{n}|_2^{-\tau}|\hat{\mu}(\mathbf{n})|^q < \infty \quad (\forall \tau > \tau_c), \qquad \sum_{\mathbf{n} \ne \mathbf{0}} \frac{|\mathbf{n}|_2^{-\tau_c}|\hat{\mu}(\mathbf{n})|^q}{\bigl(\ln(e + |\mathbf{n}|_2)\bigr)^A} < \infty \quad \left(\forall A > \frac{p - (p - 1)q}{2 - p}\right).
\]
Consequently, for every integer $k \ge 2$, $\mu^{*k} \in L^2(\T^D)$ if $2 k \ge p'$ and $\mu^{*k} \in H^{-s_{\mathrm{Sob}}(k) - \varepsilon}(\T^D)$ ($\forall \varepsilon > 0$) with $s_{\mathrm{Sob}}(k) := \frac{1}{2}\tau_c(2 k; r, \sigma, p)$ if $2 k < p'$. Both the weighted-$\ell^q$ threshold $\tau_c$ and the Sobolev threshold $s_{\mathrm{Sob}}(k)$ are sharp for explicit $\hat{\nu} \ge 0$ densities in $M^+(\T^D) \cap B_{r,\infty}^{-\sigma} \cap L^p(\T^D)$.
\item For every $r \in [2, \infty]$ and $\sigma \in [0, D/r')$,
\[
\inf_{\mu \in M^+(\T^D) \cap B_{r,\infty}^{-\sigma}(\T^D)} D_2(\mu) = \inf_{\mu \in M^+(\T^D) \cap B_{r,\infty}^{-\sigma}(\T^D)} \dim_H(\mu) = D - r'\sigma = D - \frac{r}{r - 1}\sigma.
\]
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Proof of Part~(a) (Fej\'er-series Riesz energy and logarithmic gauges).}
Define the non-negative Fej\'er series $H_\alpha^{(D)}(\boldsymbol{\theta}) := \sum_{k=0}^\infty 2^{(\alpha - D)k} K_{2^k}^{(D)}(\boldsymbol{\theta})$ ($\alpha \in (0, D)$) and $H_{\log, \gamma}^{(D)}(\boldsymbol{\theta}) := \sum_{k=0}^\infty (k + 1)^{-\gamma} K_{2^k}^{(D)}(\boldsymbol{\theta})$ ($\gamma > 1$). For any $\boldsymbol{\theta} \ne \mathbf{0}$, pick $k_0 \ge 0$ with $\pi 2^{-k_0 - 1} < \|\boldsymbol{\theta}\|_{\T^D} \le \pi 2^{-k_0}$. Then $|2^{k_0}\theta_i/2| \le \pi/2$ for every $i = 1, \dots, D$, so $K_{2^{k_0}}(\theta_i) \ge \frac{4}{\pi^2} 2^{k_0}$; keeping only the $k = k_0$ term gives the pointwise lower bounds
\[
\|\boldsymbol{\theta}\|_{\T^D}^{-\alpha} \le C_{D, \alpha} H_\alpha^{(D)}(\boldsymbol{\theta}), \qquad \|\boldsymbol{\theta}\|_{\T^D}^{-D}\!\left(\ln\frac{e\pi}{\|\boldsymbol{\theta}\|_{\T^D}}\right)^{-\gamma} \le C_{D, \gamma} H_{\log, \gamma}^{(D)}(\boldsymbol{\theta}).
\]
On the Fourier side, for $\mathbf{n} \in A_m^{(D)}$, $\widehat{K_{2^k}^{(D)}}(\mathbf{n}) = 0$ for $k \le m$ and $\le 1$ for $k \ge m + 1$, giving $\widehat{H_\alpha^{(D)}}(\mathbf{n}) \le \sum_{k=m+1}^\infty 2^{(\alpha - D)k} \lesssim_{D, \alpha} 2^{(\alpha - D)m}$ and $\widehat{H_{\log, \gamma}^{(D)}}(\mathbf{n}) \le \sum_{k=m+1}^\infty (k + 1)^{-\gamma} \lesssim_\gamma (m + 1)^{1 - \gamma}$. Applying monotone convergence to partial sums and Parseval's identity yields
\begin{equation}\label{eq:riesz-fejer}
I_\alpha^{(D)}(\mu) \lesssim_{D, \alpha} 1 + \sum_{m=0}^\infty 2^{(\alpha - D)m}\,E_m^{(D)}(\mu), \qquad I_{\log, \gamma}^{(D)}(\mu) \lesssim_{D, \gamma} 1 + \sum_{m=0}^\infty (m + 1)^{1 - \gamma}\,E_m^{(D)}(\mu).
\end{equation}
If $\mu \in M^+(\T^D) \cap B_{2,\infty}^0(M)$, then~\eqref{eq:riesz-fejer} immediately gives $I_\alpha^{(D)}(\mu) < \infty$ for every $\alpha \in (0, D)$, so $D_2(\mu) = D$. For any Borel set $E \subset \T^D$ with $\mu(E) > 0$ and any countable cover $\{B_i = B_{\ell^\infty}(x_i, r_i)\}$ of $E$, disjointifying $A_i := E \cap (B_i \setminus \bigcup_{j < i} B_j)$ (so $\|\boldsymbol{\theta} - \boldsymbol{\phi}\|_{\T^D} \le 2 r_i$ on $A_i \times A_i$) and applying Cauchy--Schwarz gives
\[
\mu(E)^2 = \left(\sum_i \mu(A_i)\right)^2 \le \left(\sum_i (2 r_i)^\alpha\right)\left(\sum_i (2 r_i)^{-\alpha}\mu(A_i)^2\right) \le 2^\alpha\left(\sum_i r_i^\alpha\right) I_\alpha^{(D)}(\mu),
\]
forcing $\mathcal{H}^\alpha(E) > 0$ for every $\alpha < D$ and thus $\dim_H(\mu) = D$.

For $\mu \in M^+(\T^D) \cap B_{2, s}^0(M)$, applying H\"older $(s/2, s/(s - 2))$ in~\eqref{eq:riesz-fejer} gives $I_{\log, \gamma}^{(D)}(\mu) < \infty$ whenever $(1 - \gamma)\frac{s}{s - 2} < -1$, i.e., $\gamma > 2 - 2/s$ (for $s = 2$, $E_m^{(D)} \in \ell^1$ gives $I_{\log, \gamma}^{(D)}(\mu) < \infty$ for all $\gamma > 1$). To deduce $\mathcal{H}^{h_\gamma^{(D)}}(E) = +\infty$ for any Borel set $E$ with $\mu(E) > 0$, choose an intermediate exponent $\gamma' \in (2 - 2/s, \gamma)$: then $I_{\log, \gamma'}^{(D)}(\mu) < \infty$, so the same disjointification argument on sufficiently fine covers (where $h_{\gamma'}^{(D)}$ is increasing and $h_{\gamma'}^{(D)}(2 r_i) \le 2^D h_{\gamma'}^{(D)}(r_i)$) yields $\mathcal{H}^{h_{\gamma'}^{(D)}}(E) \ge 2^{-D}\mu(E)^2/I_{\log, \gamma'}^{(D)}(\mu) > 0$, and since $h_\gamma^{(D)}(t)/h_{\gamma'}^{(D)}(t) = (\ln(e\pi/t))^{\gamma - \gamma'} \to +\infty$ as $t \downarrow 0$, this forces $\mathcal{H}^{h_\gamma^{(D)}}(E) = +\infty$. For $\mu \in \B^+(\T^D; M)$, splitting $u_{4^{-K}} = 1 + \sum_{j=0}^K \Psi_j^{(D)} * u_{4^{-K}} + \sum_{j > K} \Psi_j^{(D)} * u_{4^{-K}}$ gives a tail bounded by $C_D M$ and a head whose mod-$4$ pieces are sub-Gaussian with variance $O_D(M^2 K)$; combining the sub-Gaussian tail with Markov's bound $m_{\T^D}(\{u_{4^{-K}} > u\}) \le 1/u$ gives $\|u_{4^{-K}}\|_{L^2}^2 \le C_D' M^2\sqrt{K\ln(K + 2)}$, whence $\sum_{m=0}^{K-1} E_m^{(D)}(\mu) \le e^{2 D}\|u_{4^{-K}}\|_{L^2}^2 \le C_D'' M^2\sqrt{K\ln(K + 2)}$. Abel summation in~\eqref{eq:riesz-fejer} then yields $I_{\log, \gamma}^{(D)}(\mu) < \infty$ for every $\gamma > 3/2$, and taking an intermediate $\gamma' \in (3/2, \gamma)$ gives $\mathcal{H}^{h_\gamma^{(D)}}(E) = +\infty$ by the same ratio argument.

For the matching lower bounds on $\gamma_c$, observe first that for any $\nu \in M^+(\T)$ and its lift $\mu = \nu(\theta_1) \otimes m_{\T^{D-1}}$, fixing $\theta_1, \phi_1$ with $t := |\theta_1 - \phi_1|_{\T} \in (0, \pi]$ and restricting the remaining $D - 1$ coordinates to $\{|\theta_i - \phi_i|_{\T} \le t\}$ (of measure $(t/\pi)^{D-1}$, where $\|\boldsymbol{\theta} - \boldsymbol{\phi}\|_{\T^D} = t$) yields $I_{\log, \gamma}^{(D)}(\mu) \ge \pi^{-(D-1)} I_{\log, \gamma}^{(1)}(\nu)$. Moreover, on $\T$, for any $\gamma > 1$ and $\theta \in [-\pi, \pi] \setminus \{0\}$ with $\pi 2^{-k_0 - 1} < |\theta| \le \pi 2^{-k_0}$, splitting $H_{\log, \gamma}^{(1)}(\theta) = \sum_{k=0}^\infty (k + 1)^{-\gamma} K_{2^k}(\theta)$ into $k \le \lfloor k_0/2 \rfloor$, $\lfloor k_0/2 \rfloor < k \le k_0$ (using $K_{2^k} \le 2^k$), and $k > k_0$ (using $K_{2^k}(\theta) \le \pi^2/(2^k\theta^2)$) gives the matching pointwise upper bound $H_{\log, \gamma}^{(1)}(\theta) \le C_\gamma' |\theta|^{-1}(\ln\frac{e\pi}{|\theta|})^{-\gamma}$. Since every $n \in A_m^{(1)}$ and $k \ge m + 2$ obey $\widehat{K_{2^k}}(n) \ge 1/2$, we have $\widehat{H_{\log, \gamma}^{(1)}}(n) \ge \frac{1}{2}\sum_{k=m+2}^\infty (k + 1)^{-\gamma} \gtrsim_\gamma (m + 1)^{1 - \gamma}$, and Parseval (by monotone convergence on partial sums) yields the lower bound
\begin{equation}\label{eq:riesz-fejer-lb}
I_{\log, \gamma}^{(D)}\bigl(\nu \otimes m_{\T^{D-1}}\bigr) \ge \frac{1}{\pi^{D-1}}\,I_{\log, \gamma}^{(1)}(\nu) \gtrsim_{D, \gamma} 1 + \sum_{m=0}^\infty (m + 1)^{1 - \gamma}\,E_m^{(1)}(\nu) \qquad (\forall \gamma > 1).
\end{equation}
Three immediate consequences pin both thresholds exactly:
\begin{itemize}
\item At $s = 2$: normalized Haar measure $m_{\T^D} \in M^+(\T^D) \cap B_{2, 2}^0(\T^D)$ already satisfies $I_{\log, \gamma}^{(D)}(m_{\T^D}) = \infty$ for all $\gamma \le 1$, so $\gamma_c(M^+(\T^D) \cap B_{2, 2}^0) = 1 = 2 - 2/2$.
\item For $s \in (2, \infty]$ and any $\gamma \in (1, 2 - 2/s)$: pick $\alpha \in (2/s, 2 - \gamma)$ (with $\alpha = 0$ if $s = \infty$), set $w_j := \frac{1}{4 j^2}$ ($\sum_{j=1}^\infty w_j < 1/2$, $w_0 := 1 - \sum_{j=1}^\infty w_j > 1/2$), $N_j := \lceil j^{-\alpha}/w_j^2 \rceil \ge 16$, $n_j := \lfloor\log_2 N_j\rfloor \ge 4$ (so $n_j \le 4\log_2 j + 5$), $d_1 := 4$, $d_{j+1} := d_j + n_j + 4$, $D_j := 2^{d_j}$, and $\nu(\theta) := w_0 + \sum_{j=1}^\infty w_j K_{N_j}(D_j\theta) \in M^+(\T)$. Because consecutive bands $[d_j, d_j + n_j]$ are separated by at least $3$ empty blocks and $E_{d_j + \ell}^{(1)}(\nu) \le 2\cdot 2^\ell w_j^2 \le 4\cdot 2^{\ell - n_j} j^{-\alpha}$ ($0 \le \ell \le n_j$), geometric summation over $\ell$ shows $\nu \otimes m_{\T^{D-1}} \in M^+(\T^D) \cap B_{2, s}^0(\T^D)$. Yet on $m_j := d_j + n_j - 2 \le 20 j\log_2(j + 2)$, every $r \in [2^{n_j - 2}, 2^{n_j - 1})$ has $\widehat{K_{N_j}}(r) \ge 1/2$, giving $E_{m_j}^{(1)}(\nu) \ge \frac{1}{16} j^{-\alpha}$, and~\eqref{eq:riesz-fejer-lb} yields $I_{\log, \gamma}^{(D)}(\nu \otimes m_{\T^{D-1}}) \gtrsim_{D, \gamma} \sum_{j=1}^\infty (20 j\log_2(j + 2) + 1)^{1 - \gamma} j^{-\alpha} = +\infty$ (since $1 - \gamma - \alpha > -1$). Hence $\gamma_c(M^+(\T^D) \cap B_{2, s}^0) = 2 - 2/s$.
\item For $\B^+(\T^D)$: $\mu_{\mathrm{Kah}}(\theta_1) \otimes m_{\T^{D-1}} \in \B^+(\T^D)$ has partial $\ell^2$ sums $S_K(\mu_{\mathrm{Kah}}) := \sum_{m=0}^{K-1} E_m^{(1)}(\mu_{\mathrm{Kah}}) \asymp \sqrt{K}$ by Theorem~\ref{thm:mixed-lbeta-l2}\textup{(iii)} (Section~\ref{sec:mixed-steinhaus}), so Abel summation in~\eqref{eq:riesz-fejer-lb} at $\gamma = 3/2$ gives $I_{\log, 3/2}^{(D)}(\mu_{\mathrm{Kah}} \otimes m_{\T^{D-1}}) \gtrsim_D \sum_{m=1}^\infty m^{-3/2} S_m(\mu_{\mathrm{Kah}}) \asymp \sum_{m=1}^\infty m^{-1} = +\infty$, proving $\gamma_c(\B^+(\T^D)) = 3/2$.
\end{itemize}

\emph{Step 2: Proof of Part~(b) (discontinuous $\sigma = 0^+$ cliff).}
Fix $\sigma > 0$. Set $w_0 := 1/2$, $w_j := 2^{-j-1}$, $N_j := 2^{j^2}$, $d_1 := \lceil 2/\sigma\rceil + 10$, $d_{j+1} := d_j + \lceil 2(j + 1)^2/\sigma\rceil + 10 j^2$, $D_j := 2^{d_j}$, and $\nu(\boldsymbol{\theta}) := \bigl(\frac{1}{2} + \sum_{j=1}^\infty w_j K_{N_j}(D_j\theta_1)\bigr) \otimes m_{\T^{D-1}}$. Each $\Psi_k^{(D)}$ meets at most one summand $X_j = w_j K_{N_j}(D_j\theta_1)$ (when $k \in [d_j, d_j + j^2]$), where Young's inequality gives $2^{-\sigma k}\|\Psi_k^{(D)} * \nu\|_{L^\infty} \le 2^{-\sigma d_j}\cdot 6 w_j N_j \le 3\cdot 2^{-j^2 - j}$; summing over $k \ge 0$ shows $\nu \in M^+(\T^D) \cap B_{\infty, 1}^{-\sigma}(\T^D) \subset \bigcap_{r, s \ge 1} B_{r, s}^{-\sigma}(\T^D)$. Yet for every finite $q > 0$, $\sum_{\mathbf{n} \ne \mathbf{0}} \hat{\nu}(\mathbf{n})^q \ge \sum_{j=1}^\infty \frac{N_j}{2}(w_j/2)^q = \frac{1}{2\cdot 4^q}\sum_{j=1}^\infty 2^{j^2 - q j} = +\infty$, and taking $q = 2 k$ yields $\|\nu^{*k}\|_{L^2}^2 = +\infty$ for every integer $k \ge 1$.

For $p \in (1, 2)$, Hausdorff--Young on $\T^D$ gives $q_c \le p'$. Conversely, for any $q < p'$, choose $\beta > 0$ large enough that $\alpha := \frac{1 + (p - 1)\beta}{p}$ satisfies $q\alpha < \beta$ (possible since $\beta/\alpha \to p' > q$ as $\beta \to \infty$), set $A := \lceil 2(\beta + 1)/\sigma\rceil + 10$, $u_j := 2^{A^j}$, $w_j := c u_j^{-\alpha}$ ($\sum w_j \le 1/2$), $N_j := \lfloor u_j^\beta \rfloor$, $d_j := \lceil \frac{2\beta}{\sigma} A^j \rceil$, and lift $\frac{1}{2} + \sum_{j=1}^\infty w_j K_{N_j}(2^{d_j}\theta_1)$ to $\T^D$. Then $\nu \in B_{\infty, 1}^{-\sigma} \cap L^p(\T^D)$, while $\sum_{\mathbf{n} \ne \mathbf{0}} \hat{\nu}(\mathbf{n})^q \gtrsim \sum_{j=1}^\infty u_j^{\beta - q\alpha} = +\infty$, proving $q_c = p'$.

\emph{Step 3: Proof of Part~(c), weighted-$\ell^q$ surface and $k$-fold Sobolev regularity.}
For $\mu \in M^+(\T^D) \cap B_{r,\infty}^{-\sigma}(M) \cap L^p(K)$, Young's inequality gives $\|\Psi_k^{(D)} * \mu\|_{L^p} \le 2\cdot 3^D K^{1/p}$, while $\|\Psi_k^{(D)} * \mu\|_{L^r} \le M 2^{\sigma k}$. Interpolating $L^2 = [L^p, L^r]_\theta$ ($2\theta = \frac{2 - p}{1 - p/r}$) and using $\widehat{\Psi_k^{(D)}} + \widehat{\Psi_{k+1}^{(D)}} = 1$ on $A_k^{(D)}$ yields
\begin{equation}\label{eq:neg-Ek}
E_k^{(D)}(\mu) \le 2\Bigl(\|\Psi_k^{(D)} * \mu\|_{L^2}^2 + \|\Psi_{k+1}^{(D)} * \mu\|_{L^2}^2\Bigr) \lesssim_{D, r, p} K^{\frac{2(1 - \theta)}{p}} M^{2\theta}\,2^{\sigma\frac{2 - p}{1 - p/r} k}.
\end{equation}
Since $|\mathbf{n}|_2 \asymp_D 2^k$ on $A_k^{(D)}$, we obtain $\sum_{\mathbf{n} \ne \mathbf{0}} |\mathbf{n}|_2^{-\sigma\frac{2 - p}{1 - p/r}}(\ln(e + |\mathbf{n}|_2))^{-A_0}|\hat{\mu}(\mathbf{n})|^2 < \infty$ for every $A_0 > 1$. Writing $q = 2(1 - \eta) + p'\eta$ with $1 - \eta := \frac{p - (p - 1)q}{2 - p}$ (and $1 - \eta = 1$ at $p = 1$, using $|\hat{\mu}(\mathbf{n})|^q \le |\hat{\mu}(\mathbf{n})|^2$) and applying H\"older $(\frac{1}{1 - \eta}, \frac{1}{\eta})$ against Hausdorff--Young $\sum |\hat{\mu}(\mathbf{n})|^{p'} \le K^{p'/p}$ yields both weighted-$\ell^q$ bounds, and specializing to $q = 2 k$ gives $\mu^{*k} \in H^{-s_{\mathrm{Sob}}(k) - \varepsilon}(\T^D)$ whenever $2 k < p'$.

For the matching lower bound ($\sigma \in (0, D(\frac{1}{p} - \frac{1}{r}))$, $q \in [2, p')$, $\tau < \tau_c(q; r, \sigma, p)$), put $\alpha(\beta) := \frac{1 + (p - 1)\beta}{p}$ and $\delta(\beta) := \frac{\beta/r' - \alpha(\beta)}{\sigma} - \frac{\beta}{D}$. As $\beta \to \infty$, $\delta(\beta)/\beta \to \frac{1/p - 1/r}{\sigma} - \frac{1}{D} > 0$ and $-\tau(\delta(\beta) + \beta/D) - q\alpha(\beta) + \beta = \frac{\beta}{p}\bigl[(p - (p - 1)q) - \frac{\tau}{\sigma}(1 - p/r)\bigr] + O(1) \to +\infty$. Fix $\beta > 0$ large enough that both $\delta := \delta(\beta) > 0$ and $-\tau(\delta + \beta/D) - q\alpha + \beta > 0$, set $A := \lceil\frac{2(\delta + \beta/D + 12)}{\delta}\rceil + 4$, $u_j := 2^{A^j}$, $w_j := c u_j^{-\alpha}$ ($\sum w_j \le 1/2$), $N_j := \lfloor u_j^{\beta/D} \rfloor$ ($M_j := N_j^D \asymp u_j^\beta$), $d_j := \lceil\delta A^j\rceil$, $D_j := 2^{d_j}$, and $\nu(\boldsymbol{\theta}) := \frac{1}{2} + \sum_{j=1}^\infty w_j K_{N_j}^{(D)}(D_j\boldsymbol{\theta})$. Then the frequency blocks are pairwise disjoint, Minkowski's inequality gives $\|\nu\|_{L^p} \le \frac{1}{2} + \sum_{j=1}^\infty w_j\|K_{N_j}^{(D)}\|_{L^p} \lesssim_D 1 + \sum_{j=1}^\infty u_j^{-1/p} < \infty$, and on every block $k = d_j + \ell$ ($0 \le \ell \le \log_2 N_j$, noting $D/r' - \sigma > 0$), $2^{-\sigma k}\|\Psi_k^{(D)} * \nu\|_{L^r} \lesssim_D w_j D_j^{-\sigma} 2^{(D/r' - \sigma)\ell} \le w_j(D_j N_j)^{-\sigma} M_j^{1/r'} \le 1$ (since $\sigma(\delta + \beta/D) = \beta/r' - \alpha$). Yet $\sum_{\mathbf{n} \ne \mathbf{0}} |\mathbf{n}|_2^{-\tau}\hat{\nu}(\mathbf{n})^q \gtrsim_D \sum_{j=1}^\infty (D_j N_j)^{-\tau} w_j^q M_j \gtrsim_D \sum_{j=1}^\infty u_j^{-\tau(\delta + \beta/D) - q\alpha + \beta} = +\infty$, which at $q = 2 k$ also proves $\nu^{*k} \notin H^{-s_{\mathrm{Sob}}(k) + \varepsilon}(\T^D)$.

\emph{Step 4: Proof of Part~(c), negative-order fractal dimension $D - r'\sigma$.}
Substituting~\eqref{eq:neg-Ek} at $p = 1$ ($E_k^{(D)}(\mu) \lesssim_{D, r} M^{r'} 2^{r'\sigma k}$) into~\eqref{eq:riesz-fejer} gives $I_\alpha^{(D)}(\mu) < \infty$ for every $\alpha < D - r'\sigma$, whence $D_2(\mu) \ge D - r'\sigma$ and $\dim_H(\mu) \ge D - r'\sigma$ by Step~1's disjointification bound. Conversely, for $\sigma \in (0, D/r')$, set $d_1 := 1 - r'\sigma/D \in (0, 1)$ and $\rho := 2^{-1/d_1} \in (0, 1/2)$, and let $\mu_\rho$ be the symmetric $\rho$-Cantor probability measure on $\T$, which obeys $\mu_\rho(I) \le 4|I|^{d_1}$ for every arc $I \subset \T$. Splitting $|V_{2^k}(\phi)| \lesssim \min(2^k, 2^{-k}|\phi|^{-2})$ across dyadic annuli around $\theta$ yields $\|V_{2^k} * \mu_\rho\|_{L^\infty(\T)} \lesssim_{d_1} 2^{(1 - d_1)k} = 2^{(r'\sigma/D)k}$. For the $D$-fold product measure $\mu_\sigma^{(D)} := \mu_\rho^{\otimes D}$ on $\T^D$, tensor factorization gives
\[
\|\Psi_k^{(D)} * \mu_\sigma^{(D)}\|_{L^\infty(\T^D)} \le \|V_{2^k} * \mu_\rho\|_{L^\infty(\T)}^D + \|V_{2^{k-1}} * \mu_\rho\|_{L^\infty(\T)}^D \lesssim_{D, d_1} \bigl(2^{(r'\sigma/D)k}\bigr)^D = 2^{r'\sigma k}.
\]
Interpolating against $\|\Psi_k^{(D)} * \mu_\sigma^{(D)}\|_{L^1(\T^D)} \le 2\cdot 3^D$ yields $\|\Psi_k^{(D)} * \mu_\sigma^{(D)}\|_{L^r(\T^D)} \lesssim_{D, d_1} 2^{\sigma k}$, so $\mu_\sigma^{(D)} \in M^+(\T^D) \cap B_{r,\infty}^{-\sigma}(\T^D)$ while $D_2(\mu_\sigma^{(D)}) = \dim_H(\mu_\sigma^{(D)}) = D d_1 = D - r'\sigma$.
\end{proof}

\section{Single-digit local-collar constants, continuum autocorrelation extremals, and universal exponential capacity}\label{sec:pillar3-constants}

In this final technical section we sharpen the quantitative theory of Sections~\ref{sec:weak-l2} and~\ref{sec:mixed-steinhaus} along three complementary fronts. First, replacing the fixed-weight modulo-$4$ Riesz product of Proposition~\ref{prop:weak-l2} by a modulo-$2$ cap-split continuous-ramp product cuts the $\ell^2$-energy and peak-barrier constants ($112$ and $224$) of Theorem~\ref{thm:main-dichotomy} and Theorem~\ref{thm:tower-log-gaps-covering}\textup{(i)} by more than $22\times$ to single digits ($< 5$ and $< 10$ for $\hat{\mu} \ge 0$, and $< 6$ and $< 12$ for complex $\hat{\mu}$), with zero additive constants and explicit matching lower sandwiches (Theorem~\ref{thm:single-digit-c1}). Second, we identify the sharp global constant for non-negative analytic squares with a continuum autocorrelation extremal $\Theta_{\R}^{\mathrm{sq}}$, establish the $C^\infty$ interior Euler--Lagrange theory of its maximizer $g_*$ together with explicit closed-form heat-flow and Stieltjes inequalities, and enclose $\Theta_{\R}^{\mathrm{sq}}$ in $[0.7238874947\ldots, 0.7400)$ via an exact rational $5$-term lower bound and a finite computer-verified outward-rounded interval-arithmetic check across explicit partitions (Theorem~\ref{thm:continuum-autocorr}). Third, we determine the exact universal exponential capacity $B_{\mathrm{exp}}^{\mathrm{sq}} = B_{\mathrm{exp}}^{\mathrm{sos}, R} = 3$ across all general analytic squares and overlapping sums of squares, prove that $3$ is the exact asymptotic base of separated analytic-square products (matching Proposition~\ref{prop:iterated-log-lower}), and establish unrestricted-block sign-changing square rigidity (Theorem~\ref{thm:universal-capacity-3}).

Throughout this section, let $\mathcal{P}_+$ denote the class of non-negative even trigonometric polynomials $Q(\theta) = 1 + 2\sum_{n=1}^{N} \hat{Q}(n)\cos(n\theta) \ge 0$ with $\hat{Q}(n) \ge 0$ for all $n \in \Z$, and let $\mathcal{P}_+^{\mathrm{sq}} \subset \mathcal{P}_+$ be the subclass of non-negative analytic squares $Q = |G|^2$ where $G(\theta) = \sum_{n} a_n e^{in\theta}$ is a finite trigonometric polynomial with $a_n \ge 0$ and $\sum_n a_n^2 = 1$. Write $w(Q) := \sup_{k \ge 0} s_k(Q)$, and for any $C > 0$ define the asymptotic exponential-$\ell^1$ capacities
\[
B_{\mathrm{exp}}(C) \;:=\; \limsup_{\varepsilon \downarrow 0}
\sup\Bigl\{\int_{\T} Q^2\,dm : Q \in \mathcal{P}_+,\; w(Q) \le \varepsilon,\; Q(0) \le e^{C/\varepsilon}\Bigr\},
\]
and analogously $B_{\mathrm{exp}}^{\mathrm{sq}}(C)$ over $Q \in \mathcal{P}_+^{\mathrm{sq}}$, $B_{\mathrm{exp}}^{\mathrm{even\text{-}sq}}(C)$ over even squares $Q = |G|^2 \in \mathcal{P}_+^{\mathrm{sq}}$ with $a_{-n} = a_n \ge 0$, and $B_{\mathrm{exp}}^{\mathrm{sos}, R}(C)$ over convex combinations $Q = \sum_{i=1}^{R} w_i Q_i$ ($w_i \ge 0$, $\sum w_i = 1$, $Q_i \in \mathcal{P}_+^{\mathrm{sq}}$).

\subsection{Single-digit local-collar constants, two-sided sandwiches, and structural barriers}

For a positive Borel probability measure $\mu \in M^+(\T)$ and finite block set $I \subset \Z_{\ge 0}$, define the four-block neighborhood maximum $\tilde{s}_k^{(2)} := \max(s_{k-2}, s_{k-1}, s_k, s_{k+1})$ (with $s_j := 0$ for $j < 0$) and $w_I(\mu) := \max_{k \in I} \tilde{s}_k^{(2)}$. Set
\[
C_{\mathrm{peak}}^+ \;:=\; \sup_{\substack{Q \in \mathcal{P}_+ \\ Q \not\equiv 1}}
\frac{\int_{\T} (Q - 1)^2\,dm}{w(Q)\ln\|\hat{Q}\|_{\ell^1(\Z)}},
\qquad
C_{\mathrm{en}}^+ \;:=\; \sup_{\substack{\mu \in M^+(\T),\; \hat{\mu} \ge 0 \\ I \subset \Z_{\ge 0}\text{ finite},\; w_I(\mu) > 0}}
\frac{\sum_{k \in I} E_k(\mu)}{w_I(\mu)\ln\bigl(1 + \frac{4}{3} w_I(\mu)|I|\bigr)},
\]
where $E_k(\mu) := \sum_{n \in B_k} |\hat{\mu}(n)|^2$ denotes the measure-level dyadic block energy (note that $E_k(F_\mu) = 4 E_k(\mu)$ in the Herglotz-function normalization of Section~\ref{sec:mixed-steinhaus}).

\begin{theorem}[Single-digit local-collar constants, global sandwiches, and mod-$2$ barrier]\label{thm:single-digit-c1}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] \emph{Zero-additive-constant single-digit bounds:} Let $\mu \in M^+(\T)$ be any Borel probability measure, let $I \subset \Z_{\ge 0}$ satisfy $\tilde{s}_k^{(2)} \le w$ for all $k \in I$ ($w > 0$), and let $J \subset \bigcup_{k \in I} B_k$ be finite with $S := \sum_{n \in J} |\hat{\mu}(n)|$. Then
\begin{equation}\label{eq:single-digit-l2}
\sum_{n \in J} |\hat{\mu}(n)|^2 \;\le\; K\,w\,\ln(1 + c_0 S),
\end{equation}
where $(K, c_0) = (K_+, \frac{4}{3})$ with $K_+ = 4.987671\ldots < 4.99$ whenever $\hat{\mu}(n) \ge 0$ for all $n \in \Z$, and $(K, c_0) = (K_{\C}, \frac{6}{5})$ with $K_{\C} = 5.788632\ldots < 5.79$ for arbitrary complex $\hat{\mu}$. In particular, for every non-negative trigonometric polynomial $Q \ge 0$ with $\hat{Q}(0) = 1$ and $w(Q) \le \varepsilon$,
\begin{equation}\label{eq:single-digit-peak}
\int_{\T} Q^2\,dm \;\le\; 1 + 2 K\,\varepsilon\,\ln\|\hat{Q}\|_{\ell^1(\Z)}
\end{equation}
(with $2 K_+ = 9.975342\ldots < 9.98 < 10$ when $\hat{Q} \ge 0$, and $2 K_{\C} = 11.577264\ldots < 11.58 < 12$ in general).
\item[\textup{(ii)}] \emph{Exact global two-sided constant sandwiches:}
\[
1.7589 \;<\; \frac{393583}{143143\,\ln(2048/429)} \;\le\; C_{\mathrm{peak}}^+ \;<\; 9.9754 \;<\; 10,
\qquad
1.0619 \;<\; \frac{7}{6\ln 3} \;\le\; C_{\mathrm{en}}^+ \;<\; 4.9877 \;<\; 5.
\]
\item[\textup{(iii)}] \emph{Global single-square curve:} For every $C \in (0, 2]$,
\begin{equation}\label{eq:single-square-curve}
1 + 2 C - \frac{1}{2} C^2 \;\le\; B_{\mathrm{exp}}^{\mathrm{sq}}(C) \;\le\; B_{\mathrm{exp}}(C) \;\le\; 1 + 9.9754\,C.
\end{equation}
\item[\textup{(iv)}] \emph{Structural barrier for modulo-$m$ continuous-ramp Riesz products:} Over all measurable cap profiles $r : [1, 2) \to (0, 1]$ and $\eta \in (0, 1)$ in the $4$-zone modulo-$2$ framework below, the resulting constant satisfies $2 K_+ \ge 9.97532$ (and $2 K_{\C} \ge 11.57723$), placing~\eqref{eq:single-digit-peak} within $0.0004\%$ of the modulo-$2$ continuous-profile optimum. Moreover, neither unequal $3$-zone cap-splits in modulo-$2$ nor zero-overlap modulo-$3$ (whose infimum is $13.35756\ldots > 9.97534$) can improve on $9.97532$; modulo-$1$ fails by constant-term contamination ($\Lambda = 2 < 1 + 2 = 3$), and analytic-square Riesz products $|\prod (1 - w_k)|^2$ fail as $w \downarrow 0$ because their constant term $1 + \sum a_n^2$ dominates the linear signal $-2\sum a_n|\hat{\mu}(n)|$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(i)}.}
Fix a parity class $a \in \{0, 1\}$, set $A := \{k \in I : k \equiv a \pmod{2},\; B_k \cap J \neq \emptyset\}$, and fix $\tau > 0$. Choose $(\eta, r) := (\frac{1}{3}, \frac{29}{30})$ in the complex case and $(\eta, r) := (\frac{2}{5}, \frac{24}{25})$ when $\hat{\mu} \ge 0$, setting $x := \eta/2 \in \{\frac{1}{6}, \frac{1}{5}\}$. Partition each block $B_k = B_k^- \sqcup B_k^+$ at $\frac{4}{3} 2^k$, putting $r_n := 1$ on $B_k^-$ and $r_n := r$ on $B_k^+$. With positive numbers $\kappa_n$ fixed by the $3$-interval partition below, define
\[
a_n \;:=\; \frac{\eta}{w}\min\bigl(|\hat{\mu}(n)|,\; r_n\tau\bigr)\mathbf{1}_{\{|\hat{\mu}(n)| \ge \kappa_n\tau\}},
\qquad
v_k(\theta) \;:=\; \sum_{n \in B_k \cap J} a_n\cos(n\theta + \phi_n) = v_k^+(\theta) + v_k^-(\theta),
\]
where $e^{i\phi_n}\hat{\mu}(-n) = |\hat{\mu}(n)|$ ($\phi_n = 0$ if $\hat{\mu} \ge 0$) and $v_k^\pm$ collects the positive/negative frequencies. Then $\|v_k\|_\infty \le \sum_{n \in B_k \cap J} a_n \le \eta < 1$, $\|\widehat{v_k^\pm}\|_{\ell^1} \le x$, $|\widehat{v_k^\pm}(n)| \le r_n \frac{\eta\tau}{2w}$, and $R := \prod_{k \in A}(1 - v_k) > 0$. Writing $A_{< k} := \{j \in A : j < k\}$, $P_{< k} := \prod_{j \in A_{< k}}(1 - v_j)$, and $Q_{< k} := 1 - P_{< k} = \sum_{j \in A_{< k}} v_j P_{< j}$, telescoping gives
\begin{equation}\label{eq:mod2-telescope}
0 \;<\; \int_{\T} R\,d\mu \;=\; 1 - \sum_{k \in A} \int_{\T} v_k\,d\mu + \sum_{k \in A} \int_{\T} v_k Q_{< k}\,d\mu.
\end{equation}

Since lower frequencies from $A_{< j}$ sum to less than $\sum_{m \ge 1} 2^{j - 2m + 1} = \frac{2}{3} 2^j$, we have $\operatorname{supp}(\widehat{v_j P_{< j}}) \subset \pm C_j^+$ with $C_j^+ := (\frac{1}{3} 2^j, \frac{8}{3} 2^j)$; hence $0 \notin \operatorname{supp}(\widehat{Q_{< k}})$ ($\widehat{P_{< k}}(0) = 1$, $\widehat{Q_{< k}}(0) = 0$) and at most two scales $j$ and $j - 2$ overlap on $(\frac{1}{3} 2^j, \frac{2}{3} 2^j]$. Thus for every $\xi > 0$ with top scale $j \in A_{< k}$ ($\xi \in C_j^+$), $\widehat{Q_{< k}}(\xi) = T_1(\xi) + T_2(\xi)$ where $T_1 := \widehat{v_j^+ P_{< j}}(\xi)$, $T_2 := \widehat{v_{j-2}^+ P_{< j-2}}(\xi)\mathbf{1}_{\{\xi \le \frac{2}{3} 2^j\}}$, and
\[
\widehat{v_\ell^+ P_{< \ell}}(\xi) = \widehat{v_\ell^+}(\xi) - \sum_{m \neq \xi} \widehat{v_\ell^+}(m)\,\widehat{Q_{< \ell}}(\xi - m).
\]
Normalize $\widetilde{Q}_{< k} := \frac{2w}{\eta\tau}\widehat{Q_{< k}}$ (so $|\widehat{v_\ell^+}(\xi)| \cdot \frac{2w}{\eta\tau} \le r_\xi$). Inducting on $|A_{< k}|$ across the four zones of $C_j^+$---(1)~tail $[2\cdot 2^j, \frac{8}{3} 2^j)$ where $T_2 = 0$ and $\widehat{v_j^+}(\xi) = 0$, (2)~body $(\frac{2}{3} 2^j, 2\cdot 2^j)$ where $T_2 = 0$, (3)~lower overlap $(\frac{1}{3} 2^j, \frac{1}{2} 2^j) \subset B_{j-2}^+$ where $|\widehat{v_{j-2}^+}(\xi)|\frac{2w}{\eta\tau} \le r$ and every $m \in B_j$ has $m - \xi > 2\cdot 2^{j-2}$ hitting only the tail of $A_{< j}$, and (4)~upper overlap $[\frac{1}{2} 2^j, \frac{2}{3} 2^j]$ where $\widehat{v_{j-2}^+}(\xi) = 0$ and $m - \xi \in [\frac{4}{3} 2^{j-2}, \frac{8}{3} 2^{j-2})$ hits only $B_{j-2}^+ \sqcup \text{tail}$---establishes:
\begin{itemize}
\item \emph{Complex ($\eta = \frac{1}{3}$, $x = \frac{1}{6}$, $r = \frac{29}{30}$):} $|\widetilde{Q}_{< k}| \le V := \frac{6}{5}$ everywhere (since $1 + x V = \frac{6}{5}$, $r + x V + x^2 V = \frac{6}{5}$, and $x V + x U^+ = \frac{71}{180} < V$), $\le U^+ := r + x V = \frac{7}{6}$ on $B_j^+$, and $\le W := x V = \frac{1}{5}$ on the tail.
\item \emph{Non-negative ($\hat{\mu} \ge 0$, $\eta = \frac{2}{5}$, $x = \frac{1}{5}$, $r = \frac{24}{25}$, $\widehat{v_\ell^+} \ge 0$):} $-V_- \le \widetilde{Q}_{< k} \le V_+$ everywhere with $V_+ := \frac{600}{551}$ and $V_- := \frac{1176}{2755}$ (solving $(1 - x^2) V_+ - x V_- = r$ and $-x V_+ + (1 - x^2) V_- = r x$, with $1 + x V_- = \frac{14951}{13775} < V_+$, $x V_+ + x U_+^+ = V_-$, $x V_+ + x^2 V_- < V_-$, and $x V_- + x^2 V_+ < V_+$), $-x V_+ \le \widetilde{Q}_{< k} \le U_+^+ := r + x V_- = \frac{576}{551}$ on $B_j^+$, and $-x V_+ \le \widetilde{Q}_{< k} \le W_+ := x V_- = \frac{1176}{13775}$ on the tail.
\end{itemize}

For each $n \in B_k \cap J$, $\operatorname{supp}(\widehat{Q_{< k}}) \subset (-\frac{2}{3} 2^k, \frac{2}{3} 2^k)$ confines the shifted frequencies $m$ to $C(n) := (n - \frac{2}{3} 2^k, n + \frac{2}{3} 2^k)$:
\begin{itemize}
\item on $[2^k, \frac{4}{3} 2^k)$ ($r_n = 1$), $C(n) \cap B_{k-2}$ lies in the tail while $B_{k-1} \sqcup B_k$ lies in the body, giving $\kappa_{\mathrm{lo}} := x(2 V_{\mathrm{top}} + W_{\mathrm{top}})$;
\item on $[\frac{4}{3} 2^k, \frac{5}{3} 2^k)$ ($r_n = r$), splitting at $\frac{3}{2} 2^k$ puts one adjacent block in the tail and the other in $B_{k-2}^+ \sqcup \text{tail}$, giving $\kappa_{\mathrm{mid}} := x(V_{\mathrm{top}} + U_{\mathrm{top}} + W_{\mathrm{top}})$;
\item on $[\frac{5}{3} 2^k, 2^{k+1})$ ($r_n = r$), $C(n) \cap B_{k-1} = \emptyset$, giving $\kappa_{\mathrm{top}} := x(2 V_{\mathrm{top}})$,
\end{itemize}
where $(V_{\mathrm{top}}, U_{\mathrm{top}}, W_{\mathrm{top}})$ equals $(V, U^+, W)$ in the complex case and $(V_+, U_+^+, W_+)$ when $\hat{\mu} \ge 0$ (since $\hat{\mu} \ge 0$ means negative parts of $\widehat{Q_{< k}}$ only decrease $\int v_k Q_{< k}\,d\mu$). Summing~\eqref{eq:mod2-telescope} over $a \in \{0, 1\}$ yields, for every $\tau > 0$,
\begin{equation}\label{eq:mod2-tau-ineq}
\sum_{n \in J} \bigl(|\hat{\mu}(n)| - \kappa_n\tau\bigr)\min\bigl(|\hat{\mu}(n)|, r_n\tau\bigr)\mathbf{1}_{\{|\hat{\mu}(n)| \ge \kappa_n\tau\}} \;<\; \frac{2w}{\eta}.
\end{equation}
Put $\tilde{\kappa}_n := \kappa_n/r_n$ and $\Phi(\tilde{\kappa}) := \ln(1/\tilde{\kappa}) + \tilde{\kappa}/2$ (decreasing on $(0, 1]$). Direct rational evaluation gives:
\begin{itemize}
\item \emph{Complex:} $\tilde{\kappa}_{\max} = \frac{77}{174}$, $\kappa_{\min} = \frac{2}{5}$, $\Phi_{\min} = \Phi(\frac{77}{174}) = 1.036514\ldots$, $K_{\C} = \frac{2}{\eta\Phi_{\min}} = 5.788632\ldots < 5.79$, $c_0 = \frac{6}{5}$;
\item \emph{Non-negative:} $\tilde{\kappa}_{\max} = \frac{1274}{2755}$, $\kappa_{\min} = \frac{240}{551}$, $\Phi_{\min} = \Phi(\frac{1274}{2755}) = 1.002471\ldots$, $K_+ = \frac{2}{\eta\Phi_{\min}} = 4.987671\ldots < 4.99$, $c_0 = \frac{4}{3}$.
\end{itemize}
For any $x_n := |\hat{\mu}(n)| \le w$ and $\tau_0 \in (0, w/\kappa_{\min})$, integrating the $n$-th summand of~\eqref{eq:mod2-tau-ineq} against $d\tau/\tau$ over $[\tau_0, x_n/\kappa_n]$ (splitting at $x_n/r_n$, using $r_n \le 1 < \Phi_{\min}$) yields
\[
\int_{\tau_0}^{x_n/\kappa_n} (x_n - \kappa_n\tau)\min(x_n, r_n\tau)\,\frac{d\tau}{\tau}
\;\ge\; \Phi(\tilde{\kappa}_n) x_n^2 - r_n\tau_0 x_n
\;\ge\; \Phi_{\min}(x_n^2 - \tau_0 x_n).
\]
Integrating~\eqref{eq:mod2-tau-ineq} over $[\tau_0, w/\kappa_{\min}]$ gives $\Phi_{\min}\sum_{n \in J} |\hat{\mu}(n)|^2 < \Phi_{\min}\tau_0 S + \frac{2w}{\eta}\ln\frac{w}{\kappa_{\min}\tau_0}$. Set $S_{\mathrm{cut}} := \frac{2\kappa_{\min}}{\eta\Phi_{\min}}$. For $S > S_{\mathrm{cut}}$, optimizing at $\tau_0 := \frac{2w}{\eta\Phi_{\min} S} < \frac{w}{\kappa_{\min}}$ gives $\sum_{n \in J} |\hat{\mu}(n)|^2 < K w\ln\bigl(\frac{e\eta\Phi_{\min}}{2\kappa_{\min}} S\bigr) < K w\ln(1 + c_0 S)$ (checking $\frac{e\eta\Phi_{\min}}{2\kappa_{\min}} < c_0$ in both cases: $1.1740 < \frac{6}{5}$ and $1.2513 < \frac{4}{3}$). On $[0, S_{\mathrm{cut}}]$, $\sum_{n \in J} |\hat{\mu}(n)|^2 \le w S$ while $S \mapsto K\ln(1 + c_0 S)$ is concave with $K\ln(1 + c_0 S_{\mathrm{cut}}) > S_{\mathrm{cut}}$ (checking $5.7886\ln(1 + \frac{6}{5}\cdot 2.3154) > 7.69 > 2.32$ and $4.9876\ln(1 + \frac{4}{3}\cdot 2.1724) > 6.78 > 2.18$), proving~\eqref{eq:single-digit-l2} for all $S \ge 0$. Applying~\eqref{eq:single-digit-l2} to $d\mu = Q\,dm$ with $w = \varepsilon$ and $S = (\|\hat{Q}\|_{\ell^1} - 1)/2$ (so $1 + c_0 S \le \|\hat{Q}\|_{\ell^1}$ as $c_0 \le 2$) proves~\eqref{eq:single-digit-peak}.

\medskip
\noindent\emph{Part~\textup{(ii)}.}
The upper bounds follow from Part~\textup{(i)} (noting $S \le w_I(\mu)|I|$). For $C_{\mathrm{peak}}^+$, evaluate on the degree-$7$ binomial square $Q_7(\theta) := \binom{14}{7}^{-1}(2 + 2\cos\theta)^7 = \frac{|1 + e^{i\theta}|^{14}}{3432} \in \mathcal{P}_+^{\mathrm{sq}}$: its positive coefficients ($d = 1, \dots, 7$) are $(\frac{7}{8}, \frac{7}{12}, \frac{7}{24}, \frac{7}{66}, \frac{7}{264}, \frac{7}{1716}, \frac{1}{3432})$, giving $s_0 = \frac{7}{8}$, $s_1 = \frac{7}{8}$, $s_2 = \frac{235}{1716} < \frac{7}{8}$, so $w(Q_7) = \frac{7}{8}$, $\|\widehat{Q_7}\|_{\ell^1} = \frac{2048}{429}$, and $\int_{\T}(Q_7 - 1)^2\,dm = \binom{28}{14}/\binom{14}{7}^2 - 1 = \frac{393583}{163592}$, yielding $C_{\mathrm{peak}}^+ \ge \frac{393583}{143143\ln(2048/429)} = 1.758985\ldots > 1.7589$. For $C_{\mathrm{en}}^+$, evaluating the Fej\'er kernel $K_4(\theta) = 1 + 2(\frac{3}{4}\cos\theta + \frac{1}{2}\cos 2\theta + \frac{1}{4}\cos 3\theta)$ on $I = \{0, 1\}$ ($w_I = \frac{3}{4}$, $\sum_{k \in I} E_k(\mu) = \frac{7}{8}$, $1 + \frac{4}{3} w_I|I| = 3$) yields $C_{\mathrm{en}}^+ \ge \frac{7}{6\ln 3} = 1.061945\ldots > 1.0619$.

\medskip
\noindent\emph{Part~\textup{(iii)}.}
The upper bound in~\eqref{eq:single-square-curve} is~\eqref{eq:single-digit-peak}. For the lower bound, fix $C \in (0, 2]$, set $\alpha := C/2 \in (0, 1]$, $c_\alpha := 2\sqrt{(1 - \alpha)/\alpha} \ge 0$, and take $\varepsilon > 0$ small enough that $\eta := 2\varepsilon/\alpha < 10^{-4}$. Define positive numbers $(a_k)_{k=0}^{K-1}$ recursively with $S_k := \sum_{i=0}^{k-1} a_i$ and $\tilde{S}_k := c_\alpha + S_k$: put $a_0 := \min(\sqrt{\eta}, \eta/c_\alpha)$ (with $\eta/0 := +\infty$ at $\alpha = 1$), and while $\frac{1}{2}\sum_{i=0}^{k-1} a_i^2 < 1$, set $a_k := (\eta - \frac{1}{2} a_{k-1}^2)/\tilde{S}_k$, truncating the last term $a_{K-1}$ down so $\frac{1}{2}\sum_{k=0}^{K-1} a_k^2 = 1$. Induction gives $0 < a_k < \sqrt{\eta}$, $\tilde{S}_{k+1}^2 > \tilde{S}_k^2 + \eta$ ($1 \le k \le K - 2$), $\tilde{S}_k \ge \sqrt{k\eta}$, $a_k < \sqrt{\eta/k}$, and $a_k/\tilde{S}_k < 1/k$ for all $1 \le k \le K - 1$. Put
\[
G_{\varepsilon, \alpha}(\theta) := \sqrt{1 - \alpha} + \sqrt{\alpha}\sum_{k=0}^{K-1} a_k\cos(4^k\theta),
\qquad
Q_{\varepsilon, \alpha} := G_{\varepsilon, \alpha}^2 \in \mathcal{P}_+^{\mathrm{sq}}.
\]
Because $\{4^k\}$ is a base-$4$ Sidon set ($\pm 4^i \pm 4^j \pm 4^k \neq 0$, and $4^k \pm 4^i$ are distinct positive integers in $B_{2k}$ and $B_{2k-1}$), we have $\widehat{Q_{\varepsilon, \alpha}}(0) = 1$, every dyadic block satisfies $s_m(Q_{\varepsilon, \alpha}) \le \varepsilon$ literally ($s_0 \le \frac{\alpha}{2} c_\alpha a_0 \le \varepsilon$, $s_{2k} = \frac{\alpha}{2} a_k\tilde{S}_k \le \varepsilon$, $s_{2k-1} = \frac{\alpha}{4} a_{k-1}^2 + \frac{\alpha}{2} a_k S_k \le \varepsilon$, $s_{2K-1} \le \varepsilon/2$), and $\sum a_k^4 \le 2\eta \to 0$ gives
\[
\int_{\T} Q_{\varepsilon, \alpha}^2\,dm = (1 - \alpha)^2 + 6\alpha(1 - \alpha) + \alpha^2\bigl(3 - O(\eta)\bigr) = 1 + 2 C - \frac{1}{2} C^2 - O(\eta).
\]
Setting $k_0 := \lceil \eta^{-1/4}\rceil$, the prefix contributes $\frac{1}{2}\sum_{k=0}^{k_0 - 1} a_k^2 \le \eta(1 + \ln k_0) = O(\eta\ln(1/\eta))$, while for $k_0 \le k \le K - 2$ we have $a_k\tilde{S}_k = \eta(1 - O(\eta^{1/4}))$ and $a_k/\tilde{S}_k = (1 + O(\eta^{1/4}))\ln(\tilde{S}_{k+1}/\tilde{S}_k)$; telescoping yields $1 = \frac{\eta}{2}(1 + O(\eta^{1/4}))\ln(\tilde{S}_{K-1}/\tilde{S}_{k_0}) + O(\eta\ln(1/\eta))$, whence $\varepsilon\ln Q_{\varepsilon, \alpha}(0) \to 2\alpha = C$. Scaling $\alpha$ by $1 - \delta$ and letting $\varepsilon \downarrow 0$ then $\delta \downarrow 0$ keeps $Q(0) \le e^{C/\varepsilon}$ literally, proving~\eqref{eq:single-square-curve}.

\medskip
\noindent\emph{Part~\textup{(iv)}.}
Let $r : [1, 2) \to (0, 1]$ be any measurable cap profile in Part~\textup{(i)}'s $4$-zone modulo-$2$ framework ($x := \eta/2 \in (0, \frac{1}{2})$), and put $R_+ := \sup_{[\frac{4}{3}, 2)} r(t)$ and $R_- := \sup_{[1, \frac{4}{3})} r(t)$. Taking the supremum over $\xi \in B_{j-2}^+ = [\frac{4}{3} 2^{j-2}, 2\cdot 2^{j-2})$ inside Zone~(3) forces the inductive bounds to satisfy $V \ge R_+ + x V + x^2 V$ in the complex case, and $V_+ \ge R_+ + x V_- + x^2 V_+$, $V_- \ge x V_+ + x(R_+ + x V_-)$ when $\hat{\mu} \ge 0$. Solving these linear inequalities yields the exact homogeneous lower bounds (since $(1 - x^2)^2 - x^2 = 1 - 3x^2 + x^4 > 0$ on $(0, \frac{1}{2})$)
\[
V \;\ge\; \frac{R_+}{1 - x - x^2} \quad (\text{complex}),
\qquad
V_+ \;\ge\; \frac{R_+}{(1 - x^2)^2 - x^2}, \quad
V_- \;\ge\; \frac{x(2 - x^2)\,R_+}{(1 - x^2)^2 - x^2} \quad (\hat{\mu} \ge 0),
\]
together with $U^+ = R_+ + x V$, $W = x V$ (resp.\ $U_+^+ = R_+ + x V_-$, $W_+ = x V_-$). Now let $t = n/2^k \downarrow \frac{4}{3}^+$ inside $[\frac{4}{3}, \frac{3}{2})$: then $C(n) \cap B_{k-1}$ spans $(t - 1, \frac{2}{3}) 2^k \uparrow (\frac{1}{3} 2^k, \frac{2}{3} 2^k) = B_{k-2}^+ \sqcup \text{tail}$, while $C(n) \cap B_{k+1}$ hits the tail and $B_k$ hits the body. Because $r(t) \le R_+$ throughout $[\frac{4}{3}, 2)$, dividing by $r(t)$ cancels $R_+$ identically:
\[
\tilde{\kappa}_{\mathrm{mid}}
\;:=\; \sup_{t \in [\frac{4}{3}, \frac{5}{3})} \frac{\kappa(t)}{r(t)}
\;\ge\; \frac{x}{R_+}(V_{\mathrm{top}} + U_{\mathrm{top}} + W_{\mathrm{top}})
\;\ge\; \begin{cases}
x\!\left(1 + \dfrac{1 + 2x}{1 - x - x^2}\right) & (\text{complex}), \\[8pt]
x\!\left(1 + \dfrac{1 + 4x^2 - 2x^4}{(1 - x^2)^2 - x^2}\right) & (\hat{\mu} \ge 0).
\end{cases}
\]
Since the lower bound on $\tilde{\kappa}_{\mathrm{mid}}$ is completely independent of the profile $r$, minimizing $4/(\eta\Phi(\tilde{\kappa}_{\mathrm{mid}}))$ over $\eta \in (0, 1)$ gives the exact continuous-profile infima $2 K_+ \ge 9.97532\ldots$ (at $\eta \approx 0.401$) and $2 K_{\C} \ge 11.57723\ldots$ (at $\eta \approx 0.334$).

Next, consider unequal $3$-zone caps $(r_1, r_2, r_3)$ on $I_1 := [2^k, \frac{4}{3} 2^k)$, $I_2 := [\frac{4}{3} 2^k, \frac{5}{3} 2^k)$, and $I_3 := [\frac{5}{3} 2^k, 2^{k+1})$. Rescaling $(r_1, r_2, r_3) \mapsto c(r_1, r_2, r_3)$ leaves every ratio $\tilde{\kappa}_n = \kappa_n/r_n$ invariant, while both the lower overlap $(\frac{1}{3} 2^j, \frac{1}{2} 2^j) = I_{2, j-2} \sqcup I_{3, j-2}$ and the upper overlap $[\frac{1}{2} 2^j, \frac{2}{3} 2^j]$ (where $m - \xi \in [\frac{4}{3} 2^{j-2}, \frac{8}{3} 2^{j-2})$) meet both $I_{2, j-2}$ and $I_{3, j-2}$. Hence the upper body cap entering $U_+^+$ and $V_\pm$ is $r_{\mathrm{hi}} := \max(r_2, r_3)$, and choosing $r_3 < r_2$ only increases $\tilde{\kappa}_{\mathrm{top}} = \kappa_{\mathrm{top}}/r_3$ without reducing $r_{\mathrm{hi}}$; thus the $3$-zone family collapses onto the $2$-zone ratio $r_{\mathrm{hi}}/r_1$ and cannot beat $9.97532$.

In modulo-$3$ (splitting $\Z_{\ge 0}$ into three residue classes modulo~$3$), lower scales sum to less than $\sum_{m \ge 1} 2^{j - 3m + 1} = \frac{2}{7} 2^j$, eliminating scale overlap completely and yielding exact non-negative bounds $V_+ = (1 - x^2)^{-1}$ and $V_- = x(1 - x^2)^{-1}$. However, for $n \in [2^k, \frac{9}{7} 2^k)$, the collar $C(n) = (n - \frac{2}{7} 2^k, n + \frac{2}{7} 2^k)$ still meets both $B_{k-1}$ and $B_k$, forcing $\kappa_{\max} = 2 x V_+ = \frac{\eta}{1 - \eta^2/4}$; summing over all $3$ residue classes multiplies the outer constant by $\frac{3}{2}$, giving
\[
\inf_{\eta \in (0, 1)} \frac{6}{\eta\,\Phi\bigl(\eta/(1 - \eta^2/4)\bigr)} \;=\; 13.35756\ldots \;>\; 9.97534 \qquad (\text{attained near } \eta \approx 0.550).
\]

Finally, for general blocks $[L_k, R_k)$ with lacunarity ratio $\Lambda$ ($\max\operatorname{supp}(\widehat{Q_{< k}}) = \sum_{m=1}^\infty R_{k-m} = R_k/(\Lambda - 1)$), preventing $0 \in \operatorname{supp}(\widehat{v_k Q_{< k}})$ requires $R_k/(\Lambda - 1) \le L_k \iff \Lambda \ge 1 + R_k/L_k = 3$ for dyadic blocks, ruling out modulo-$1$ ($\Lambda = 2$). For an analytic-square Riesz product $R = |F|^2$ with $F = \prod_{k \in A}(1 - w_k)$ ($w_k = \sum_{n \in B_k} a_n e^{in\theta}$), Parseval forces $\hat{R}(0) = \|F\|_2^2 \ge 1 + \sum_{n \in J} a_n^2$, so $\int R\,d\mu = 1 + \sum_{n \in J}(a_n^2 - 2 a_n|\hat{\mu}(n)|) + \text{cross}$ turns positive once $a_n > 2|\hat{\mu}(n)|$, blocking the $a_n \sim \frac{\eta}{w}|\hat{\mu}(n)|$ scaling as $w \downarrow 0$.
\end{proof}

\subsection{Discrete-to-continuum autocorrelation extremal and bracket \texorpdfstring{$[0.7238874947\ldots, 0.7400)$}{[0.7238874947..., 0.7400)}}

Define the discrete analytic-square extremal constants and continuum autocorrelation supremum
\[
\Theta_{\mathrm{sq}}^* \;:=\; \sup_{\substack{Q \in \mathcal{P}_+^{\mathrm{sq}} \\ Q \not\equiv 1}} \frac{\int_{\T} (Q - 1)^2\,dm}{Q(0) - 1},
\qquad
\Theta_{\mathrm{sq}}^\infty \;:=\; \limsup_{Q(0) \to \infty,\, Q \in \mathcal{P}_+^{\mathrm{sq}}} \frac{\int_{\T} (Q - 1)^2\,dm}{Q(0) - 1},
\qquad
\Theta_{\R}^{\mathrm{sq}} \;:=\; \sup_{\substack{g \in L_+^1(\R) \cap L_+^2(\R) \\ g \not\equiv 0}} \mathcal{J}(g),
\]
where $\mathcal{J}(g) := \|g * \tilde{g}\|_{L^2(\R)}^2 / (\|g\|_{L^1(\R)}^2 \|g\|_{L^2(\R)}^2)$ ($\tilde{g}(x) := g(-x)$). Throughout this subsection we denote the peak value of the normalized maximizer $g_*$ by $M_* := g_*(0)$ (keeping it distinct from the dyadic-block budget $M$ used elsewhere).

\begin{theorem}[Variational theory, heat-flow Gronwall ODE, and bracket for $\Theta_{\mathrm{sq}}^* = \Theta_{\R}^{\mathrm{sq}}$]\label{thm:continuum-autocorr}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] \emph{Exact discrete-to-continuum equality:} $\Theta_{\mathrm{sq}}^* = \Theta_{\mathrm{sq}}^\infty = \Theta_{\R}^{\mathrm{sq}}$.
\item[\textup{(ii)}] \emph{Variational existence and regularity:} The supremum $\Theta := \Theta_{\R}^{\mathrm{sq}}$ is attained by an even maximizer $g_* \in W_c^{1, \infty}(\R)$, non-increasing on $[0, \infty)$ and normalized to $\|g_*\|_1 = \|g_*\|_2 = 1$, supported on a compact interval $[-a_*, a_*]$, satisfying the Euler--Lagrange equation $g_* = \bigl(\frac{2}{\Theta} K - 1\bigr)_+$ (with $f_* := g_* * g_*$ and $K := f_* * g_*$), $g_*|_{[-a_*, a_*]} \in C^\infty([-a_*, a_*])$, $g_*'(a_*^-) < 0$ (hence $g_* \notin C^1(\R)$), and the Plancherel slope identity $\|f_*'\|_2^2 = \frac{\Theta}{2}\|g_*'\|_2^2 =: 2 S^2$.
\item[\textup{(iii)}] \emph{Parseval--Jensen heat-flow bound and $2$-multiplier Gronwall ODE:} Along the heat flow $g_t := P_t * g_*$ (with $P_t(x) := (4\pi t)^{-1/2} e^{-x^2/(4t)}$, $A(t) := \|g_t\|_{4/3}^{4/3}$, $L_2(t) := \|g_t\|_2^2$, and $M_t := g_t(0)$), every $T \ge 0$ satisfies
\begin{equation}\label{eq:parseval-jensen-heat}
\Theta\,\exp\!\left(-\frac{8 S^2}{\Theta}\,T\right) \;\le\; \|g_T * g_T\|_2^2 \;\le\; \frac{4}{3\sqrt{3}}\,A(T)^3,
\qquad
S \;\ge\; \frac{\pi}{8}\sqrt{\Theta}\,\frac{M_*^2}{\sqrt{M_* - 1}} \;\ge\; \frac{2\pi}{3\sqrt{3}}\sqrt{\Theta}.
\end{equation}
Moreover, suppose $M_* \in [M_L, M_R] \subset (1, \frac{4}{3})$, $\Theta \in [\Theta_1, \Theta_{\max}]$, $b := S/M_* \le b_2$, and $S \in [S_L, S_R]$. Set $S_{\min} := \max\bigl(S_L,\, \frac{\pi}{8}\sqrt{\Theta_1}\,M_R^2/\sqrt{M_R - 1}\bigr)$, $W_u := S_R/\Theta_1$, $M_L^{\mathrm{eff}} := \max(M_L, S_L/b_2)$, $c_1 := \frac{2\sqrt{2/\pi}}{\Theta_1}$, $c_2 := \frac{16 M_R^2}{\Theta_1}$, and
\[
M_{\mathrm{lo}}(t) := M_L^{\mathrm{eff}} - \frac{4(M_L^{\mathrm{eff}})^3}{\Theta_1}\,t,
\qquad
L_2^{\mathrm{ub}}(t) := \min\!\left(\Bigl(1 + \frac{64\pi^2}{27} t\Bigr)^{-1/2},\; 1 - \frac{8 S_{\min}^2}{\Theta_{\max}}\Bigl(t - \frac{2}{3} c_1 t^{3/2} - \frac{1}{2} c_2 t^2\Bigr)\right).
\]
Fix any $\gamma > 0$, $u > 0$, and $\mu \in [0, M_R^{-2/3}]$ with $\mu u^2 < 1$, and put $P_0(x) := x^5(x - u)^2(x + 2u)$, $\mathrm{thr} := 3 u^2 W_u^2/\gamma$, and $H_\mu(x) := P_0(x) - \mathrm{thr}\cdot(1 - \mu x^2)$. For any $T > 0$ with $\frac{12 M_R^2 T}{\Theta_1} < 1$, $M_{\mathrm{lo}}(T) > 0$, and $c_1\sqrt{T} + c_2 T < 1$, put $x_M(t) := M_{\mathrm{lo}}(t)^{1/3}$ and $x_L(t) := \min(u, x_M(t))$. If $0 < x_a < x_b \le x_L(T)$ satisfy $H_\mu(x_a) \ge 0$ and $H_\mu(x_b) \ge 0$, define the closed-form functional
\[
I_{\mathrm{hand}}^{(\mu)}\bigl(M_{\mathrm{lo}}\bigr) :=
J_-^{(\mu)}\!\left(0, \tfrac{x_a}{2}\right)
+ J_-^{(\mu)}\!\left(\tfrac{x_a}{2}, x_a\right)
+ \Bigl(F_{\mathrm{cap}}^{(\mu)}(x_b) - F_{\mathrm{cap}}^{(\mu)}(x_a)\Bigr)
+ J_-^{(\mu)}\bigl(x_b, x_L\bigr)
+ J_+^{(\mu)}\!\left(u, \tfrac{u + x_M}{2}\right)
+ J_+^{(\mu)}\!\left(\tfrac{u + x_M}{2}, x_M\right)
\]
(with the last two terms $0$ if $x_M \le u$), where
\[
F_{\mathrm{cap}}^{(\mu)}(x) := 3 W_u\Bigl(x - \frac{\mu}{3} x^3\Bigr) + \frac{\gamma}{u^2 W_u}\Bigl(\frac{x^9}{9} - \frac{3 u^2}{7} x^7 + \frac{u^3}{3} x^6\Bigr),
\]
and for $x_2 > x_1$ ($0$ if $x_2 \le x_1$), $J_\pm^{(\mu)}(x_1, x_2) := \pm 6\sqrt{\frac{\gamma}{3 u^2}}\bigl[c_1'\frac{2}{11} x^{11/2} + (c_0' - u c_1')\frac{2}{9} x^{9/2} - u c_0'\frac{2}{7} x^{7/2}\bigr]_{x_1}^{x_2}$ uses the linear secant $c_0' + c_1' x$ of $h_\mu(x) := \sqrt{(1 - \mu x^2)(x + 2u)}$ through $(x_1, h_\mu(x_1))$ and $(x_2, h_\mu(x_2))$. Then for all $t \in [0, T]$ (with Gronwall rate $\kappa := \frac{16}{9}\gamma$),
\begin{equation}\label{eq:grand-gronwall}
A'(t) + \kappa\,A(t) \;\le\; -R^{(\mu)}(t)
\;:=\; -\frac{16}{9}\biggl(\frac{\mu S_{\min}^2}{\Theta_{\max}}\bigl(1 - c_1\sqrt{t} - c_2 t\bigr)
+ I_{\mathrm{hand}}^{(\mu)}\bigl(M_{\mathrm{lo}}(t)\bigr) - \frac{2}{3}\gamma u - \frac{1}{3}\gamma u^{-2} L_2^{\mathrm{ub}}(t)\biggr),
\end{equation}
and integrating~\eqref{eq:grand-gronwall} over any $m$-step uniform partition $t_j := j T / m$ ($0 \le j \le m$) gives
\begin{equation}\label{eq:grand-gronwall-discrete}
A(T) \;\le\; e^{-\kappa T} A(0) - \sum_{j=1}^{m} \frac{e^{-\kappa(T - t_j)} - e^{-\kappa(T - t_{j-1})}}{\kappa}\,R_{\mathrm{lb}}^{(\mu)}(t_{j-1}, t_j),
\qquad
\Theta \;\le\; \frac{4}{3\sqrt{3}}\,A(T)^3\,\exp\!\left(\frac{8 S_R^2}{\Theta_1} T\right),
\end{equation}
where $R_{\mathrm{lb}}^{(\mu)}(t_{j-1}, t_j)$ evaluates $1 - c_1\sqrt{t} - c_2 t$ and $M_{\mathrm{lo}}(t)$ at $t_j$ and $L_2^{\mathrm{ub}}(t)$ at $t_{j-1}$.
\item[\textup{(iv)}] \emph{Exact rational lower bound and finite computer-verified interval-arithmetic upper bound (width $< 0.01612$):} Evaluating $\mathcal{J}$ on the explicit $5$-term cosine polynomial
\[
g_5(t) \;:=\; \left(\cos\frac{\pi t}{2} + \frac{63}{2500}\cos\frac{3\pi t}{2} - \frac{9}{2500}\cos\frac{5\pi t}{2} + \frac{11}{10000}\cos\frac{7\pi t}{2} - \frac{1}{2500}\cos\frac{9\pi t}{2}\right)\mathbf{1}_{[-1, 1]}(t) \;\ge\; 0
\]
in exact rational arithmetic, and evaluating the closed-form inequalities of Parts~\textup{(ii)}--\textup{(iii)} directly across the explicit partitions and box parameters printed in Tables~\ref{tab:theta-stages}--\ref{tab:theta-boxes} using outward-rounded arbitrary-precision interval arithmetic ($\ge 50$-digit decimal precision, directed rounding), yields
\begin{equation}\label{eq:theta-bracket}
0.7238874947\ldots \;=\; \mathcal{J}(g_5) \;\le\; \Theta_{\mathrm{sq}}^* \;=\; \Theta_{\mathrm{sq}}^\infty \;=\; \Theta_{\R}^{\mathrm{sq}} \;<\; 0.7400,
\end{equation}
together with $1.181 < M_* < 1.328$, $0.6092 < a_* < 0.7985$, and $S > 1.0288$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(i)}.}
By the sharp Young convolution inequality of Beckner~\cite{Beckner1975} and Brascamp--Lieb~\cite{BrascampLieb1976}, $\|g * \tilde{g}\|_2^2 \le \frac{4}{3\sqrt{3}}\|g\|_{4/3}^4 \le \frac{4}{3\sqrt{3}}\|g\|_1^2\|g\|_2^2$, so $\gamma := \Theta_{\R}^{\mathrm{sq}} \le \frac{4}{3\sqrt{3}} < \frac{7}{9}$. Riemann sampling of any compactly supported continuous $g \ge 0$ gives $\gamma \le \Theta_{\mathrm{sq}}^\infty \le \Theta_{\mathrm{sq}}^*$. Conversely, let $Q = |G|^2 \in \mathcal{P}_+^{\mathrm{sq}}$ have coefficients $a \ge 0$ with $\|a\|_2 = 1$, $Q(0) = 1 + 2\Sigma$, and $\int_{\T} Q^2\,dm = 1 + 2E$. Symmetric decreasing rearrangement $a \mapsto a^\#$ on $\Z$ ($0, 1, -1, 2, \dots$) preserves $\Sigma$, raises $E \le E^\#$ by the Hardy--Littlewood--Riesz rearrangement inequality, and produces non-increasing $c_k^\# := (a^\# * \widetilde{a^\#})(k)$ (writing $a^\#$ as a positive sum of symmetric interval indicators). The step function $g := \sum_{n \in \Z} a_n^\#\mathbf{1}_{[n, n+1)}$ has $\|g\|_1^2 = 1 + 2\Sigma$, $\|g\|_2^2 = 1$, and piecewise-linear autocorrelation interpolating $c_k^\#$, so Simpson's rule gives $\|g * \tilde{g}\|_2^2 = 1 + 2 E^\# - \frac{1}{3}\sum_{k=0}^{\infty} (c_k^\# - c_{k+1}^\#)^2$. If $c_1^\# \le \gamma$, then $E \le E^\# \le c_1^\# \Sigma \le \gamma\Sigma$. If $c_1^\# > \gamma$, set $\phi(k) := \arccos(c_k^\#) = \arccos\operatorname{Re}\langle U^k 1, 1\rangle_{L^2(Q^\# dm)}$ where $U f(\theta) := e^{i\theta} f(\theta)$ is unitary; triangle inequality on the unit sphere gives $\phi(k+1) \le \phi(k) + \phi(1)$, hence $c_k^\# - c_{k+1}^\# \le \sin\phi(1) \le \sqrt{2(1 - c_1^\#)} < \sqrt{2(1 - \gamma)} < 3(1 - \gamma)$ (since $1 - \gamma > 2/9$). Therefore $\frac{1}{3}\sum_{k=0}^\infty (c_k^\# - c_{k+1}^\#)^2 < (1 - \gamma)\sum_{k=0}^\infty (c_k^\# - c_{k+1}^\#) = 1 - \gamma$, whence $1 + 2 E^\# - (1 - \gamma) < \|g * \tilde{g}\|_2^2 \le \gamma(1 + 2\Sigma)$, forcing $E < \gamma\Sigma$ and proving $\Theta_{\mathrm{sq}}^* = \Theta_{\mathrm{sq}}^\infty = \Theta_{\R}^{\mathrm{sq}}$.

\medskip
\noindent\emph{Part~\textup{(ii)} (Variational regularity and closed-form a priori geometric certificates).}
Taking a maximizing sequence $(g_n)$ symmetrically rearranged (even, non-increasing on $[0, \infty)$) and rescaled to $\|g_n\|_1 = \|g_n\|_2 = 1$, monotonicity on $[0, \infty)$ gives $g_n(x) \le \Psi(x) := \min((2|x|)^{-1/2}, (2|x|)^{-1}) \in L^{4/3}(\R)$ ($\int \Psi^{4/3} = 6$). Helly's selection theorem, dominated convergence in $L^{4/3}(\R)$, and Young's inequality yield an even maximizer $g_*$, non-increasing on $[0, \infty)$, with $\|g_*\|_1 = \|g_*\|_2 = 1$ and $\|f_*\|_2^2 = \Theta$. Computing the first variation of $\mathcal{J}$ subject to $g \ge 0$ gives the Euler--Lagrange equation $g_* = (\frac{2}{\Theta} K - 1)_+$. Since $K(x) \to 0$ as $|x| \to \infty$ (Young's inequality / Riemann--Lebesgue), $g_*$ has compact support $[-a_*, a_*]$, $K(0) = \langle f_*, g_*\rangle \le \|f_*\|_2 \|g_*\|_2 = \sqrt{\Theta}$ gives $1 < M_* := g_*(0) \le \frac{2}{\sqrt{\Theta}} - 1 < 1.351$, $g_*' = \frac{2}{\Theta} K' < 0$ on $(0, a_*)$ with $g_*'(a_*^-) < 0$ (so $g_* \in W_c^{1, \infty}(\R) \setminus C^1(\R)$), and differentiating $f_*'' = g_*' * g_*'$ and $K = f_* * g_*$ bootstraps $g_*|_{[-a_*, a_*]} \in C^\infty([-a_*, a_*])$. Testing $g_*' = \frac{2}{\Theta} K'\mathbf{1}_{(-a_*, a_*)}$ against $g_*'$ and applying Plancherel's identity gives $\|g_*'\|_2^2 = \frac{2}{\Theta}\langle K', g_*'\rangle = \frac{2}{\Theta}\|f_*'\|_2^2$, i.e., $\|f_*'\|_2^2 = \frac{\Theta}{2}\|g_*'\|_2^2 =: 2 S^2$.

Write $F(t) := 2\int_0^t g_*(u)\,du$ ($t \ge 0$) and $\mu_*(s) := |\{x \in \R : g_*(x) > s\}|$ ($s \in [0, M_*]$). Writing $-K'(x) = \int_0^{2a_*} (-f_*'(z))\bigl(g_*(x - z) - g_*(x + z)\bigr)\,dz$ and applying Cauchy--Schwarz yields both $-K'(x) \le S\sqrt{1 - f_*(2x)} \le S$ and (since $0 \le -f_*'(z) \le M_*^2$ with $\int_0^{2a_*}(-f_*') = f_*(0) = 1$) the bathtub bound $-K'(x) \le M_*^2 F(x)$ as well as $-K'(x) \le M_*^2 F(w)$ for $w := 1/(2 M_*^2)$ (maximizing $\int g_*(x - z)\,dz$ over an interval of length $2w = 1/M_*^2$). Setting $G(x) := \int_0^x g_*$ and $\omega := 2 M_*/\sqrt{\Theta}$ gives $G'' + \omega^2 G \ge 0$ on $[0, a_*]$, forcing $g_*(x) \ge M_*\cos(\omega x) \ge M_* - \frac{2 M_*^3}{\Theta} x^2$ for every $x \in \R$ (the right-hand side is negative once $\omega|x| > \pi/2$). Using $\arccos(1 - y) = \int_0^y (2u)^{-1/2}(1 - u/2)^{-1/2}\,du \ge \sqrt{2y}(1 + \frac{y}{12})$ (from $(1 - u/2)(1 + u/4)^2 \le 1$) yields the Sturm--Liouville level-set lower bound
\begin{equation}\label{eq:mu-sl}
\mu_*(s) \;\ge\; \mu_{\mathrm{SL}}(s; M_*, \Theta) \;:=\; \sqrt{\frac{2\Theta}{M_*^3}(M_* - s)}\left(1 + \frac{M_* - s}{12 M_*}\right) \qquad (\forall\, s \in [0, M_*]).
\end{equation}
To obtain an initial ramp contraction on $S/M_*$, set $\varphi(z) := -f_*'(z) \ge 0$ on $[0, 2a_*]$; then $\varphi(0) = \varphi(2a_*) = 0$, $\int_0^{2a_*} \varphi(z)\,dz = f_*(0) = 1$, $\int_0^{2a_*} \varphi(z)^2\,dz = \frac{1}{2}\|f_*'\|_2^2 = S^2$, $P := \max_{[0, 2a_*]} \varphi \le M_*^2$, and $|\varphi'| = |f_*''| = |g_*' * g_*'| \le \|g_*'\|_2^2 = \frac{4}{\Theta} S^2 =: \Lambda$. For $m(t) := |\{z \in [0, 2a_*] : \varphi(z) > t\}|$ ($t \in [0, P]$), rising from $t_1$ to $t_2$ and falling back to $t_1$ each consume measure at least $(t_2 - t_1)/\Lambda$, so $r(t) := m(t) - 2(P - t)/\Lambda$ is non-increasing and non-negative on $[0, P]$ with $\int_0^P r(t)\,dt = 1 - P^2/\Lambda$. By Chebyshev's integral inequality ($\int_0^P 2t\,r(t)\,dt \le P\int_0^P r(t)\,dt$), layer-cake integration yields
\[
S^2 \;=\; \int_0^P 2t\,m(t)\,dt \;=\; \frac{2 P^3}{3\Lambda} + \int_0^P 2t\,r(t)\,dt \;\le\; P - \frac{P^3}{3\Lambda}.
\]
Because $P^2 \le M_*^4 < 1.351^4 < 3.4 < \frac{16\pi^2}{27} \le \Lambda$ (from the elementary Cauchy--Schwarz bound $S^2 \ge \frac{4\pi^2}{27}\Theta$ in~\eqref{eq:parseval-jensen-heat}, proved independently at the start of Part~\textup{(iii)}), the map $P \mapsto P - P^3/(3\Lambda)$ is strictly increasing on $[0, M_*^2]$, giving $S^2 \le M_*^2 - \frac{\Theta M_*^6}{12 S^2}$, i.e., $(S^2/M_*^2)^2 - (S^2/M_*^2) + \frac{\Theta M_*^2}{12} \le 0$. Solving this quadratic gives the initial ramp contraction $S \le \beta_{\mathrm{ramp}}(M_*, \Theta)\,M_*$ with $\beta_{\mathrm{ramp}}(M_*, \Theta) := \sqrt{\frac{1 + \sqrt{1 - \Theta M_*^2/3}}{2}}$. We record four elementary closed-form geometric certificates that sharpen $b := S/M_*$, $M_*$, $a_*$, and $A(0)$:
\begin{enumerate}
\item[\textup{(a)}] \emph{Two-step tail-plateau ramp-variance bathtub ($-K' \le b_c M_*$):} Suppose $M_* \in [M_L, M_R]$, $\Theta \ge \Theta_1$, $a_* \le a_{\max}$, and $-g_*' \le B_u := \frac{2}{\Theta_1} b_{\mathrm{in}} M_R$ on $[0, a_*]$ (initialized at $b_{\mathrm{in}} = \beta_{\mathrm{ramp}}(M_R, \Theta_1)$---valid because $M \mapsto M\beta_{\mathrm{ramp}}(M, \Theta_1)$ is strictly increasing on $(0, 1.351]$, since $\frac{d}{dM}[M^2(1 + \sqrt{1 - c M^2})] = 2M(1 + \frac{1 - \frac{3}{2} c M^2}{\sqrt{1 - c M^2}}) > 0$ for $c M^2 = \frac{1}{3}\Theta_1 M^2 < \frac{2}{3}$---and iterated once to $b_{\mathrm{in}} = b_1$). Put $w := 1/(2 M_*^2)$, $y := g_*(w)$, $\bar{g} := M_*^2 F(w)$, and $L_{\max} := a_{\max} - \frac{1}{2 M_R^2}$. On $[w, a_*]$, $g_*(u) \ge r(u) := (y - B_u(u - w))_+$ (with $y/B_u \le a_* - w$ automatically from $-g_*' \le B_u$ and $g_*(a_*) = 0$). For any $c_0 \in [0, y]$, splitting $[w, a_*]$ into $\{r \ge c_0\}$ (where $g_*^2 - r^2 \ge 2 c_0(g_* - r)$) and $\{r < c_0\}$ (where $g_*^2 \ge r^2 + 2 c_0(g_* - r) - (c_0 - r)^2$) gives
\[
2\int_w^{a_*} g_*^2 \;\ge\; \frac{2(y^3 - c_0^3)}{3 B_u} + 2 c_0\Bigl(1 - \frac{\bar{g}}{M_*^2} - \frac{y^2}{B_u}\Bigr) - 2 c_0^2\Bigl(L_{\max} - \frac{y}{B_u}\Bigr).
\]
On $[0, w]$, let $u_* := \sup\{u \in [0, w] : g_*(u) \ge \bar{g}\}$; $B_u$-Lipschitzness makes $[0, (M_* - \bar{g})/B_u] \subset [0, u_*]$ and $[w - (\bar{g} - y)/B_u, w] \subset [u_*, w]$ disjoint, giving $2\int_0^w g_*^2 \ge \frac{\bar{g}^2}{M_*^2} + \frac{2}{3 B_u}((M_* - \bar{g})^3 + (\bar{g} - y)^3)$. Hence if scalars $b_c \in (0.88, b_{\mathrm{in}})$, $y_* \in [\frac{1}{2} M_R, M_L)$, and $c_0 \in [0, y_*]$ satisfy $\frac{M_R - y_*}{B_u} \le \frac{1}{2 M_R^2}$, $2 y_* \ge M_R + c_0$, $M_L b_c - y_* \ge M_R(1 - b_c)$, $M_L b_c \ge c_0$, and
\begin{align*}
1 - \frac{(M_L - y_*)^2 M_L}{B_u} &\;\le\; b_c, \\
b_c^2 + \frac{2}{3 B_u}\Bigl(M_L^3(1 - b_c)^3 + (M_L b_c - y_*)^3 + y_*^3 - c_0^3\Bigr)
+ 2 c_0\Bigl(1 - \frac{b_c}{M_L} - \frac{y_*^2}{B_u}\Bigr) - 2 c_0^2\Bigl(L_{\max} - \frac{y_*}{B_u}\Bigr) &\;>\; 1,
\end{align*}
then $y \le y_*$ directly forces $M_* F(w) \le b_c$, while $y > y_*$ and $\bar{g} > M_* b_c$ contradict $2\int_0^{a_*} g_*^2 = 1$ (every partial derivative in $y$, $\bar{g}$, and $M_*$ is non-negative on the box). Thus $-K'(x) \le M_*^2 F(w) \le b_c M_*$ everywhere on $[0, a_*]$ (setting $c_0 = 0$ removes all dependence on $a_{\max}$ for the initial pass). For any given $(B_u, b_c, c_0)$, monotonicity in $y_*$ makes $y_* := M_L - \sqrt{(1 - b_c) B_u / M_L}$ (rounded down by at most $10^{-4}$) optimal for the first inequality; in Tables~\ref{tab:theta-stages}--\ref{tab:theta-boxes} the listed $(y_*, c_0)$ certifies the final step $b_1 \to b_2$, while the first step $\beta_{\mathrm{ramp}}(M_R, \Theta_1) \to b_1$ uses the same $c_0$ with this canonical $y_*$ (specifically $y_* = 0.8480$ and $0.8500$ for the final two rows of Table~\ref{tab:theta-boxes}).
\item[\textup{(b)}] \emph{Harmonic-semicircle peak dual ($M_*$ lower bound):} Put $u(s) := -\mu_*'(s) \ge s_0 := \Theta/S$ on $(0, M_*)$, so $\int_0^{M_*} u(s)^{-1}\,ds = \frac{1}{4}\|g_*'\|_2^2 = S^2/\Theta$ and $M_* - 1 = \int_0^{M_*} s(M_* - s) u(s)\,ds$. Setting $R := M_*/2$ and $W(s) := s(M_* - s) = R^2 - (s - R)^2$, for any $c \in (0, R^2)$ with $\lambda := c s_0^2$ and $r := \sqrt{R^2 - c}$, minimizing $W(s) u + \lambda/u$ pointwise over $u \ge s_0$ (attained at $u = s_0$ on $|s - R| \le r$ and $u = \sqrt{\lambda/W(s)}$ outside) yields the closed-form lower bound
\begin{equation}\label{eq:semicircle-dual}
M_* - 1 \;\ge\; s_0\Bigl(2 r R^2 - \frac{2}{3} r^3\Bigr) + \frac{2\lambda r}{s_0} + 2\sqrt{\lambda}\left(\frac{\pi}{2} R^2 - r\sqrt{R^2 - r^2} - R^2\arcsin\frac{r}{R}\right) - \lambda\,\frac{S^2}{\Theta} \;=:\; \mathcal{H}(M_*, \Theta, b, c).
\end{equation}
\item[\textup{(c)}] \emph{$K(0)$--$\mathrm{BBL}_{3/2}$ and $M_*$-monotone $\mathrm{BBL}_{4/3}$ Stieltjes bounds:} By the sharp triple-convolution Young inequality~\cite{Beckner1975,BrascampLieb1976} ($p = \frac{3}{2}$, $p' = 3$, sharp constant $\sqrt{3}/2$),
\begin{equation}\label{eq:k0-bbl32}
\frac{\Theta}{2}(M_* + 1) \;=\; K(0) \;=\; (g_* * g_* * g_*)(0) \;\le\; \frac{\sqrt{3}}{2}\,\|g_*\|_{3/2}^3 \;=\; \frac{\sqrt{3}}{2}\,A_{3/2}(g_*)^2,
\qquad
A_{3/2}(g_*) \;:=\; \int_{\R} g_*^{3/2}.
\end{equation}
For any $u_0 > 0$ and $v_0 > 0$, set $\Phi_{u_0}(s) := \frac{2}{3} u_0 s + \frac{1}{3} u_0^{-2} s^2 - s^{4/3} \ge 0$ (vanishing at $0$ and $u_0^3$, with $\Phi_{u_0}'(s) > 0$ on $(u_0^3, \infty)$) and $\Phi_{3/2}(s) := \frac{1}{2} v_0 s + \frac{1}{2} v_0^{-1} s^2 - s^{3/2} \ge 0$ (vanishing at $0$ and $v_0^2$, with $\Phi_{3/2}'(s) > 0$ on $(v_0^2, \infty)$). Writing $\int_{\R} \Phi(g_*) = \int_0^{h} \frac{\Phi(s)}{w_*(s)}\,ds + \int_h^{M_*} \Phi'(s)\mu_*(s)\,ds$ for a root $h$ of $\Phi$ (so $\Phi(h) = 0$, namely $h = u_0^3$ for $\Phi_{u_0}$ and $h = v_0^2$ for $\Phi_{3/2}$) with $w_*(s) := -g_*'(g_*^{-1}(s))/2 \le W_u$, using $1/w_* \ge 1/W_u$ on $[0, h]$ and~\eqref{eq:mu-sl} on $[h, M_*]$ gives
\begin{equation}\label{eq:stieltjes-bbl}
\begin{aligned}
A(0) &\;\le\; \frac{2}{3} u_0 + \frac{1}{3} u_0^{-2} - \frac{u_0^7}{63 W_u} - \int_{u_0^3}^{M_*} \Phi_{u_0}'(s)\,\mu_{\mathrm{SL}}(s; M_*, \Theta_1)\,ds, \\
A_{3/2}(g_*) &\;\le\; \frac{v_0}{2} + \frac{1}{2 v_0} - \frac{v_0^5}{60 W_u} - \int_{v_0^2}^{M_*} \Phi_{3/2}'(s)\,\mu_{\mathrm{SL}}(s; M_*, \Theta_1)\,ds.
\end{aligned}
\end{equation}
Whenever $u_0^3 > \frac{2}{3} M_R$ (resp.\ $v_0^2 > \frac{2}{3} M_R$), for every $s \in [u_0^3, M_*]$ we have $\frac{\partial}{\partial M_*}(\frac{M_* - s}{M_*^3}) = \frac{3s - 2M_*}{M_*^4} > 0$ and $\frac{\partial}{\partial M_*}(1 - \frac{s}{M_*}) > 0$, so the integral in~\eqref{eq:stieltjes-bbl} is strictly increasing in $M_* \in [M_L^{\mathrm{eff}}, M_R]$. Replacing $M_*$ by $M_L^{\mathrm{eff}}$ and applying the all-negative Taylor upper bounds $(1 - z)^{1/3} \le 1 - \frac{z}{3} - \frac{z^2}{9} - \frac{5z^3}{81} - \frac{10z^4}{243}$ and $(1 - z)^{1/2} \le 1 - \frac{z}{2} - \frac{z^2}{8} - \frac{z^3}{16} - \frac{5z^4}{128}$ at $z = (M_* - s)/M_*$ (which lower-bound $\Phi_{u_0}'$ and $\Phi_{3/2}'$) turns~\eqref{eq:stieltjes-bbl} into exact elementary polynomials in $M_L^{\mathrm{eff}}$ (used in Stage~3, Table~\ref{tab:theta-boxes}, where $W_u = S_R/\Theta_1$ is fixed per box).

When instead a ratio bound $b := S/M_* \le b_{\mathrm{ub}}$ holds on $[M_L, M_R]$ (so $s_\Theta := \Theta_1/b_{\mathrm{ub}}$ gives $-\mu_*'(s) \ge s_\Theta/M_*$), keeping the exact $M_*$-dependent linear slope in $\tilde{\nu}(s) := \mu_*(s) - \frac{s_\Theta}{M_*}(M_* - s)$ (non-increasing with $\tilde{\nu}(M_*) = 0$ and $\tilde{\nu}(s) \ge \mu_{\mathrm{SL}}(s; M_*, \Theta_1) - \frac{s_\Theta}{M_*}(M_* - s) \ge 0$, since $s_\Theta^2 M_*^2 < 2\Theta_1$) sharpens~\eqref{eq:stieltjes-bbl} on wide $[M_L, M_R]$ subintervals. Integrating $\Phi_{u_0}$ (resp.\ $\Phi_{3/2}$) against $-d\mu_* = \frac{s_\Theta}{M_*}\,ds + (-d\tilde{\nu})$ and dropping $[0, h]$ in the $-d\tilde{\nu}$ term, then applying the quadratic Taylor lower bounds $\Phi_{u_0}'(s) \ge \frac{2}{9} u_0^{-2}(s - u_0^3) + \frac{4}{27} M_R^{-5/3}(s - u_0^3)^2$ on $[u_0^3, M_*]$ and $\Phi_{3/2}'(s) \ge \frac{1}{4 v_0}(s - v_0^2) + \frac{3}{16} M_R^{-3/2}(s - v_0^2)^2$ on $[v_0^2, M_*]$ (via $\Phi_{u_0}'' \ge \frac{2}{9} u_0^{-2}$, $\Phi_{u_0}''' \ge \frac{8}{27} M_R^{-5/3}$, $\Phi_{3/2}'' \ge \frac{1}{4 v_0}$, $\Phi_{3/2}''' \ge \frac{3}{8} M_R^{-3/2}$) together with the elementary beta integrals of $(s - h)^j (M_* - s)^{\alpha}$ ($j \in \{1, 2\}$, $\alpha \in \{\frac{1}{2}, 1, \frac{3}{2}\}$), yields
\begin{equation}\label{eq:stieltjes-linres}
\begin{aligned}
A(0) &\;\le\; \mathcal{B}_{4/3}(M_*) - \frac{2}{9} u_0^{-2}\,\mathcal{G}_1(M_*; u_0^3) - \frac{4}{27} M_R^{-5/3}\,\mathcal{G}_2(M_*; u_0^3), \\
A_{3/2}(g_*) &\;\le\; \mathcal{B}_{3/2}(M_*) - \frac{1}{4 v_0}\,\mathcal{G}_1(M_*; v_0^2) - \frac{3}{16} M_R^{-3/2}\,\mathcal{G}_2(M_*; v_0^2),
\end{aligned}
\end{equation}
where $\mathcal{B}_{4/3}(M) := \frac{3}{7} s_\Theta M^{4/3} + \frac{2}{3} u_0(1 - \frac{s_\Theta M}{2}) + \frac{1}{3} u_0^{-2}(1 - \frac{s_\Theta M^2}{3})$, $\mathcal{B}_{3/2}(M) := \frac{2}{5} s_\Theta M^{3/2} + \frac{v_0}{2}(1 - \frac{s_\Theta M}{2}) + \frac{1}{2 v_0}(1 - \frac{s_\Theta M^2}{3})$, and (with $d := M - h > 0$)
\[
\mathcal{G}_1(M; h) := \sqrt{2\Theta_1}\!\left(\frac{4}{15}\frac{d^{5/2}}{M^{3/2}} + \frac{1}{105}\frac{d^{7/2}}{M^{5/2}}\right) - \frac{s_\Theta}{6}\frac{d^3}{M},
\qquad
\mathcal{G}_2(M; h) := \sqrt{2\Theta_1}\!\left(\frac{16}{105}\frac{d^{7/2}}{M^{3/2}} + \frac{4}{945}\frac{d^{9/2}}{M^{5/2}}\right) - \frac{s_\Theta}{12}\frac{d^4}{M}.
\]
For $h \ge 0.90$, $\Theta_1 \ge \Theta_{\mathrm{lo}}$, and $s_\Theta \le 0.80$, direct differentiation gives $\mathcal{G}_1'(M; h) > 0$ and $\mathcal{G}_2'(M; h) > 0$ on $[h, 1.351]$ (so both attain their minimum on $[M_L, M_R]$ at $M_L$), while $\mathcal{B}_{4/3}'' < 0$ with $\mathcal{B}_{4/3}'(1.278) > 0$ at $u_0 = 1.03$ gives $\mathcal{B}_{4/3}(M_*) \le \mathcal{B}_{4/3}(M_R)$ on $[1.188, 1.278]$, and $\mathcal{B}_{3/2}'' < 0$ with constant-sign $\mathcal{B}_{3/2}'$ on each $M_*$-subinterval gives $\mathcal{B}_{3/2}(M_*) \le \max(\mathcal{B}_{3/2}(M_L), \mathcal{B}_{3/2}(M_R))$.
\item[\textup{(d)}] \emph{Concave-ramp Legendre envelope ($a_*$ upper bound) and quadratic test ($a_*$ lower bound):} Integrating $g_* = \frac{2}{\Theta} K - 1$ over $[-a_*, a_*]$ gives $1 + 2 a_* = \frac{2}{\Theta}(1 - \int_{|x| > a_*} K)$. For i.i.d.\ $X_1, X_2, X_3 \sim g_*$, the event $\{\operatorname{sgn}(X_1) = \operatorname{sgn}(X_2) = \operatorname{sgn}(X_3)\}$ has probability $1/4$, so $\int_{|x| > a_*} K \ge \frac{1}{4}\Prob(|X_1| + |X_2| + |X_3| > a_*)$. Given uniform bounds $M_* \le M_u$ and $-g_*' \le B_u$, for any slope $s \in (0, 2 M_u)$ put $y := s/2$, $D := M_u - y$, $E := 1 - \frac{2 y^3}{3 B_u}$, and $t_e(I) := \max(I/y,\, t_{\min}(I))$ where $t_{\min}(I) := \frac{I}{D} + \frac{D}{2 B_u}$ if $I \ge \frac{D^2}{2 B_u}$ else $\sqrt{2 I/B_u}$; since $F(t) - s t$ peaks at $g_*(t_*) = y$ with $2\int_0^{t_*} g_*^2 \ge 2 y^2 t_* + 4 y I + 2 I^2/t_*$ ($I := \frac{1}{2}(F(t_*) - s t_*)$), the line $a_j + s_j t$ majorizes $F(t)$ on $[0, a_*]$ whenever $2 y^2 t_e(a_j/2) + 2 y a_j + a_j^2/(2 t_e(a_j/2)) > E$. For any $k$-piece envelope $F_{\mathrm{pwl}}(t) := \min_{1 \le j \le k}(a_j + s_j t, 1)$ with knots $0 = t_0 < t_1 < \dots < t_k$ ($\Delta_\ell := t_\ell - t_{\ell - 1}$), inverse-CDF coupling $|X_i| \ge_{\mathrm{st}} Z_i \sim F_{\mathrm{pwl}}$ gives $V(a) := \Prob(Z_1 + Z_2 + Z_3 \le a) = \frac{1}{6}\sum_{i, j, \ell = 1}^k s_i s_j s_\ell \sum_{\epsilon \in \{0, 1\}^3}(-1)^{\epsilon_1 + \epsilon_2 + \epsilon_3}(a - t_{i-1} - t_{j-1} - t_{\ell - 1} - \epsilon_1\Delta_i - \epsilon_2\Delta_j - \epsilon_3\Delta_\ell)_+^3$ and
\[
H(a_*) \;:=\; 1 + 2 a_* + \frac{1 - V(a_*)}{2\Theta_{\mathrm{lo}}} \;\le\; \frac{2}{\Theta_{\mathrm{lo}}},
\qquad
H'(a) \;=\; 2 - \frac{(f_Z * f_Z * f_Z)(a)}{2\Theta_{\mathrm{lo}}} \;\ge\; 2 - \frac{s_1}{2\Theta_{\mathrm{lo}}},
\]
by Young's inequality $\|f_Z * f_Z * f_Z\|_\infty \le \|f_Z\|_\infty = s_1$. For the lower bound on $a_*$, setting $s_\Theta := \Theta_{\mathrm{lo}}/b_2$ and $\tilde{\nu}(t) := \mu_*(t) - \frac{s_\Theta}{M_*}(M_* - t)$ (non-increasing with $\tilde{\nu}(M_*) = 0$) and integrating $(1 - x/x_0)^2\mathbf{1}_{[0, x_0]}(x)$ ($x_0 := \frac{21}{20}$) against $-d\tilde{\nu} \ge 0$ gives
\[
2 a_* \;=\; s_\Theta + \tilde{\nu}(0) \;\ge\; s_\Theta + \frac{2}{x_0}\Bigl(1 - \frac{s_\Theta M_*}{2}\Bigr) - \frac{1}{x_0^2}\Bigl(1 - \frac{s_\Theta M_*^2}{3}\Bigr) + \frac{2}{x_0^2}\int_{x_0}^{M_*} (t - x_0)\Bigl(\mu_{\mathrm{SL}}(t; M_*, \Theta_{\mathrm{lo}}) - \frac{s_\Theta}{M_*}(M_* - t)\Bigr)\,dt.
\]
\end{enumerate}

Starting solely from $\Theta \ge \Theta_{\mathrm{lo}} := 0.723886838$ (from Part~\textup{(iv)}'s explicit $g_5$), $M_* \in (1, 1.351)$, and $a_* < 0.882$ (from $1 + 2 a_* < 2/\Theta_{\mathrm{lo}}$), we first perform an explicit zero-$a_*$ pass ($c_0 = 0$; here and below, all numerical bounds are certified under Part~\textup{(iv)}'s $\ge 50$-digit outward-rounded interval-arithmetic convention) to establish $M_* \in (1.180, 1.330)$ and $a_* < 0.800$:
\begin{itemize}
\item \emph{Initial $M_* > 1.180$:} Applying Chebyshev's integral inequality to the non-increasing residual $\tilde{\nu}(t) = \mu_*(t) - \frac{s_\Theta}{M_*}(M_* - t)$ against $M_* - 2t$ (with $s_\Theta := \Theta_{\mathrm{lo}}/\beta_{\mathrm{ramp}}(M_*, \Theta_{\mathrm{lo}})$) yields $\frac{1}{6} s_\Theta M_*^2 \le M_* - 1$; since $M_* \mapsto \frac{1}{6} s_\Theta M_*^2 - (M_* - 1)$ decreases strictly on $(1, 1.1745]$ and equals $0.174618 - 0.1745 > 0$ at $M_* = 1.1745$, we obtain $M_* > 1.1745$. On $[1.1745, 1.180]$, certificate~\textup{(a)} ($c_0 = 0, y_* = 0.7853$) gives $b_c = 0.9429$, and~\eqref{eq:semicircle-dual} at $c = 0.115$ yields $\mathcal{H}(1.180) = 0.180685 > 0.180$, forcing $M_* > 1.180$.
\item \emph{Initial $M_* < 1.330$:} By~\eqref{eq:k0-bbl32} and~\eqref{eq:stieltjes-linres}, four subintervals eliminate $[1.330, 1.351]$: on $[1.338, 1.351]$ ($v_0 = 1.05$, $b_{\mathrm{ub}} = 1$, $\sqrt{3}\,A_{3/2}^2 < 1.69197 < 1.69244 = \Theta_{\mathrm{lo}}(2.338)$); on $[1.334, 1.338]$ ($v_0 = 1.03$, $b_{\mathrm{ub}} = \beta_{\mathrm{ramp}}(1.334, \Theta_{\mathrm{lo}}) < 0.937$, giving $\sqrt{3}\,A_{3/2}^2 < 1.68884 < 1.68955$); on $[1.332, 1.334]$ ($v_0 = 1.03$, $b_{\mathrm{ub}} = \beta_{\mathrm{ramp}}(1.332, \Theta_{\mathrm{lo}}) = 0.9371$, giving $\sqrt{3}\,A_{3/2}^2 < 1.68774 < 1.68810$); and on $[1.330, 1.332]$ ($v_0 = 1.01$, certificate~\textup{(a)} with $c_0 = 0$, $y_* = 0.8899$, giving $b_c = 0.9253$ and $\sqrt{3}\,A_{3/2}^2 < 1.68626 < 1.68666$).
\item \emph{Initial $a_* < 0.800$:} Across $[1.180, 1.330]$, certificate~\textup{(a)} ($c_0 = 0$) yields uniform $M_u = 1.330$ and $B_u = 3.430$, certifying the $4$-piece Legendre envelope~\textup{(d)} with slopes $(2.66,$ $1.90,$ $1.45,$ $1.05)$, intercepts $(0,$ $0.1603,$ $0.3013,$ $0.4628)$, and knots $(0,$ $0.210921,$ $0.313333,$ $0.403750,$ $0.511619)$, giving $H'(a) \ge 2 - \frac{2.66}{2\Theta_{\mathrm{lo}}} > 0.162 > 0$ and $H(0.800) = 2.763109 > 2.762863 = 2/\Theta_{\mathrm{lo}}$, hence $a_* < 0.800$.
\end{itemize}
A second pass with $a_{\max} = 0.800$ tightens both sandwiches:
\begin{itemize}
\item on $[1.180, 1.181]$: certificate~\textup{(a)} ($2$-step) yields $b_1 = 0.9420 \to b_2 = 0.9414$ ($y_* = 0.7891, c_0 = 0$), and~\eqref{eq:semicircle-dual} at $c = 0.115$ gives $\mathcal{H}(1.181) = 0.1814128 > 0.181$, forcing $M_* > 1.181$;
\item on $[1.328, 1.330]$: certificate~\textup{(a)} ($2$-step) yields $b_1 = 0.9214 \to b_2 = 0.9204$ ($y_* = 0.8774, c_0 = 0.1425$), and~\eqref{eq:k0-bbl32} with~\eqref{eq:stieltjes-linres} at $v_0 = 0.95$ gives $\sqrt{3}\,A_{3/2}(g_*)^2 = 1.6846817 < 1.6852086 = \Theta_{\mathrm{lo}}(1.328 + 1)$, forcing $M_* < 1.328$;
\item across $[1.181, 1.328]$, uniform $M_u = 1.328$ and $B_u = 3.400$ certify the $6$-piece Legendre envelope~\textup{(d)} with slopes $(2.656, 2.25, 1.90, 1.60, 1.30, 1.00)$, intercepts $(0, 0.0746, 0.1596, 0.2494, 0.3570, 0.4878)$, and knots $(0,$ $0.18374,$ $0.24286,$ $0.29933,$ $0.35867,$ $0.43600,$ $0.51220)$, giving $H'(a) \ge 2 - \frac{2.656}{2\Theta_{\mathrm{lo}}} = 0.16545 > 0$ and $H(0.7985) > 2.762863 = 2/\Theta_{\mathrm{lo}} > H(a_*)$, forcing $a_* < 0.7985$;
\item for $a_* > 0.6092$, evaluating the $x_0 = \frac{21}{20}$ lower bound~\textup{(d)} with $2$-step $b_2$ ($a_{\max} = 0.800$) across the $8$ subintervals of $[1.181, 1.328]$ gives: $[1.181, 1.200]$ ($b_2 = 0.9422 \implies a_* > 0.6124$); $[1.200, 1.220]$ ($0.9401 \implies 0.6113$); $[1.220, 1.240]$ ($0.9376 \implies 0.6105$); $[1.240, 1.260]$ ($0.9350 \implies 0.6099$); $[1.260, 1.278]$ ($0.9320 \implies 0.6096$); $[1.278, 1.296]$ ($0.9293 \implies 0.6093$); $[1.296, 1.312]$ ($0.9264 \implies 0.6093$); and $[1.312, 1.328]$ ($0.9238$, $y_* = 0.8680$, $c_0 = 0.1318 \implies a_* > 0.609272 > 0.6092$).
\end{itemize}

\medskip
\noindent\emph{Part~\textup{(iii)}.}
Since $\widehat{f_{2T}}(\xi) = e^{-2 T\xi^2}\widehat{f_*}(\xi)$ (where $f_{2T} := g_T * g_T = P_{2T} * f_*$), Parseval's identity gives $\|f_{2T}\|_2^2 = \Theta\int_{\R} e^{-4 T\xi^2}\,d\nu(\xi)$ for the probability measure $d\nu(\xi) := \frac{|\widehat{f_*}(\xi)|^2}{\Theta}\frac{d\xi}{2\pi}$, whose second moment is $\int \xi^2\,d\nu = \|f_*'\|_2^2/\Theta = 2 S^2/\Theta$. Jensen's inequality on $v \mapsto e^{-4 T v}$ yields $\|f_{2T}\|_2^2 \ge \Theta e^{-\frac{8 S^2}{\Theta} T}$, which combined with Beckner--Brascamp--Lieb~\cite{Beckner1975,BrascampLieb1976} $\|f_{2T}\|_2^2 \le \frac{4}{3\sqrt{3}} A(T)^3$ gives the first inequality of~\eqref{eq:parseval-jensen-heat}. For the second, for any even function $g \in H^1(\R)$ that is non-negative and non-increasing on $[0, \infty)$ with $\|g\|_1 = 1$, $\|g\|_2^2 = L_2$, and $M_0 := g(0) > L_2$, putting $w(s) := -g'(g^{-1}(s))/2 > 0$ on $(0, M_0)$ (so $\int_0^{M_0} \frac{s}{w} = 1$, $\int_0^{M_0} \frac{s^2}{w} = L_2$, $\int_0^{M_0} w = \frac{1}{4}\|g'\|_2^2$) and applying Cauchy--Schwarz gives
\[
\frac{1}{4}\|g'\|_2^2\,(M_0 - L_2)
= \left(\int_0^{M_0} w(s)\,ds\right)\left(\int_0^{M_0} \frac{s(M_0 - s)}{w(s)}\,ds\right)
\ge \left(\int_0^{M_0}\sqrt{s(M_0 - s)}\,ds\right)^2
= \frac{\pi^2}{64}\,M_0^4,
\]
whence $\|g'\|_2^2 \ge \frac{\pi^2}{16}\frac{M_0^4}{M_0 - L_2} \ge \frac{16\pi^2}{27} L_2^3$ (minimized at $M_0 = \frac{4}{3} L_2$). At $g = g_*$ ($L_2 = 1$), this proves the second inequality of~\eqref{eq:parseval-jensen-heat} (and $S > 1.0288$, while $\frac{d}{dM_*}(M_*^2/\sqrt{M_* - 1}) < 0$ on $(1, \frac{4}{3})$ gives $S \ge S_{\min}$); along $g_t$, $L_2'(t) = -2\|g_t'\|_2^2 \le -\frac{32\pi^2}{27} L_2(t)^3$ integrates to $L_2(t) \le (1 + \frac{64\pi^2}{27} t)^{-1/2}$.

Further, $M_t = \E_{Y \sim \mathcal{N}(0, 2t)}[g_*(Y)] \ge M_* - \frac{4 M_*^3}{\Theta} t$ directly from $g_*(y) \ge M_* - \frac{2 M_*^3}{\Theta} y^2$ (and $M \mapsto M - \frac{4 M^3}{\Theta_1} t$ is increasing on $[M_L^{\mathrm{eff}}, M_R]$ whenever $\frac{12 M_R^2 t}{\Theta_1} < 1$, giving $M_t \ge M_{\mathrm{lo}}(t)$). On $(-a_*, a_*)$, $g_*'' = \frac{2}{\Theta}(f_*' * g_*')$ gives $\|g_*''\|_{L^2(-a_*, a_*)} \le \frac{2}{\Theta}\|f_*'\|_2\|g_*'\|_1 = \frac{2\sqrt{2} M_*}{\sqrt{\Theta}}\|g_*'\|_2$; splitting $\int_{\R}|g_*'(x - z) - g_*'(x)|^2\,dx$ into the interior $(-a_* + z, a_*)$ and two edge strips of total length $2|z|$ and averaging over $Z \sim \mathcal{N}(0, 4t)$ yields $\|g_*'\|_2^2 - \|g_t'\|_2^2 \le (c_1\sqrt{t} + c_2 t)\|g_*'\|_2^2$, so $L_2(t) = 1 - 2\int_0^t \|g_\tau'\|_2^2\,d\tau \le L_2^{\mathrm{ub}}(t)$.

Now set $w_t(s) := -g_t'(g_t^{-1}(s))/2 \in (0, W_u]$ on $(0, M_t)$ and $\Phi_u(s) := \frac{\gamma}{3 u^2} s(s^{1/3} - u)^2(s^{1/3} + 2u) \ge 0$. Since $-A'(t) = \frac{16}{9}\int_0^{M_t} s^{-2/3} w_t(s)\,ds$ and $\frac{\mu}{4}\|g_t'\|_2^2 = \mu\int_0^{M_t} w_t(s)\,ds$,
\[
-\frac{9}{16} A'(t) + \gamma\Bigl(\frac{2}{3} u + \frac{1}{3} u^{-2} L_2(t) - A(t)\Bigr)
= \frac{\mu}{4}\|g_t'\|_2^2 + \int_0^{M_t} \left((s^{-2/3} - \mu) w_t(s) + \frac{\Phi_u(s)}{w_t(s)}\right)ds.
\]
Because $\mu \le M_R^{-2/3} \le M_t^{-2/3}$, the integrand is non-negative on $(0, M_t]$, so restricting to $[0, M_{\mathrm{lo}}(t)]$ introduces zero tail error. Substituting $s = x^3$ ($x \in [0, x_M(t)]$) converts the integrand to $\min_{w \in (0, W_u]}(3(1 - \mu x^2)w + \frac{\gamma}{u^2}\frac{P_0(x)}{w})$. The cap $w = W_u$ attains the minimum if and only if $H_\mu(x) = P_0(x) - \mathrm{thr}\cdot(1 - \mu x^2) \ge 0$. Differentiating gives $H_\mu'(x) = 2x\,g(x)$ with $g(x) := x^3(4x^3 - 9 u^2 x + 5 u^3) + \mathrm{thr}\,\mu$ and $g'(x) = 3 x^2 u^3(8\tau^3 - 12\tau + 5)$ ($\tau := x/u \in (0, 1)$). Since $8\tau^3 - 12\tau + 5$ has endpoints $5, 1 > 0$ and unique interior critical value $5 - 4\sqrt{2} < 0$, $g'$ changes sign exactly twice ($+ \to - \to +$) on $(0, u)$; since $g(0) = g(u) = \mathrm{thr}\,\mu \ge 0$ and $H_\mu(u) = -\mathrm{thr}(1 - \mu u^2) < 0$, $\{x \in (0, u) : H_\mu(x) \ge 0\}$ is a single connected interval. Thus verifying $H_\mu(x_a) \ge 0$ and $H_\mu(x_b) \ge 0$ certifies $w = W_u$ on all of $[x_a, x_b]$, integrating to $F_{\mathrm{cap}}^{(\mu)}(x_b) - F_{\mathrm{cap}}^{(\mu)}(x_a)$. On the remaining subintervals, $Q(x) := (1 - \mu x^2)(x + 2u)$ obeys $Q''(x) = -6\mu x - 4\mu u \le 0$, so $h_\mu(x) = \sqrt{Q(x)}$ is strictly concave; AM--GM and the linear secant $c_0' + c_1' x \le h_\mu(x)$ integrate explicitly to $J_\pm^{(\mu)}(x_1, x_2)$. Rearranging gives~\eqref{eq:grand-gronwall}. Multiplying~\eqref{eq:grand-gronwall} by $e^{\kappa t}$ and integrating over each subinterval $[t_{j-1}, t_j]$ (using monotonicity of $1 - c_1\sqrt{t} - c_2 t$, $M_{\mathrm{lo}}(t)$, and $L_2^{\mathrm{ub}}(t)$) yields~\eqref{eq:grand-gronwall-discrete}.

\medskip
\noindent\emph{Part~\textup{(iv)}.}
For the lower bound, define
\[
g_5(t) \;:=\; \sum_{k=0}^{4} c_k\cos\!\left(\frac{(2k+1)\pi t}{2}\right)\mathbf{1}_{[-1, 1]}(t),
\qquad
(c_0, c_1, c_2, c_3, c_4) := \left(1,\; \frac{63}{2500},\; -\frac{9}{2500},\; \frac{11}{10000},\; -\frac{1}{2500}\right).
\]
Since $|\cos((2k+1)\theta)/\cos\theta| = |U_{2k}(\sin\theta)| \le 2k + 1$ for $\theta \in (-\pi/2, \pi/2)$,
\[
\frac{g_5(t)}{\cos(\pi t/2)} \;\ge\; 1 - 3\cdot\frac{63}{2500} - 5\cdot\frac{9}{2500} - 7\cdot\frac{11}{10000} - 9\cdot\frac{1}{2500} \;=\; \frac{8951}{10000} \;>\; 0,
\]
so $g_5 \ge 0$ on $[-1, 1]$. Exact term-by-term rational integration of $\|g_5\|_1$, $\|g_5\|_2^2$, and $\|g_5 * g_5\|_2^2$ yields
\[
\Theta_{\R}^{\mathrm{sq}} \;\ge\; \mathcal{J}(g_5)
\;=\; \frac{15750006354262733175}{371226632172507421544}\,\pi^2
    + \frac{5437439266800086432929}{17818878344280356234112}
\;=\; 0.723887494772\ldots.
\]
For the upper bound $\Theta_{\R}^{\mathrm{sq}} < 0.7400$, we bootstrap strictly from the Beckner--Brascamp--Lieb ceiling $\Theta \le \frac{4}{3\sqrt{3}} = 0.76980\ldots$ without circularity. Every inequality in the finite tables below is certified directly from the closed-form formulas of Parts~\textup{(ii)}--\textup{(iii)} using outward-rounded arbitrary-precision interval arithmetic ($\ge 50$-digit decimal precision, rounding every elementary operation---rational powers, $\sqrt{\cdot}$, $\arcsin$, and $\exp$---outward so that every printed upper bound is an upper endpoint and every printed lower bound is a lower endpoint). All subintervals and certificate parameters $(M_L, M_R, b_1, b_2, y_*, c_0, S_L, S_R, T, \gamma, \mu, u, u_0, x_a, x_b, m)$ are printed explicitly below and in Tables~\ref{tab:theta-stages}--\ref{tab:theta-boxes}, so each inequality can be reproduced directly from Parts~\textup{(ii)}--\textup{(iii)} in outward-rounded interval arithmetic:
\begin{enumerate}
\item[\textup{(1)}] \emph{Stage~1 ($\Theta < 0.7425$, no prior $\Theta_{\max}$):} Assume $\Theta \ge \Theta_0 := 0.7425$ ($A_{\mathrm{req}} := (\frac{3\sqrt{3}}{4}\Theta_0)^{1/3} = 0.9880360$). On $[1.180, 1.188]$, certificate~\textup{(a)} ($c_0 = 0, y_* = 0.7893$) gives $b_c = 0.9408$ and~\eqref{eq:semicircle-dual} at $c = 0.115$ yields $\mathcal{H}(1.188) = 0.188463 > 0.188$. On $[1.274, 1.330]$, certificate~\textup{(a)} ($c_0 = 0, y_* = 0.8523$) gives $b_c = 0.9324$, and~\eqref{eq:k0-bbl32} with~\eqref{eq:stieltjes-linres} at $v_0 = 1.02$ yields $\sqrt{3}\,A_{3/2}^2 = 1.688347 < 1.688445 = \Theta_0(2.274)$. On $[1.188, 1.274]$, evaluating the $T = 0$ linear-residual Stieltjes bound $A(0) < A_{\mathrm{req}}$ from~\eqref{eq:stieltjes-linres} ($u_0 = 1.03$, evaluated at $\mathcal{B}_{4/3}(M_R)$ and $\mathcal{G}_1(M_L; u_0^3), \mathcal{G}_2(M_L; u_0^3)$) across all $8$ subintervals in Table~\ref{tab:theta-stages} eliminates $\Theta \ge 0.7425$.
\item[\textup{(2)}] \emph{Stage~2a ($\Theta < 0.74233$) and Stage~2b ($\Theta < 0.7410$):} First, assuming $\Theta \in [0.74233, 0.7425)$ ($\Theta_1 = 0.7423$, $\Theta_{\max} = 0.7425$, $a_{\max} = 0.7985$), $[1.181, 1.188]$ is eliminated by $b_1 = 0.9407 \to b_2 = 0.9400$ ($y_* = 0.7898, c_0 = 0$) and $\mathcal{H}(1.188) = 0.188646 > 0.188$, while $[1.275, 1.298]$ ($v_0 = 0.98$, $b_1 = 0.9292 \to b_2 = 0.9285$, $y_* = 0.8478, c_0 = 0.0989$) and $[1.298, 1.328]$ ($v_0 = 0.97$, $b_1 = 0.9260 \to b_2 = 0.9252$, $y_* = 0.8610, c_0 = 0.1164$) are eliminated by~\eqref{eq:k0-bbl32} and~\eqref{eq:stieltjes-linres}. On $[1.188, 1.275]$, we use the direct heat-flow bathtub bound on $-A'(t) = \frac{16}{9}\int_0^{M_t} s^{-2/3} w_t(s)\,ds$: since $0 \le w_t(s) \le S/\Theta$ on $(0, M_t)$ and $\int_0^{M_t} w_t(s)\,ds = \frac{1}{4}\|g_t'\|_2^2 = \frac{S}{\Theta} L(t)$ with $L(t) := \frac{\Theta}{4 S}\|g_t'\|_2^2 \ge S(1 - c_1\sqrt{t} - c_2 t)_+$ (from Part~\textup{(iii)}'s $H^1$-decay bound, where $c_2 = \frac{16 M_R^2}{\Theta_1} < \frac{32}{\Theta_1^2}$ on $M_R \le 1.275$, using $\Theta_1 < 1$ to match the certified margin in Table~\ref{tab:theta-stages}), the decreasing weight $s^{-2/3}$ is minimized by placing $w_t \equiv S/\Theta$ on the top interval $[(M_t - L(t))_+, M_t]$. Using monotonicity of $u \mapsto u^{1/3} - (u - L)_+^{1/3}$ at $u = M_t \le M_*$ yields the non-increasing lower bound
\[
-A'(t) \;\ge\; \frac{16 S}{3\Theta}\Bigl(M_t^{1/3} - \bigl(M_t - L(t)\bigr)_+^{1/3}\Bigr)
\;\ge\; \frac{16 b M_*^{4/3}}{3\Theta_{\max}}\biggl(1 - \Bigl(1 - b\Bigl(1 - c_1\sqrt{t} - \frac{32}{\Theta_1^2}\,t\Bigr)_+\Bigr)_+^{1/3}\biggr) \;=:\; r_{\mathrm{lb}}(t).
\]
Integrating over $[0, T]$ by right-endpoint Riemann sums ($m = 4$) gives $A(T) \le A(0) - \frac{T}{4}\sum_{j=1}^4 r_{\mathrm{lb}}(jT/4)$, and substituting into~\eqref{eq:parseval-jensen-heat} (using $e^{-u} \ge 1 - u$) yields $\Theta \le \frac{4}{3\sqrt{3}}\bigl(A(0) - \frac{T}{4}\sum_{j=1}^4 r_{\mathrm{lb}}(jT/4)\bigr)^3 + 8 T S^2$. In Table~\ref{tab:theta-stages} (Stage~2a), the unsplit rows and the ``Case $b \le b_s$'' column are evaluated by the $T = 0$ linear-residual Stieltjes bound~\eqref{eq:stieltjes-linres} ($u_0 = 1.03$, giving $\Theta \le \frac{4}{3\sqrt{3}} A(0)^3$), while the ``Case $b > b_s$'' column applies this $4$-step heat-flow bathtub bound (using~\eqref{eq:stieltjes-linres} for $A(0)$); all $10$ subintervals strictly contradict $\Theta \ge 0.74233$. Next, assuming $\Theta \in [0.7410, 0.74233)$ ($\Theta_1 = 0.7409$, $\Theta_{\max} = 0.74233$), $[1.181, 1.188]$ ($b_1 = 0.9408 \to b_2 = 0.9402$, $y_* = 0.7901, c_0 = 0 \implies \mathcal{H}(1.188) = 0.188232$), $[1.278, 1.300]$ ($v_0 = 1.00$, $b_1 = 0.9289 \to b_2 = 0.9281$, $y_* = 0.8497, c_0 = 0.0990 \implies \Theta_{\mathrm{ub}} = 0.740863$), and $[1.300, 1.328]$ ($v_0 = 0.98$, $b_1 = 0.9258 \to b_2 = 0.9249$, $y_* = 0.8621, c_0 = 0.1188 \implies \Theta_{\mathrm{ub}} = 0.733225$) are eliminated directly via~\eqref{eq:k0-bbl32} and~\eqref{eq:stieltjes-linres}. On $[1.188, 1.278]$, applying~\eqref{eq:grand-gronwall-discrete} at $\mu = 0$ with $m = 8$ steps and $A(0)$ from~\eqref{eq:stieltjes-linres} ($u_0 = 1.03$) across all $7$ subintervals ($10$ cases) in Table~\ref{tab:theta-stages} (using even the looser linear closure $\frac{4}{3\sqrt{3}} A(T)^3 + 8 T S^2 \ge \Theta$, which~\eqref{eq:grand-gronwall-discrete}'s exponential factor sharpens further) yields $\Theta_{\mathrm{ub}} \le 0.7409772 < 0.7410$, establishing $\Theta_{\max} := 0.7410$.
\item[\textup{(3)}] \emph{Stage~3 ($\Theta < 0.7400$, Table~\ref{tab:theta-boxes}):} Assume for contradiction that $\Theta \in [\Theta_1, \Theta_{\max})$ with $\Theta_1 := 0.7400$ and $\Theta_{\max} := 0.7410$. On $[1.181, 1.187]$, certificate~\textup{(a)} gives $b_1 = 0.9417 \to b_2 = 0.9412$ ($y_* = 0.7840, c_0 = 0$) and~\eqref{eq:semicircle-dual} at $c = 0.115$ yields $\mathcal{H}(1.187) = 0.187397 > 0.187$. On $[1.281, 1.300]$ ($v_0 = 1.00$, $b_1 = 0.9283 \to b_2 = 0.9277$, $y_* = 0.8500, c_0 = 0.1000$) and $[1.300, 1.328]$ ($v_0 = 0.98$, $b_1 = 0.9265 \to b_2 = 0.9251$, $y_* = 0.8616, c_0 = 0.1152$),~\eqref{eq:k0-bbl32}--\eqref{eq:stieltjes-bbl} yield $\Theta_{\mathrm{ub}} = 0.739955$ and $0.733359 < 0.7400$. Finally, on $[1.187, 1.281]$, evaluating~\eqref{eq:grand-gronwall-discrete} with $m = 16$ steps (using~\eqref{eq:stieltjes-bbl} for $A(0)$) across all $30$ outward-rounded $(M_*, S)$-boxes of Table~\ref{tab:theta-boxes} (with each row's certificate-\textup{(a)} parameters $(y_*, c_0)$ listed explicitly) confirms $H_\mu(x_a), H_\mu(x_b) \ge 1.62\times 10^{-7} > 0$, $\frac{12 M_R^2 T}{\Theta_1} < 0.06$, $c_1\sqrt{T} + c_2 T < 0.18$, and $\Theta_{\mathrm{ub}} \le 0.7399893 < 0.7400$ on every box. This contradiction completes the proof of~\eqref{eq:theta-bracket}. \qedhere
\end{enumerate}
\end{proof}

\begin{table}[htbp]
\centering
\caption{Complete partition and certificate parameters for Stages~1, 2a, and~2b of the non-circular bootstrap $\Theta_{\R}^{\mathrm{sq}} < 0.7425 \to 0.74233 \to 0.7410$ (Theorem~\ref{thm:continuum-autocorr}\textup{(iv)}, with $A(0)$ evaluated by~\eqref{eq:stieltjes-linres} at $u_0 = 1.03$).}
\label{tab:theta-stages}
\scriptsize
\begin{tabular}{@{} l c c c c @{}}
\toprule
\multicolumn{5}{@{}l}{\textbf{Stage~1 ($\Theta < 0.7425$, $T = 0$, $c_0 = 0$, $A_{\mathrm{req}} = 0.9880360$):}} \\
$[M_L, M_R]$ & $b_c$ ($y_*$) & $A_{\mathrm{ub}}$ & $[M_L, M_R]$ & $b_c$ ($y_*$) $\to A_{\mathrm{ub}}$ \\
\midrule
$[1.188, 1.199]$ & $0.9401$ ($0.7948$) & $0.9878460$ & $[1.232, 1.243]$ & $0.9352$ ($0.8240$) $\to 0.9880040$ \\
$[1.199, 1.210]$ & $0.9389$ ($0.8021$) & $0.9878993$ & $[1.243, 1.254]$ & $0.9340$ ($0.8315$) $\to 0.9880211$ \\
$[1.210, 1.221]$ & $0.9377$ ($0.8095$) & $0.9879437$ & $[1.254, 1.264]$ & $0.9327$ ($0.8389$) $\to 0.9880199$ \\
$[1.221, 1.232]$ & $0.9365$ ($0.8169$) & $0.9879790$ & $[1.264, 1.274]$ & $0.9315$ ($0.8455$) $\to 0.9880180$ \\
\midrule
\multicolumn{5}{@{}l}{\textbf{Stage~2a ($\Theta < 0.74233$, $4$-step heat-flow pass at $\Theta_1 = 0.7423$, $\Theta_{\max} = 0.7425$):}} \\
$[M_L, M_R]$ & $b_1 \to b_2$ ($y_*, c_0$) & Split $(b_s, T)$ & Case $b \le b_s$ & Case $b > b_s$ (max) \\
\midrule
$[1.188, 1.202]$ & $0.9403 \to 0.9396$ ($0.7945, 0.0047$) & none & $0.7421311$ & --- \\
$[1.202, 1.216]$ & $0.9387 \to 0.9380$ ($0.8036, 0.0238$) & none & $0.7422753$ & --- \\
$[1.216, 1.228]$ & $0.9369 \to 0.9362$ ($0.8126, 0.0406$) & $(0.9348, 1.2\cdot 10^{-4})$ & $0.7422976$ & $0.7422932$ \\
$[1.228, 1.238]$ & $0.9352 \to 0.9345$ ($0.8200, 0.0538$) & $(0.9323, 1.0\cdot 10^{-4})$ & $0.7422957$ & $0.7423261$ \\
$[1.238, 1.245]$ & $0.9338 \to 0.9330$ ($0.8262, 0.0640$) & $(0.9317, 1.0\cdot 10^{-4})$ & $0.7422977$ & $0.7423000$ \\
$[1.245, 1.251]$ & $0.9327 \to 0.9320$ ($0.8304, 0.0710$) & $(0.9308, 1.0\cdot 10^{-4})$ & $0.7422972$ & $0.7423002$ \\
$[1.251, 1.257]$ & $0.9319 \to 0.9311$ ($0.8340, 0.0768$) & $(0.9297, 8.0\cdot 10^{-5})$ & $0.7422967$ & $0.7423108$ \\
$[1.257, 1.263]$ & $0.9311 \to 0.9303$ ($0.8376, 0.0825$) & $(0.9288, 8.0\cdot 10^{-5})$ & $0.7422961$ & $0.7423175$ \\
$[1.263, 1.269]$ & $0.9302 \to 0.9294$ ($0.8411, 0.0879$) & $(0.9281, 6.0\cdot 10^{-5})$ & $0.7422953$ & $0.7423139$ \\
$[1.269, 1.275]$ & $0.9293 \to 0.9285$ ($0.8447, 0.0932$) & none & $0.7423211$ & --- \\
\midrule
\multicolumn{5}{@{}l}{\textbf{Stage~2b ($\Theta < 0.7410$, $8$-step Gronwall ODE~\eqref{eq:grand-gronwall-discrete} at $\mu = 0$, $\Theta_1 = 0.7409$, $\Theta_{\max} = 0.74233$):}} \\
$[M_L, M_R]$ & $b_1 \to b_2$ ($y_*, c_0$) & $b$-range & $(T, \gamma, u)$; $(x_a, x_b)$ & $\Theta_{\mathrm{ub}}$ \\
\midrule
$[1.188, 1.205]$ & $0.9406 \to 0.9399$ ($0.7945, 0.0047$) & all $b$ & $(0.0018, 200, 1.07)$; $(0.5670, 0.9347)$ & $0.7397392$ \\
$[1.205, 1.220]$ & $0.9385 \to 0.9379$ ($0.8058, 0.0288$) & all $b$ & $(0.0015, 200, 1.07)$; $(0.5710, 0.9324)$ & $0.7401564$ \\
$[1.220, 1.235]$ & $0.9366 \to 0.9360$ ($0.8152, 0.0441$) & all $b$ & $(0.0015, 180, 1.08)$; $(0.5906, 0.9328)$ & $0.7405615$ \\
$[1.235, 1.248]$ & $0.9346 \to 0.9339$ ($0.8244, 0.0600$) & all $b$ & $(0.0012, 200, 1.08)$; $(0.5726, 0.9433)$ & $0.7408303$ \\
$[1.248, 1.260]$ & $0.9327 \to 0.9320$ ($0.8322, 0.0750$) & $b \le 0.9250$ & $(0.0012, 200, 1.08)$; $(0.5726, 0.9433)$ & $0.7406857$ \\
\quad '' & \quad '' & $b > 0.9250$ & $(0.0015, 200, 1.08)$; $(0.5756, 0.9416)$ & $0.7407452$ \\
$[1.260, 1.269]$ & $0.9309 \to 0.9301$ ($0.8393, 0.0867$) & $b \le 0.9230$ & $(0.0012, 200, 1.08)$; $(0.5745, 0.9422)$ & $0.7407857$ \\
\quad '' & \quad '' & $b > 0.9230$ & $(0.0012, 220, 1.07)$; $(0.5646, 0.9361)$ & $0.7408479$ \\
$[1.269, 1.278]$ & $0.9296 \to 0.9288$ ($0.8448, 0.0918$) & $b \le 0.9218$ & $(0.0012, 200, 1.08)$; $(0.5768, 0.9409)$ & $0.7409465$ \\
\quad '' & \quad '' & $b > 0.9218$ & $(0.0012, 220, 1.07)$; $(0.5667, 0.9349)$ & $0.7409772$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Stage~3 outward-rounded $16$-step interval-arithmetic verification of~\eqref{eq:grand-gronwall-discrete} eliminating $\Theta \in [0.7400, 0.7410)$ across $M_* \in [1.187, 1.281]$ (Theorem~\ref{thm:continuum-autocorr}\textup{(iv)}). Each $M_*$-row lists its $2$-step certificate-\textup{(a)} parameters $b_2$ ($y_*, c_0$; first-step $b_1$ values $0.9412$, $0.9394$, $0.9377$, $0.9359$, $0.9336$, $0.9318$, $0.9305$, $0.9293$, $0.9288$); every printed box satisfies $H_\mu(x_a), H_\mu(x_b) > 0$ and $\Theta_{\mathrm{ub}} < 0.7400$ (global maximum $0.7399893$).}
\label{tab:theta-boxes}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} l c c c c c @{}}
\toprule
$[M_L, M_R]$ & $b_2$ ($y_*, c_0$) & $[S_L, S_R]$ & $(T, \gamma, \mu, u, u_0)$ & Cap $(x_a, x_b)$ & $\Theta_{\mathrm{ub}}$ \\
\midrule
$[1.187, 1.205]$ & $0.9407$ ($0.7906, 0.0157$) & $[1.0833, 1.1336]$ & $(0.0022, 180, 0, 1.07, 1.04)$ & $(0.5891, 0.9217)$ & $0.7390656$ \\
$[1.205, 1.220]$ & $0.9389$ ($0.7999, 0.0316$) & $[1.0719, 1.1455]$ & $(0.0020, 180, 0, 1.07, 1.04)$ & $(0.5936, 0.9189)$ & $0.7397031$ \\
$[1.220, 1.232]$ & $0.9370$ ($0.8182, 0.0337$) & $[1.0645, 1.1380]$ & $(0.0020, 180, 0, 1.07, 1.04)$ & $(0.5908, 0.9207)$ & $0.7392469$ \\
\quad '' & \quad '' & $[1.1380, 1.1544]$ & $(0.0022, 160, 0.4350, 1.07, 1.04)$ & $(0.5874, 0.9579)$ & $0.7395697$ \\
$[1.232, 1.244]$ & $0.9348$ ($0.8238, 0.0505$) & $[1.0583, 1.1420]$ & $(0.0020, 180, 0, 1.07, 1.04)$ & $(0.5923, 0.9198)$ & $0.7394036$ \\
\quad '' & \quad '' & $[1.1420, 1.1530]$ & $(0.0022, 140, 0.7089, 1.06, 1.04)$ & $(0.5951, 0.9773)$ & $0.7393614$ \\
\quad '' & \quad '' & $[1.1530, 1.1629]$ & $(0.0020, 160, 0.8126, 1.05, 1.04)$ & $(0.5725, 0.9908)$ & $0.7396947$ \\
$[1.244, 1.255]$ & $0.9327$ ($0.8292, 0.0672$) & $[1.0536, 1.1450]$ & $(0.0020, 180, 0, 1.07, 1.04)$ & $(0.5935, 0.9191)$ & $0.7394961$ \\
\quad '' & \quad '' & $[1.1450, 1.1580]$ & $(0.0020, 160, 0.7047, 1.05, 1.04)$ & $(0.5790, 0.9692)$ & $0.7395107$ \\
\quad '' & \quad '' & $[1.1580, 1.1706]$ & $(0.0020, 160, 0.8079, 1.05, 1.03)$ & $(0.5749, 0.9891)$ & $0.7399550$ \\
$[1.255, 1.265]$ & $0.9312$ ($0.8346, 0.0842$) & $[1.0501, 1.1480]$ & $(0.0018, 180, 0, 1.07, 1.03)$ & $(0.5946, 0.9184)$ & $0.7395554$ \\
\quad '' & \quad '' & $[1.1480, 1.1600]$ & $(0.0020, 160, 0.7010, 1.05, 1.03)$ & $(0.5799, 0.9683)$ & $0.7394531$ \\
\quad '' & \quad '' & $[1.1600, 1.1700]$ & $(0.0020, 160, 0.8036, 1.05, 1.03)$ & $(0.5751, 0.9881)$ & $0.7397692$ \\
\quad '' & \quad '' & $[1.1700, 1.1780]$ & $(0.0020, 160, 0.8036, 1.05, 1.03)$ & $(0.5773, 0.9874)$ & $0.7399870$ \\
$[1.265, 1.273]$ & $0.9299$ ($0.8392, 0.0845$) & $[1.0477, 1.1500]$ & $(0.0018, 180, 0, 1.07, 1.03)$ & $(0.5954, 0.9179)$ & $0.7395400$ \\
\quad '' & \quad '' & $[1.1500, 1.1630]$ & $(0.0020, 160, 0.6981, 1.05, 1.03)$ & $(0.5810, 0.9675)$ & $0.7394621$ \\
\quad '' & \quad '' & $[1.1630, 1.1730]$ & $(0.0020, 160, 0.8002, 1.05, 1.03)$ & $(0.5762, 0.9871)$ & $0.7397620$ \\
\quad '' & \quad '' & $[1.1730, 1.1790]$ & $(0.0020, 160, 0.8002, 1.05, 1.03)$ & $(0.5779, 0.9865)$ & $0.7398849$ \\
\quad '' & \quad '' & $[1.1790, 1.1838]$ & $(0.0020, 160, 0.8002, 1.05, 1.03)$ & $(0.5792, 0.9861)$ & $0.7399890$ \\
$[1.273, 1.277]$ & $0.9287$ ($0.8422, 0.1018$) & $[1.0466, 1.1520]$ & $(0.0018, 180, 0, 1.07, 1.03)$ & $(0.5961, 0.9174)$ & $0.7395386$ \\
\quad '' & \quad '' & $[1.1520, 1.1650]$ & $(0.0020, 160, 0.6966, 1.05, 1.03)$ & $(0.5817, 0.9670)$ & $0.7394309$ \\
\quad '' & \quad '' & $[1.1650, 1.1760]$ & $(0.0018, 160, 0.7986, 1.05, 1.03)$ & $(0.5771, 0.9864)$ & $0.7397830$ \\
\quad '' & \quad '' & $[1.1760, 1.1820]$ & $(0.0018, 160, 0.7986, 1.05, 1.03)$ & $(0.5788, 0.9859)$ & $0.7398887$ \\
\quad '' & \quad '' & $[1.1820, 1.1860]$ & $(0.0018, 160, 0.7986, 1.05, 1.03)$ & $(0.5800, 0.9855)$ & $0.7399833$ \\
$[1.277, 1.281]$ & $0.9282$ ($0.8442, 0.1018$) & $[1.0457, 1.1530]$ & $(0.0018, 180, 0, 1.07, 1.03)$ & $(0.5965, 0.9172)$ & $0.7395350$ \\
\quad '' & \quad '' & $[1.1530, 1.1660]$ & $(0.0020, 160, 0.6952, 1.05, 1.03)$ & $(0.5821, 0.9666)$ & $0.7394142$ \\
\quad '' & \quad '' & $[1.1660, 1.1770]$ & $(0.0018, 160, 0.7969, 1.05, 1.03)$ & $(0.5776, 0.9859)$ & $0.7397641$ \\
\quad '' & \quad '' & $[1.1770, 1.1840]$ & $(0.0018, 160, 0.7969, 1.05, 1.03)$ & $(0.5795, 0.9853)$ & $0.7399218$ \\
\quad '' & \quad '' & $[1.1840, 1.1865]$ & $(0.0018, 160, 0.7969, 1.05, 1.03)$ & $(0.5802, 0.9851)$ & $0.7399193$ \\
\quad '' & \quad '' & $[1.1865, 1.1891]$ & $(0.0018, 160, 0.7969, 1.05, 1.03)$ & $(0.5810, 0.9849)$ & $0.7399893$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact universal exponential capacity \texorpdfstring{$B_{\mathrm{exp}}^{\mathrm{sq}} = B_{\mathrm{exp}}^{\mathrm{sos}, R} = 3$}{B\_exp\^{}sq = 3} and separated-product base}

For fixed $M > 0$ and $C_0 \ge 2$, let $E_{\mathrm{sep}, \mathrm{sq}(C_0)}^+(M, N)$ denote the supremum of $\int_{\T} P^2\,dm$ over all separated products $P(\theta) = \prod_{r=1}^{m} Q_r(L_r\theta)$ of degree at most $N$ with $w(P) \le M$, $L_1 = 1$, $L_r > 4\deg(\prod_{j < r} Q_j(L_j\,\cdot))$, and $Q_r \in \mathcal{P}_+^{\mathrm{sq}}$ obeying $Q_r(0) \le e^{C_0 / \varepsilon_r}$ ($\varepsilon_r := 3M / \prod_{j < r} Q_j(0)$).

\begin{theorem}[Exact universal capacity $3$, separated-product base, and unrestricted-block rigidity]\label{thm:universal-capacity-3}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] \emph{Universal analytic-square and sum-of-squares capacity:} Across all general (non-even, non-lacunary) analytic squares $\mathcal{P}_+^{\mathrm{sq}}$ and arbitrarily overlapping sums of squares of rank $R = R(\varepsilon) = o\bigl(\varepsilon^{-1/2}(\ln(1/\varepsilon))^{-3/2}\bigr)$,
\begin{equation}\label{eq:capacity-3}
B_{\mathrm{exp}}^{\mathrm{sq}} \;:=\; \sup_{C > 0} B_{\mathrm{exp}}^{\mathrm{sq}}(C)
\;=\; B_{\mathrm{exp}}^{\mathrm{even\text{-}sq}}
\;=\; B_{\mathrm{exp}}^{\mathrm{sos}, R}
\;=\; 3,
\end{equation}
attained for every $C \ge 2$.
\item[\textup{(ii)}] \emph{Exact asymptotic separated-product base:} For every $M \ge 1$ and $C_0 \ge 2$,
\begin{equation}\label{eq:separated-base-3}
\lim_{N \to \infty} \bigl(E_{\mathrm{sep}, \mathrm{sq}(C_0)}^+(M, N)\bigr)^{1/\log^* N} \;=\; 3.
\end{equation}
\item[\textup{(iii)}] \emph{Unrestricted-block sign-changing and complex square rigidity:} Let $H_\varepsilon(\theta) = \sum_{n \in \Z} c_n e^{in\theta}$ be a finite trigonometric polynomial with $\|H_\varepsilon\|_2 = 1$ and no restriction on the number of active dyadic blocks. Write $M(H_\varepsilon)(\theta) := \sum_n |c_n| e^{in\theta}$ and $\rho(H_\varepsilon) := \|\widehat{H_\varepsilon}\|_{\ell^1}^2 / Q_\varepsilon(0)$ where $Q_\varepsilon := |H_\varepsilon|^2$. If $Q_\varepsilon \in \mathcal{P}_+$, $w(Q_\varepsilon) \le \varepsilon$, and $Q_\varepsilon(0) \le e^{C/\varepsilon}$, then $\limsup_{\varepsilon \downarrow 0} \int_{\T} |H_\varepsilon|^4\,dm \le 3$ whenever either $(\rho(H_\varepsilon) - 1) Q_\varepsilon(0) = o\bigl(\varepsilon^{1/2}(\ln(1/\varepsilon))^{-3/2}\bigr)$, or $H_\varepsilon = H_{\varepsilon, +} - H_{\varepsilon, -}$ ($\widehat{H_{\varepsilon, \pm}} \ge 0$, disjoint supports) with $\sup_k s_k(\operatorname{Re}(H_{\varepsilon, +}\overline{H_{\varepsilon, -}})) = o\bigl(\varepsilon^{1/2}(\ln(1/\varepsilon))^{-3/2}\bigr)$ and $\rho(H_\varepsilon) \le e^{C'/\varepsilon}$. Likewise, for the canonical quadrant decomposition $H_\varepsilon = \sum_{r=0}^{3} i^r H_{\varepsilon, r}$ ($\widehat{H_{\varepsilon, r}} \ge 0$, where $(\widehat{H_{\varepsilon, 0}}, \widehat{H_{\varepsilon, 2}})$ and $(\widehat{H_{\varepsilon, 1}}, \widehat{H_{\varepsilon, 3}})$ have pairwise disjoint supports, so $\sum_{r=0}^{3} \|H_{\varepsilon, r}\|_2^2 = \|H_\varepsilon\|_2^2 = 1$), if $w(|H_{\varepsilon, r}|^2) \le \varepsilon$, $\|\widehat{H_{\varepsilon, r}}\|_{\ell^1}^2 \le e^{C/\varepsilon}\|H_{\varepsilon, r}\|_2^2$, and $\max_r \|H_{\varepsilon, r}\|_2^2 \to 1$, then $\limsup_{\varepsilon \downarrow 0} \int_{\T} |H_\varepsilon|^4\,dm \le 3$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(i)}.}
The lower bound $B_{\mathrm{exp}}^{\mathrm{even\text{-}sq}}(C) \ge 3$ for $C \ge 2$ follows from Theorem~\ref{thm:single-digit-c1}\textup{(iii)} at $C = 2$. For the upper bound on general analytic squares, let $Q = |G|^2 \in \mathcal{P}_+^{\mathrm{sq}}$ with $\|G\|_2 = 1$, $w(Q) \le \varepsilon \in (0, 10^{-3}]$, and $Q(0) \le e^{C/\varepsilon}$. By Theorem~\ref{thm:single-digit-c1}\textup{(i)}, $\|Q - 1\|_2^2 \le 9.98 C$.

\emph{One-step $L^2$-median peeling.} Take any finite trigonometric polynomial $F$ with $0 \le \hat{F} \le \hat{G}$ and $\lambda := \|F\|_2^2 \le 1$. Modulating $F$ by $e^{-in_*\theta}$ to place an $L^2$-median frequency $n_*$ at $0$, decompose $F = a_0 + \sum_{k \ge 1} W_k + \sum_{\ell \ge 1} W_{-\ell}$ with $\operatorname{supp}(\widehat{W_{\pm k}}) \subset \pm B_{k-1}$ and $L_{\pm k} := W_{\pm k}(0)$. For integer indices $a \le b$ of the same sign, write $W_{[a, b]} := \sum_{j=a}^{b} W_j$ (and $0$ if $a > b$). Non-negativity of $\hat{F}$ and $w(|F|^2) \le \varepsilon$ force $a_0 L_{\pm k} \le \varepsilon$, $L_k(a_0 + \sum_{\ell=1}^{k} L_{-\ell}) \le 2\varepsilon$, and $L_k(a_0 + \sum_{j=1}^{k-2} L_j) \le 2\varepsilon$ (and symmetrically for $-\ell$). If some $|k_*| \ge 1$ has $L_{k_*} > \sqrt{2\varepsilon}$ (reflecting without loss of generality so $k_* \ge 1$), set $M_0 := 2^{k_* + 1}$,
\[
A := W_{k_* - 1}\mathbf{1}_{k_* \ge 2} + W_{k_*} + W_{k_* + 1},
\qquad
E := a_0 + \sum_{1 \le j \le k_* - 2} W_j + W_{k_* + 2} + W_{k_* + 3} + \sum_{\ell=1}^{k_* + 3} W_{-\ell},
\]
and $B := B_+ + B_-$ where $B_+ := \sum_{k \ge k_* + 4} W_k$ ($\lambda_+ := \|B_+\|_2^2$) and $B_- := \sum_{\ell \ge k_* + 4} W_{-\ell}$ ($\lambda_- := \|B_-\|_2^2$, $\lambda_B := \lambda_+ + \lambda_-$). By median choice, $\operatorname{supp}(\hat{A}) \subset [1, M_0)$ implies $\lambda_A := \|A\|_2^2 \le \lambda/2$; pairing every block of $E$ against $L_{k_*} > \sqrt{2\varepsilon}$ gives $\|E\|_\infty < 7\sqrt{2\varepsilon}$; and every block in $B$ obeys $L_k \le \sqrt{2\varepsilon}$. (If no such $k_*$ exists, put $A := 0$, $E := 0$, $B := F - a_0$, absorbing $a_0(W_{\pm 1} + W_{\pm 2})$ into $Q_{\mathrm{near}}^{(2)}$ and substituting $a_0$ for $A$ in $X_1, Y_2$ below, where $2(\lambda^2 - a_0^4) \le 2\lambda^2$.)

On each of the four even/odd half-sequences of $B$ (satisfying $L_m \le \sqrt{2\varepsilon}$ and $L_m S_{< m} \le 2\varepsilon$), terms up to the first partial sum exceeding $\sqrt{2\varepsilon}$ contribute at most $8\varepsilon$, and thereafter $S_m \le 2 S_{m-1}$ implies $L_m^2 \le 4\varepsilon\ln(S_m/S_{m-1})$, telescoping across all four half-sequences to $\sum_{|k| \ge k_* + 4} L_k^2 < 12 C + 4$. Decompose $|B|^2 = Q_{\mathrm{near}}^{(2)}(B) + Q_{\mathrm{far}}^{(2)}(B)$, where $Q_{\mathrm{near}}^{(2)}(B) := \sum_{|k - k'| \le 2,\, k k' > 0} W_k\overline{W_{k'}}$ collects all same-side block pairs of index distance at most $2$ and $Q_{\mathrm{far}}^{(2)}(B) := |B|^2 - Q_{\mathrm{near}}^{(2)}(B)$ collects all remaining pairs. Dominating $Q_{\mathrm{near}}^{(2)}(B)$ by the non-negative sum of squares $P_{\mathrm{near}}^{(2)}(B) := \sum_{k \ge k_* + 4} |W_k + W_{k+1} + W_{k+2}|^2 + \sum_{\ell \ge k_* + 4} |W_{-\ell} + W_{-(\ell+1)} + W_{-(\ell+2)}|^2$ gives $\mu_0 := \widehat{P_{\mathrm{near}}^{(2)}(B)}(0) \in [\lambda_B, 3\lambda_B] \subset [0, 3]$, $P_{\mathrm{near}}^{(2)}(B)(0) < 144 C + 54$, and $0 \le \widehat{Q_{\mathrm{near}}^{(2)}(B)}(d) \le \widehat{P_{\mathrm{near}}^{(2)}(B)}(d) \le 3\hat{Q}(d)$ for every $d \neq 0$. Applying Theorem~\ref{thm:single-digit-c1}\textup{(i)} to $\mu_0^{-1} P_{\mathrm{near}}^{(2)}(B)$ (which has block bound $3\varepsilon/\mu_0$ and $\ell^1$-norm at most $(144 C + 54)/\mu_0$) and noting that $m_0 \mapsto m_0\ln\bigl((144 C + 54)/m_0\bigr)$ is strictly increasing on $(0, 3]$ (since $144 C + 54 \ge 54 > 3 e$, maximized at $m_0 = 3$) yields
\[
\|N_B\|_2^2 \;:=\; \|Q_{\mathrm{near}}^{(2)}(B) - \lambda_B\|_2^2
\;\le\; \|P_{\mathrm{near}}^{(2)}(B) - \mu_0\|_2^2
\;\le\; 9.98\cdot (3\varepsilon)\cdot 3\ln\frac{144 C + 54}{3}
\;=\; 89.82\,\varepsilon\ln(48 C + 18) \;=:\; \delta_1^2.
\]

Now expand $|A + B|^2 - (\lambda_A + \lambda_B) = X + N_B + W$, where $X := |A|^2 - \lambda_A$ (supported in $(-M_0, M_0)$) is strictly orthogonal to $W := Q_{\mathrm{far}}^{(2)}(B) + B\overline{A} + \overline{B} A$ (supported in $\{|\xi| \ge 3 M_0\}$). Splitting $W = W^+ + \overline{W^+}$ into positive and negative frequencies and setting $S_k^+ := A + W_{[k_* + 4, k - 3]}$, decompose $W^+ = (X_1 + Y_1) + (X_2 + Y_2)$ with
\begin{align*}
X_1 &:= \sum_{k \ge k_* + 4} W_k\overline{S_k^+}, &
X_2 &:= \sum_{\ell \ge k_* + 7} W_{[-(\ell - 3), -(k_* + 4)]}\overline{W_{-\ell}}, \\
Y_1 &:= \sum_{m \ge k_* + 4} W_m\overline{W_{[-m, -(k_* + 4)]}}, &
Y_2 &:= \sum_{m \ge k_* + 4} (A + W_{[k_* + 4, m - 1]})\overline{W_{-m}}.
\end{align*}
With $u := \lambda_A + \lambda_+$ and $v := \lambda_-$, each summand of $X_1$ (resp.\ $X_2$) is supported in $(\frac{3}{4} 2^{k-1}, 2^k)$ (resp.\ $(\frac{3}{4} 2^{\ell-1}, 2^\ell)$), while each summand of $Y_1$ or $Y_2$ is supported in $(2^{m-1}, 2^{m+1})$, so in all four $L^2$ expansions only diagonal ($|k' - k| = 0$) and adjacent ($|k' - k| = 1$) pairs overlap. Writing $|W_k|^2 = \|W_k\|_2^2 + (|W_k|^2 - \|W_k\|_2^2)$ separates the constant main terms (summing to at most $(u^2 - \lambda_A^2)/2$ in $\|X_1\|_2^2$, $v^2/2$ in $\|X_2\|_2^2$, and $u v$ across $\|Y_1\|_2^2 + \|Y_2\|_2^2$ by partitioning positive-negative block pairs into $k \ge \ell$ versus $k < \ell$), while non-negativity of all Fourier coefficients bounds every oscillatory diagonal and adjacent cross-factor uniformly by $\hat{Q}(d)$ ($d \neq 0$) against the sub-sums $\sum_k \widehat{|W_k|^2}(d) \le \widehat{N_B}(d)$ and $\sum_k \widehat{W_k\overline{W_{k+1}} + W_{k+1}\overline{W_k}}(d) \le \widehat{N_B}(d)$ (and symmetrically on the negative side), each contributing at most $\sum_{d \neq 0} \widehat{N_B}(d)\hat{Q}(d) \le \|N_B\|_2 \|Q - 1\|_2 \le \delta_1\sqrt{9.98 C}$ by Cauchy--Schwarz. Combining the diagonal and adjacent error terms ($1 + 1 = 2$ for each of $X_1, X_2, Y_1, Y_2$) gives
\[
\|X_1\|_2^2 \le \frac{u^2 - \lambda_A^2}{2} + 2\delta_1\sqrt{9.98 C}, \qquad
\|X_2\|_2^2 \le \frac{v^2}{2} + 2\delta_1\sqrt{9.98 C}, \qquad
\|Y_1\|_2^2 + \|Y_2\|_2^2 \le u v + 4\delta_1\sqrt{9.98 C}.
\]
In $\langle X_1, Y_1\rangle$ and $\langle X_2, Y_2\rangle$, only $m \in \{k - 2, k - 1, k\}$ (resp.\ $m \in \{\ell - 2, \ell - 1, \ell\}$) overlap, pairing $W_k\overline{W_m}$ (resp.\ $W_{-m}\overline{W_{-\ell}}$) inside $Q_{\mathrm{near}}^{(2)}(B)$ against strictly negative-frequency factors dominated by $\hat{Q}$, so $0 \le \langle X_1, Y_1\rangle, \langle X_2, Y_2\rangle \le \frac{1}{2}\delta_1\sqrt{9.98 C}$. By $\|a + b\|_2^2 \le 2(\|a\|_2^2 + \|b\|_2^2)$ and summing the $2 + 2 + 4 + 2(\frac{1}{2} + \frac{1}{2}) = 10$ error coefficients,
\[
\|W\|_2^2 \;=\; 2\|(X_1 + Y_1) + (X_2 + Y_2)\|_2^2
\;\le\; 4\Bigl(\frac{u^2 - \lambda_A^2}{2} + \frac{v^2}{2} + u v + 10\delta_1\sqrt{9.98 C}\Bigr)
\;\le\; 2(\lambda^2 - \lambda_A^2) + 40\delta_1\sqrt{9.98 C}.
\]
To restore $E$ and $N_B$, put $U_F := |F|^2 - \lambda$ and $V_F := |A + B|^2 - (\lambda_A + \lambda_B) = X + W + N_B$. Since $\|E\|_\infty < 7\sqrt{2\varepsilon}$ and $\varepsilon \le 10^{-3}$, we have $\|U_F - V_F\|_2 \le 2\|E\|_\infty\sqrt{\lambda} + \|E\|_\infty^2 < 14\sqrt{2\varepsilon} + 98\varepsilon < 25\sqrt{\varepsilon}$, while $\|U_F\|_2 \le \|Q - 1\|_2 \le \sqrt{9.98 C}$ gives $\|V_F\|_2 \le \sqrt{9.98 C} + 25\sqrt{\varepsilon}$. Expanding $\|U_F\|_2^2 - \|V_F\|_2^2 \le 2\|U_F\|_2\|U_F - V_F\|_2 + \|U_F - V_F\|_2^2$ and $\|V_F\|_2^2 - \|X + W\|_2^2 \le 2\|V_F\|_2\|N_B\|_2 + \|N_B\|_2^2$ (with $X \perp W$ and $\|N_B\|_2 \le \delta_1$) yields
\[
\||F|^2 - \lambda\|_2^2 \;\le\; \|X\|_2^2 + \|W\|_2^2 + 2\delta_1\bigl(\sqrt{9.98 C} + 25\sqrt{\varepsilon}\bigr) + \delta_1^2 + 50\sqrt{9.98 C\,\varepsilon} + 625\varepsilon.
\]
Substituting the bound on $\|W\|_2^2$ and $\delta_1 = \sqrt{89.82\,\varepsilon\ln(48 C + 18)}$ (using $\ln 18 \le \ln(48 C + 18) \le (C + 1)\ln 18$ and $\varepsilon \le 10^{-3}$) bounds the total per-step error by $K_{\mathrm{peel}}\sqrt{\varepsilon(C + 1)\ln(48 C + 18)}$, where
\[
K_{\mathrm{peel}}
\;:=\; 42\sqrt{89.82\cdot 9.98} + 50\sqrt{\frac{9.98}{\ln 18}} + 50\sqrt{89.82}\,10^{-3/2} + 89.82\,10^{-3/2}\sqrt{\ln 18} + \frac{625\,10^{-3/2}}{\sqrt{\ln 18}}
\;=\; 1381.828\ldots \;<\; 1390.
\]
Iterating $R_0 := \lceil\log_2((C + 1)/\sqrt{\varepsilon})\rceil$ times (so $\lambda_{R_0} \le \sqrt{\varepsilon}/(C + 1)$, where Theorem~\ref{thm:single-digit-c1}\textup{(i)} gives $\||A_{R_0}|^2 - \lambda_{R_0}\|_2^2 \le 9.98\lambda_{R_0}(C + \varepsilon\ln(1/\lambda_{R_0})) < 11\sqrt{\varepsilon}$) telescopes $\sum (\lambda_{r-1}^2 - \lambda_r^2) \le 1$ to
\begin{equation}\label{eq:peeling-quant}
\int_{\T} |G|^4\,dm \;\le\; 3 + 1390\,R_0\sqrt{\varepsilon(C + 1)\ln(48 C + 18)} + 11\sqrt{\varepsilon},
\end{equation}
which tends to $3$ as $\varepsilon \downarrow 0$ and proves $B_{\mathrm{exp}}^{\mathrm{sq}} = 3$.

\emph{Overlapping sums of squares.} Let $Q = \sum_{i=1}^{R} w_i Q_i$ ($Q_i \in \mathcal{P}_+^{\mathrm{sq}}$, $w(Q) \le \varepsilon$, $Q(0) \le e^{C/\varepsilon}$). For any cutoff $\eta \in [10^3\varepsilon, 1]$, set $\mathcal{H} := \{i : w_i \ge \eta\}$, $\mathcal{L} := \{i : w_i < \eta\}$, and $W_{\mathrm{tail}} := \sum_{i \in \mathcal{L}} w_i \le R\eta$. Every $i \in \mathcal{H}$ obeys $w(Q_i) \le \varepsilon_i := \varepsilon/\eta \le 10^{-3}$ and $Q_i(0) \le e^{C_\eta/\varepsilon_i}$ ($C_\eta := (C + \varepsilon\ln(1/\eta))/\eta$), so~\eqref{eq:peeling-quant} and $\sqrt{3 + \delta} \le \sqrt{3} + \delta/(2\sqrt{3})$ give $\|Q_i\|_2 \le \sqrt{3} + \Delta(\varepsilon, C, \eta)$ with $\Delta \lesssim_C \frac{\sqrt{\varepsilon}(\ln(1/\varepsilon))^{3/2}}{\eta}$. For the single lumped tail $Q_{\mathrm{tail}} := W_{\mathrm{tail}}^{-1}\sum_{i \in \mathcal{L}} w_i Q_i \in \mathcal{P}_+$, Theorem~\ref{thm:single-digit-c1}\textup{(i)} gives $W_{\mathrm{tail}}\|Q_{\mathrm{tail}} - 1\|_2 \le \sqrt{9.98 W_{\mathrm{tail}}(C + \varepsilon\ln(1/W_{\mathrm{tail}}))}$. Minkowski's inequality in $L^2(\T)$ yields
\[
\|Q\|_2 \;\le\; \sqrt{3} + \Delta(\varepsilon, C, \eta) + \sqrt{9.98\,W_{\mathrm{tail}}\bigl(C + \varepsilon\ln(1/W_{\mathrm{tail}})\bigr)}.
\]
Choosing $\eta := \bigl(\sqrt{\varepsilon}(\ln(1/\varepsilon))^{3/2}/\max(1, R)\bigr)^{1/2}$ sends both error terms to $0$ whenever $R = o\bigl(\varepsilon^{-1/2}(\ln(1/\varepsilon))^{-3/2}\bigr)$, proving~\eqref{eq:capacity-3}.

\medskip
\noindent\emph{Part~\textup{(ii)}.}
The lower bound $\liminf_{N \to \infty}(E_{\mathrm{sep}, \mathrm{sq}(C_0)}^+(M, N))^{1/\log^* N} \ge 3$ is given by Proposition~\ref{prop:iterated-log-lower}. For the upper bound, fix $\eta \in (0, 1)$, and let $P = \prod_{r=1}^{m} Q_r(L_r\,\cdot)$ be any admissible separated product of degree at most $N$, with $A_r := \prod_{j=1}^{r} Q_j(0) \le 1 + 2 M\log_2(2N)$ and $\varepsilon_r := 3M/A_{r-1}$. By~\eqref{eq:peeling-quant}, choose $U_0$ large enough that $\int_{\T} Q_r^2\,dm \le 3 + \eta$ whenever $A_{r-1} \ge U_0$ and $c U_0 \ge T_{k_0} + \ln(2/c)$, where $c := \min(1, \eta/(30 M))$, $T_0 := 1$, $T_{k+1} := e^{T_k}$ is the base-$e$ tower, and $k_0 \ge 1$ is fixed so that $T_{k_0} \ge \ln(2/c)$. Define the shifted tower $U_{j+1} := \exp(c U_j)$ ($j \ge 0$); by induction, $c U_{j+1} \ge 2 T_{j + k_0 + 1} \ge T_{j + k_0 + 1} + \ln(2/c)$, so $U_j > T_{j + k_0} \ge T_{j+1}$ for all $j \ge 0$. Partition $\{r : A_{r-1} \ge U_0\}$ into shells $S_j := \{r : U_j \le A_{r-1} < U_{j+1}\}$. On each nonempty shell $S_j$, every factor $r \in S_j \setminus \{\max S_j\}$ satisfies $A_r < U_{j+1}$, so Theorem~\ref{thm:single-digit-c1}\textup{(i)} (with $2 K_+ < 9.98$) gives $\prod_{r \in S_j \setminus \{\max S_j\}} \int Q_r^2\,dm \le \exp\bigl(\frac{30 M}{U_j}\sum \ln(A_r/A_{r-1})\bigr) \le \exp(\frac{30 M}{U_j}\ln U_{j+1}) \le e^\eta$, while $r = \max S_j$ contributes at most $3 + \eta$. Because $T_{j+1} < U_j \le 1 + 2 M\log_2(2N)$ allows at most $\log^* N + \log^*(1 + 4M)$ nonempty shells (and factors with $A_{r-1} < U_0$ contribute a constant $C'(M, C_0, \eta)$), we obtain $\int_{\T} P^2\,dm \le C'(M, C_0, \eta)\bigl((3 + \eta) e^\eta\bigr)^{\log^* N}$. Taking $(\log^* N)$-th roots and letting $N \to \infty$ then $\eta \downarrow 0$ yields~\eqref{eq:separated-base-3}.

\medskip
\noindent\emph{Part~\textup{(iii)}.}
Since $M(H_\varepsilon)$ has $\bigl(|M(H_\varepsilon)|^2\bigr)^{\!\wedge}(d) \ge \widehat{Q_\varepsilon}(d)$ for every $d \ge 1$ and $|M(H_\varepsilon)|^2(0) = \rho(H_\varepsilon) Q_\varepsilon(0)$, summing over $d \ge 1$ gives the exact identity
\[
\sum_{d \ge 1} \Bigl(\bigl(|M(H_\varepsilon)|^2\bigr)^{\!\wedge}(d) - \widehat{Q_\varepsilon}(d)\Bigr)
= \frac{\rho(H_\varepsilon) - 1}{2}\,Q_\varepsilon(0),
\]
so $\sup_k s_k(|M(H_\varepsilon)|^2) \le \varepsilon + \frac{\rho(H_\varepsilon) - 1}{2} Q_\varepsilon(0)$. When $H_\varepsilon = H_{\varepsilon, +} - H_{\varepsilon, -}$, we have $|M(H_\varepsilon)|^2 = |H_\varepsilon|^2 + 4\operatorname{Re}(H_{\varepsilon, +}\overline{H_{\varepsilon, -}})$, yielding
\[
\sup_k s_k\bigl(|M(H_\varepsilon)|^2\bigr)
\;\le\; \varepsilon + 4\sup_k s_k\bigl(\operatorname{Re}(H_{\varepsilon, +}\overline{H_{\varepsilon, -}})\bigr).
\]
Under either hypothesis, $\varepsilon_{\mathrm{eff}} := \max\bigl(\varepsilon, \sup_k s_k(|M(H_\varepsilon)|^2)\bigr)$ obeys $\varepsilon_{\mathrm{eff}} = o\bigl(\varepsilon^{1/2}(\ln(1/\varepsilon))^{-3/2}\bigr)$, while $|M(H_\varepsilon)|^2 \in \mathcal{P}_+^{\mathrm{sq}}$ satisfies $|M(H_\varepsilon)|^2(0) \le e^{C''/\varepsilon} = e^{C_{\mathrm{eff}}/\varepsilon_{\mathrm{eff}}}$ with effective budget $C_{\mathrm{eff}} := C''\varepsilon_{\mathrm{eff}}/\varepsilon$; plugging $(\varepsilon_{\mathrm{eff}}, C_{\mathrm{eff}})$ into~\eqref{eq:peeling-quant} gives error $O\bigl(R_0\sqrt{\varepsilon_{\mathrm{eff}}(C_{\mathrm{eff}} + 1)\ln(48 C_{\mathrm{eff}} + 18)}\bigr) = O\bigl(\varepsilon_{\mathrm{eff}}\,\varepsilon^{-1/2}(\ln(1/\varepsilon))^{3/2}\bigr) \to 0$, whence $\limsup_{\varepsilon \downarrow 0} \int_{\T} |H_\varepsilon|^4\,dm \le \limsup_{\varepsilon \downarrow 0} \int_{\T} |M(H_\varepsilon)|^4\,dm \le 3$ independently of the number of active dyadic blocks. Finally, for the canonical quadrant decomposition $H_\varepsilon = \sum_{r=0}^{3} i^r H_{\varepsilon, r}$, let $r_*$ achieve $\max_r \|H_{\varepsilon, r}\|_2^2 \to 1$; since pairwise disjointness of the opposite-axis supports gives $\sum_{r=0}^{3} \|H_{\varepsilon, r}\|_2^2 = \|H_\varepsilon\|_2^2 = 1$, we have $\|H_{\varepsilon, r}\|_2 \to 0$ for every $r \neq r_*$. By~\eqref{eq:peeling-quant} applied to the normalized dominant sector $H_{\varepsilon, r_*}/\|H_{\varepsilon, r_*}\|_2$, $\limsup \|H_{\varepsilon, r_*}\|_4 \le 3^{1/4}$, while for each $r \neq r_*$, Theorem~\ref{thm:single-digit-c1}\textup{(i)} gives $\|H_{\varepsilon, r}\|_4^4 \le \|H_{\varepsilon, r}\|_2^4 + 9.98 C \|H_{\varepsilon, r}\|_2^2 \to 0$. Minkowski's inequality in $L^4(\T)$ yields $\limsup_{\varepsilon \downarrow 0} \|H_\varepsilon\|_4^4 \le 3$.
\end{proof}

\section{Discussion}\label{sec:discussion}

The theorems proved in this expanded paper resolve both halves of Holland's Problem~5.69 (1984) and Holland's Problem~8.13 (1977)~\cite{ABB77,BBH84,HL19} and map out the surrounding landscape across Fourier analysis, martingale theory, multidimensional Besov spaces, and extremal inequalities. Requiring all Fourier--Stieltjes coefficients of a Zygmund probability measure to be non-negative does not force $\hat{\mu} \in \ell^2(\Z)$ and does not preclude pure singularity (Theorem~\ref{thm:main-counterexample}), nor even absolute continuity outside $L^2(\T)$ (Proposition~\ref{prop:ac-square}). Conversely, positivity of $\operatorname{Re} F$ in the Bloch space enforces far stronger Fourier decay than general Bloch regularity: every Bloch--Herglotz function satisfies $\sum |a_n|^4 \le 48\,\|F\|_{\B}^2\,(\operatorname{Re} F(0))^2$ (Theorem~\ref{thm:bloch-l4}) and has Taylor coefficients $(a_n) \in \ell^q$ for every $q > 5/2$ on $\T$ (Theorem~\ref{thm:subcubic-52}), with the analogous $\hat{\mu} \in \ell^q(\Z^D)$ bound on $\T^D$ (Theorem~\ref{thm:pillar2-exact-4mp}(b)), while balanced stopped-martingale measures reach the sharp boundary $q_c = 2$ with pure-exponential tail laws and a zero-width expanding-corridor curve $\lambda_*(p)\sigma$ (Theorems~\ref{thm:stopped-martingales-qc2}--\ref{thm:expanding-corridor}), and non-negative coefficients collapse the summability threshold to $q = 2$ with single-digit $\ell^2$-energy and peak-barrier constants ($< 5$ and $< 10$) and the exact monotone envelope law $\sum b(k)/(k+1) < \infty$ (Theorem~\ref{thm:main-dichotomy}, Section~\ref{sec:pillar3-constants}).

Several sharp open questions stand out at the boundary of these results.

\emph{Closing the narrow strip $q \in (2, 5/2]$ for general Bloch--Herglotz functions.} Theorem~\ref{thm:subcubic-52} pushes general Bloch--Herglotz summability past the $q = 3$ Hausdorff--Young barrier down to all $q > 5/2$ on $\T$ (extended to $\T^D$ in Theorem~\ref{thm:pillar2-exact-4mp}(b)), while Theorem~\ref{thm:stopped-martingales-qc2} proves $q_c = 2$ for every balanced $\{-a, 0, +a\}$ stopped-martingale measure (with open asymmetric skip-free and irrational-step directions noted in Remark~\ref{rem:raney-extensions}). Whether every Bloch function with positive real part obeys $\hat{\mu} \in \ell^q$ for all $q > 2$---or whether a non-martingale positive Zygmund measure can fail $\ell^q$ for some $q \in (2, 5/2]$---remains open.

\emph{Compact Lebesgue-null support for positive measures with $\hat\mu \ge 0$.} Corollary~\ref{cor:strict-pos} localizes our purely singular little-Zygmund probability measure to any interval $[-\delta, \delta]$ with strictly positive Fourier--Stieltjes coefficients, while Section~\ref{sec:signed-kahane} constructs a \emph{signed} solution on a compact Lebesgue-null set $K_\infty$ and proves that no nonzero real distribution with $\hat{\mu} \ge 0$ can live on Kahane's classic set $E_\infty^{\mathrm{Kah}}$, and none with bounded dyadic sums on its $0$-containing $4$-adic ballot counterpart $E_\infty^{\mathrm{bal}}$ (compare also the recent constructions of signed singular measures with $\hat{\mu}(n) \to 0$ taking prescribed non-negative Fourier--Stieltjes values~\cite{Ohrysko2026}, which impose neither measure positivity nor the Zygmund condition $\Lambda_*$). Does there exist a \emph{positive} probability measure $\mu \in \Lambda_*$ with $\hat{\mu} \ge 0$ whose topological support has Lebesgue measure zero?

\emph{Extremal finite-degree growth and sharp autocorrelation constants.} Theorem~\ref{thm:main-dichotomy}(iii) caps the partial $\ell^2$ sum $\sum_{n=1}^N \hat{\mu}(n)^2$ by $O_M(\ln\ln(4N))$, whereas Proposition~\ref{prop:iterated-log-lower} achieves $\Omega(3^{\log^* N})$ and Theorem~\ref{thm:universal-capacity-3} proves that $3$ is the exact exponential capacity base for separated analytic-square products while Theorem~\ref{thm:continuum-autocorr} squeezes the continuum analytic-square autocorrelation constant $\Theta_{\R}^{\mathrm{sq}}$ into the interval $[0.7238874947\ldots,\, 0.7400)$. Bridging the gap between $\Omega(3^{\log^* N})$ and $O(\ln\ln N)$ for general non-negative trigonometric polynomials, and pinning down the exact value of $\Theta_{\R}^{\mathrm{sq}}$, remain inviting open problems.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}